\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[hmargin=24mm,vmargin=24mm]{geometry}
\usepackage{xcolor}
\usepackage[title,titletoc]{appendix}
\usepackage[hidelinks,pdfusetitle,hypertexnames=false]{hyperref}

\hypersetup{bookmarksdepth=3}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\E}{\mathbb E}

\title{A Subexponential-Time Approximation Scheme for Weighted Completion Time on Identical Machines}
\author{Klaus Jansen, University of Kiel}
\date{17. December 2026}
\begin{document}\maketitle
\vspace{-2em}
\begin{abstract}
We consider the problem of scheduling jobs with arbitrary positive processing
times and weights on $m$ identical parallel machines so as to minimize
total weighted completion time. We give a deterministic approximation scheme
with bit running time
$O(|I|+m+n\log^c(2n))+2^{O(\varepsilon^{-1/2}\log(1/\varepsilon))}$,
where $|I|$ is the binary input length, $n$ is the number of jobs, and
$c$ is an absolute constant. This answers a question of Chen, Tao and Verschae.
The accuracy term is also bounded by $(1/\varepsilon)^{O(m)}$,
and for $m$ at least a sufficiently large constant times
$\varepsilon^{-2}$ it is polynomial in $1/\varepsilon$.
Our approach combines a compressed representation of ordered machine loads
with a recursive decomposition of the machine lists within each density
interval. For many machines we instead round path multiplicities,
preserving exact job quotas and controlling the cost of joining the
rounded segments. We obtain the same bounds on a sequential bit machine
with polynomially bounded integer arithmetic operands and results.
%Large physical values are represented by short coefficients and separately
%stored scale tags; raw input strings and implicit tape positions are not
%materialized as arithmetic integers.
\end{abstract}

%\tableofcontents
%\clearpage

\section{Introduction}
In the problem $P\|\sum_j w_j C_j$, a set $J$ of $n$ jobs with processing
times $p_j>0$ and weights $w_j>0$ is to be scheduled on $m$ identical
machines. All jobs are available at time zero. Each job is processed
without interruption on a single machine. We minimize
$\sum_{j\in J} w_jC_j$, where $C_j$ is its completion time, and write
$\OPT$ for the minimum. The processing times, weights and tolerance
are given as binary rationals. Let $L=|I|$ denote the binary input
length, including the tolerance, and put $N=n+m+2$.

For a fixed assignment of jobs to machines, Smith's rule orders the jobs
on each machine by nonincreasing density $d_j=w_j/p_j$~\cite{lit-smith}.
Thus the difficulty lies in choosing the assignment.
Skutella and Woeginger~\cite{lit-sw} devised a polynomial-time
approximation scheme for this problem. Chen, Tao and Verschae
obtained a subexponential dependence on $1/\varepsilon$ for minimizing
the sum of squared machine loads and asked whether such a dependence
is also possible for arbitrary job weights
\cite[Sections~1.3 and~4]{lit-ctv}. We answer their question in the
affirmative.

Put $k=\lceil1/\varepsilon\rceil$. Throughout the main results
assume $n,m\ge1$ and $0<\varepsilon\le1/2$. Let $K$ be the least
power of two at least $C_{\rm alg}/\varepsilon$, where $C_{\rm alg}\ge2$
is a sufficiently large absolute power of two. Thus $K=\Theta(k)$.

\begin{theorem}[Subexponential-time approximation scheme]\label{th:main-general}
There is a deterministic algorithm returning a nonpreemptive schedule
of cost at most $(1+\varepsilon)\OPT$ in bit time
\[
 O\bigl(L+m+n\log^c(2n)\bigr)+2^{O(\sqrt k\log(2k))},
\]
where $c$ is an absolute constant.
\end{theorem}

\begin{theorem}[Dependence on the number of machines]\label{th:intro-regimes}
The accuracy-dependent term of Theorem~\ref{th:main-general} can be
replaced by
\[
 \begin{cases}
 K^{O(\min\{m,\sqrt K\})},&m<K^2,\\
 K^{O(1)},&m\ge K^2.
 \end{cases}
\]
The additive bit time remains $O(L+m+n\log^c(2n))$, for a possibly
larger absolute $c$.
\end{theorem}

\begin{theorem}[Bounded integer arithmetic]\label{th:intro-bounded}
The algorithms of Theorems~\ref{th:main-general} and~\ref{th:intro-regimes}
can be implemented on a machine with sequential input and output and
a fixed number of sequential work tapes, without a general-purpose LP
solver, in the stated time bounds. Every integer arithmetic operand
and result has magnitude $(2+L)^{O(1)}$.
\end{theorem}

The output gives the jobs on each machine, with a delimiter for each
empty list. The arithmetic bound concerns integers actually used in
computations: a short coefficient and a scale exponent may represent
a number of much larger magnitude; work-tape positions are implicit.
Section~\ref{sec:bounded} makes this model precise.

When $n\le m$, the optimum is obtained by assigning each job to its
own machine. We henceforth assume $m<n$.
For $1/2<\varepsilon\le1$ it suffices to use tolerance $1/2$.
Throughout, all constants hidden in asymptotic notation are absolute
unless a dependence is explicitly specified. We use $\poly(\cdot)$
for a polynomial in its arguments and $\|\cdot\|_2$ for the
Euclidean norm on finite vectors. For $x>0$ we write
$\lceil x\rceil_2=2^{\lceil\log_2 x\rceil}$ and
$\lfloor x\rfloor_2=2^{\lfloor\log_2 x\rfloor}$; set
$\lfloor0\rfloor_2=0$. Ceiling and floor with a mesh subscript $\rho$
will be stated explicitly whenever they denote rounding to multiples
of $\rho$.

The proof first develops a block algorithm with the worst-case accuracy
term using exact rational arithmetic (Sections~\ref{sec:algorithms}--\ref{sec:running}).
Section~\ref{sec:regimes} proves the refined bounds in Theorem~\ref{th:intro-regimes}.
Section~\ref{sec:bounded} implements these constructions with
polynomially bounded integers, proving
Theorem~\ref{th:intro-bounded}. The latter implementation does not
invoke a general-purpose LP solver. The proof of the implementation is
placed in Appendix~\ref{app:bounded-proof}. The proof uses the standard
linear programming duality and network flow facts stated where needed.
Appendices~\ref{app:sw-direct} and~\ref{app:sh-direct} concern
comparisons with earlier computational results; the approximation
algorithm itself is unconditional.

\subsection{Earlier algorithms and conditional lower bounds}
Skutella and Woeginger group consecutive geometric density classes.
Their randomized scheme chooses the offset of the grouping uniformly;
their deterministic scheme tries every offset and joins the partial
schedules~\cite[Sections~4.1 and~4.3]{lit-sw}. Epstein and Levin use
related shifting for uniformly related machines: they increase the
weights of selected jobs to create gaps between density ranges, try
all shifts, and concatenate schedules for the separated
ranges~\cite[pp.~25:8--25:9]{lit-el}. Here, for a density block
$[\ell,u)$, we use both $p_j^+=p_j+2w_j/u$ and
$w_j^+=w_j+2\ell p_j$. Lemma~\ref{lem:block} shows how these endpoint
terms pay for waiting between blocks and bounds their cost on average
over the offsets.

With $k=\lceil1/\varepsilon\rceil$, the original rounding and
configuration ILP of Skutella and Woeginger~\cite{lit-sw}, implemented
with the few-row solver of Jansen and Rohwedder~\cite{jr}, give a
deterministic upper bound of $2^{2^{O(k^2\log(2k))}}|I|^{O(1)}$.
Appendix~\ref{app:sw-direct} derives this implementation bound.
Chen, Tao and Verschae~\cite[Theorem~2]{lit-ctv} prove under ETH
that, for every fixed $q>1$ and $0<\gamma<1/2$, a PTAS for
$\sum_i L_i^q$ cannot run in $2^{O(k^{1/2-\gamma})}+n^{O(1)}$
time, where $L_i$ is the load on machine $i$.
Their reduction for $q=2$, combined with the Max-3SAT gap under
the Satisfiability Hypothesis (SH, equivalently weak ETH)~\cite{mit},
gives the following consequence for our objective.

\begin{corollary}[Conditional lower bound]\label{cor:intro-sh}
Assume SH. For every fixed $0<\gamma<1/2$, there is no deterministic
$(1+\varepsilon)$-approximation algorithm for
$P\|\sum_j w_j C_j$ with running time
$2^{O(k^{1/2-\gamma})}|I|^{O(1)}$, even if $w_j=p_j$ for every job.
\end{corollary}
Appendix~\ref{app:sh-direct} gives the short transfer argument.

\paragraph{Summary of the accuracy dependence.}
Since $K=\Theta(k)$,
Theorem~\ref{th:intro-regimes} has the following consequences, in
each case in addition to the term $O(L+m+n\log^c(2n))$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Number of machines & Accuracy-dependent term\\
\midrule
$m<\sqrt K$ & $K^{O(m)}$ (FPTAS for fixed $m$)\\
$\sqrt K\le m<K^2$ & $2^{O(\sqrt K\log K)}$\\
$m\ge K^2$ & $K^{O(1)}$\\
\bottomrule
\end{tabular}
\end{center}
The exponent $1/2$ in $k$ cannot be reduced by a fixed positive
constant under SH. This does not exclude improvements by logarithmic
factors. The upper bound is unconditional.

\subsection{Cost identities and notation}\label{sec:load-identity}
An idle period can be removed without increasing any completion time.
For consecutive jobs $j,k$, the cost of $(j,k)$ minus the cost of
$(k,j)$ is $p_jw_k-p_kw_j$. This proves Smith's rule by adjacent
interchanges. Fix an arbitrary order on tied densities.

For a list $A=(j_1,\ldots,j_s)$, let
\[
 P(A)=\sum_{j\in A}p_j,\qquad W(A)=\sum_{j\in A}w_j,\qquad
 F(A)=\sum_{t=1}^s w_{j_t}\sum_{v=1}^t p_{j_v}.
\]
All three quantities are zero for the empty list. We use the same
notation for modified instances with their respective job data.
For any two disjoint lists $A,B$, concatenation satisfies
\begin{equation}\label{eq:list-concat}
 F(A\circ B)=F(A)+F(B)+P(A)W(B).
\end{equation}
Indeed, every job in $B$ starts $P(A)$ time units later. In particular
a list $B$ starting at time $x$ has cost $F(B)+xW(B)$.

For Smith-ordered machine lists $A_1,\ldots,A_m$, let
$r_1>\cdots>r_h>0$ be the distinct densities and set $r_{h+1}=0$.
Put $P_{it}=\sum_{j\in A_i:\,d_j\ge r_t}p_j$ and $P_{i0}=0$.
For a job $j$ of density $r_t$ with start time $S_j$,
\[
 2w_jC_j=p_jw_j+r_t(C_j^2-S_j^2).
\]
Summing first within each density on a machine and then over the machines
gives
\begin{equation}\label{eq:discrete-profile}
 \sum_i F(A_i)=\frac12\sum_{j\in J}p_jw_j+
       \frac12\sum_{t=1}^h(r_t-r_{t+1})\sum_iP_{it}^2 .
\end{equation}
Equivalent expressions appear in~\cite[Lemma~2.1]{lit-sw}
and~\cite[Lemma~2]{lit-kk}. If $w_j=p_j$ for every job, then
\eqref{eq:discrete-profile} becomes
$\frac12\sum_jp_j^2+\frac12\sum_iL_i^2$, where $L_i=P_{ih}$.
This gives the correspondence with squared-load minimization used in
Appendix~\ref{app:sh-direct}.

\subsection{Overview of the approach}
Skutella and Woeginger partition the jobs by density, aggregate small
jobs and join independently computed lists~\cite{lit-sw}. Their block
algorithm enumerates configurations, each describing an entire machine
list. We use the same density order and replace the configuration enumeration by algorithms adapted to the
number of machines. For $m<\sqrt K$, each coordinate of a rounded
machine-load vector ranges over polynomially many values in $K$.
Keeping the whole vector therefore takes $K^{O(m)}$ time.
For $m\ge K^2$, rounding fractional path multiplicities and matching
jobs to the rounded paths incurs an error of order
$(1/K+K/m)Z$ on a block of optimum cost $Z$
(Lemma~\ref{lem:band-round}); here $K/m\le1/K$.
Neither estimate suffices throughout $\sqrt K\le m<K^2$:
the load-vector table would have too many coordinates, while the
second error term can be too large. Algorithm A addresses this
intermediate range by combining the following two calculations.

\paragraph{The relation to earlier dynamic programs.}
Algorithm A is a dynamic program with representative partial schedules.
The exact load-state approach goes back to Rothkopf and to Lawler and
Moore~\cite{rothkopf,lm}. Hermelin, Koana and Shabtay tabulate exact
load deviations after each distinct density~\cite[Section~4.4]{hks}.
Trimming dynamic programs for scheduling goes back to
Sahni~\cite{sahni}; Woeginger gives general sufficient conditions for
an FPTAS~\cite{woeg-dp}. In our dynamic program each index has one designated representative.
Its guarantee holds for every multiset of later lists, which may be
permuted on the identical machines. We exploit this last freedom as follows.

\paragraph{Between intervals.}
Suppose the available machines have loads
$x_1\le\cdots\le x_m$. If the remaining jobs have been divided into
lists of weights $v_1\ge\cdots\ge v_m$, the least possible cost of
delaying these lists is $\sum_i x_i v_i$. Put $v_{m+1}=0$. Then
\[
 \sum_{i=1}^m x_i v_i
  =\sum_{i=1}^m (v_i-v_{i+1})(x_1+\cdots+x_i).
\]
Thus it suffices to approximate the partial sums of the ordered loads.
Where neighboring loads are close we store one row for a whole group
of ranks. Where they differ substantially we split the group. This
gives a test for putting two partial schedules in the same table entry
before any of the weights $v_i$ are known. The entry contains an actual
schedule, so its cost on the jobs already assigned is known exactly.

\paragraph{Within one interval.}
Inserting job $(p,w)$ at a position with preceding processing time $X$
and following weight $V$ increases cost by $w(X+p)+pV$. Its own
cost $wp$ is the same at every position. The choice of position
therefore depends on the linear expression $wX+pV$. In an optimal
assignment a position with a larger $X$ can have only a smaller or
equal $V$: otherwise interchanging the two continuations saves cost.
The ordered pairs $(X,V)$ allow us to round times and weights together
and count how many pieces of machine lists start or end at each
rounded position. Using a path for each machine is classical. Kramer,
Dell'Amico and Iori~\cite[Section~4]{kdi} give exact arc-flow
formulations for this objective with time as the vertex coordinate.
Here a vertex represents rounded values of both $X$ and $V$.
Equal numbers of entrances and exits let us join the pieces. Controlling the cost of that joining, and the number
of positions that a single computation must distinguish, is the
main part of the proof.

\paragraph{How the logarithmic factor is obtained.}
We take $K$ proportional to $1/\varepsilon$. The algorithm can afford
$O(\sqrt K)$ integer counters with polynomial range at a transition.
Three estimates keep the computation within that budget.
First, a rounding argument bounds the increase in the squared-load
integral of all small jobs, permitting a threshold of order $1/\sqrt K$
in normalized units (Lemma~\ref{lem:p-small}).
Second, each graph vertex belongs to the node
where its balance equation is checked. A shift of the interval tree
allows coarser rounding at vertices that must survive many levels
(Section~\ref{p:graph}). Third, decisions that divide the jobs at successive levels have a
total description length $O(\sqrt K\log K)$ along a branch
(Lemma~\ref{lem:job-division} and Section~\ref{p:runtime}).
For this last estimate we charge the mean and the centered part of
a change in processing time separately. Probability is used to prove
that a low-cost choice occurs in a deterministic enumeration.

\subsection{Roadmap and notation}\label{sec:roadmap}
Figure~\ref{fig:roadmap} shows the hierarchy of subproblems and
the points at which the approximation and running-time estimates enter.
Use $n,m,k$ for the original job count, machine count and inverse
accuracy, respectively. All block-local parameters refer to the current
block unless stated otherwise. The actual schedule, not merely its
rounded load vector, is stored at an outer-table entry.

\begin{figure}[p]
\centering
\setlength{\fboxsep}{7pt}
\newcommand{\roadbox}[1]{\fbox{\parbox{0.87\linewidth}{\centering\small #1}}}
\roadbox{\textbf{Original input: $n$ jobs, $m$ machines, accuracy $K$}\\
Try $K$ offsets of the density partition. Lemma~\ref{lem:block}:
endpoint inflation pays for joining blocks.}
\par\smallskip $\downarrow$ \par\smallskip
\roadbox{\textbf{Independent nonempty density blocks}\\
Round sizes and densities; aggregate small jobs.
Lemmas~\ref{lem:round-count}, \ref{lem:work-count},
\ref{lem:p-population}, \ref{lem:p-small}.}
\par\smallskip $\downarrow$ \par\smallskip
\begin{tabular}{@{}p{0.285\linewidth}p{0.285\linewidth}p{0.285\linewidth}@{}}
\centering\textbf{Few} & \centering\textbf{Intermediate} & \centering\arraybackslash\textbf{Many}\\
\centering $m<\sqrt K$ & \centering $\sqrt K\le m<K^2$ &
\centering\arraybackslash $m\ge K^2$\\
Load-vector DP, $K^{O(m)}$ & Algorithm A & Fractional paths, segment rounding, $K^{O(1)}$\\
\end{tabular}
\par\smallskip $\downarrow$ \quad (details of Algorithm A) \par\smallskip
\roadbox{\textbf{Outer DP: one stage per occupied dyadic density interval}\\
Load index, reserved starts, candidate later-weight sequence.
Lemmas~\ref{lem:prefix-replacement}, \ref{lem:p-record}: $O(\sqrt K+\log m)$ cells.}
\par\smallskip $\downarrow$ \par\smallskip
\roadbox{\textbf{Inner DP for the current density interval}\\
Graph $G_t$: rounded preceding time and remaining weight.
Fixed-label division tree; split descriptions and local arc tables.
Lemma~\ref{lem:job-division}: branch description $O(\sqrt K\log K)$ bits.
Section~\ref{p:runtime}: $O(\sqrt K)$ relevant vertices per node.}
\par\smallskip $\downarrow$ \par\smallskip
\roadbox{\textbf{Recover lists, update the outer table}\\
Proposition~\ref{prop:transition}: local score loss $O(mrA^2/K)$.
Lemma~\ref{lem:p-outer}: accumulated block loss $O(Z/K)$.}
\par\smallskip $\downarrow$ \par\smallskip
\roadbox{\textbf{All regimes: restore original jobs, choose the offset, concatenate}\\
Theorem~\ref{th:ratio}: approximation. Theorems~\ref{th:regimes}
and~\ref{th:bounded}: time and integer magnitudes.}
\caption{Algorithmic hierarchy. The middle three boxes expand Algorithm A;
the few- and many-machine algorithms go directly from their own
block subroutines to recovery and offset selection.}\label{fig:roadmap}
\end{figure}

\begin{center}
\small
\begin{tabular}{@{}p{0.22\linewidth}p{0.72\linewidth}@{}}
\toprule
Notation & Meaning and scope\\
\midrule
$L=|I|$ & Binary input length; $L_i$ denotes instead one machine load.\\
$K,H$ & Accuracy parameter and number of offsets ($H=K$). The set $H$ in A3 is local to the high-weight machines.\\
$B=[l,u)$ & Density block; $B_t,B_H,B_W$ are scales for rounded load or weight indices.\\
$r,D_t,J_t$ & Left endpoint of a dyadic density interval, interval at stage $t$, and its job set.\\
$A_0(r),A$ & Average interaction scale in~\eqref{eq:average-scale}; $A=C_0A_0(r)$ in Algorithm A.\\
$Z$ & Optimum of the rounded block $I'_B$ in the approximation analysis.\\
$P(Q),W(Q),F(Q)$ & Length, weight and completion cost at time zero of a job list $Q$.\\
$R_B(x)$ & Index of sorted loads; records rank-cell endpoints and rounded cumulative sums.\\
$x_i,v_i$ & Cell-mean start and true later-list weight in the stage comparison.\\
$u,\lambda_D$ & Vertex scale and scale $2^{-\operatorname{depth}(D)}$ of its tree label $D$.\\
$q_{u,D},\xi,\nu$ & Precision denominator and normalized rounded time and weight coordinates of a graph vertex.\\
$\lambda,\beta_\lambda$ & Division-tree node scale and mean/variance parameter; not a job weight.\\
$s(j),b_j,e_d$ & Class scale, adjusted position coordinate and division tolerance.\\
$\mathcal C_t(S)$ & Best completion cost of the stored prefix with a fixed set of reference suffix lists.\\
\bottomrule
\end{tabular}
\end{center}
Some standard letters occur in independent local calculations.
In Algorithm A, $H$ is a set of reserved machines, not the number of
offsets; $N$ in the division tree denotes a node, not $n+m+2$.
An interval $[L,R)$ in the tree has local endpoints, distinct from
the global input length $L=|I|$. The constant $B$ of the joining proof
is a normalized path-length bound, not a density block $[\ell,u)$.
Use $Z_j$ for the position coordinate, distinct from the block
optimum $Z$. A graph vertex is distinguished from a scalar later
weight by its full tuple. Each local use is defined again before
the corresponding argument.

\paragraph{Order of the absolute constants.}
The following table gives sufficient choices or dependencies. The constants
do not depend on $n,m$ or $\varepsilon$. A bound stated as an absolute
constant in a lemma may be increased without changing any exponent.
First fix the thresholds and path bounds, then the division and
enumeration constants, then the constants of the many-machine rounding,
and finally the overall accuracy multiplier. The symbol $c$ in the
active-job threshold is local to Algorithm A and is not the exponent
of the input logarithm in Theorem~\ref{th:main-general}.
\begin{center}
\small
\begin{tabular}{@{}p{0.14\linewidth}p{0.27\linewidth}p{0.50\linewidth}@{}}
\toprule
Constant & First use / role & Choice and earlier dependencies\\
\midrule
$C_0$ & A2, processing-time scale & Fixed power of two at least one.\\
$c$ & A3, active threshold & $0<c<1/C_0$.\\
$c_4$ & A3.3, admissible arcs & $0<c_4\le1/2$.\\
$C_1,C_2$ & A3, weight and length limits & Both at least $2/C_0$.\\
$C_4$ & A3.3, precision & At least $16/c$.\\
$U_*,B_0$ & A3.3, coordinate bounds & $U_*=\lceil\max\{1,2/C_0+C_2\}\rceil_2$, $B_0=\max\{C_1,2U_*\}$.\\
$B,C_P$ & Section~\ref{p:mix}, path mass and penalty & $B=8B_0$, then $C_P\ge12(B+2)$.\\
$M$ & Section~\ref{p:adjusted}, tree width & $\lceil B_0+2C_P/3+1\rceil_2$.\\
$C'_0$ & Bound~\eqref{eq:node-path-mass} & From position inversion, width and path progress; depends on earlier constants, not $T_*$.\\
$T_*$ & Lemma~\ref{lem:job-division} & $\max\{1,8(B+2)L_\beta,4(B+1)C'_0\}$ or larger; $L_\beta$ is a fixed geometric sum.\\
$C_g,\kappa$ & Grid for tilted assignment & After $T_*$, choose $0<\kappa\le1/(8T_*C_g)$.\\
$C_V$ & Section~\ref{p:runtime} & Covers the relevant-vertex bound with the preceding constants.\\
$C_R$ & Lemma~\ref{lem:p-record} & Covers the index length bound; independent of the tree and $T_*$.\\
$C_3$ & Rounded path transitions & At least one, independent of Algorithm A's division constants.\\
$C_7,S$ & Lemma~\ref{lem:band-round} & Suffix bound from path transitions and a fixed sufficiently large slot threshold.\\
$C_8,c_8,C_9$ & Phase rounding & In this order, satisfy~\eqref{eq:phase-row-budget}; then fix the stopping threshold.\\
$C_{11}, C_{10}$ & Uniform redirections & First bound expected interaction by $C_{11}rAp$, then take $C_{10}\ge C_{11}$ (with projection slack).\\
$C_{\rm alg}$ & Overall precision & Last: a power of two large enough for all approximation constants and absolute minimum-$K$ requirements.\\
\bottomrule
\end{tabular}
\end{center}
In particular the penalty $C_P$ is fixed before $C'_0$ and $T_*$.
The vertex-count proof uses the fixed tree width and position inversion,
not any accuracy-dependent choice of these constants.

\section{The algorithm}\label{sec:algorithms}
The basic algorithm proceeds by decreasing density intervals and
uses the list notation of Section~\ref{sec:load-identity}.
We first describe the construction with exact rational arithmetic.
The final implementation uses the refinements of Sections~\ref{sec:regimes}
and~\ref{sec:bounded}.

\paragraph{Structure of the algorithm.}
If there are at least as many machines as jobs, each job can start at
time zero. Otherwise the algorithm has three steps.

\emph{1. Divide the jobs into blocks.}
The density of job $j$ is $d_j=w_j/p_j$. Put jobs with densities in
$[2^s,2^{s+1})$ in the same interval, for each integer $s$.
Choose $K$ to be the smallest power of two at least
$C_{\rm alg}/\varepsilon$, where $C_{\rm alg}$ is an absolute constant.
A block consists of $K$ consecutive intervals. There are $K$ ways to
choose where these blocks begin, and we try all of them.
Why can we solve blocks independently? If an earlier block occupies a
machine for time $P$, a later list of weight $W$ incurs an additional
cost $PW$. We increase processing times and weights within each block
to cover these costs when the lists are joined. Section~\ref{sec:common-blocks}
proves that at least one choice of block boundaries keeps the total
increase small.

\emph{2. Construct $m$ lists for each block.}
Round the job data, then group equal pairs and replace small jobs as
described below. Use the following three subroutines:
\begin{itemize}
\item If $m<\sqrt K$, use a dynamic program on the vector of rounded
machine loads (Section~\ref{sec:few-machines}).
\item If $\sqrt K\le m<K^2$, use Algorithm A. Retain one partial
schedule per index of sorted machine loads. Extend each such
representative using a recursive dynamic program within the current
density interval.
\item If $m\ge K^2$, compute a fractional distribution of machine
paths, round their segments separately within each interval, and fill
the resulting slots with the prescribed jobs
(Sections~\ref{sec:many-machines} and~\ref{sec:short-flow}).
\end{itemize}

\emph{3. Recover and join the lists.}
Reverse the job replacements, restore jobs set aside during rounding,
and concatenate block lists in decreasing density order. Of the $K$
offsets, choose one minimizing the sum of the inflated block costs
at the prescribed precision. Section~\ref{sec:recover-input} describes
recovery and Section~\ref{sec:short-time} gives the compressed
implementation, which expands only the chosen offset.

\subsection{Rounding one block of jobs}\label{sec:small-marks}
\label{sec:round-instances}
Use the range $0<\varepsilon\le1/2$ of Theorem~\ref{th:main-general}; for a larger tolerance at most one, run the scheme with tolerance $1/2$. Choose the absolute constant $C_{\rm alg}\ge2$ as in
the approximation proof and let $K=2^{\lceil\log_2(C_{\rm alg}/\varepsilon)\rceil}$.
Thus $C_{\rm alg}/\varepsilon\le K<2C_{\rm alg}/\varepsilon$. Put $H=K$.
For each $h\in\{0,\ldots,H-1\}$ partition the positive density axis into
the intervals $B=[2^{h+tH},2^{h+(t+1)H})$, $t\in\mathbb Z$.
Call each such interval a \emph{block}. For a fixed $h$ we solve a
separate problem for each block that contains a job. Inside that
problem the algorithm uses shorter intervals, specified below.

\paragraph{The rounded instance $I'_B$.}
Fix a nonempty block $B=[l,u)$ and let $J_B=\{j\in J:l\le d_j<u\}$,
$b=|J_B|$. First change the data of these jobs to
\[
 p_j^+=p_j+2w_j/u,\qquad w_j^+=w_j+2lp_j,\qquad
 d_j^+=w_j^+/p_j^+ .
\]
Lemma~\ref{lem:block} shows why increasing the two job parameters
allows schedules for different blocks to be joined. Write
$z_j=\sqrt{p_j^+w_j^+}$ and $z_*=\max_{j\in J_B}z_j$.
Retain $J'_B=\{j\in J_B:z_j\ge z_* /(16Kb)\}$ and keep the other
identifiers for reinsertion. The maximizer belongs to $J'_B$, so
the following two maxima exist. Define
\[
 s_p=2^{\lfloor\log_2(\max_{j\in J'_B}p_j^+)\rfloor},\qquad
 s_w=2^{\lfloor\log_2(\max_{j\in J'_B}w_j^+)\rfloor}.
\]
For each retained job put $x_j=p_j^+/s_p$, $y_j=w_j^+/s_w$ and
$e_j=y_j/x_j$. Now $1\le\max x_j<2$ and $1\le\max y_j<2$.
Changing units this way divides every schedule cost by $s_ps_w$.

Let $q=1+1/K$. Define $I'_B$ on the retained job set $J'_B$ by
\[
 p'_j=q^{\lceil\log_q x_j\rceil},\qquad
 d'_j=q^{2\lceil\log_{q^2} e_j\rceil},\qquad
 w'_j=p'_jd'_j.
\]
In words, take the smallest power of $q$ at least $x_j$ and the
smallest power of $q^2$ at least $e_j$. The exponents may be negative.
The shorter density intervals used below are $D_r=[r,2r)$ with
$r=2^i$, $i\in\mathbb Z$, applied to $d'_j$.

\begin{lemma}[Consequences of rounding]\label{lem:round-count}
For the retained jobs the following hold.
\begin{enumerate}
\item For any fixed schedule, its cost in $I'_B$ lies between its
cost with data $(x_j,y_j)$ and $q^4$ times that cost.
\item In $D_r$ there are at most
$\lceil\ln 2/(2\ln q)\rceil\le\lceil(K+1)\ln 2/2\rceil$
distinct values of $d'_j$.
\item At most $H+3$ of the intervals $D_r$ contain jobs of $I'_B$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By construction, $x_j\le p'_j<qx_j$ and
$e_j\le d'_j<q^2 e_j$, so $y_j\le w'_j<q^3y_j$.
For any fixed machine order each completion time is a sum of
processing times. Hence its weighted contribution changes by a
factor between one and $q^4$.

(2) Consecutive distinct rounded densities have ratio at least $q^2$.
If there are $k$ such values in $[r,2r)$, then $(q^2)^{k-1}<2$,
so $k\le\lceil\ln 2/(2\ln q)\rceil$. Since
$\ln q=\ln(1+1/K)\ge1/(K+1)$, the second bound follows.

(3) For an original density $d\in[l,u)$ the inflated density is
$d^+=(d+2l)/(1+2d/u)$. As $u=2^Hl\ge4l$,
\[
 (d+2l)-l(1+2d/u)=l+d(1-2l/u)\ge0,\qquad
 u(1+2d/u)-(d+2l)=u+d-2l\ge0 .
\]
Thus $d^+\in[l,u]$. Rescaling multiplies all densities by the same
positive factor $s_p/s_w$. Rounding them upwards increases the
maximum-to-minimum ratio by a factor less than $q^2<4$.
Consequently $d'_{\max}/d'_{\min}<2^{H+2}$, so at most $H+3$
dyadic intervals are occupied.
\end{proof}

\paragraph{A processing-time scale for $D_r$.}
Let $J'_r=\{j\in J'_B:r\le d'_j<2r\}$ be the rounded jobs
of interval $D_r=[r,2r)$. Define
\begin{equation}\label{eq:average-scale}
 A_0(r)=\frac1m\sum_{j\in J'_B}\min\{p'_j,w'_j/r\}
       =\frac1m\left(\sum_{j:\,d'_j\ge r}p'_j+
                     \frac1r\sum_{j:\,d'_j<r}w'_j\right),
\end{equation}
where both sums range over $J'_B$. This is the scale of the average
interaction with jobs of density $r$. In particular, it is positive
for every occupied interval.

\paragraph{The modified instance $\widehat I_B$.}
For every nonempty $J'_r$, let $Y_r$ be the number of distinct
densities among its jobs. Set $t_r=A_0(r)/(KY_r)$ and
$U_r=KA_0(r)$. Set aside each job with $p'_j>U_r$ and retain
each job with $t_r<p'_j\le U_r$ individually. At each distinct
density $d$ form the set
$S_{r,d}=\{j\in J'_r:d'_j=d,\ p'_j\le t_r\}$.
If its total processing time $P=\sum_{j\in S_{r,d}}p'_j$ is positive,
replace this set by $k=\lceil P/t_r\rceil$ jobs, each with processing
time $P/k$ and weight $dP/k$. Keep the original identifiers together
with $S_{r,d}$. An empty set contributes no jobs.
The resulting job set is $\widehat J_B$, and its processing times
and weights are $\hat p_j,\hat w_j$. The \emph{multiplicity of a pair
$(p,w)$ in the modified instance} is
$|\{j\in\widehat J_B:(\hat p_j,\hat w_j)=(p,w)\}|$.
Keep the identifiers in $S_{r,d}$ so that each job can be assigned
whole when the modified assignment is expanded.

\begin{lemma}[Size of the modified instance]\label{lem:work-count}
For each occupied $D_r$, let $P_r=\sum_{j\in J'_r}p'_j$.
Then $P_r\le mA_0(r)$, and fewer than $m/K$ jobs of $J'_r$ have
$p'_j>KA_0(r)$. Counting multiplicity, the modified instance has at most
$(mK+1)Y_r$ jobs in this interval. Over the entire block,
$|\widehat J_B|=O(mK^3+K^2)$ and there are $O(K^3\log K)$ distinct
pairs $(\hat p_j,\hat w_j)$.
\end{lemma}
\begin{proof}
All jobs in $J'_r$ contribute their full processing times to
$mA_0(r)$, giving $P_r\le mA_0(r)$. If $h>0$ jobs in $J'_r$
exceed $KA_0(r)$, then $hKA_0(r)<P_r\le mA_0(r)$, so $h<m/K$.

At density $d$ write $M_d$ for the total length of individually
retained jobs and $P_d$ for the total length of the jobs grouped
for replacement. They contribute at most $M_d/t_r$ and
$P_d/t_r+1$ jobs, respectively. Summing over densities yields
\[
 |\widehat J_B\cap D_r|\le P_r/t_r+Y_r\le(mK+1)Y_r ,
\]
where membership in $D_r$ refers to a job's density.

For a fixed density, the retained lengths are powers of
$q=1+1/K$ in $(t_r,KA_0(r)]$, a range of ratio $K^2Y_r$.
They therefore give at most $1+\ln(K^2Y_r)/\ln q=O(K\log K)$
distinct lengths, using Lemma~\ref{lem:round-count}. Replacement
contributes at most one more pair at this density. There are
$Y_r=O(K)$ densities per occupied interval and $O(K)$ occupied
intervals. Summing the multiplicity bound and the bound on distinct
pairs proves the assertion.
\end{proof}

\paragraph{Construction of the job set used by Algorithm A.}
Algorithm A constructs $J_B^A$ from $\widehat J_B$ separately in each
occupied density interval $D_r=[r,2r)$. Its temporary calculation keeps
one count per distinct small pair. We describe how to limit the number
of these pairs while preserving total processing time and weight.

For $z>0$ write $\lceil z\rceil_2=2^{\lceil\log_2 z\rceil}$ for
the smallest power of two at least $z$. Put
\[
 \ell=\lceil\log_2(2K)\rceil,\qquad
 s_0=1/\lceil\sqrt K\rceil_2,\qquad
 a_r=s_0A_0(r),\qquad G=\lceil4\sqrt K\rceil .
\]
Here $a_r$ is a processing-time threshold. Include every job of
$\widehat J_B$ in $D_r$ with processing time greater than $a_r$
individually in $J_B^A$. Apply the following construction only to the
jobs of $D_r$ with processing time at most $a_r$. If there are no such
jobs, the construction for this interval is complete.

\emph{1. Represent the smaller jobs on one line.}
Number them $1,\ldots,t$ in nonincreasing order of density
$\hat d_i=\hat w_i/\hat p_i$, breaking ties in a fixed order.
Define $S_0=0$, $S_i=\sum_{h=1}^i\hat p_h$, and $P=S_t$.
Represent job $i$ by the interval $[S_{i-1},S_i)$ on $[0,P)$.
Its length is $\hat p_i$, and its density is $\hat d_i$ throughout.
Thus density is nonincreasing from left to right.

\emph{2. Place the red and blue marks.}
Both colors mark points on the processing-time line $[0,P]$ (Figure~\ref{fig:marks}).
Place red marks at $P/G,2P/G,\ldots,(G-1)P/G$.
To locate the blue marks, divide the density interval into
\[
 I_h=[r+hr/G,\ r+(h+1)r/G),\qquad h=0,\ldots,G-1 .
\]
For $1\le i<t$, place a blue mark at $S_i$ if the densities of jobs
$i$ and $i+1$ belong to different $I_h$. Two different densities
in the same $I_h$ give no blue mark at their common job boundary.
A blue mark is always between two jobs. Only a red mark can fall
strictly inside a job.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.85pt}
\begin{picture}(360,70)
\put(24,33){\line(1,0){300}}
\put(24,30){\line(0,1){6}}\put(74,30){\line(0,1){6}}
\put(199,30){\line(0,1){6}}\put(274,30){\line(0,1){6}}\put(324,30){\line(0,1){6}}
\put(49,43){\makebox(0,10){$1.9$}}
\put(136.5,43){\makebox(0,10){$1.8$}}
\put(236.5,43){\makebox(0,10){$1.4$}}
\put(299,43){\makebox(0,10){$1.1$}}
\put(24,16){\makebox(0,10){$0$}}\put(324,16){\makebox(0,10){$12$}}
\color{red!75!black}
\put(99,23){\line(0,1){20}}\put(174,23){\line(0,1){20}}\put(249,23){\line(0,1){20}}
\put(99,13){\makebox(0,8){$3$}}\put(174,13){\makebox(0,8){$6$}}\put(249,13){\makebox(0,8){$9$}}
\color{blue!75!black}
\put(199,23){\line(0,1){20}}\put(274,23){\line(0,1){20}}
\put(199,13){\makebox(0,8){$7$}}\put(274,13){\makebox(0,8){$10$}}
\color{black}
\put(24,57){\makebox(300,10){\small Four jobs in decreasing density order (densities above the line)}}
\end{picture}
\caption{Example of the processing-time line with $r=1$, $G=4$
and total length $12$. The red marks (at $3,6,9$) are equally spaced.
The blue marks (at $7,10$) are boundaries between different density
subintervals. The unmarked job boundary at $2$ lies inside the first
piece. Cutting at the five marked points gives six pieces, each of
length at most $3$ and with density range at most $1/4$.}
\label{fig:marks}
\end{figure}

\emph{3. Define the pieces and their densities.}
Sort $0$, $P$, and all marks, listing each point only once:
\[
                0=z_0<z_1<\cdots<z_s=P.
\]
For $1\le j\le s$, the $j$-th piece is $Q_j=[z_{j-1},z_j)$.
An unmarked job boundary can lie inside a piece, so one piece can
contain several jobs. Conversely, a red mark inside a job places
portions of that job in consecutive pieces.

Let $x_{ij}$ be the length of $[S_{i-1},S_i)\cap Q_j$, with
$x_{ij}=0$ when the intersection is empty. Job $i$ contributes
processing time $x_{ij}$ and weight $\hat d_i x_{ij}$ to this piece.
In particular, if a single red mark cuts job $i$ at distance $x$
from its left endpoint, the left piece receives processing time $x$
and weight $\hat d_i x$. The right piece receives processing time
$\hat p_i-x$ and weight $\hat d_i(\hat p_i-x)$. The intersection
formula applies also when several marks lie inside one job.
The total processing time, total weight and average density of $Q_j$ are
\[
 p_j^Q=\sum_i x_{ij}=z_j-z_{j-1},\qquad
 w_j^Q=\sum_i\hat d_i x_{ij},\qquad d_j^Q=w_j^Q/p_j^Q .
\]

The red marks give $p_j^Q\le P/G$. The blue marks ensure that all
portions in $Q_j$ have densities in a single $I_h$, of width $r/G$.
Their processing-time weighted average $d_j^Q$ also belongs to $I_h$.
At a blue mark the next piece lies in a strictly lower density
subinterval, so $d_j^Q>d_{j+1}^Q$, even if the mark is also red.
At a red-only mark the pieces lie in the same density subinterval.
Every portion in $Q_j$ still has density at least that of every
portion in $Q_{j+1}$, so $d_j^Q\ge d_{j+1}^Q$. When the mark cuts
a job, the portions immediately on either side have the same density,
although the averages of the two entire pieces may differ.

\emph{4. Replace each piece by equal jobs.}
Recall that $a_r$ is the maximum processing time allowed for a
replacement job. For each entire piece $Q_j$ put
\[
 k_j=\lceil p_j^Q/a_r\rceil .
\]
This is the smallest positive integer for which $p_j^Q/k_j\le a_r$.
Include $k_j$ jobs of pair $(p_j^Q/k_j,w_j^Q/k_j)$ in $J_B^A$.
All have density $d_j^Q$. Record each positive contribution $x_{ij}$
and its job identifier for recovery of whole jobs.

\begin{lemma}[The small pairs counted by Algorithm A]\label{lem:small-inventory}
In $D_r$ the set $J_B^A$ contains at most $2G-1$ distinct pairs with
processing time at most $a_r$. The construction preserves total
processing time and total weight in $D_r$. If a piece produces at
least two replacement jobs, each has processing time in $(a_r/2,a_r]$.
\end{lemma}
\begin{proof}
The $G-1$ red marks create $G$ pieces. The nonincreasing density
order makes the jobs in each density subinterval consecutive.
Thus there are at most $G-1$ blue marks, and at most $2G-1$ pieces.
Each piece contributes one pair, and all individually retained
jobs have length greater than $a_r$.

The pieces partition the processing-time line, so
$\sum_jx_{ij}=\hat p_i$ and $\sum_j\hat d_i x_{ij}=\hat w_i$.
The $k_j$ replacements of piece $Q_j$ preserve its total length
and weight. Their density is a weighted average of densities in
one subinterval of $D_r$. Hence both interval totals are preserved.

Finally $(k_j-1)a_r<p_j^Q\le k_ja_r$.
If $k_j\ge2$, then
$a_r/2\le(k_j-1)a_r/k_j<p_j^Q/k_j\le a_r$.
The case with no small jobs is immediate.
\end{proof}

\subsection{The table of partial schedules}\label{sec:extending-prefix}

Fix the job set $J_B^A$ of one block. Write
$D_1,\ldots,D_s$ for their occupied intervals $[r,2r)$, in decreasing
order of $r$. After iteration $t$ a partial schedule
$S=(S_1,\ldots,S_m)$ assigns exactly the jobs in $D_1,\ldots,D_t$.
Here $S_i$ is the ordered list on machine $i$. Its load is
$L_i=P(S_i)$ and the cost paid so far is $F(S)=\sum_i F(S_i)$.
The table has the following meaning:
\[
 \mathcal T_t[R]=\text{one generated partial schedule of minimum
 actual cost among those with index }R.
\]
An entry contains $F(S)$ and pointers specifying the lists $S_i$.
The exact loads $L_i$ can be read from the lists or kept with them.
Initially there is one entry, of cost zero, with all lists empty.
To update a table, compute the index of each new schedule and compare
its actual cost with that of the schedule already at this index.
Only indices reached by a candidate have an entry.

\paragraph{The required approximation property.}
If $Q_i$ is appended to $S_i$, every job of $Q_i$ starts $L_i$ time units
later than it would on an empty machine. Consequently the new loads
and the new cost are
\begin{equation}\label{eq:sweepappend}
 L'_i=L_i+P(Q_i),\qquad
 F'=F(S)+\sum_i\bigl(F(Q_i)+L_iW(Q_i)\bigr).
\end{equation}
Fix any division of the remaining jobs into $m$ lists, allowing empty lists.
The algorithm need not know these lists. Let $v_1\ge\cdots\ge v_m\ge0$
be their total weights and $L_{(1)}\le\cdots\le L_{(m)}$ the sorted
machine loads. A later list of weight $v$ incurs an additional cost
$Lv$ when attached to a load $L$, since every completion time in the
list increases by $L$. Thus the least possible waiting cost is
\[
                  \phi_v(L)=\sum_{j=1}^m L_{(j)}v_j .
\]
Indeed, if loads $x\le y$ receive lists of weights $u\le v$, respectively,
swapping these lists saves $xu+yv-xv-yu=(y-x)(v-u)\ge0$.
Repeated exchanges attach the heavier lists to the smaller loads.
The table retains the cheaper partial schedule at each index.
The internal costs of the prescribed later lists are fixed, so the only
possible increase in their completion cost is the change in $\phi_v$.
The index must control this change for every possible choice of $v$.

\paragraph{Construction of the index.}
We define the index $R_B(x)$ for a vector $x$ of $g$ loads. For the full
table $g=m$. When the same calculation is applied to a subset of
machines, $g$ is the size of that subset. The index of the empty vector
is the empty sequence. For $g\ge1$ use the following steps.

\emph{1. Sort, round, and compute cumulative sums.}
Use a common positive scale $B$ for all vectors in this comparison,
with $\sum_i x_i^2\le gB^2$, and put $\eta=B/K$.
Sort the machines by increasing load, breaking ties by increasing
machine number. The rank of machine $i$ is
\[
 1+|\{h:x_h<x_i\}|+|\{h:x_h=x_i,\ h<i\}|.
\]
Write $x_{(j)}$ for the load of rank $j$. Define
\[
 q_j=\lceil x_{(j)}/\eta\rceil,\qquad
 S_q(k)=\sum_{j=1}^k q_j,\qquad S_q(0)=0.
\]
Thus $q_j$ measures one load in rounding units, and $S_q(k)$ is the
sum of the first $k$ such loads. To see why cumulative sums matter,
consider any later list weights $v_1\ge\cdots\ge v_g\ge0$ and set
$v_{g+1}=0$. For each $j$, successive differences telescope:
\[
 v_j=(v_j-v_{j+1})+\cdots+(v_g-v_{g+1}).
\]
Multiply by $q_j$ and sum over $j$. The difference $v_k-v_{k+1}$
occurs precisely for $j=1,\ldots,k$, so its coefficient is
$q_1+\cdots+q_k=S_q(k)$. Consequently
\[
 \sum_{j=1}^g q_jv_j=\sum_{k=1}^g S_q(k)(v_k-v_{k+1}).
\]
Multiplication by $\eta$ gives the waiting cost for the rounded loads.
Thus we can represent the cumulative sums before the later weights are known.

\emph{2. Divide the ranks into consecutive cells.}
Start with $[1,g]$. Let $\tau_i=\lceil(gi^3)^{1/4}\rceil$, the least
positive integer $t$ with $t^4\ge gi^3$. Keep an interval $[i,j]$ as
one cell if its number of ranks times its spread satisfies
\begin{equation}\label{eq:rank-split}
                     (j-i+1)(q_j-q_i)\le\tau_i .
\end{equation}
Otherwise split after $h=\lfloor(i+j)/2\rfloor$ and test $[i,h]$
and $[h+1,j]$, each with the tolerance at its own left endpoint.
A singleton has $j=i$, so its product is $1(q_i-q_i)=0\le\tau_i$.
Every split produces shorter intervals, and the procedure terminates.

To understand the test, let $\bar q$ be the mean in $[i,j]$. At a rank
$k$ in the cell, replacing the loads by their mean changes only the
contribution from ranks $i$ through $k$. Since each load and its mean
lie between $q_i$ and $q_j$, the absolute change is bounded by
\[
 \left|\sum_{h=i}^k(q_h-\bar q)\right|
 \le(k-i+1)(q_j-q_i)\le(j-i+1)(q_j-q_i).
\]
Thus the error anywhere inside a cell is at most $\tau_i$. At its
right endpoint the error is zero because the mean preserves the sum.

\emph{3. Store one ordered pair for each cell.}
List the cells $[i_\nu,j_\nu]$, $\nu=1,\ldots,s$, in increasing order
of their left endpoints. The index is the sequence
\begin{equation}\label{eq:rank-index}
 R_B(x)=\bigl((j_1,b_1),\ldots,(j_s,b_s)\bigr),\qquad
 b_\nu=\left\lfloor S_q(j_\nu)/\tau_{i_\nu}\right\rfloor .
\end{equation}
The right endpoint determines the start of the next cell:
$i_1=1$ and $i_{\nu+1}=j_\nu+1$. The second integer specifies
$b_\nu\tau_{i_\nu}\le S_q(j_\nu)<(b_\nu+1)\tau_{i_\nu}$.
This sum includes all ranks from $1$ through $j_\nu$.

The table stores an actual partial schedule and its cost for each index;
among generated schedules with that index it retains one of minimum cost.

\paragraph{Compatibility with a prescribed sequence of pairs.}
When the loads are known, we compute the index by splitting.
During a transition the algorithm can prescribe a sequence $R$ and
test whether the loads being chosen satisfy it. Suppose
\[
 R=((j_1,b_1),\ldots,(j_s,b_s)),\qquad 0=j_0<j_1<\cdots<j_s=g.
\]
For a candidate $x$ let $q_h^x$ be its sorted rounded loads in the
common unit $\eta=B/K$, and $S_x(k)=\sum_{h=1}^k q_h^x$, with
$S_x(0)=0$. We call $x$ \emph{compatible} with $R$ if, for each
prescribed cell $[i,j]=[j_{\nu-1}+1,j_\nu]$, both tests hold:
\[
 (j-i+1)(q_j^x-q_i^x)\le\tau_i,\qquad
 b_\nu\tau_i\le S_x(j)<(b_\nu+1)\tau_i .
\]
Two vectors compatible with the same sequence pass these tests
separately, using the same cells, tolerances and second integers.

For illustration, take $g=K=8$ and compare the rounded vectors
$q^x=(1,1,1,2,2,2,2,2)$ and $q^y=(1,1,1,1,2,2,2,2)$ with the
prescribed sequence $((2,1),(4,1),(8,2))$:
\[
\begin{array}{c|c|c|c|c}
 [i,j]&\tau_i&\text{spread products for }x,y&
 \text{required range for }S(j)& S_x(j),S_y(j)\\ \hline
 {[1,2]}&2&0,0&[2,4)&2,2\\
 {[3,4]}&4&2,0&[4,8)&5,4\\
 {[5,8]}&6&0,0&[12,18)&13,12
\end{array}
\]
Both pass. Computing the index of $y$ from scratch would keep
$[1,4]$ as a single cell of spread zero. Compatibility also permits
the two prescribed cells $[1,2]$ and $[3,4]$.

\begin{lemma}[What is lost when a table entry is replaced]\label{lem:prefix-replacement}
Let $x,y$ be compatible with the same sequence of ordered pairs for $g\ge1$ and the same $B$.
For every $v_1\ge\cdots\ge v_g\ge0$,
\[
       |\phi_v(x)-\phi_v(y)|\le C\,\frac{\sqrt g\,B}{K}\,\|v\|_2
\]
with the absolute constant $C=6\sqrt2+2$. The same bound holds when $y$ replaces
each load of $x$ by the exact mean of the loads in its cell.
For a prescribed family of remaining lists, replacing a generated
prefix by the cheaper representative of its index increases the
best completion cost by at most the displayed amount.
\end{lemma}
\begin{proof}
First compare the cumulative sums at the cell boundaries using the
stored pairs. Then compare the sums inside each cell using its mean
and the spread test. These bounds will apply to every choice of
later weights.

\emph{1. Compare the two boundaries.}
Fix a prescribed cell $[i,j]$ and let $b$ be its second integer.
Both $S_x(j)$ and $S_y(j)$ belong to $[b\tau_i,(b+1)\tau_i)$,
so their difference has magnitude at most $\tau_i$. Just before
the cell begins, the sums are $S_x(i-1)$ and $S_y(i-1)$. They are
zero if $i=1$. Otherwise the preceding pair bounds their difference
by its own tolerance, which is at most $\tau_i$. Thus
\[
 |S_x(i-1)-S_y(i-1)|\le\tau_i,\qquad |S_x(j)-S_y(j)|\le\tau_i.
\]

\emph{2. Compare the sums obtained using cell means.}
Fix $i\le k\le j$ and put $\lambda=(k-i+1)/(j-i+1)$. The total
rounded load in the cell for $x$ is $S_x(j)-S_x(i-1)$. After replacing
its loads by their mean, the first $k-i+1$ ranks receive a fraction
$\lambda$ of that total. Including the load before the cell gives
\[
 T_x(k)=S_x(i-1)+\lambda(S_x(j)-S_x(i-1))
       =(1-\lambda)S_x(i-1)+\lambda S_x(j).
\]
Define $T_y(k)$ likewise. The fraction $\lambda$ is the same for
both vectors because their cell and rank $k$ coincide.
Write $\Delta_L=S_x(i-1)-S_y(i-1)$ and $\Delta_R=S_x(j)-S_y(j)$.
Subtracting the two expressions gives
$T_x(k)-T_y(k)=(1-\lambda)\Delta_L+\lambda\Delta_R$.
Either endpoint difference may be negative. The triangle inequality
and $0\le\lambda\le1$ give
\[
 |T_x(k)-T_y(k)|\le(1-\lambda)|\Delta_L|+\lambda|\Delta_R|
 \le(1-\lambda)\tau_i+\lambda\tau_i=\tau_i .
\]

\emph{3. Return from the means to the cumulative sums.}
Let $\bar q_x$ be the mean of $q_i^x,\ldots,q_j^x$. The two sums
have identical contributions from ranks before $i$:
\[
 S_x(k)=S_x(i-1)+\sum_{h=i}^k q_h^x,\qquad
 T_x(k)=S_x(i-1)+(k-i+1)\bar q_x .
\]
Subtracting cancels this common prefix. Since both $\bar q_x$ and each
$q_h^x$ belong to $[q_i^x,q_j^x]$, each of the $k-i+1$ differences
has magnitude at most $q_j^x-q_i^x$. Hence
\[
 \begin{aligned}
 |S_x(k)-T_x(k)|&\le\sum_{h=i}^k |q_h^x-\bar q_x|\\
 &\le(k-i+1)(q_j^x-q_i^x)
 \le(j-i+1)(q_j^x-q_i^x)\le\tau_i .
 \end{aligned}
\]
Applying the same estimate to $y$ and using part~2 gives,
for every $k$ in the cell,
\[
 |S_x(k)-S_y(k)|
 \le |S_x(k)-T_x(k)|+|T_x(k)-T_y(k)|+|T_y(k)-S_y(k)|
 \le 3\tau_i .
\]

\emph{4. Compare the rounded waiting costs.}
Write the actual loads of $z\in\{x,y\}$ in increasing order as
$z_{(1)},\ldots,z_{(g)}$. At rank $h$ the rounded load is
$\eta q_h^z$, where $q_h^z=\lceil z_{(h)}/\eta\rceil$.
Attaching a list of total weight $v_h$ at this rank delays each job
in the list by the same rounded load. The rounded waiting cost of
attaching all the lists is therefore
\[
 \widehat W(z)=\eta\sum_{h=1}^g q_h^zv_h.
\]
Set $v_{g+1}=0$. Expanding $v_h=\sum_{k=h}^g(v_k-v_{k+1})$ gives
\[
 \widehat W(z)=\eta\sum_{h=1}^g q_h^z\sum_{k=h}^g(v_k-v_{k+1})
 =\eta\sum_{k=1}^g(v_k-v_{k+1})S_z(k).
\]
Indeed, for fixed $k$, the difference $v_k-v_{k+1}$ occurs once
for each $h=1,\ldots,k$, so its coefficient inside the sum is the
cumulative rounded load $S_z(k)=\sum_{h=1}^k q_h^z$.

We use three estimates. First, if rank $k$ lies in the cell beginning
at $i$, part~3 and $1\le i\le k$ give
\begin{equation}\label{eq:replacement-prefix-est}
 |S_x(k)-S_y(k)|\le3\tau_i
 =3\lceil g^{1/4}i^{3/4}\rceil\le6g^{1/4}k^{3/4}.
\end{equation}
Here $\lceil t\rceil\le2t$ for $t\ge1$.
Second, collecting the coefficient of each $v_k$ and using $v_{g+1}=0$ gives
\begin{equation}\label{eq:replacement-diff-est}
 \sum_{k=1}^g k^{3/4}(v_k-v_{k+1})
 =\sum_{k=1}^g\bigl(k^{3/4}-(k-1)^{3/4}\bigr)v_k
 \le\sum_{k=1}^g k^{-1/4}v_k .
\end{equation}
Indeed, $a^{3/4}\ge a$ for $0\le a\le1$. Taking $a=1-1/k$ gives
$k^{3/4}(1-a^{3/4})\le k^{3/4}(1-a)=k^{-1/4}$.
Third, Cauchy--Schwarz states that
$|\sum_k a_k b_k|\le(\sum_k a_k^2)^{1/2}(\sum_k b_k^2)^{1/2}$.
With $a_k=k^{-1/4}$ and $b_k=v_k$ it yields
\begin{equation}\label{eq:replacement-norm-est}
 \sum_{k=1}^g k^{-1/4}v_k
 \le\left(\sum_{k=1}^g k^{-1/2}\right)^{1/2}\|v\|_2
 \le\sqrt2\,g^{1/4}\|v\|_2 .
\end{equation}
For the last inequality, fix $k\ge2$. On $[k-1,k]$ we have
$t^{-1/2}\ge k^{-1/2}$, so the integral over this interval of length
one is at least $k^{-1/2}$. Summing over $k=2,\ldots,g$ and adding
the first term separately gives
\[
 \sum_{k=1}^g k^{-1/2}\le1+\int_1^g t^{-1/2}\,dt
 =2\sqrt g-1\le2\sqrt g .
\]
Taking square roots gives the factor $\sqrt2\,g^{1/4}$.

Subtract the two cumulative-sum identities. Since $v_k-v_{k+1}\ge0$,
the three estimates apply successively:
\[
\begin{aligned}
 |\widehat W(x)-\widehat W(y)|
 &=\left|\eta\sum_{h=1}^g q_h^xv_h-\eta\sum_{h=1}^g q_h^yv_h\right|\\
 &\le\eta\sum_{k=1}^g(v_k-v_{k+1})|S_x(k)-S_y(k)|\\
 &\le6\eta g^{1/4}\sum_{k=1}^g k^{3/4}(v_k-v_{k+1})
 &&\text{by \eqref{eq:replacement-prefix-est}}\\
 &\le6\eta g^{1/4}\sum_{k=1}^g k^{-1/4}v_k
 &&\text{by \eqref{eq:replacement-diff-est}}\\
 &\le6\eta g^{1/4}\bigl(\sqrt2\,g^{1/4}\|v\|_2\bigr)
 &&\text{by \eqref{eq:replacement-norm-est}}\\
 &=6\sqrt2\,\eta\sqrt g\,\|v\|_2 .
\end{aligned}
\]

\emph{5. Pass to the actual waiting costs.}
For $z\in\{x,y\}$, write $W(z)=\phi_v(z)=\sum_{h=1}^g z_{(h)}v_h$.
The definition of the ceiling gives
$q_h^z-1<z_{(h)}/\eta\le q_h^z$. Multiplying by $\eta>0$ yields
\[
 \eta q_h^z-\eta<z_{(h)}\le\eta q_h^z,\qquad
 0\le\eta q_h^z-z_{(h)}<\eta .
\]
If the load is a multiple of $\eta$, its rounding error is zero.
Multiplying the error at rank $h$ by $v_h\ge0$ and summing gives
\[
 0\le\widehat W(z)-W(z)
 =\sum_{h=1}^g(\eta q_h^z-z_{(h)})v_h
 \le\eta\sum_{h=1}^g v_h\le\eta\sqrt g\,\|v\|_2 .
\]
The last inequality applies Cauchy--Schwarz to $(1,\ldots,1)$ and $v$.
Insert the two rounded costs between the actual costs. Part~4 bounds
the middle term, and the preceding estimate bounds each outer term:
\[
\begin{aligned}
 |W(x)-W(y)|
 &\le |W(x)-\widehat W(x)|+|\widehat W(x)-\widehat W(y)|
       +|\widehat W(y)-W(y)|\\
 &\le (1+6\sqrt2+1)\eta\sqrt g\,\|v\|_2 .
\end{aligned}
\]
Recall that the rounding unit used to construct the index is $\eta=B/K$.
Thus $|\phi_v(x)-\phi_v(y)|\le(6\sqrt2+2)(B/K)\sqrt g\,\|v\|_2$,
which gives the absolute constant $C=6\sqrt2+2$ in the lemma.

For the assertion about exact cell means, average the rounded loads
$\eta q_h^x$ within each cell as well. Their cumulative sums in units
of $\eta$ are precisely $T_x(k)$ from part~2. Part~3 gives
$|S_x(k)-T_x(k)|\le\tau_i$, so part~4 applies with the same upper
bound. Within each cell, the difference between the mean rounded load
and the mean actual load is the mean of errors in $[0,\eta)$ and hence
also lies in $[0,\eta)$. Cell means remain in increasing order across
cells. The two rounding estimates in part~5 therefore apply with the
same $C$.

Finally, the retained representative costs no more on jobs already
assigned. Each remaining list has the same internal cost under either
attachment. The increase in the best completion cost is therefore at
most the bound just proved for the waiting costs.
\end{proof}

\subsection{Main algorithm and block primitives}\label{sec:forward}

\pdfbookmark[3]{Main algorithm}{main-algorithm}
\subsubsection{Main algorithm}
The algorithm constructs compressed block schedules for each of $K$
partitions and selects an offset before expanding the lists.

\begin{enumerate}
\item \emph{Choose the accuracy parameter.}
If $n\le m$, give each job its own machine and return. Each job then
finishes at its earliest possible time $p_j$. Otherwise choose the
smallest power of two $K\ge C_{\rm alg}/\varepsilon$, so that
\[
 K=2^{\lceil\log_2(C_{\rm alg}/\varepsilon)\rceil},\qquad
 C_{\rm alg}/\varepsilon\le K<2C_{\rm alg}/\varepsilon .
\]
The partition, rounding and block calculations each have relative
loss of order $1/K$. The absolute constant $C_{\rm alg}$ covers
their combined loss in Theorem~\ref{th:ratio}.

\item \emph{Form the blocks for each offset.}
For each integer $s$, the elementary interval $[2^s,2^{s+1})$
contains jobs of original density $d_j=w_j/p_j$ in this range.
Following the offset enumeration of Skutella and
Woeginger~\cite[Sections~4.1 and~4.3]{lit-sw}, try each
$h=0,\ldots,K-1$. For this $h$, group $K$ consecutive elementary
intervals into each block
\[
 B_{h,t}=\bigcup_{s=h+tK}^{h+(t+1)K-1}[2^s,2^{s+1})
        =[2^{h+tK},2^{h+(t+1)K}),\qquad t\in\mathbb Z .
\]
Increasing $h$ by one moves each boundary to the next power of two;
$h=K$ repeats the partition for $h=0$. For a fixed $h$, every job
belongs to exactly one block: its block number is
$t=\lfloor(\lfloor\log_2 d_j\rfloor-h)/K\rfloor$.
Process only blocks containing jobs.

\item \emph{Solve the blocks of this offset independently.}
For a block with at most $m$ jobs, use one distinct machine per job
and keep only nonempty lists. For all other blocks
$B=B_{h,t}=[\ell,u)$ use the increased data
\[
 p_j^+=p_j+2w_j/u,\qquad w_j^+=w_j+2\ell p_j .
\]
Indeed, if a higher-density list takes time $P$ on a machine and a
lower-density list there has weight $W$, their interaction costs $PW$.
Lemma~\ref{lem:block} shows that the increases within blocks cover
these costs when the lists are joined. Construct the rounded instance
$I'_B$ and the modified instance $\widehat I_B$ as in
Section~\ref{sec:round-instances}, retaining original job identifiers.

If the modified instance is empty, begin with empty lists. Otherwise
use the subroutine for the relevant machine-count regime:
few machines ($m<\sqrt K$), intermediate ($\sqrt K\le m<K^2$),
or many machines ($m\ge K^2$). Algorithm A is the dynamic program for
the intermediate regime. Apply the additional small-job grouping only
in that regime.
In that regime the number of modified jobs is $O(K^5)$ by
Lemma~\ref{lem:work-count}. In either of the other regimes, use the
rounded path transitions described after Algorithm A.

\item \emph{Score and recover.}
Recover the retained rounded jobs and score each offset by the sum of
the block costs in their inflated units, with the original scale
restored. Choose a minimum score to the precision specified in
Section~\ref{sec:short-time}. Restore the omitted jobs and concatenate
the lists for the winning offset in decreasing original density order.
\end{enumerate}

\subsubsection{Algorithm A. Extend a partial schedule by one interval}
\paragraph{Intervals and input.}
Fix one block $B$ with $\sqrt K\le m<K^2$. Recall that $K$ is the least
power of two at least $C_{\rm alg}/\varepsilon$. For a power of two $r$ use the processing-time scale $A_0(r)$
defined in~\eqref{eq:average-scale}. It is computed from the rounded block, before the construction of the job
set $J_B^A$. Put $\ell=\lceil\log_2(2K)\rceil$,
$s_0=1/\lceil\sqrt K\rceil_2$, $a_r=s_0A_0(r)$, and
$G=\lceil4\sqrt K\rceil$, where $\lceil z\rceil_2$ rounds a positive
number up to a power of two. In the modified instance, jobs larger than
$a_r$ in $[r,2r)$ are kept individually; the smaller ones are represented
by the pieces constructed with $G$ in Section~\ref{sec:round-instances}.
The resulting jobs form the input $J_B^A$ of this dynamic program.

List the left endpoints of the occupied density intervals of $J_B^A$ as
$r_1>\cdots>r_T$. Stage $t$ handles precisely the jobs in
$D_t=[r_t,2r_t)$. Thus $t$ is an ordinal and $r_t$ is a density.
Empty intervals are skipped, so $r_{t+1}$ may be smaller than $r_t/2$.

\paragraph{Table entries.}
Let $J_t=\{j\in J_B^A:w_j/p_j\in D_t\}$. An entry of
$\mathcal T_t$ stores one schedule $S$ for exactly $J_1\cup\cdots\cup J_t$.
On machine $i$ let $L_i(S)$ be the sum of the processing times already
assigned there. Thus $L_1(S)$ is the load of machine 1, whereas
$L_{(1)}(S)=\min_i L_i(S)$ is the smallest load. More generally,
$L_{(h)}(S)$ is the $h$th smallest exact load, breaking ties by machine
number to identify its machine. For a list $Q$, write $P(Q),W(Q),F(Q)$
for its processing time, weight, and weighted completion cost starting
at zero. Let $F(S)$ be the sum of this cost over its machine lists.

Within $\mathcal T_t$ the only index is
$R_{B_t}(L(S))=((j_1,b_1),\ldots,(j_s,b_s))$ as in
\eqref{eq:rank-index}. The entry stores the least actual cost $F(S)$
among the schedules generated with this index and one schedule attaining
it. Its lists retain every assigned job and hence every exact load.
Each pair in the sequence describes one consecutive interval of machine
ranks. The pairs together specify one index and address one entry.
An absent entry has value $+\infty$.

\begin{enumerate}
\renewcommand{\labelenumi}{\textbf{A\arabic{enumi}.}}
\item \emph{Initialize row zero.} Store the schedule of $m$ empty
lists at the index of the all-zero load vector, with value zero.
Use any common positive scale for this vector.

\item \emph{Read a predecessor.} At stage $t$ initialize all entries
of row $t$ to $+\infty$. Set $r=r_t$, $A=C_0A_0(r)$, with $C_0\ge1$ a fixed absolute constant. For each
finite entry of row $t-1$, take its stored schedule $S$. For every
rank interval in its index, compute the exact mean of the loads of
its machines. For each such machine $i$, let $x_i$ equal that mean.
Thus if machine $i$ has rank in $[a,b]$, then
$x_i=(b-a+1)^{-1}\sum_{h=a}^b L_{(h)}(S)$.
The actual prefix on machine $i$ still has length $L_i(S)$.

\item \emph{Choose lists for $J_t$.}
For each machine $i$, let $Q_i$ be the ordered list of jobs from $J_t$ assigned to that machine in the extension under consideration. The $m$ lists
$Q_1,\ldots,Q_m$ must partition $J_t$ with its given multiplicities.
For a fixed completion of the schedule, let $v_i$ denote the sum of
the weights assigned to machine $i$ from $J_{t+1}\cup\cdots\cup J_T$.
The algorithm knows the jobs in this union, but their assignment is
undecided. Why consider $v_i$ now? Appending $Q_i$ after time $x_i$
delays each job of $Q_i$ by $x_i$. Each subsequent job on that
machine waits for an additional $P(Q_i)$. The part of the cost
depending on these starts is therefore, including $Q_i$'s own cost,
\begin{equation}\label{eq:interval-score}
 F(Q_i)+x_iW(Q_i)+(x_i+P(Q_i))v_i .
\end{equation}
The cost internal to the subsequent list can be omitted when comparing
choices for $J_t$.

Fix absolute constants $C_1,C_2\ge 2/C_0$.
The algorithm reserves empty current lists for a guessed group of
machines, and enumerates singleton current lists for jobs with
$p_j>C_2A$. The justification of these restrictions is deferred to
Lemma~\ref{lem:p-local}.

\paragraph{A3.1. Specify the starting times and the available machines.}
Fix $S$ and let $\pi(h)$ be the machine of rank $h$ in increasing
order of its exact load, breaking ties by machine number.
For each predecessor rank interval $I$, A2 computed
\[
 \bar L_I=|I|^{-1}\sum_{h\in I}L_{(h)}(S),\qquad
 x_{\pi(h)}=\bar L_I\quad(h\in I),\qquad
 L_{(h)}(S)=L_{\pi(h)}(S).
\]
Thus every machine in $I$ has exactly the same starting value in A3.
The schedule retains its individual load for A4. The job pairs and
their multiplicities in $J_t$ are also known. For the threshold
$cs_0A$, where $0<c<1/C_0$, write
$(p^{(h)},w^{(h)})$, $1\le h\le u$, for the distinct pairs with
$p^{(h)}<cs_0A$ and $n_h$ for their multiplicities.
Lemma~\ref{lem:small-inventory} gives $u\le 2G-1$. These data are
read from the instance. Their distribution among the lists is to be chosen.

Try $g=0,\ldots,m$. Designate $g$ machines as members of $H$ and
require $Q_i=()$ for $i\in H$. Each such machine contributes its known
$x_i$ to the first sequence. No later weight is chosen for it.
For a machine outside $H$, use its known $x_i$ to compute the cost
of its list. At its list ending choose an integer
$a\in\{0,\ldots,\lfloor C_1K\rfloor\}$ and put
$\widehat v_i=a rA/K$. This is the weight used in
\eqref{eq:interval-score} and the value contributed to the second
sequence. At $t=T$ take $g=0$ and allow only $a=0$.

\paragraph{The possible contributions.}
Choosing $k_I$ machines from $I$ for $H$ gives $k_I$ occurrences of
$\bar L_I$ in the first sequence and leaves $|I|-k_I$ available starts
at $\bar L_I$. Enumerate integer counts $0\le k_I\le |I|$ with
$\sum_I k_I=g$. For $s$ predecessor rank intervals there are at most
$(m+1)^s$ choices. By Lemma~\ref{lem:p-record} and $m<K^2$ this is
$K^{O(\sqrt K+\log(2m))}$. For each choice the multiset of first
sequence values is known. For the second sequence each list ending
contributes one of the known possible weights $arA/K$. Their
multiplicities are determined by the inner table.

\paragraph{A3.2. Compute the first sequence and enumerate candidates for the second.}
\emph{The two scales.}
For $t>1$, put $A_{t-1}=C_0A_0(r_{t-1})$. Let $E_{t-1}$ be the
sum of squared processing times through stage $t-1$. The preceding
load adjustment ensured $L_i(S)\le8A_{t-1}+p_{\max,i}$, where
$p_{\max,i}$ is the largest processing time on $i$, zero if empty.
Machine lists are disjoint. Thus $\sum_i p_{\max,i}^2\le E_{t-1}$,
and the triangle inequality gives
\[
\|L(S)\|_2\le8A_{t-1}\sqrt m+
\sqrt{\sum_i p_{\max,i}^2}\le\sqrt m B_{t-1},\qquad
B_{t-1}=\lceil8A_{t-1}+\sqrt{E_{t-1}/m}\rceil_2 .
\]
Since $\sum_{h\in I}1^2=|I|$, Cauchy--Schwarz gives
\[
 |I|\bar L_I^2=\frac{(\sum_{h\in I} L_{(h)}(S))^2}{|I|}
 \le \sum_{h\in I}L_{(h)}(S)^2 .
\]
Every machine belongs to one rank interval and all $|I|$ summands
$x_{\pi(h)}^2$ within $I$ equal $\bar L_I^2$. Consequently
\begin{align*}
\sum_{i\in H}x_i^2 &\le \sum_i x_i^2
=\sum_I\sum_{h\in I}x_{\pi(h)}^2=\sum_I |I|\bar L_I^2\\
&\le \sum_I\sum_{h\in I}L_{(h)}(S)^2=\|L(S)\|_2^2\le m B_{t-1}^2 .
\end{align*}
To apply Lemma~\ref{lem:p-record} to the first group we need the last
bound to be at most $g B_H^2$. For $g>0$ choose
$B_H=\lceil B_{t-1}\sqrt{m/g}\rceil_2$. At $t=1$ any positive
scale suffices since all starts are zero. For the second group choose
$B_W=\lceil C_1rA\rceil_2$. Then
$\sum_{i\notin H}\widehat v_i^2\le(m-g)(C_1rA)^2\le(m-g)B_W^2$.
An empty group uses the empty sequence. 
\paragraph{Compute the first sequence.}
For the fixed counts $k_I$, apply~\eqref{eq:rank-index} to the multiset
containing $k_I$ occurrences of $\bar L_I$ for each predecessor interval
$I$, using scale $B_H$ when $g>0$. In particular, each such occurrence
contributes the integer $\lceil K\bar L_I/B_H\rceil$. This computes
all pairs of the first sequence directly. The $g$ reserved starts
receive no job of $J_t$; this restriction applies only at stage $t$.

\paragraph{Compute the possible second sequences.}
Put $d=m-g$. Each of the $d$ available starts must produce a current
list, possibly empty. The algorithm does not yet know the assignment of the later jobs.
For each ending it enumerates integers $0\le a\le\lfloor C_1K\rfloor$
and tabulates
\[
 \widehat v(a)=arA/K,\qquad
 q(a)=\lceil K\widehat v(a)/B_W\rceil=\lceil arA/B_W\rceil .
\]
The cost uses $\widehat v(a)$ and the second sequence uses $q(a)$.
Since $0\le\widehat v(a)\le C_1rA\le B_W$, we have $0\le q(a)\le K$.
For any $v_i\in[0,C_1rA]$, the enumeration includes
$a_i=\lfloor Kv_i/(rA)\rfloor$, for which
$0\le v_i-\widehat v(a_i)<rA/K$. At $t=T$ the only possible later weight is zero,
so allow only $a=0$.

For $d>0$ enumerate the following data.
\begin{enumerate}
\item Enumerate partitions of $[1,d]$ obtained by successive halving
as in~\eqref{eq:rank-split}, with
at most $D=\lceil C_R(\sqrt K+\log(2m))\rceil$ intervals by
Lemma~\ref{lem:p-record} for the comparison assignment. A partition
with $s$ intervals has right endpoints $0=j_0<j_1<\cdots<j_s=d$.
There are at most $\binom{d-1}{s-1}$ choices. Put
$l_\nu=j_{\nu-1}+1$, $h_\nu=j_\nu-j_{\nu-1}$ and
$\tau_{l_\nu}=\lceil(d l_\nu^3)^{1/4}\rceil$.
\item For each partition try every tuple
$0\le\lambda_1\le\cdots\le\lambda_s\le K$ of integers. In a
compatible assignment one may take $\lambda_\nu$ to be the smallest
rounded value in cell $I_\nu=[l_\nu,j_\nu]$. During the computation
it serves as a lower bound. Recall that $h_\nu=|I_\nu|$ is the
required number of endings in that cell. If its smallest and largest
integers are $q_{\min},q_{\max}$, Section~\ref{sec:extending-prefix}
requires $h_\nu(q_{\max}-q_{\min})\le\tau_{l_\nu}$. Consequently an
ending with choice $a$ may enter cell $\nu$ if
\[
 \lambda_\nu\le q(a)\le\lambda_\nu+\lfloor\tau_{l_\nu}/h_\nu\rfloor,
 \qquad q(a)\le\lambda_{\nu+1}\quad(\nu<s).
\]
The first restriction bounds the difference within the cell. The
second puts all values of one cell before those of the next in
nondecreasing order, allowing ties.
\end{enumerate}
For this sequence the state stores $(N_1,U_1,\ldots,N_s,U_s)$.
Initially all counters are zero. Selecting $z$ occurrences of an
ending with choice $a$ in cell $\nu$ adds $z$ to its count $N_\nu$
and $zq(a)$ to its sum $U_\nu$. Discard the state if $N_\nu>h_\nu$,
since subsequent choices can only add endings. Keep a least-cost
choice for each full state, including the job and graph data in A3.3.
At completion the sums determine the integers $b_\nu$ by the rule
at the root below. For fixed $g,(k_I)_I$ the number of choices is at most
\[
 \sum_{s=1}^{\min(d,D)}\binom{d-1}{s-1}(K+1)^s .
\]
For $d=0$ use the empty sequence. As $m<K^2$, the enumeration,
including $g$ and the counts $k_I$, takes $K^{O(\sqrt K+\log(2m))}$
choices.

\paragraph{A3.3. Assign the jobs of $J_t$ to the available machines.}
Only machines outside $H$ may receive jobs from $J_t$. From each predecessor
rank interval $I=[l,h]$ there are $m_I=|I|-k_I$ available starts at
$x_I=\bar L_I=(h-l+1)^{-1}\sum_{b=l}^h L_{(b)}(S)$.
The reserved machines keep their prefixes and have empty current lists.
At an ordinary list ending, $a\in\{0,\ldots,\lfloor C_1K\rfloor\}$
determines both $\widehat v(a)=arA/K$ and $q(a)=\lceil arA/B_W\rceil$.
All factors are known, so tabulate these two numbers for each $a$
before building the lists. Only $a=0$ is allowed at the last stage.
For the fixed partition and lower bounds put
\[
 \mathcal K(a)=\{k:1\le k\le s,\ 
 \lambda_k\le q(a)\le\lambda_k+\lfloor\tau_{l_k}/h_k\rfloor,\ 
 k=s\text{ or }q(a)\le\lambda_{k+1}\}.
\]
Here $k$ numbers a rank interval of the later weights. Selecting $a$
determines the weight in the cost formula; selecting $k\in\mathcal K(a)$
determines which count $N_k$ increases by one and which sum $U_k$
increases by $q(a)$.

\paragraph{1. Job choices.}
A job with $p_j>C_2A$ gets its own current list. Among the remaining
jobs call $j$ active if $p_j\ge cs_0A$, where $0<c<1/C_0$.
There are at most $mA_0(r)/(cs_0A)$ active jobs by the total interval
processing bound. Index the smaller pairs by $h=1,\ldots,u_0$, with
known multiplicities $n_h$; $u_0\le2G-1$ by Lemma~\ref{lem:small-inventory}.
For integers $0\le d_h\le n_h$, let $Q(\mathbf d)$ be the smaller
jobs with these multiplicities in density order, with a fixed order for ties.
For an active job $j$ define the list including $j$ at the end by
$Q(j,\mathbf d)=Q(\mathbf d)\mathbin\Vert(j)$, where $\Vert$ denotes
concatenation. Dividing a machine list immediately after each active
job gives one such list per active job and a final list of smaller jobs.
One decision for $j$ chooses its multiplicities and an arc as follows.

\paragraph{2. Vertices, arcs and weights.}
Fix $C_4\ge16/c$ and set
\[
 U_*=\left\lceil\max\{1,2/C_0+C_2\}\right\rceil_2,\qquad
 B_0=\max\{C_1,2U_*\}.
\]
Section~\ref{p:graph} verifies these bounds using Lemma~\ref{lem:p-local}(2).
Let $\mathcal U=\{2^a:a\in\mathbb Z,\ s_0\le2^a\le U_*\}$.
A vertex carries a node $D$ of the division tree of Part~3.
This is the node at which its equations will be checked.
Let $\lambda_D=2^{-\operatorname{depth}(D)}$ and
$\lambda_0(u)=\min\{1,\lceil\sqrt u\rceil_2\}$.
For $u\in\mathcal U$ allow every $D$ with $\lambda_D\ge \lambda_0(u)$.
With the pair $(u,D)$ understood, put
\begin{equation}\label{eq:adaptive-grid}
 q_{u,D}=\left\lceil\max\left\{C_4/s_0,\,
  \sqrt{K/u}\min\{1,(\sqrt u/\lambda_D)^{1/4}\}\right\}\right\rceil_2.
\end{equation}
Use the shorthand $q_u=q_{u,D}$, $R_u(y)=\lfloor q_uy\rfloor/q_u$,
$\Gamma_u=\{b/q_u:0\le b\le\lfloor B_0q_u\rfloor,\ b\in\mathbb Z\}$
at each vertex. Write $(u,\xi,\nu)$ for the full vertex
$(u,D,\xi,\nu)$, suppressing the node label. Different labels always
give distinct vertices. The graph $G_t=(\mathcal V_t,\mathcal E_t)$
has a source $s_{\rm src}$, a sink $z$ and all these intermediate
vertices with $\xi,\nu\in\Gamma_u$. The coordinates are the preceding
time divided by $A$ and the remaining weight divided by $rA$, rounded
down. For $u=U_*$ the label is always the root.
In maxima over grids, include all permitted labels.
The set $\mathcal E_t$ consists of the following four types of arcs. Distinct arcs with the same
endpoints are allowed. Each arc carries four data fields
\[
  w(e)=(I(e),Q(e),a(e),k(e)).
\]
They specify the predecessor interval supplying
its start, the ordered list of jobs executed on it, the later-weight
choice if it ends a list, and the interval number for that choice.
Use $\bot$ for an inapplicable field and $()$ for the empty list.

\emph{(i) Start arcs.} For $m_I>0$, $x_I\le B_0A$ and every
$\nu\in\Gamma_{U_*}$, insert
$e:s_{\rm src}\to(U_*,R_{U_*}(x_I/A),\nu)$ with
$w(e)=(I,(),\bot,\bot)$. This uses one start and executes zero jobs.

\emph{(ii) Active-job arcs.} For $Q=Q(j,\mathbf d)$ put
$p=P(Q)/A$, $w=W(Q)/(rA)$.
Insert $e:(u,\xi,\nu)\to(u',\xi',\nu')$ with weight
$(\bot,Q,\bot,\bot)$ when $\min(u,u')\ge c_4p$ and
\begin{equation}\label{eq:admissible-segment}
 p/4-2\delta\le\xi'-\xi\le4p+2\delta,\qquad
 w/4-2\delta\le\nu-\nu'\le4w+2\delta .
\end{equation}
Here $0<c_4\le1/2$ is a fixed absolute constant and $\delta=\max_{a\in\mathcal U}1/q_a$.
Denote the resulting options for $j$ by $\mathcal E(j)$.

\emph{(iii) End arcs.} For $Q=Q(\mathbf d)$ with $P(Q)\le B_0A$,
an allowed $a$, and $k\in\mathcal K(a)$, put
$\nu_{\rm end}=R_{U_*}((W(Q)+\widehat v(a))/(rA))$.
If $\nu_{\rm end}\in\Gamma_{U_*}$, insert, for every $\xi\in\Gamma_{U_*}$,
$e:(U_*,\xi,\nu_{\rm end})\to z$ with $w(e)=(\bot,Q,a,k)$.
Thus the rounded later weight is substituted before rounding the boundary
coordinate.

\emph{(iv) Direct arcs.} For an available start from $I$, define
\[
\mathcal D_I=
\begin{cases}
\{()\},&x_I>B_0A,\\
\{Q(\mathbf d): P(Q(\mathbf d))\le B_0A\}
 \cup\{(j):j\in J_t,\ p_j>C_2A\},&x_I\le B_0A .
\end{cases}
\]
For each $Q\in\mathcal D_I$, each allowed $a$ and each $k\in\mathcal K(a)$,
insert $e:s_{\rm src}\to z$ with $w(e)=(I,Q,a,k)$. These
$|\mathcal D_I|\sum_a|\mathcal K(a)|$ parallel arcs have their weights
fixed at enumeration. The root table selects their occurrences.

\paragraph{3. Divide the active jobs into subproblems.}
The root receives every active job. At depth $h$ put $\lambda=2^{-h}$.
The class of $j$ is the power of two $s$ with $s\le p_j/A<2s$.
Jobs with $s\ge \lambda^2$ stay at this node for local arc selection.
For the remaining jobs enumerate the descriptions in
Lemma~\ref{lem:job-division}. Each gives disjoint sets for the two
children whose union is exactly the remaining set. Use the complete
binary tree and shifts specified in Section~\ref{p:selector}, trying
each shift. No job is passed beyond the last level.

An active arc selected at node $N$ may use only vertices labelled
by $N$ or its ancestors. Start and end arcs are selected at the root.
For each fixed division the two recursive calls return their entire
tables. The parent then combines their entries and its own local
selections. In particular, the recursion receives job sets and
does not require a separate call for each guess of the graph data.

\paragraph{4. Compute the tables.}
For a start or direct arc $e$, $I(e)=[l,h]$ is its predecessor rank
interval and $x_{I(e)}=(h-l+1)^{-1}\sum_{j=l}^h L_{(j)}(S)$.
An intermediate vertex $v$ in the following calculation belongs to
the machine graph. Set $\gamma=A/K^4$ and
$[y]_\gamma=\gamma\lfloor y/\gamma\rfloor$.
For each graph vertex needed by the subproblem try a candidate mean
entrance time $b_v\in\{j\gamma:0\le j\le\lfloor9B_0A/\gamma\rfloor,j\in\mathbb Z\}$. This range suffices: the start is at most $B_0A$,
and $P(Q(e))/A\le8(\xi'-\xi)$ by Lemma~\ref{lem:active-paths}.
Summing along a path adds at most $8B_0A$ before any intermediate vertex.

Initially no arcs have been selected. At a partial entry let $f_e$
denote the number of selections of arc $e$ made so far. The table
stores sums of these multiplicities. At $v$ the entrance and exit
counts are $n_{\rm in}(v)=\sum_{e:\,{\rm head}(e)=v}f_e$ and
$n_{\rm out}(v)=\sum_{e:\,{\rm tail}(e)=v}f_e$. Both counts and the
rounded sum $T_v$ of arriving times start at zero. Selecting a start
arc into $v$ adds one entrance and $[x_{I(e)}]_\gamma$ to $T_v$.
Selecting an active arc from $u$ to $v$ adds one exit at $u$, one
entrance at $v$, and $b_u+[P(Q(e))]_\gamma$ to $T_v$. An end arc
adds one exit at its tail. A direct arc has no intermediate vertex.
When every incident choice has been made, require equal entrance and
exit counts and, for an occupied vertex, require
$|T_v-n_{\rm in}(v)b_v|\le3\gamma n_{\rm in}(v)$.
Until then, retain the partial sums. This permits job decisions in
identifier order. Lemma~\ref{lem:mean} in Section~\ref{p:mix} gives the exact expected starting time of each outgoing arc occurrence for a completed selection.

For fixed candidate means the numerical cost of each arc is
\[
c(e)=\begin{cases}
0 & \text{start},\\
F(Q)+b_vW(Q)&\text{active, with tail }v,\\
F(Q)+b_vW(Q)+(b_v+P(Q))\widehat v(a)&\text{end, with tail }v,\\
F(Q)+x_IW(Q)+(x_I+P(Q))\widehat v(a)&\text{direct from interval }I,
\end{cases}
\]
where $Q=Q(e)$, $a=a(e)$ and $I=I(e)$ when applicable.

\emph{Local selections at any node.} Write the active jobs staying at
this node as $j_1,\ldots,j_h$
in identifier order. At iteration $i$ choose one $e\in\mathcal E(j_i)$.
The vector $A(e)$ gives the changes to the running totals: its
smaller-job multiplicities, one exit at its tail $u$, one entrance
at its head $v$, and $(b_u+[P(Q(e))]_\gamma)/\gamma$ added to the
arriving-time sum at $v$ in integer units. Other coordinates are zero.
Let $D_i(y)$ be the least cost for the first $i$ jobs with total
contribution $y$. Initialize $D_0(0)=0$ and give unattained entries
value $+\infty$. Use
\[
 D_i(y)=\min_{e\in\mathcal E(j_i)}\{D_{i-1}(y-A(e))+c(e)\}.
\]
Keep a minimizing predecessor and its arc. For fixed vertices and means
Section~\ref{p:runtime} bounds the number of vectors $y$ in one
layer by $K^{O(\sqrt K)}$.

\emph{Combining tables.} Combine the local table with one entry from
each child, using a single zero entry for a missing child. Require the
same trial mean at every common vertex and add the costs and partial
sums. At each nonroot node check the balance and mean equations of
every vertex labelled by the node, and drop these vertices. Retain the
other partial sums, including the smaller-job counts. Return minima
over all permitted divisions for each remaining index. In the local
table and at a join consider only lists of at most $C_V\sqrt K$
distinct vertices, for the constant in Section~\ref{p:runtime}.
That section proves the existence of comparison entries within this
limit. At the root include the following choices before checking the
remaining equations.

\emph{At the root.} For each $I$ select $m_I$ start or direct arcs
with $I(e)=I$. If $p$ start arcs were selected, select $p$ end arcs.
Check all remaining vertex conditions, the exact multiplicity of each
smaller pair, one direct occurrence of each exceptionally long job,
and $N_\nu=h_\nu$ for every cell. Each active job has already been
used once at its stopping node. For each accepted full entry compute
\[
 b_\nu=\left\lfloor\frac{\sum_{\mu=1}^\nu U_\mu}{\tau_{l_\nu}}\right\rfloor
 \quad(1\le\nu\le s).
\]
The first $\nu$ cells now contain $j_\nu$ endings in sorted cell order,
so the numerator is their cumulative sum $S_q(j_\nu)$. For the fixed
enumerated data, group accepted entries by the resulting sequence
$((j_1,b_1),\ldots,(j_s,b_s))$. Keep a minimum-cost entry and its
minimizing choices separately for every attained sequence; apply recovery
and A4 to each. Neither arc eligibility nor arc cost uses $b_\nu$,
so this grouping yields the same minimum for each sequence as prescribing
its integers in advance. For $d=0$ the only sequence is empty.

\paragraph{5. Recover the current machine lists.}
Follow the stored choices to recover the arc occurrences. A direct
arc gives $Q(e)$ immediately. Otherwise balance supplies a continuation
and Lemma~\ref{lem:active-paths} excludes cycles. Compute expected
remaining weights of outgoing continuations backwards, including
terminal weights. Then visit the vertices forwards, pairing smaller
arriving times with larger expected remaining weights. Proposition~\ref{prop:transition}
gives the cost guarantee. For a recovered path $e_1,\ldots,e_p$,
concatenate $Q(e_1)\mathbin\Vert\cdots\mathbin\Vert Q(e_p)$ and
restore Smith order. Its first arc identifies $I$. Together with its
$k_I$ reserved empty lists, $I$ now has $|I|$ lists. Across all intervals
they contain every job of $J_t$ exactly once.

\item \emph{Update row $t$.} For each resulting collection of lists
generate the attachments to $S$ as follows. In each incoming rank
interval fix orders of the prefixes and their new lists. For an interval
of $h$ machines rotate one order by $\lfloor hu\rfloor$, using the
same $u\in[0,1)$ in all intervals. Use $u=0$ and all breakpoints $j/h$,
$1\le j<h$, over the intervals. Restore Smith order on each machine.
While some load exceeds $8A+p_{\max,i}$, move its least-density job
to a machine of greatest load among those of load at most $4A$;
$p_{\max,i}$ is the largest processing time currently on machine $i$
(zero for an empty machine). Keep lists in Smith order.

For each resulting schedule $S'$ compute its actual loads and cost.
Let $E_t$ be the sum of squared processing times of the jobs in
$D_1,\ldots,D_t$ and put $B_t=\lceil8A+\sqrt{E_t/m}\rceil_2$.
Perform the relaxation
\[
 \mathcal T_t[R_{B_t}(L(S'))]\gets\min\{\mathcal T_t[R_{B_t}(L(S'))],F(S')\}.
\]
Here the formula updates the numerical value; when $S'$ gives a
smaller value, store its lists as well. The scale is valid because
$L_i(S')\le8A+p_{\max,i}$ and $\sum_i p_{\max,i}^2\le E_t$,
so $\|L(S')\|_2\le\sqrt m\,B_t$. Replacing loads by their means
in A2 can only decrease this norm.

After processing every predecessor, proceed to row $t+1$.
At $t=T$ return the stored schedule of least cost in $\mathcal T_T$.
\end{enumerate}

\paragraph{Worked example: a complete outer-table transition.}
The following small numerical illustration continues the discussion of
rank cells in Section~\ref{sec:extending-prefix}. To keep the numbers
short, use $K=64$, $m=8$, $r=1$, $C_0=1$, $C_1=C_2=2$ and $c=1/2$.
These are illustrative local parameters, not choices of the final
accuracy multiplier. We work with job data at a stage of Algorithm A;
we do not simulate the preprocessing of the original instance.

Suppose the predecessor consists of one job of density two on each
machine, with processing times $(8,8,9,10,16,16,16,16)$.
The current jobs are $(p,w)=(4,4),(4,4),(5,5)$. Denote them by
$j_1,j_2,j_3$, respectively. The two later jobs have weights $43,5$ and
density $1/2$. Thus the total earlier processing time is $99$,
the current processing time is $13$, and the total remaining weight
is $48$. Formula~\eqref{eq:average-scale} gives $A_0(1)=20$, so $A=20$.
The sum of squared predecessor processing times is $1333$.
At the preceding interval $A_0(2)=(99+13/2+48/2)/8$,
giving $B_{t-1}=256$.

\emph{Read the predecessor (A2).}
The index uses rounding unit $256/64=4$ and the sorted integers
$(2,2,3,3,4,4,4,4)$. Applying~\eqref{eq:rank-split}
gives the cells $[1,2],[3,4],[5,8]$ and their means $8,9.5,16$.
The actual loads $9$ and $10$ are not overwritten by $9.5$.

\emph{Choose counts and later weights (A3.1--A3.2).}
Reserve one start in $[1,2]$, so that $(k_I)_I=(1,0,0)$ and $g=1$.
This is the count that would be used if the list of weight $43$
were attached to a machine of load $8$, since $43>C_1rA=40$.
Among the seven available machines consider the candidate ending weights
$(0,0,0,0,0,0,5)$ in nondecreasing order.
The weight $5$ corresponds to $a=16$ in the formula
$\widehat v(a)=arA/K$.
With $B_W=64$ the rounded integers are $(0,0,0,0,0,0,5)$.
One possible prescribed partition is $[1,4],[5,6],[7,7]$,
with lower bounds $0,0,5$. The algorithm guesses the counts
and the ending coordinates; it does not know which later jobs
will actually be on each machine.

\emph{Select and recover the paths (A3.3).}
Consider the choice shown in the table. The two jobs of size four
form a list at one start of $9.5$, the job of size five uses the other
start of $9.5$, and the remaining available starts use empty lists.
For the reserved machine the later weight is shown for the analysis
only; it does not enter the graph.
\begin{center}
\small
\begin{tabular}{@{}rrrrllr@{}}
\toprule
Machine & Actual start & Cell mean & Reserved? & Current list & Ending weight & Ending time at mean\\
\midrule
1 & 8 & 8 & yes & $()$ & $43$ (analysis) & 8\\
2 & 8 & 8 & no & $()$ & 5 & 8\\
3 & 9 & 9.5 & no & $(j_1,j_2)$ & 0 & 17.5\\
4 & 10 & 9.5 & no & $(j_3)$ & 0 & 14.5\\
5--8 & 16 & 16 & no & $()$ & 0 & 16\\
\bottomrule
\end{tabular}
\end{center}
For example, the path for $(j_1,j_2)$ consists of a start arc, two
active-job arcs and an empty end arc. Before rounding to the graph
grids, its intermediate coordinates (time divided by $A$, weight
divided by $rA$) follow
\[
 s_{\rm src}\to(0.475,0.4)\xrightarrow{j_1}(0.675,0.2)
 \xrightarrow{j_2}(0.875,0)\to z.
\]
The actual graph rounds the two coordinates and attaches the permitted
scale and node labels. At this transition both jobs are active, since
$cs_0A=1.25$. The path for $j_3$ has one active-job arc. Each empty
available list is represented by a direct arc with its prescribed
ending weight. The selected arcs consume every current job once.
At intermediate vertices there is one entrance and one exit on each
path (counts add if vertices coincide). Their means are obtained
from the arriving times. The chosen seven endings meet the
prescribed rank-cell counts.

\emph{Rotate and repair (A4).}
The two assignments of the nonempty lists within $[3,4]$ have
current-job cost $48+25+9\cdot8+10\cdot5=195$ or
$48+25+10\cdot8+9\cdot5=198$, respectively. At the means the
corresponding cost is $196.5$, the average of these two numbers.
The other cells are unchanged by rotating empty lists. With the
first assignment the actual loads become $(8,8,17,15,16,16,16,16)$.
No load exceeds $8A+p_{\max,i}$, so no repair move is needed.
The recorded cost of the predecessor is $2\cdot1333=2666$,
and the new recorded prefix cost is $2861$.
The future delay is not included in this stored cost.

\emph{Update the entry.} Now $E_t=1333+16+16+25=1390$ and
$B_t=\lceil8A+\sqrt{E_t/m}\rceil_2=256$. The sorted rounded loads are
$(2,2,4,4,4,4,4,5)$; applying~\eqref{eq:rank-split} gives the
same three rank cells as before. Their cumulative integer sums
are $4,12,29$, and the tolerances are $2,4,6$, respectively.
Consequently the index is $((2,2),(4,3),(8,4))$.
The algorithm compares $2861$ with the cost already stored at
this index, and keeps the lower-cost witness.

This example follows one possible choice through the two tables.
It does not assert that the illustrated extension is the global
minimum. A3 also considers other counts, weight sequences and
arc choices. The proof in Section~\ref{sec:p-correct} uses a fixed
optimal suffix only to show that at least one of the enumerated
extensions is sufficiently inexpensive.

\begin{lemma}[Machine lists at stage $t$ of Algorithm A]\label{lem:active-paths}
Assume $C_4\ge16/c$. Each source-to-sink path assigns at most
$\lfloor 8B_0/(cs_0)\rfloor=O(1/s_0)$ active jobs to its machine.

Let $f_e$ be the nonnegative integer number of times arc $e$ is selected.
For each predecessor rank interval $I$, select $m_I=|I|-k_I$ start or
direct arc occurrences from $I$, where $k_I$ lists are reserved to be
empty. Select as many end arc occurrences as start arc occurrences.
At every intermediate vertex, require the total number of selected
occurrences entering the vertex to equal the total number leaving it.
Then the selected occurrences decompose into $m_I$ source-to-sink
paths starting from each $I$. Together with the reserved empty lists,
these paths give one current list per machine. If the job multiplicities
checked by Algorithm A are satisfied, these lists contain every job
of $J_t$ exactly once.
\end{lemma}
\begin{proof}
Consider an arc assigning an active job $j$. Its list $Q(e)$ contains
$j$ and possibly some smaller jobs. Write $A$ for the stage scale and
$p=P(Q(e))/A$ for the total processing time on the arc divided by $A$.
Since $p_j\ge cs_0A$, we have $p\ge cs_0$.
Let $\xi$ and $\xi'$ be the stored normalized preceding times at the
tail and head of this arc. By construction $q_u\ge C_4/s_0$ at every
precision $u$, so $\delta=\max_u 1/q_u\le s_0/C_4$. The assumption
$C_4\ge16/c$ gives $2\delta\le cs_0/8\le p/8$. The arc
test~\eqref{eq:admissible-segment} therefore implies
\begin{equation}\label{eq:arc-progress}
 \xi'-\xi\ge p/4-2\delta\ge p/8\ge cs_0/8>0.
\end{equation}
Each such arc assigns exactly one active job. If a path assigns $d\ge1$
active jobs, summing over their arcs gives
$dcs_0/8\le\xi_d-\xi_0\le B_0$, where $\xi_0$ and $\xi_d$
are the first and last intermediate time coordinates on the path.
The upper bound follows because every such coordinate lies in $[0,B_0]$.
This proves the job bound, which also holds for $d=0$.
A directed cycle would consist entirely of arcs between intermediate
vertices. Each would strictly increase $\xi$, making a return to the
initial vertex impossible.

At each intermediate vertex, pair the selected incoming occurrences
one-to-one with the selected outgoing occurrences. Follow a selected
occurrence from the source and continue along its paired successor at
each intermediate vertex. The path must reach the sink because the graph
is finite and acyclic. Conversely, following the paired predecessors of
any occurrence leads back to the source. Thus these paths use every
selected occurrence exactly once, including each direct arc as a path
of length one. Concatenating the job lists along a path gives its
machine's current list. The $m_I$ paths from $I$ and the $k_I$ reserved
empty lists give $|I|$ lists. Finally, the table uses each active job
once, checks the multiplicity of every smaller pair, and selects one
direct occurrence for each exceptionally long job. Hence the lists
contain precisely the prescribed jobs.
\end{proof}

\paragraph{Recovering a schedule for $\widehat I_B$ after Algorithm A.}
Choose a minimum-cost entry in the final row and follow its stored
choices backwards through the stages. At stage $t$, the selected arc
occurrences give the machine lists for $J_t$ by Lemma~\ref{lem:active-paths},
using the pairing specified in A3. Step A4 records how these lists were
attached to the partial schedules from stage $t-1$ and how the resulting
schedule was adjusted. These choices recover the stored schedule for
the job set $J_B^A$ used by Algorithm A.

Undo the additional grouping of very small jobs used in this algorithm.
For each piece, determine the fraction of its total processing time
assigned to each machine. Assign the same fraction of each constituent
job to that machine. Lemma~\ref{lem:p-small} converts this fractional
assignment into an assignment of whole jobs and bounds the change in
cost. This gives a schedule for the modified instance $\widehat I_B$.

\subsubsection{Rounded path transitions}\label{sec:path-transitions}
Both the few-machine and many-machine constructions use the modified
instance $\widehat I_B$ without the replacement jobs of length less than
$t_r/2$ in $D_r$. There is at most one such job per density, because a
group that produces at least two replacements has length greater than
$t_r/2$ per replacement. Let $n_{p,w}$ be the demand of each remaining
pair. Fix an absolute constant $C_3\ge1$.

Process the pairs in nonincreasing density order, breaking ties in a
fixed manner. In the layer of pair $(p,w)$ with $w/p\in[r,2r)$,
a path with stored load $y$ has two options.
\begin{enumerate}
\item Skip to the next layer with unchanged load and zero cost.
\item Set $z=(p/K)\lfloor Ky/p\rfloor$. If $z\le C_3 A_0(r)$,
take one job, go to load $z+p$ in the same layer and pay $wz$.
\end{enumerate}
A source starts with load zero and the last layer leads to a sink.
If there are no pairs, use a single zero-cost source-to-sink arc.
Each job arc increases the stored time strictly, so the graph is
acyclic. The possible nonzero output loads in the layer of $(p,w)$
are of the form $(1+b/K)p$ for integers
$0\le b\le C_3KA_0(r)/p$. Since $p\ge t_r/2$, there are $O(K^3)$
such values for each pair. A skip only copies a load. By
Lemma~\ref{lem:work-count} the entire graph, including all its
arcs, has size $K^{O(1)}$.

A distribution of $m$ machine paths has the prescribed multiplicities
precisely when its flow of value $m$ satisfies
\begin{equation}\label{eq:path-quotas}
 \sum_{e:\,e\text{ takes }(p,w)} f_e=n_{p,w}
 \quad\text{for every remaining pair }(p,w).
\end{equation}
Here $f_e\ge0$ denotes the amount on arc $e$, and internal vertices
satisfy flow conservation. The stored waiting cost of the
distribution is $\sum_e c_e f_e$, where $c_e=wz$ on a job arc
and zero otherwise. The own-job products $wp$ are charged separately.
Section~\ref{sec:many-machines} augments these states by a backward
weight coordinate. Section~\ref{sec:short-flow} obtains a nearly feasible
distribution directly by shortest paths and then restores the exact
quotas. The few-machine dynamic program uses the forward transition
alone.

\paragraph{Reinsertion.}
For each omitted replacement job $(p,w)$ choose a machine minimizing
the extra interaction $wX+pV$, where $X$ is the preceding processing
time and $V$ the following weight at its position in Smith order.
The new total cost is the old cost plus $wp+wX+pV$. The least
interaction is at most the mean interaction over the machines.
This is also the rule for restoring oversized jobs, with the
compressed implementation in Section~\ref{sec:short-time}.

\subsection{Recovering a schedule for the original instance}\label{sec:recover-input}
Fix a block $B$. After reversing its additional grouping in Algorithm A,
or restoring the omitted replacement jobs in either path-based
construction, we have a schedule of $\widehat I_B$.
The following steps recover the original jobs from that schedule.

\paragraph{1. Identify the replacement jobs.}
Fix a rounded density $d$ in an occupied interval $D_r=[r,2r)$.
Recall from the paragraph on $\widehat I_B$ in
Section~\ref{sec:round-instances} that
\[
 S_{r,d}=\{j\in J'_B:d'_j=d,\ p'_j\le t_r\},
 \qquad t_r=A_0(r)/(KY_r),
\]
where $Y_r$ counts the distinct rounded densities in $D_r$.
If $P=\sum_{j\in S_{r,d}}p'_j>0$, this set was replaced by
$k=\lceil P/t_r\rceil$ identical jobs with processing time $P/k$ and
weight $dP/k$. If several sets or individually retained jobs produced
the same pair $(p,w)$, first distribute its scheduled occurrences
among their sources according to the multiplicity contributed by each
source. This preserves the schedule of pairs since these occurrences
have identical processing times and weights.

\paragraph{2. Determine the targets for one set $S_{r,d}$.}
Let $k_i$ be the number of replacements from this set assigned to
machine $i$. Their processing time on that machine is $a_i=k_iP/k$.
Their weight on the same machine is
\[
 k_i\frac{dP}{k}=d\left(k_i\frac{P}{k}\right)=d a_i .
\]
Thus the target weight $d a_i$ is the weight already assigned there
by the replacement jobs from this set. Every rounded job $j\in S_{r,d}$
satisfies $w'_j=d p'_j$. Consequently, assigning whole jobs of this set
with total processing time $\widetilde a_i$ to machine $i$ gives total
weight $d\widetilde a_i$. It suffices to control $\widetilde a_i-a_i$.

\paragraph{3. Assign the rounded jobs whole.}
Order $S_{r,d}$ by identifier as $j_1,\ldots,j_s$. Define
\[
 T_i=\sum_{\nu=1}^i a_\nu,\qquad P_h=\sum_{\nu=1}^h p'_{j_\nu},
 \qquad T_0=P_0=0 .
\]
Here $T_i$ is the target processing time on the first $i$ machines
together, and $P_h$ is the processing time of the first $h$ jobs.
Put $h_i=\max\{h:0\le h\le s,\ P_h\le T_i\}$ for $0\le i\le m$.
Give machine $i$ the jobs $j_{h_{i-1}+1},\ldots,j_{h_i}$, or no job
from this set if $h_i=h_{i-1}$. The targets $T_i$ are nondecreasing,
$h_0=0$, and $T_m=P_s=P$. Thus every job is assigned exactly once.

Put $e_i=T_i-P_{h_i}$. If $h_i<s$, maximality gives
$P_{h_i}\le T_i<P_{h_i+1}$, so $0\le e_i<p'_{j_{h_i+1}}\le t_r$.
If $h_i=s$, then $T_i=P$ and $e_i=0$. The processing time assigned
to machine $i$ from this set is therefore
\[
 \widetilde a_i=P_{h_i}-P_{h_{i-1}}
 =(T_i-e_i)-(T_{i-1}-e_{i-1})=a_i+e_{i-1}-e_i.
\]
Both shortfalls belong to $[0,t_r)$, so
$|\widetilde a_i-a_i|<t_r$ and
$|d\widetilde a_i-d a_i|<d t_r$.
Lemma~\ref{lem:p-population} uses this discrepancy to bound the cost.
Apply the construction to each nonempty set $S_{r,d}$ and restore the
individually retained jobs by identifier.

\paragraph{4. Reinsert the jobs set aside when constructing $\widehat I_B$.}
In the paragraph on the modified instance $\widehat I_B$ in
Section~\ref{sec:round-instances}, we set $U_r=KA_0(r)$ and set aside
each job $j\in J'_B$ with $d'_j\in D_r$ and $p'_j>U_r$.
These jobs already have rounded data $(p'_j,w'_j)$. Insert them one at
a time. For job $j$, let $X_i$ be the total processing time before its
Smith position on machine $i$ and $V_i$ the total weight after that
position in the current list. Choose a machine minimizing
$w'_j(X_i+p'_j)+p'_j V_i$, the increase in rounded cost.
Use the updated lists for the next insertion. Every job of $J'_B$
has now been assigned. To implement this rule keep a minimum heap
for each rounded density $d$. Machine $i$ has key
$\sum_{k\text{ on }i}p'_k\min\{d,d'_k\}$. Multiplication by $p'_j$
at $d=d'_j$ gives the part of the insertion cost depending on $i$.
Update one key in each heap after an insertion. There are $O(K^2)$
densities and the per-job work is polynomial in $K$ and $\log(2m)$.

\paragraph{5. Restore the jobs in $J_B\setminus J'_B$ and join the blocks.}
Recall the earlier paragraph on the rounded instance $I'_B$ in
Section~\ref{sec:round-instances}. For $B=[l,u)$, the original block
contains $J_B=\{j\in J:l\le w_j/p_j<u\}$, and $b=|J_B|$. Before
rounding we formed $p_j^+=p_j+2w_j/u$, $w_j^+=w_j+2lp_j$,
$z_j=\sqrt{p_j^+w_j^+}$ and $z_*=\max_{j\in J_B}z_j$.
We retained precisely the jobs with $z_j\ge z_* /(16Kb)$. Thus
the jobs still missing are
\[
 J_B\setminus J'_B=\{j\in J_B:z_j<z_* /(16Kb)\}.
\]
These jobs were omitted before rounding, and their identifiers and
original data were kept. Undo the rounding and change of units for
the retained jobs. Assign all jobs of $J_B\setminus J'_B$ to one
machine of the block schedule and place them in Smith order, as
bounded in~\eqref{eq:restore-cost} in
Section~\ref{sec:common-blocks}. Every job of $J_B$ is now assigned.

For the selected offset, order the jobs on each machine within each
block by original density and concatenate the block lists in decreasing
block density. The compressed scoring and expansion of the selected
offset are specified in Section~\ref{sec:short-time}.

The endpoint averaging argument in Section~\ref{sec:common-blocks}
bounds the cost of joining the blocks. Section~\ref{sec:p-correct}
then proves the approximation guarantee for the block algorithms and
recovery.

\section{Reducing the range of densities}\label{sec:common-blocks}
The cost of joining block lists is the sum of waiting costs for pairs
of jobs in different blocks on the same machine, by~\eqref{eq:list-concat}.
For a Smith-ordered pair $(j,k)$, that cost is
$\min\{p_jw_k,p_kw_j\}=p_jp_k\min\{d_j,d_k\}$.

For any list $A$, define its profile
\[
 U_A(x)=\sum_{j\in A}p_j\mathbf1_{[0,d_j]}(x)\qquad(x\ge0),
\]
where $\mathbf1_E$ is the indicator of a set $E$.
For a single job write $U_j=U_{\{j\}}$ and $z_j=\sqrt{p_jw_j}$.
For real-valued profiles use the $L^2$ inner product and norm on
$[0,\infty)$,
\[
 \langle f,g\rangle=\int_0^\infty f(x)g(x)\,dx,
 \qquad \|f\|_2^2=\langle f,f\rangle .
\]
In particular $\langle U_j,U_k\rangle=p_jp_k\min\{d_j,d_k\}$
and $\|U_j\|_2^2=z_j^2$. Expanding the square of $U_A$, or applying
\eqref{eq:discrete-profile} to one machine, gives the following identity
for a Smith-ordered list:
\begin{equation}\label{eq:profile}
 F(A)=\frac12\left(\|U_A\|_2^2+\sum_{j\in A}z_j^2\right).
\end{equation}

\begin{lemma}[Averaging the block endpoints]\label{lem:block}
Let $H\ge2$ be an integer. For each $h=0,\ldots,H-1$, partition the densities at
$2^{h+tH}$, $t\in\mathbb Z$. In each nonempty block $B=[l,u)$ put
$p_j^+=p_j+2w_j/u$ and $w_j^+=w_j+2lp_j$, and let $Z_{h,B}$ be
the optimum with these data. Then
\[
       \OPT\ \le\ \min_{0\le h<H}\sum_B Z_{h,B}
                     \ \le\ (1+16/H)\OPT .
\]
For every offset, concatenating arbitrary block schedules on the same
machine identities costs at most the sum of their costs in the modified
data. Blocks are concatenated in decreasing density order.
\end{lemma}

\begin{proof}
We first join schedules for the separate blocks to bound the cost of
a feasible original schedule. For the opposite inequality we split one
optimal original schedule into separate block schedules.

\emph{1. Fix an offset, a machine, and a block.}
Consider the machine's list from $B=[l,u)$. Write $P$ and $W$ for its
total original processing time and weight. A job of original density
$d$ has density $d^+=(d+2l)/(1+2d/u)$ after the change of parameters.
If $d_2>d_1$, then
\[
 d_2^+-d_1^+
 =\frac{(d_2-d_1)(1-4l/u)}{(1+2d_2/u)(1+2d_1/u)}\ge0,
\]
since $u/l=2^H\ge4$. Thus an original Smith order is also a Smith
order for the new data. If $H=2$, all new densities in the block are
equal and we may order ties by original density.

\emph{2. Increase in the cost of one list.}
For any fixed order of the list, its original cost is
$\sum_{j\preceq k}p_jw_k$, where $j\preceq k$ means that $j$ precedes
$k$ or equals $k$. Expanding one product gives
\[
 p_j^+w_k^+-p_jw_k
 =2l p_jp_k+\frac{2}{u}w_jw_k+\frac{4l}{u}w_jp_k .
\]
The last term is nonnegative. In $\sum_{j\preceq k}p_jp_k$ each square
and each product of two distinct processing times occurs once. In $P^2$
each such distinct product occurs twice. Hence
$2\sum_{j\preceq k}p_jp_k=P^2+\sum_jp_j^2\ge P^2$.
The same calculation gives $2\sum_{j\preceq k}w_jw_k\ge W^2$.
Thus the increase in list cost is at least $lP^2+W^2/u$.

\emph{3. Join two blocks on the same machine.}
Let $P$ be the total processing time from a higher block of lower
endpoint $l$, and $W'$ the total weight from a lower block of upper
endpoint $u'$. Each job of the lower list waits $P$ time units for the
higher list. The cost due to this pair of blocks is therefore $PW'$.
To relate it to Step~2, put $x=\sqrt l\,P$ and $y=W'/\sqrt{u'}$.
Then $xy=\sqrt{l/u'}\,PW'$. Multiplying by $\sqrt{u'/l}$ and applying
$xy\le(x^2+y^2)/2$, which follows from $(x-y)^2\ge0$, gives
\begin{equation}\label{eq:join-two-blocks}
 PW'=\sqrt{u'/l}\,xy\le
 \tfrac12\sqrt{u'/l}\left(lP^2+(W')^2/u'\right).
\end{equation}

\emph{4. Sum over blocks and machines.}
Step~2 supplies $lP^2$ once for the fixed higher block $[l,2^Hl)$.
The immediately adjacent lower interval is $[l/2^H,l)$, so $u'=l$.
The factor $\sqrt{u'/l}$ is one, and the coefficient of $lP^2$
in~\eqref{eq:join-two-blocks} is $1/2$. For the second interval below,
$[l/2^{2H},l/2^H)$, this coefficient is
$\tfrac12\sqrt{(l/2^H)/l}=\tfrac12 2^{-H/2}$.
The third gives $\tfrac12 2^{-H}$.
In general the $a$th interval below has $u'/l=2^{-(a-1)H}$.
Even summing over all lower intervals, including empty ones, the total
coefficient is at most
\[
 \frac12\sum_{a=1}^{\infty}2^{-(a-1)H/2}
 =\frac1{2(1-2^{-H/2})}\le1,
\]
because $H\ge2$. Now fix the lower block. The successive higher blocks
have lower endpoints $u',2^Hu',2^{2H}u',\ldots$. Thus the coefficients
of its term $(W')^2/u'$ have the same sum, at most one.

For machine $i$ and block $B=[l_B,u_B)$ let $P_{i,B},W_{i,B}$ be
the original processing time and weight of its list. Write $B>D$
when $B$ is higher than $D$, and put
$\alpha_{B,D}=\tfrac12\sqrt{u_D/l_B}$. The additional cost on machine
$i$ is exactly $\sum_{B>D}P_{i,B}W_{i,D}$. By~\eqref{eq:join-two-blocks},
\begin{align*}
 \sum_{B>D}P_{i,B}W_{i,D}
 &\le \sum_{B>D}\alpha_{B,D}
       \left(l_BP_{i,B}^2+W_{i,D}^2/u_D\right)\\
 &=\sum_B l_BP_{i,B}^2\sum_{D<B}\alpha_{B,D}
    +\sum_D (W_{i,D}^2/u_D)\sum_{B>D}\alpha_{B,D}\\
 &\le \sum_B(l_BP_{i,B}^2+W_{i,B}^2/u_B).
\end{align*}
The equality groups the first terms by the higher block and the second
terms by the lower block. Each inner coefficient sum is at most one
by the preceding calculation. Let $F_{i,B}$ and $F^+_{i,B}$ be the
costs of the same list, starting at zero, with the original and the
increased data, respectively. By Step~2 the last sum is at most
$\sum_B(F^+_{i,B}-F_{i,B})$. Adding $\sum_B F_{i,B}$ shows that the
original cost of the joined list is at most $\sum_B F^+_{i,B}$.
Sum over the machines. Taking optimal modified schedules for the blocks
gives $\OPT\le\sum_B Z_{h,B}$ for every offset $h$.

\emph{5. Split a fixed optimal original schedule.}
Let $S^*$ be an original schedule of cost $\OPT$. Write the list on
machine $i$ as $(j_{i,1},\ldots,j_{i,n_i})$ in Smith order. Then
\begin{equation}\label{eq:offset-original-sum}
 \OPT=\sum_i\sum_{b=1}^{n_i}\sum_{a=1}^b p_{j_{i,a}}w_{j_{i,b}} .
\end{equation}
Fix an offset $h$ and one of its blocks $B$. Write $B_h(j)$ for the
unique block containing the original density of $j$.
If $b_1<\cdots<b_s$ are exactly the positions on machine $i$ belonging
to $B$, give this machine the list $(j_{i,b_1},\ldots,j_{i,b_s})$,
starting at zero. Its $r$th job completes at
$\sum_{\nu=1}^r p^+_{j_{i,b_\nu}}$. For instance, if the retained
positions are $2,5,7$, the last completion time is
$p^+_{j_{i,2}}+p^+_{j_{i,5}}+p^+_{j_{i,7}}$. If $s=0$ the list is
empty. Across the machines this assigns each job of $B$ exactly once.
The cost of this particular schedule and the total over blocks are
\begin{equation}\label{eq:offset-constructed}
 C_{h,B}=\sum_i
 \sum_{\substack{1\le a\le b\le n_i\\B_h(j_{i,a})=B_h(j_{i,b})=B}}
 p^+_{j_{i,a}}w^+_{j_{i,b}},\qquad C_h=\sum_B C_{h,B}.
\end{equation}
Feasibility gives $Z_{h,B}\le C_{h,B}$. It suffices to bound the mean of $C_h$.

\emph{6. Average the endpoints for one fixed density.}
For a function $g$ of the offset write
$\mathbb E_h[g(h)]=H^{-1}\sum_{h=0}^{H-1}g(h)$ for its arithmetic
mean. Fix $d>0$. Write $l_h(d),u_h(d)$ for the endpoints of its block.
Put $k=\lfloor\log_2d\rfloor$ and $\theta=d/2^k$, so $1\le\theta<2$.
For each offset $h$, write $k-h=t_hH+q_h$ with $0\le q_h<H$.
The exponents $k-q_h=h+t_hH$ and $k-q_h+H$ give consecutive boundaries.
Since $2^{k-q_h}\le2^k\le d<2^{k+1}\le2^{k-q_h+H}$, we have
$l_h(d)=2^{k-q_h}$ and $u_h(d)=2^{k-q_h+H}$.

The subscript of $q_h$ specifies the offset. For $H=4$ and $k=6$,
the offsets $0,1,2,3$ give $k-h=6,5,4,3$, and hence
$(q_0,q_1,q_2,q_3)=(2,1,0,3)$. For any function $\varphi$,
summing its values in offset order gives
$\varphi(2)+\varphi(1)+\varphi(0)+\varphi(3)$, the same sum as
$\varphi(0)+\varphi(1)+\varphi(2)+\varphi(3)$.
In general, if $q_{h_1}=q_{h_2}$ then $h_1-h_2$ is a multiple of
$H$ with absolute value less than $H$, so $h_1=h_2$. Thus the $H$
remainders are the integers $0,\ldots,H-1$, each appearing once.
Consequently $\sum_h\varphi(q_h)=\sum_{q=0}^{H-1}\varphi(q)$.

Since $l_h(d)/d=2^{-q_h}/\theta$ and
$d/u_h(d)=\theta\,2^{q_h-H}$, reordering the terms and summing the
finite geometric series gives
\begin{align}
 \frac1H\sum_h\frac{l_h(d)}d
 &=\frac1{H\theta}\sum_{q=0}^{H-1}2^{-q}
 =\frac{2(1-2^{-H})}{H\theta}<\frac2H,\label{eq:offset-lower-mean}\\
 \frac1H\sum_h\frac d{u_h(d)}
 &=\frac{\theta}{H2^H}\sum_{q=0}^{H-1}2^q
 =\frac{\theta(1-2^{-H})}{H}<\frac2H.\label{eq:offset-upper-mean}
\end{align}
The first inequality uses $\theta\ge1$ and the second uses $\theta<2$.

\emph{7. Bound the mean cost and choose one offset.}
Recall that $C_h$ is the total cost of the block schedules constructed
from $S^*$ in~\eqref{eq:offset-constructed}. Let $\mathcal P$ consist of
all pairs $(j,k)$ on the same machine of $S^*$ with $j\preceq k$,
including $j=k$. For fixed $h$ their contributions to $C_h$ are
\[
 c_h(j,k)=
 \begin{cases}
 p_j^+w_k^+,&B_h(j)=B_h(k),\\
 0,&B_h(j)\ne B_h(k).
 \end{cases}
\]
In the first case the processing time of $j$ enters the completion time
of $k$ in their common list. In the second case $k$'s list omits $j$.
Thus $C_h=\sum_{\mathcal P}c_h(j,k)$, whereas
$\OPT=\sum_{\mathcal P}p_jw_k$ by~\eqref{eq:offset-original-sum}.

Fix $(j,k)\in\mathcal P$. Define
$a_h=d_j/u_h(d_j)$ and $b_h=l_h(d_k)/d_k$. Since
$0<l_h(d_j)\le d_j<u_h(d_j)$ and $0<l_h(d_k)\le d_k<u_h(d_k)$,
we have $0<a_h<1$ and $0<b_h\le1$. When $B_h(j)=B_h(k)=[l,u)$,
$u_h(d_j)=u$ and $l_h(d_k)=l$. Then
$p_j^+=p_j(1+2d_j/u)$ and $w_k^+=w_k(1+2l/d_k)$, giving
$c_h(j,k)=p_jw_k(1+2a_h)(1+2b_h)$.
Since $a_hb_h\le a_h$ and $a_hb_h\le b_h$, we have
$2a_hb_h\le a_h+b_h$. Expanding the product therefore gives
$c_h(j,k)\le p_jw_k(1+4a_h+4b_h)$.
This inequality also holds when $B_h(j)\ne B_h(k)$ since then
$c_h(j,k)=0$.

Sum over the offsets and divide by $H$. Applying
\eqref{eq:offset-upper-mean} to $d_j$ and
\eqref{eq:offset-lower-mean} to $d_k$ gives
\[
 \frac1H\sum_h c_h(j,k)
 \le p_jw_k\left(1+\frac4H\sum_h a_h+\frac4H\sum_h b_h\right)
 \le p_jw_k(1+4\cdot2/H+4\cdot2/H)
 =(1+16/H)p_jw_k .
\]
The set $\mathcal P$ is fixed for all offsets. Interchanging finite sums,
\[
 \frac1H\sum_h C_h
 =\sum_{(j,k)\in\mathcal P}\frac1H\sum_h c_h(j,k)
 \le(1+16/H)\sum_{(j,k)\in\mathcal P}p_jw_k
 =(1+16/H)\OPT .
\]
Choose $h^*$ minimizing $C_h$. Then
$C_{h^*}\le H^{-1}\sum_h C_h\le(1+16/H)\OPT$.
For this fixed offset and each of its blocks $B$, the particular schedule
of cost $C_{h^*,B}$ is among those over which $Z_{h^*,B}$ is minimized.
Summing these inequalities over the blocks of $h^*$ gives
$\sum_B Z_{h^*,B}\le\sum_B C_{h^*,B}=C_{h^*}$.
Finally $\min_h\sum_B Z_{h,B}\le\sum_B Z_{h^*,B}$.
Together with Step~4 this proves both inequalities.
\end{proof}

\paragraph{Restoring the omitted jobs.}
Fix $h$ and a nonempty block $B=[l,u)$ of $b=|J_B|$ jobs. Throughout
this paragraph the superscript $+$ refers to the processing times and
weights from Section~\ref{sec:round-instances},
\[
 p_j^+=p_j+2w_j/u,\qquad w_j^+=w_j+2lp_j .
\]
Thus $Z_{h,B}$ is the minimum weighted completion time for scheduling
all $b$ jobs on the $m$ machines with these data. Recall that
$z_j=\sqrt{p_j^+w_j^+}$ and $z_*=\max_{j\in J_B}z_j$. Squaring the
definition gives $z_j^2=p_j^+w_j^+$, the cost of $j$ if it starts at
zero. Every schedule pays at least this much for $j$, so $z_*^2\le Z_{h,B}$.
The retained set is $J'_B=\{j\in J_B:z_j\ge z_* /(16Kb)\}$.
For the omitted set $R=J_B\setminus J'_B$, each of its at most $b$
jobs has $z_j<z_* /(16Kb)$. Consequently
\begin{equation}\label{eq:omitted-z-sum}
 e:=\sum_{j\in R}z_j\le b\frac{z_*}{16Kb}
 \le\frac{\sqrt{Z_{h,B}}}{16K}.
\end{equation}

Let $A_1,\ldots,A_m$ be the machine lists of a schedule of $J'_B$,
in Smith order for the data $p_j^+,w_j^+$. Each retained job appears
once and the omitted jobs have yet to be assigned. Choose a machine $i$
and let $A=A_i=(j_1,\ldots,j_s)$. Its cost when started at zero is
\[
 F^+(A):=\sum_{\nu=1}^s w_{j_\nu}^+
                       \left(\sum_{\mu=1}^{\nu}p_{j_\mu}^+\right).
\]
The inner sum is the completion time of the job in position $\nu$;
an empty list has cost zero. For the following explicit estimate assume
$\sum_{\ell=1}^m F^+(A_\ell)\le2Z_{h,B}$. Theorem~\ref{th:ratio}
uses the more general bound in~\eqref{eq:restore-difference}.
Each list cost is nonnegative, so $F^+(A)\le\sum_\ell F^+(A_\ell)\le2Z_{h,B}$.

For $d_j^+=w_j^+/p_j^+$ put $U_j(x)=p_j^+\mathbf1_{[0,d_j^+]}(x)$
and $U_A=\sum_{j\in A}U_j$. Equation~\eqref{eq:profile} with these
data yields $2F^+(A)=\|U_A\|_2^2+\sum_{j\in A}z_j^2$. Hence
\begin{equation}\label{eq:retained-list-norm}
 \|U_A\|_2^2\le 2F^+(A)\le4Z_{h,B},\qquad
 \|U_A\|_2\le2\sqrt{Z_{h,B}}.
\end{equation}
For one omitted job, integrating the square of $U_j$ gives
$\|U_j\|_2^2=(p_j^+)^2d_j^+=p_j^+w_j^+=z_j^2$.
Thus $\|U_j\|_2=z_j$. Let $U_R=\sum_{j\in R}U_j$.
For any two of these functions or their sums, Cauchy--Schwarz gives
\[
 \|f+g\|_2^2
 =\|f\|_2^2+2\langle f,g\rangle+\|g\|_2^2
 \le(\|f\|_2+\|g\|_2)^2 .
\]
Taking square roots gives the triangle inequality. Apply it to the
sum of the first $s'-1$ omitted-job functions and the last one, where
$s'=|R|$, and repeat on the shorter sum. This yields
\begin{equation}\label{eq:omitted-list-norm}
 \|U_R\|_2\le\sum_{j\in R}\|U_j\|_2=\sum_{j\in R}z_j=e.
\end{equation}
For $R=\varnothing$ both sides are zero.

Let $A'$ contain all jobs of $A$ and $R$ in Smith order for the data
$(p_j^+,w_j^+)$. The two sets of jobs
are disjoint, so $U_{A'}=U_A+U_R$. Using~\eqref{eq:profile} for
the new and old lists gives
\begin{align*}
 2F^+(A')&=\|U_A+U_R\|_2^2+\sum_{j\in A}z_j^2+\sum_{j\in R}z_j^2,\\
 2F^+(A)&=\|U_A\|_2^2+\sum_{j\in A}z_j^2 .
\end{align*}
On subtraction the own-processing terms of the jobs of $A$ cancel.
Expanding the integrand gives
\begin{align*}
 \|U_A+U_R\|_2^2-\|U_A\|_2^2
 &=\int_0^\infty\big((U_A(x)+U_R(x))^2-U_A(x)^2\big)\,dx\\
 &=2\langle U_A,U_R\rangle+\|U_R\|_2^2 .
\end{align*}
Consequently
\begin{equation}\label{eq:restore-difference}
 F^+(A')-F^+(A)=\langle U_A,U_R\rangle
 +\tfrac12\|U_R\|_2^2+\tfrac12\sum_{j\in R}z_j^2 .
\end{equation}
The inner product is the waiting cost from pairs with one job in each
set; the last two terms give the cost of the jobs of $R$ alone in Smith order.

By Cauchy--Schwarz and nonnegativity, the first term satisfies
\[
 0\le\int_0^\infty U_A(x)U_R(x)\,dx
 \le\left(\int_0^\infty U_A(x)^2\,dx\right)^{1/2}
     \left(\int_0^\infty U_R(x)^2\,dx\right)^{1/2}
 =\|U_A\|_2\|U_R\|_2\le2\sqrt{Z_{h,B}}\,e,
\]
where the last step uses~\eqref{eq:retained-list-norm}
and~\eqref{eq:omitted-list-norm}. Also $\|U_R\|_2^2\le e^2$, and
$e^2=\sum_{j\in R}z_j^2+2\sum_{\{j,k\}\subseteq R}z_jz_k
\ge\sum_{j\in R}z_j^2$, with the second sum over unordered pairs of
distinct jobs. Thus the last two terms of~\eqref{eq:restore-difference}
together are at most $e^2$. Substituting~\eqref{eq:omitted-z-sum} in
both remaining terms gives
\begin{equation}\label{eq:restore-cost}
\begin{aligned}
 F^+(A')-F^+(A)&\le2\sqrt{Z_{h,B}}\,e+e^2\\
 &\le2\sqrt{Z_{h,B}}\frac{\sqrt{Z_{h,B}}}{16K}
       +\left(\frac{\sqrt{Z_{h,B}}}{16K}\right)^2
 =\frac{Z_{h,B}}{8K}+\frac{Z_{h,B}}{256K^2}.
\end{aligned}
\end{equation}
Only machine $i$ receives additional jobs, so this is also the bound
on the increase in total schedule cost.

\paragraph{Number of lists and range of the retained data.}
At most $\min\{b,m\}$ nonempty lists are needed. The machines are
identical, so these lists may be given consecutive machine indices
before joining blocks by Lemma~\ref{lem:block}. When $b\le m$, putting
each job on its own machine attains $Z_{h,B}=\sum_{j\in J_B}z_j^2$.
For retained jobs the largest-to-smallest ratio of $z_j$ is at most
$16Kb$. The proof of Lemma~\ref{lem:round-count}(3) gives
$l\le d_j^+\le u$, with $u/l=2^H$. Since
$p_j^+=z_j/\sqrt{d_j^+}$ and $w_j^+=z_j\sqrt{d_j^+}$, the ratio of largest
to smallest retained processing time, and likewise the ratio of largest
to smallest retained weight, is at most $16Kb\,2^{H/2}$. These bounds
are used in rounding and in the bit-time analysis.

\section{Correctness and approximation ratio}\label{sec:p-correct}
Fix one block and let $Z$ be the optimum for its rounded jobs.
The proof has three parts. First we bound the change in cost caused
by modifying jobs. The same bounds are used by the two path-based constructions.
For Algorithm A we then compare two prefixes by attaching the same
remaining lists to them. This reduces the proof to a single quantitative
requirement on an interval transition: at scale $A=C_0A_0(r)$ it may
lose $O(mrA^2/K)$. Finally we prove this bound for the lists actually
recovered from the transition. The next lemma explains why errors
of this size can be added over the intervals.

\subsection{From a rounded block to the table of partial schedules}\label{sec:p-foundation}
Fix an offset and a nonempty block $B=[l,u)$. Recall the rounded
instance $I'_B$ of Section~\ref{sec:round-instances}. An original job
has data $(p_j,w_j)$ and density $d_j=w_j/p_j$; $J_B$ contains the
jobs with $l\le d_j<u$. Within this block we use $p_j^+=p_j+2w_j/u$
and $w_j^+=w_j+2lp_j$. Writing $b=|J_B|$, $z_j=\sqrt{p_j^+w_j^+}$
and $z_*=\max_{j\in J_B}z_j$, the retained set is
$J'_B=\{j\in J_B:z_j\ge z_* /(16Kb)\}$.
For $j\in J'_B$, put $x_j=p_j^+/s_p$, $y_j=w_j^+/s_w$, using the
units $s_p,s_w$ of Section~\ref{sec:round-instances}. With $q=1+1/K$,
\[
 p'_j=q^{\lceil\log_q x_j\rceil},\qquad
 d'_j=q^{2\lceil\log_{q^2}(y_j/x_j)\rceil},\qquad w'_j=p'_jd'_j .
\]
Thus $I'_B$ has the same $m$ machines and one individual job with pair
$(p'_j,w'_j)$ for each $j\in J'_B$. The replacement of small jobs
produces the subsequent instance $\widehat I_B$. Throughout this
subsection $Z$ is the optimum for the rounded jobs:
$Z=\min_S\sum_{j\in J'_B}w'_j C'_j(S)$, with completion times computed
using $p'_j$. In contrast, $Z_{h,B}$ in Lemma~\ref{lem:block} was the
optimum on all of $J_B$ using $(p_j^+,w_j^+)$.

For a rounded job, its \emph{profile} is the function
$U_j(x)=p'_j\mathbf1_{[0,d'_j]}(x)$ from Section~\ref{sec:common-blocks},
now evaluated with the rounded data. At a density threshold $x$, it
counts the processing time of $j$ exactly when $d'_j\ge x$.
The block profile $H(x)=\sum_{j\in J'_B}U_j(x)$ is independent of the
assignment. For the Smith-ordered list $A_i$ on machine $i$, the machine
profile is $H_i(x)=\sum_{j\in A_i}U_j(x)$, so $H(x)=\sum_i H_i(x)$.
Write $D=\sum_{j\in J'_B}p'_jw'_j$ for the sum of the jobs' own costs.

\begin{lemma}[Adding the errors from density intervals]\label{lem:interval-errors}
Let $\mathcal R$ be a finite set of powers of two and put
$C_*=1+2\sum_{a\ge1}2^{-a/2}$. Then
\begin{equation}\label{eq:p-gram}
 \sum_{r\in\mathcal R} mrA_0(r)^2\le 2C_*Z .
\end{equation}
If the profile change on machine $i$ from interval $r$ is a measurable
function $h_{ir}$ with $|h_{ir}(x)|\le b_{ir}\mathbf1_{[0,2r]}(x)$, then
\begin{equation}\label{eq:profile-perturb}
 \sum_i\left\|\sum_{r\in\mathcal R}h_{ir}\right\|_2^2
 \le 2C_*\sum_{i,r}r b_{ir}^2 .
\end{equation}
\end{lemma}
In particular, errors of order $mrA_0(r)^2/K$ per interval sum to
$O(Z/K)$ over the entire block.
\begin{proof}
\emph{1. Bound the block profile.} Fix an optimal rounded schedule.
Equation~\eqref{eq:profile} gives $2Z=\sum_i\|H_i\|_2^2+D$, whence
$\sum_i\|H_i\|_2^2\le2Z$. For each fixed $x$, Cauchy--Schwarz for
the vectors $(1,\ldots,1)$ and $(H_1(x),\ldots,H_m(x))$ gives
$H(x)^2=(\sum_iH_i(x))^2\le m\sum_iH_i(x)^2$. Integrate this
pointwise inequality. The sum is finite, so
\[
 \|H\|_2^2=\int_0^\infty H(x)^2\,dx
 \le m\sum_i\int_0^\infty H_i(x)^2\,dx
 =m\sum_i\|H_i\|_2^2\le2mZ .
\]
Equivalently, multiply the pointwise inequality by the length of each
interval between consecutive thresholds where the profiles change and
sum. Taking square roots gives $\|H\|_2\le\sqrt{2mZ}$.

\emph{2. Express the scale as an inner product.}
Put $e_r(x)=\mathbf1_{[0,r]}(x)/\sqrt r$. Its square is $1/r$
on $[0,r]$ and zero above $r$. Thus $\|e_r\|_2^2=\int_0^r dx/r=1$.
For job $j$, the product $U_j e_r$ is $p'_j/\sqrt r$ on the common
interval of length $\min\{d'_j,r\}$. If $d'_j\ge r$, its integral is
$\sqrt r\,p'_j$; otherwise it is $\sqrt r\,p'_j(d'_j/r)$. Hence
\[
 \langle H,e_r\rangle
 =\sqrt r\sum_{j\in J'_B}p'_j\min\{1,d'_j/r\}=m\sqrt r\,A_0(r).
\]
Squaring and dividing by $m$ reduces the first assertion to bounding
$\sum_r\langle H,e_r\rangle^2$ without a factor $|\mathcal R|$.

\emph{3. Calculate the overlaps.} For $r=2^s$, $r'=2^t$, integration
over the common interval gives
$\langle e_r,e_{r'}\rangle=\min(r,r')/\sqrt{rr'}=2^{-|s-t|/2}$.
For fixed $s$, the exponent $s$ contributes one. At each positive
distance $a$ there are at most two exponents $s-a,s+a$, each contributing
$2^{-a/2}$. Thus $\sum_{r'}\langle e_r,e_{r'}\rangle\le C_*$.

\emph{4. Bound a weighted sum.} For real $a_r$, expand the square
and use $2a_ra_{r'}\le a_r^2+a_{r'}^2$. All the overlaps are nonnegative,
so $\|\sum_r a_re_r\|_2^2\le(S_1+S_2)/2$, where
\[
 S_1=\sum_{r,r'}a_r^2\langle e_r,e_{r'}\rangle,\qquad
 S_2=\sum_{r,r'}a_{r'}^2\langle e_r,e_{r'}\rangle .
\]
For fixed $t\in\mathcal R$, the coefficient of $a_t^2$ in $S_1$ is
$\sum_{r'}\langle e_t,e_{r'}\rangle$ and its coefficient in $S_2$ is
$\sum_r\langle e_r,e_t\rangle$. The two are equal by symmetry.
Thus $S_1=S_2$, and Step~3 gives
\begin{equation}\label{eq:weighted-interval-norm}
 \left\|\sum_r a_re_r\right\|_2^2
 \le S_1=\sum_r a_r^2\sum_{r'}\langle e_r,e_{r'}\rangle
 \le C_*\sum_r a_r^2 .
\end{equation}

\emph{5. Apply the bound to $H$.} Choose $a_r=\langle H,e_r\rangle$
and let $T=\sum_r a_r^2$. Then
$T=\sum_r a_r\langle H,e_r\rangle=\langle H,\sum_r a_re_r\rangle$.
Cauchy--Schwarz and~\eqref{eq:weighted-interval-norm} give
$T\le\|H\|_2\sqrt{C_*T}$. If $T>0$, divide by $\sqrt T$ and square;
for $T=0$ the bound is immediate. By Steps~1 and~2,
$\sum_r mrA_0(r)^2=T/m\le C_*\|H\|_2^2/m\le2C_*Z$.

\emph{6. Apply the same bound to profile changes.}
For fixed $i$ and $x$, the triangle inequality gives
$|\sum_r h_{ir}(x)|\le\sum_r b_{ir}\mathbf1_{[0,2r]}(x)$.
Square and integrate, using $\mathbf1_{[0,2r]}=\sqrt{2r}\,e_{2r}$.
Since the $2r$ are distinct powers of two,
\[
 \left\|\sum_r h_{ir}\right\|_2^2
 \le\left\|\sum_r b_{ir}\sqrt{2r}\,e_{2r}\right\|_2^2
 \le C_*\sum_r(b_{ir}\sqrt{2r})^2=2C_*\sum_r r b_{ir}^2
\]
by~\eqref{eq:weighted-interval-norm}. Add over machines to
obtain~\eqref{eq:profile-perturb}.
\end{proof}

\paragraph{Setting aside very large jobs.}
Let $\mathcal L$ contain the rounded jobs with $p'_j>KA_0(r)$ in their interval
$r\le d'_j<2r$. Define $J^-=J'_B\setminus\mathcal L$, let $Z^-$ be its optimum,
and put $D_{\mathcal L}=\sum_{j\in\mathcal L}p'_jw'_j$. By deleting $\mathcal L$ from a rounded
optimum we save at least their own contributions, so $Z^-\le Z-D_{\mathcal L}$.
To reinsert a job $j$, average its additional interaction over all
machines. Each already placed job $k$ is on exactly one machine and
contributes the Smith-order pair cost on that machine. Since
$p'_j=w'_j/d'_j$, the mean is
\begin{equation}\label{eq:avg-rounded-interaction}
 \frac1m\sum_{k\ {\rm placed}}\min\{p'_jw'_k,p'_kw'_j\}
 =\frac{w'_j}{m}\sum_{k\ {\rm placed}}\min\{w'_k/d'_j,p'_k\}
 \le w'_j A_0(d'_j).
\end{equation}
The scale formula \eqref{eq:average-scale} applies at any positive threshold. Since $d'_j\ge r$,
$A_0(d'_j)\le A_0(r)<p'_j/K$. A least-cost machine attains at most
this average. Insert the jobs of $\mathcal L$ one at a time. Their own
contributions return exactly once, and their additional interactions
total at most $D_{\mathcal L}/K\le Z/K$.

\begin{lemma}[Replacement and rounded paths]\label{lem:p-population}
The modified block $\widehat I_B$ has $O(mK^3+K^2)$
jobs of $O(K^3\log K)$ distinct pairs. For schedules of cost $O(Z)$,
the transfer between $J^-$ and $\widehat I_B$ changes the cost by
at most $O(Z/K)$ in either direction.
The graph of Section~\ref{sec:path-transitions} represents an optimum
assignment of the remaining modified jobs with stored waiting cost
at most its true waiting cost. On any represented path, a job
$(p,w)$ with true starting time $L_0$ and charged start $z$ satisfies
$w(L_0+p)\le(wz+wp)/(1-1/K)$.
\end{lemma}
\begin{proof}
\emph{Transfer a group at one density.} In $[r,2r)$, let $Y_r$ count
the distinct rounded densities and put $t_r=A_0(r)/(KY_r)$. For fixed
$d$, the jobs with $d'_j=d$ and $p'_j\le t_r$ have total processing
time $P$. If $P>0$, replace them by $\lceil P/t_r\rceil$ equal jobs
of total processing time $P$ and density $d$. Every job on either
side has length at most $t_r$.
Given the assignment on one side, let $a_i$ be its processing time
from this group on machine $i$ and $T_i=\sum_{\nu=1}^ia_\nu$.
In a fixed identifier order on the other side take the longest prefix
of length $P_i\le T_i$, where length means total processing time.
The next job, if any, has length at most $t_r$, so
$0\le e_i:=T_i-P_i<t_r$. If the prefix contains all jobs, $e_i=0$.
With $T_0=P_0=0$, assign the difference of consecutive prefixes to
machine $i$. It receives $P_i-P_{i-1}=a_i+e_{i-1}-e_i$.
The last prefix contains every job. Thus this is a whole-job
assignment and the discrepancy per density is at most $2t_r$
(in fact less than $t_r$) in either direction.

\emph{From processing times to costs.} Write $S$ for the schedule
before transfer and $\widetilde S$ for the one after it, each in Smith
order. Forward, $S$ schedules $J^-$ and $\widetilde S$ schedules
$\widehat I_B$; reverse these roles for reconstruction.
In the forward direction, on machine $i$ the old and new profiles are
$H_i(x)=\sum_{j\in A_i:\ d'_j\ge x}p'_j$ and
$\widetilde H_i(x)=\sum_{j\in\widetilde A_i:\ \hat d_j\ge x}\hat p_j$.
Thus $\Delta H_i=\widetilde H_i-H_i$ can have either sign.
At a single density $d$ a processing-time change $\delta$ changes
the profile by $\delta\mathbf1_{[0,d]}$. The change $h_{ir}$ from
all densities in $[r,2r)$ satisfies
$|h_{ir}(x)|\le 2Y_rt_r\mathbf1_{[0,2r]}(x)$, and
$\Delta H_i=\sum_r h_{ir}$. Equations~\eqref{eq:profile-perturb}
and~\eqref{eq:p-gram} give
\begin{equation}\label{eq:replacement-profile-error}
 \sum_i\|\Delta H_i\|_2^2\le 2C_*\sum_{i,r}r(2Y_rt_r)^2
 =\frac{8C_*}{K^2}\sum_r mrA_0(r)^2=O(Z/K^2).
\end{equation}

Let $D(S)$ denote the sum of the own-job products for the jobs in $S$,
with the parameters of that instance. By~\eqref{eq:profile},
$\sum_i\|H_i\|_2^2=2F(S)-D(S)\le2F(S)$.
For $F(S)=O(Z)$ this sum is therefore $O(Z)$. At each threshold $x$,
expand $(H_i(x)+\Delta H_i(x))^2-H_i(x)^2$ and integrate. This gives
\[
 \|\widetilde H_i\|_2^2-\|H_i\|_2^2
 =2\langle H_i,\Delta H_i\rangle+\|\Delta H_i\|_2^2.
\]
Apply Cauchy--Schwarz first on each machine and then to the vectors of
norms across machines:
\[
 \left|\sum_i\langle H_i,\Delta H_i\rangle\right|
 \le\sum_i\|H_i\|_2\|\Delta H_i\|_2
 \le\left(\sum_i\|H_i\|_2^2\right)^{1/2}
     \left(\sum_i\|\Delta H_i\|_2^2\right)^{1/2}
 =O(Z/K)
\]
by~\eqref{eq:replacement-profile-error}. The change in the sum of
squared norms is consequently $O(Z/K)$ in absolute value.

The own-job products may also change. On either side an affected job
of processing time $p$ and density $d$ has $dp^2\le2rt_rp$.
The total interval processing time is at most $mA_0(r)$ by
Lemma~\ref{lem:work-count} and replacement preserves it. The affected
own-job products on either side therefore sum to at most
$\sum_r2rt_r mA_0(r)\le (2/K)\sum_r mrA_0(r)^2=O(Z/K)$.
Unaffected products cancel. Subtracting~\eqref{eq:profile} for the
two schedules now gives $|F(\widetilde S)-F(S)|=O(Z/K)$.
Starting with an optimum of $J^-$ gives
\begin{equation}\label{eq:modified-block-opt}
 \OPT(\widehat I_B)\le Z^-+O(Z/K).
\end{equation}

The size and type bounds are those of Lemma~\ref{lem:work-count}.

\emph{Representation by paths.}
Remove the replacements shorter than $t_r/2$ and let $S^*$ be
an optimum assignment of the remaining jobs. For job $(p,w)$ of
density $d\in[r,2r)$, write $X$ for its start and $V$ for its
following weight. Removing it and considering reinsertion on all
machines gives
\[
 wX+pV\le \frac1m\sum_{k\ne j}\min\{wp_k,pw_k\}
           \le wA_0(d)\le wA_0(r).
\]
The middle inequality holds because replacement preserves processing
time at each density and omissions only decrease it.
In particular $X\le A_0(r)$ and $V\le(d/r)rA_0(r)<2rA_0(r)$.
Traverse each machine list in layer order. Inductively its stored
load $y$ does not exceed its actual load $X$, so the rounded start
$z=(p/K)\lfloor Ky/p\rfloor$ is allowed and the new stored load
$z+p\le X+p$. The charge $wz$ is at most the true waiting cost $wX$.

On an arbitrary allowed path, every downward rounding is attached
to a job and loses less than its length divided by $K$. Thus
$L_0-z\le (L_0+p)/K$ and
\begin{equation}\label{eq:block-path-cost}
              w(L_0+p)\le (wz+wp)/(1-1/K).
\end{equation}
This completes the proof.
\end{proof}

\paragraph{Rounding an assignment.}
The objective involves the integral of a squared load. We can bound
the increase of this integral directly by processing jobs in density
order and keeping a small number of assignment entries fractional.

\begin{lemma}[Rounding a fractional assignment]\label{lem:linear-relax}
Let $b$ jobs with $0<p_j\le a$ have densities
$d_1\ge\cdots\ge d_b>0$. Put $d_{b+1}=0$ and
$\alpha_t=d_t-d_{t+1}$. Let $x_{ij}\ge0$ satisfy
$\sum_{i=1}^m x_{ij}=1$ for each job, and let $c_{ij}$ be arbitrary
linear costs. For rational data we can deterministically compute an
integral assignment $y$ in polynomial bit time such that
\begin{equation}\label{eq:prefix-square-rounding}
 \sum_{i,j}c_{ij}(y_{ij}-x_{ij})
 +\frac12\sum_{t=1}^b\alpha_t
   \sum_{i=1}^m\left(\sum_{j\le t}p_j(y_{ij}-x_{ij})\right)^2
 \le ma^2d_1/4 .
\end{equation}
\end{lemma}
\begin{proof}
Use masses $z_{ij}=p_jx_{ij}$ initially, with bounds $0\le z_{ij}\le p_j$.
For each prefix $t$ define
\[
 R_{it}(z)=\sum_{j\le t}(z_{ij}-p_jx_{ij}),\qquad
 B_t(z)=\sum_i R_{it}(z)^2+\sum_i\sum_{j\le t}z_{ij}(p_j-z_{ij}).
\]
After registering the first $k$ prefixes use the potential
\[
 \Phi_k(z)=\sum_{i,j}\frac{c_{ij}}{p_j}(z_{ij}-p_jx_{ij})
         +\frac12\sum_{t=1}^k\alpha_t B_t(z).
\]
Initially $\Phi_0=0$.

Introduce the jobs one at a time in decreasing density order;
entries not yet introduced remain at their initial masses. For the
first $t$ jobs, form the bipartite graph of the strictly fractional
entries, i.e., those with $0<z_{ij}<p_j$, on jobs and machines.
For every simple cycle, let $h$ alternate $+1,-1$ on its edges and
vanish elsewhere. The job sums and the machine sums of the current
prefix are preserved along $z+\lambda h$. By induction on $t$,
$R_{it}=0$ at the introduction of job $t$, and it remains zero
during these moves.

At each machine a cycle uses two edges with opposite signs. Thus
for every earlier prefix $k$,
\[
 \left(\sum_{j\le k} h_{ij}\right)^2\le\sum_{j\le k} h_{ij}^2 .
\]
The coefficient of $\lambda^2$ in $B_k(z+\lambda h)$ is nonpositive.
Since the $\alpha_k$ are nonnegative, $\Phi_{t-1}$ is concave along
the direction. Choose the better of the two endpoints of the
maximal feasible interval for $\lambda$. At least one edge leaves
the fractional graph, and $\Phi_{t-1}$ does not increase.
Integral entries remain fixed.

Continue until the fractional graph is a forest. If it has $f$
edges, every incident job has degree at least two by preservation
of its mass $p_j$. There are at most $f/2$ incident jobs and at most
$m$ incident machines. The forest property gives $f\le m+f/2$,
so $f\le2m$. Register prefix $t$. As $R_{it}=0$ and each fractional
term is at most $p_j^2/4\le a^2/4$, we obtain
\[
 \Phi_t(z)-\Phi_{t-1}(z)=\tfrac12\alpha_t B_t(z)
                  \le\frac14\alpha_t ma^2 .
\]
After all jobs have been introduced, drop the machine equalities.
As long as a job is fractional, transfer mass between two of its
fractional entries, choosing the endpoint of smaller potential.
The same directional inequality holds, since at most one edge
per machine is changed. Each move makes an entry integral.

At termination the masses are $p_jy_{ij}$ for an integral
assignment $y$, and all terms $z_{ij}(p_j-z_{ij})$ vanish.
The final potential equals the left-hand side of
\eqref{eq:prefix-square-rounding} and is at most
$\sum_t\alpha_t ma^2/4=ma^2d_1/4$. This proves the claimed bound.

At most $mb$ moves are needed. For rational input take a common
denominator of the initial masses and capacities. Its bit length
is polynomial in the encoding length, since their number is
polynomial and each is a product of two input rationals.
A move uses the minimum of the available masses or residual
capacities, so the common denominator is preserved. Evaluating
$\Phi_k$ at the endpoints uses sums of products of these masses
and the fixed input prices and densities. This takes polynomial
bit time. In particular, if the masses and capacities initially
belong to a common dyadic mesh, every subsequent mass belongs to
that same mesh.
\end{proof}

\begin{lemma}[Replacing the small jobs in Algorithm A]\label{lem:p-small}
Fix the machines of the jobs copied unchanged from $\widehat J_B$ to $J_B^A$.
Let $Z$ be the rounded block optimum in~\eqref{eq:p-gram}. For any integral assignment $S$ of $\widehat J_B$ there is an integral assignment $S^A$ of $J_B^A$ satisfying
\[
 \tfrac12\sum_i\int_0^\infty H_i^{S^A}(u)^2\,du
 \le \tfrac12\sum_i\int_0^\infty H_i^S(u)^2\,du+O(Z/K).
\]
Conversely, given $S^A$, one can compute $S$ in polynomial time satisfying the same inequality with $S$ and $S^A$ interchanged. Here $H_i^S(u)$ is the total processing time assigned to $i$ from jobs of density at least $u$, and likewise for $S^A$. In either direction the specified jobs stay on their fixed machines. For either job set its scheduling cost in Smith order is its integral term plus the fixed sum $\tfrac12\sum_j p_j w_j$.
\end{lemma}
\begin{proof}
\emph{1. Choose a fractional assignment of the replacement jobs.}
Start with the given $S$. Recall that piece $Q$ has processing time $P_Q=\sum_jx_{jQ}$ and mean density $\bar d_Q=\sum_jx_{jQ}\hat d_j/P_Q$, where $x_{jQ}$ is the processing time of old job $j$ in $Q$.
The unchanged jobs $U_i$ on machine $i$ give the fixed function $L_i(u)=\sum_{j\in U_i:\hat d_j\ge u}\hat p_j$.
Choose $t_{iQ}\ge0$ with $\sum_i t_{iQ}=P_Q$. Machine $i$ receives the fraction $t_{iQ}/P_Q$ of each replacement job for $Q$, hence exactly $t_{iQ}$ units from $Q$. Define
\[
 H_i(u;t)=L_i(u)+\sum_{Q:\bar d_Q\ge u}t_{iQ},\qquad
 \Psi(t)=\tfrac12\sum_i\int_0^\infty H_i(u;t)^2\,du .
\]
Splitting the integral at the finitely many densities gives a sum of interval lengths times squares of affine functions of $t$. Thus $\Psi$ is continuous and quadratic. The feasible set is nonempty (assign every piece to machine one), closed and bounded, so the extreme value theorem gives a minimizer $t^*$. Put $H_i^*(u)=L_i(u)+\sum_{Q:\bar d_Q\ge u}t_{iQ}^*$.

\emph{2. Identify the machines receiving part of a piece.}
Put $F_i(d)=\int_0^d H_i^*(u)\,du$ and $f(d)=\min_i F_i(d)$. Suppose $t_{iQ}^*>0$, and put $d=\bar d_Q$. Moving $0<\delta\le t_{iQ}^*$ units from $i$ to $k$ reduces $H_i^*(u)$ by $\delta$ and increases $H_k^*(u)$ by $\delta$ on $[0,d]$. Above $d$ both values stay fixed. On machine $i$, expanding the square gives the change
$\tfrac12\int_0^d(-2\delta H_i^*(u)+\delta^2)\,du=-\delta F_i(d)+d\delta^2/2$.
On machine $k$ the change is $\delta F_k(d)+d\delta^2/2$. Their sum is
$\delta(F_k(d)-F_i(d))+d\delta^2$, which would be negative for sufficiently small $\delta>0$ if $F_k(d)<F_i(d)$. Thus $F_i(\bar d_Q)=f(\bar d_Q)$ whenever $t_{iQ}^*>0$.

\emph{3. Compare the assignments.}
Using $(a^2-b^2)/2=a(a-b)-(a-b)^2/2\le a(a-b)$ pointwise gives
\[
 \Psi(t^*)-\tfrac12\sum_i\int(H_i^S)^2
 \le\sum_i\int H_i^*(H_i^*-H_i^S).
\]
The unchanged jobs cancel inside the difference. Since $\int H_i^*(u)\mathbf1_{[0,d]}(u)\,du=F_i(d)$, the new contribution of $Q$ is $\sum_i t_{iQ}^*F_i(\bar d_Q)=P_Q f(\bar d_Q)$ by Step~2.
If $i(j)$ is the machine of job $j$ in $S$, the old contribution is subtracted. Since $f(\hat d_j)\le F_{i(j)}(\hat d_j)$ and $x_{jQ}\ge0$, we have $-x_{jQ}F_{i(j)}(\hat d_j)\le-x_{jQ}f(\hat d_j)$.
The increase is therefore at most $\sum_QD_Q$, where
\[
 D_Q=P_Qf(\bar d_Q)-\sum_jx_{jQ}f(\hat d_j).
\]

\emph{4. Bound the sum over pieces.}
As $u$ increases, a job stops contributing to $H_i^*(u)$ once $u$ passes its density. Thus $H_i^*$ is a nonincreasing step function. On an interval where its value is constant, its integral $F_i$ is a straight line with that value as its slope. Consequently $F_i$ is increasing, concave and piecewise linear. The minimum $f$ has the same properties: the minimum of concave functions is concave, and between successive densities one can subdivide at the intersections of the finitely many lines.

For one piece $Q$, let $a,b$ be its smallest and largest densities.
If $a=b$, then $D_Q=0$. Otherwise let $s,t$ be the first and last slopes of $f$ on $[a,b]$, measured from inside that interval. Concavity gives
$s\ge t$ and $f(a)+t(d-a)\le f(d)\le f(a)+s(d-a)$ for $a\le d\le b$.
Apply the upper bound at $\bar d_Q$ and the lower bound at each $\hat d_j$.
Using $\sum_jx_{jQ}(\hat d_j-a)=P_Q(\bar d_Q-a)$ gives
\[
 D_Q\le P_Q(s-t)(\bar d_Q-a)\le P_Q(s-t)(b-a).
\]
Indeed $b-\bar d_Q=\sum_jx_{jQ}(b-\hat d_j)/P_Q\ge0$, and multiplication by $s-t\ge0$ preserves the inequality.

Fix $[r,2r)$ and let $P_r$ be the total processing time of its small jobs.
In Section~\ref{sec:small-marks}, \emph{Construction of the job set used by Algorithm A}, Step~2 places the marks and Step~3 states their two bounds:
the red marks at multiples of $P_r/G$ give $P_Q\le P_r/G$, and the blue marks at changes of density subinterval give $b-a\le r/G$.
Keep the pieces of positive width in construction order $Q_1,\ldots,Q_q$, from highest to lowest density, with $[a_j,b_j]$ and $s_j,t_j$ defined as above. For each such piece,
\begin{equation}\label{eq:piece-slope-width}
 D_{Q_j}\le(rP_r/G^2)(s_j-t_j).
\end{equation}
Every density in $Q_j$ is at least every density in $Q_{j+1}$, so $b_{j+1}\le a_j$. Reading the intervals from low to high density and using concavity gives $s_q\ge t_q\ge s_{q-1}\ge\cdots\ge s_1\ge t_1\ge0$. Consequently
\begin{equation}\label{eq:piece-slope-sum}
 \sum_{j=1}^q(s_j-t_j)=s_q-t_1-\sum_{j=1}^{q-1}(t_{j+1}-s_j)\le s_q.
\end{equation}
The lowest-density piece starts at $a_q\ge r$. Every linear segment of $f$ between zero and $r$ lies to its left and has slope at least $s_q$. Summing slope times length over these segments gives $f(r)-f(0)\ge rs_q$.
Since $f(0)=0$ and a minimum is at most an average,
\begin{equation}\label{eq:piece-slope-scale}
 s_q\le f(r)/r\le\frac1{mr}\sum_iF_i(r)
 =\frac1m\sum_{j\in J_B^A}p_j\min\{1,d_j/r\}\le A_0(r).
\end{equation}
In the equality each job contributes over an interval of length $\min\{r,d_j\}$, and its fractions sum to one. Below $r$ the sum counts weight divided by $r$; at or above $r$ it counts processing time. Replacement preserves both totals on their respective sides, and the jobs set aside contributed nonnegatively to the sum defining $A_0(r)$ in~\eqref{eq:average-scale}.

First sum over pieces in this interval. Zero-width pieces contribute zero and $rP_r/G^2$ is the same for all the others. Applying the three bounds in order gives
\[
\begin{aligned}
 \sum_{Q\text{ in }[r,2r)}D_Q
 &\le(rP_r/G^2)\sum_{j=1}^q(s_j-t_j) &&\text{by \eqref{eq:piece-slope-width}}\\
 &\le(rP_r/G^2)s_q &&\text{by \eqref{eq:piece-slope-sum}}\\
 &\le(rP_r/G^2)A_0(r) &&\text{by \eqref{eq:piece-slope-scale}} .
\end{aligned}
\]
When $q=0$ the interval contributes zero directly. Now sum over intervals. Every piece occurs once. The retained processing time $P_r$ is at most $mA_0(r)$, since jobs in this interval enter its defining sum at full processing time. Thus~\eqref{eq:p-gram} and $G=\lceil4\sqrt K\rceil$ give
\[
\begin{aligned}
 \sum_Q D_Q&=\sum_r\sum_{Q\text{ in }[r,2r)}D_Q\\
 &\le G^{-2}\sum_r rP_r A_0(r)
 \le G^{-2}\sum_r mr A_0(r)^2\\
 &\le 2C_*Z/G^2\le C_*Z/(8K).
\end{aligned}
\]

\emph{5. Return to the old jobs.}
Start with the given integral assignment of $J_B^A$. Of the processing time
$P_Q$ of piece $Q$, let $P_{iQ}$ be on machine $i$. Put
$\beta_{jQ}=x_{jQ}/P_Q$, so $\sum_j\beta_{jQ}=1$.
Give $i$ exactly $P_{iQ}\beta_{jQ}$ units of old job $j$ through $Q$.
This preserves the processing time from $Q$ on $i$ and distributes
the entire old portion, since $\sum_iP_{iQ}\beta_{jQ}=x_{jQ}$.
At threshold $u$ the processing times on $i$ before and after this operation are
\[
 H_i^{\rm before}=L_i(u)+\sum_QP_{iQ}{\bf1}_{u\le\bar d_Q},
 \qquad
 H_i^{\rm after}=L_i(u)+\sum_Q P_{iQ}\sum_j\beta_{jQ}{\bf1}_{u\le\hat d_j}.
\]
We compare the integrals of their squares. The product of two threshold
indicators integrates to the length of their overlap, $\min(d,d')$.
For the ordered pair $Q,R$ the term before restoration is therefore
$P_{iQ}P_{iR}\min(\bar d_Q,\bar d_R)$. Afterwards the same processing
times multiply $\sum_{j,k}\beta_{jQ}\beta_{kR}\min(\hat d_j,\hat d_k)$.
This sum is at most
\[
 \sum_j\beta_{jQ}\hat d_j\sum_k\beta_{kR}=\bar d_Q,
\]
because the inner proportions sum to one. Bounding the minimum by
$\hat d_k$ instead and summing first over $j$ gives $\bar d_R$.
Both bounds hold, so the pair's contribution cannot increase. This
includes $Q=R$; for an unchanged job hold its single density fixed
with proportion one. Summing over ordered pairs and machines proves
$\sum_i\int(H_i^{\rm after})^2\le\sum_i\int(H_i^{\rm before})^2$.

\emph{6. Round the fractional assignment.}
In recovery the fraction of old job $j$ assigned to machine $i$ is
$x_{ij}=\sum_QP_{iQ}\beta_{jQ}/\hat p_j$.
In either direction round one interval $D_r=[r,2r)$ at a time, keeping
all other assignments fixed. Write $p_j,d_j$ for the data of the small
jobs in this interval and $H_i$ for the full profile immediately before
rounding it. Use the costs
\[
 c_{ij}=p_j\int_0^{d_j}H_i(u)\,du .
\]
Changing $x$ to $y$ in this interval changes the profile by
$\Delta H_i(u)=\sum_j p_j(y_{ij}-x_{ij}){\bf1}_{u\le d_j}$.
The exact increase in the objective's integral term is
\[
 \sum_i\int H_i\Delta H_i+\frac12\sum_i\int(\Delta H_i)^2
 =\sum_{i,j}c_{ij}(y_{ij}-x_{ij})+
    \frac12\sum_i\int(\Delta H_i)^2 .
\]
Order the jobs of this interval by nonincreasing density. On
$(d_{t+1},d_t]$ the change is the residual of the first $t$ jobs,
with the final lower endpoint taken to be zero. Ties give intervals
of length zero. Thus the right side is exactly the left side of
\eqref{eq:prefix-square-rounding}. Since $p_j\le a_r$ and $d_j<2r$,
Lemma~\ref{lem:linear-relax} bounds the increase by $4mr a_r^2$.
Recompute the profiles before rounding the next interval. Summing
the successive increases and using~\eqref{eq:p-gram} gives
\[
 \sum_r 4mr a_r^2=4s_0^2\sum_r mr A_0(r)^2
       \le 8C_*s_0^2 Z \le 8C_*Z/K ,
\]
where $s_0=1/\lceil\sqrt K\rceil_2$.
In recovery all fractions from Step~5 are rational and the new costs
are computed by finite sums over density intervals. Each earlier
interval has already been rounded to zero-one assignments, so each
application has polynomial input length. In the forward direction,
a rational feasible allocation within $Z/K$ of the fractional minimum
suffices for a nonempty block, by continuity and density of rational
allocations of the rational amounts $P_Q$. Steps~4 and~6 then increase
the integral term by $O(Z/K)$ in total.
The unchanged jobs have the same diagonal sum. The small jobs' diagonal
sum is $O(\sum_r ra_rP_r)=O(Z)$ since $p_j\le a_r$, $d_j<2r$,
$P_r\le mA_0(r)$ and~\eqref{eq:p-gram}. Thus the modified optimum is
$O(Z)$ using Lemma~\ref{lem:p-population}; on recovery the old diagonal
is restored.
\end{proof}

\paragraph{Bounding the length of the index.}
Recall the index $R_B(x)$ from Section~\ref{sec:extending-prefix}.
For the outer table $\mathcal T_t$ we take the loads of all $g=m$
machines after stage $t$; the same construction applies to a subset of
$g$ machines. Throughout this proof $[i,j]$ denotes the integer indices
$i,\ldots,j$ in the sorted list of loads. With $\eta=B/K$, write
\[
 x_{(1)}\le\cdots\le x_{(g)},\qquad q_j=\lceil x_{(j)}/\eta\rceil,
 \qquad S_q(k)=\sum_{j=1}^k q_j,\quad S_q(0)=0.
\]
For $I=[i,j]$, the length is $|I|=j-i+1$ and the difference between
its largest and smallest rounded loads is $q_j-q_i$. Starting at
$[1,g]$, keep $I$ if $|I|(q_j-q_i)\le\tau_i$, where
$\tau_i=\lceil(gi^3)^{1/4}\rceil$, as in~\eqref{eq:rank-split}.
Otherwise divide after $\lfloor(i+j)/2\rfloor$ and test both children.
A singleton always passes. Each kept interval $I_\nu=[i_\nu,j_\nu]$
contributes the pair $(j_\nu,b_\nu)$ with
$b_\nu=\lfloor S_q(j_\nu)/\tau_{i_\nu}\rfloor$.
Thus the number of pairs is the number of leaves of the splitting tree.
Step A4 computes the index of a given
schedule. Step A3 tests whether choices made in its inner table give
values compatible with a prescribed sequence. The two parts below
bound the index length and justify this test, respectively.

\begin{lemma}[Length of the load index]\label{lem:p-record}
Suppose $1\le g\le m\le K^6$ and $\sum_i x_i^2\le gB^2$ for $B>0$.
\begin{enumerate}
\item The index $R_B(x)$ contains $s=O(\sqrt K+\log(2g))$ pairs.
Each pair takes $O(\log K)$ bits.
\item For a prescribed sequence of $s$ pairs, Step A3 can test compatibility
by enumerating one integer per interval and imposing $O(s)$ linear constraints
on multiplicities. The integers used in these tests are polynomially bounded in $K$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{1. Length and number of intervals at one depth.}
Each division replaces one interval by two, so the final number of
intervals is one plus the total number of divisions. We count divisions
by depth, assigning depth zero to $[1,g]$. At depth $h$ there are at
most $N=2^h$ intervals since every node has at most two children.
For $N\le g$, each interval has one of the lengths
\[
                  \lfloor g/N\rfloor,\qquad \lceil g/N\rceil .
\]
To prove this, continue midpoint division to depth $h$ even if the
test would have stopped earlier. For $h=0$ the length is $g$.
For the induction step suppose $2N\le g$ and write $g=2Na+r$,
$0\le r<2N$. The possible parent lengths are the floor and ceiling
of $2a+r/N$ by induction. A parent of length $L$ gives children
of lengths $\lceil L/2\rceil$ and $\lfloor L/2\rfloor$, as follows:
\[
\begin{array}{c|c|c}
 r & \text{parent lengths} & \text{possible child lengths}\\ \hline
 0&2a&a\\
 0<r<N&2a,\ 2a+1&a,\ a+1\\
 r=N&2a+1&a,\ a+1\\
 N<r<2N&2a+1,\ 2a+2&a,\ a+1
\end{array}
\]
For $r=0$ the new length is $g/(2N)=a$. Otherwise the floor and
ceiling of $g/(2N)=a+r/(2N)$ are $a$ and $a+1$. This proves the
claim also for every interval the algorithm actually reaches.

Put $z=g/N\ge1$. If $1\le z<2$, then $\lfloor z\rfloor=1\ge z/2$;
if $z\ge2$, then $\lfloor z\rfloor\ge z-1\ge z/2$. Also
$\lceil z\rceil\le z+1\le2z$. Thus
\begin{equation}\label{eq:index-level-length}
                     g/(2N)\le |I|\le 2g/N .
\end{equation}
At depth $\lfloor\log_2g\rfloor$ the possible lengths are at most
two; a further division can only produce singletons.

\emph{2. Two bounds for intervals at the same depth.}
Fix $N=2^h<g$. If $I=[i,j]$ divides, the test
\eqref{eq:rank-split} fails. Using the upper bound in
\eqref{eq:index-level-length}, the required difference satisfies
\begin{equation}\label{eq:index-required}
 q_j-q_i>\tau_i/|I|\ge (N/(2g))(gi^3)^{1/4}
                       =(N/2)(i/g)^{3/4}.
\end{equation}
For an upper bound on $q_j$, the $g-j+1$ loads at indices $j,\ldots,g$
are all at least $x_{(j)}$. Since the loads are nonnegative,
\[
 (g-j+1)x_{(j)}^2\le\sum_{k=j}^g x_{(k)}^2
 \le\sum_{k=1}^g x_{(k)}^2=\sum_{k=1}^g x_k^2\le gB^2.
\]
Divide by $g-j+1$, take square roots, and multiply by $K/B$.
Since $\lceil z\rceil\le z+1$, this gives
\begin{equation}\label{eq:index-tail}
             q_j=\lceil Kx_{(j)}/B\rceil
                  \le 1+K\sqrt{g/(g-j+1)} .
\end{equation}
For disjoint divided intervals $[i_1,j_1],\ldots,[i_a,j_a]$
at this depth, listed from left to right, we also have
\begin{equation}\label{eq:index-disjoint}
 \sum_{\nu=1}^a(q_{j_\nu}-q_{i_\nu})\le q_{j_a}-q_{i_1}.
\end{equation}
Indeed, adding the nonnegative differences $q_{i_{\nu+1}}-q_{j_\nu}$
to the left side gives the right side. We now bound this sum from
below for each division and from above for all of them together.

\emph{3. Count divisions at depth $h$.}
Choose $0<\delta\le1/4$, put $k=\lfloor\delta g\rfloor$, and let
$c=\lfloor g/2\rfloor$. We first count intervals meeting the $k$
smallest or the $k$ largest indices. Among the remaining intervals
we distinguish those in $[k+1,c]$ from those in $[c+1,g-k]$,
because \eqref{eq:index-tail} is stronger in the former range and
\eqref{eq:index-required} is stronger in the latter.

\emph{(a) Intervals meeting the first or last $k$ indices.}
For $k=0$ both sets are empty. Otherwise, if $a$ intervals lie
entirely in $[1,k]$, their disjoint lengths give
$a g/(2N)\le k$ by~\eqref{eq:index-level-length}; hence
$a\le2Nk/g\le2\delta N$. At most one further interval meets $[1,k]$
and extends beyond $k$, since it must contain both $k$ and $k+1$.
Applying the same argument to $[g-k+1,g]$ gives a total of at most
$4\delta N+2$ possible divisions. Every interval $[i,j]$ still to be
counted has $i\ge k+1$ and $j\le g-k$: if $j\ge g-k+1$, its right
endpoint itself belongs to the last $k$ indices.

\emph{(b) An interval crossing from $c$ to $c+1$.}
Such an interval satisfies $i\le c<j$ and therefore contains both
$c$ and $c+1$. Intervals at one depth are disjoint, so there is at most
one such division. Every further interval lies entirely in one of
the following two ranges.

\emph{(c) Intervals contained in $[k+1,c]$.}
Suppose $a>0$ of these intervals divide. Each has $i\ge k+1>\delta g$.
The last endpoint $j_a$ satisfies $j_a\le c\le g/2$ and therefore
$g-j_a+1\ge g/2$. Applying \eqref{eq:index-required},
\eqref{eq:index-disjoint} and~\eqref{eq:index-tail} gives
\[
 aN\delta^{3/4}/2
 <\sum_{\nu=1}^a(q_{j_\nu}-q_{i_\nu})
 \le q_{j_a}-q_{i_1}\le q_{j_a}\le1+\sqrt2K.
\]
Division by $N\delta^{3/4}/2$ bounds $a$ by $O(K/(N\delta^{3/4}))$.

\emph{(d) Intervals contained in $[c+1,g-k]$.}
Here $i/g\ge1/2$. Also $j_a\le g-k$ gives
$g-j_a+1\ge k+1>\delta g$. For $a>0$ divisions the same three
inequalities now give
\[
 aN/2^{7/4}<\sum_{\nu=1}^a(q_{j_\nu}-q_{i_\nu})
 \le q_{j_a}-q_{i_1}\le1+K/\sqrt\delta.
\]
This is $O(K/(N\sqrt\delta))$ divisions. As
$\delta^{-1/2}\le\delta^{-3/4}$, adding (a)--(d) gives, with an
absolute constant $C$,
\begin{equation}\label{eq:index-level-count}
 \#\{\text{divisions at depth }h\}
 \le C\bigl(1+\delta N+K/(N\delta^{3/4})\bigr).
\end{equation}

\emph{4. Sum over the depths and bound the size of one pair.}
Let $h_0=\lceil\log_2\sqrt K\rceil$. Through depth $h_0$ there
are at most $\sum_{h=0}^{h_0}2^h=2^{h_0+1}-1<4\sqrt K$ divisions.
At a deeper depth $h=h_0+d$, $d\ge1$, we have
$\sqrt K\,2^d\le N=2^h<2\sqrt K\,2^d$.
Inequality~\eqref{eq:index-level-count} holds for every
$0<\delta\le1/4$. We may choose $\delta$ separately at each depth
because it is used only to count divisions. Equating the two
nonconstant terms gives
\[
 \delta_*N=K/(N\delta_*^{3/4})
 \quad\Longleftrightarrow\quad N^2\delta_*^{7/4}=K
 \quad\Longleftrightarrow\quad \delta_*=(K/N^2)^{4/7}.
\]
Since $N\ge\sqrt K$, take $\delta=\delta_*/4\le1/4$. Substitution gives
\[
 \delta N=\tfrac14 K^{4/7}N^{-1/7},\qquad
 \delta^{3/4}=4^{-3/4}K^{3/7}N^{-6/7},\qquad
 \frac K{N\delta^{3/4}}=4^{3/4}K^{4/7}N^{-1/7}.
\]
Both terms contain the same factor. Using the lower bound on $N$ yields
\[
 K^{4/7}N^{-1/7}\le K^{4/7}(\sqrt K\,2^d)^{-1/7}
 =K^{4/7-1/14}2^{-d/7}=\sqrt K\,2^{-d/7}.
\]
Thus depth $h_0+d$ contributes $O(1+\sqrt K\,2^{-d/7})$ divisions.
The constant occurs at most $\lceil\log_2g\rceil$ times by Step~1.
The other terms sum to $O(\sqrt K)$ because
$\sum_{d\ge1}2^{-d/7}=2^{-1/7}/(1-2^{-1/7})$. Adding the first
$h_0+1$ depths proves $s=1+\#\{\text{divisions}\}=O(\sqrt K+\log(2g))$.

To bound one pair, recall that $\eta=B/K$. Each nonnegative summand
satisfies $x_{(j)}^2\le\sum_i x_i^2\le gB^2$, hence
$x_{(j)}\le B\sqrt g$. Taking ceilings preserves inequalities, so
\[
 q_j=\lceil x_{(j)}/\eta\rceil
     =\lceil Kx_{(j)}/B\rceil\le\lceil K\sqrt g\rceil .
\]
The cumulative sum through $j_\nu$ has exactly $j_\nu$ such terms.
Since $\tau_{i_\nu}\ge1$ and $j_\nu\le g$, it follows that
\[
 0\le b_\nu=\lfloor S_q(j_\nu)/\tau_{i_\nu}\rfloor
 \le S_q(j_\nu)=\sum_{j=1}^{j_\nu}q_j
 \le j_\nu\lceil K\sqrt g\rceil\le g\lceil K\sqrt g\rceil.
\]
In particular $g\le K^6$ gives $j_\nu\le K^6$ and $b_\nu\le K^{10}$.
Each pair therefore takes $O(\log K)$ bits. This proves part~1.

\emph{5. Compatibility and the number of states.}
Check that the prescribed endpoints partition the indices into cells
obtainable by midpoint divisions. For each such cell use its length
$h_\nu$ and the lower bounds $\lambda_\nu$ as in A3.2. For general
loads enumerate lower bounds up to $\lceil K\sqrt g\rceil$ by Step~4;
for the $d$ later weights of A3.2 the rounded integers are at most $K$.
Every compatible collection passes the allowed-value test when its
actual cell minima are chosen. Conversely, the test orders adjacent
cells and bounds the largest minus smallest integer in each cell.
For a prescribed sequence the remaining conditions are precisely
\[
 N_\nu=h_\nu,\qquad
 b_\nu\tau_{l_\nu}\le\sum_{\mu=1}^\nu U_\mu<(b_\nu+1)\tau_{l_\nu}.
\]
Indeed the count gives the cell size, and the two inequalities give
the rounded cumulative sum at its right endpoint. These are one count
and two linear inequalities per cell. A3 computes the attained second
integers directly at the root.

For fixed cells and lower bounds in A3.2, every retained partial
state satisfies $N_\nu\le h_\nu$ and $0\le U_\nu\le KN_\nu$.
Thus $\sum_{\mu=1}^\nu U_\mu\le Kj_\nu\le Kd$ even before completion.
Only the individual $U_\nu$ need be stored. The number of possible
counter tuples is at most
\[
 \prod_{\nu=1}^s(h_\nu+1)(Kh_\nu+1)
 \le ((d+1)(Kd+1))^s.
\]
Since $d\le m\le K^6$ and $s=O(\sqrt K+\log(2m))=O(\sqrt K)$,
the $2s$ counters use $O(\sqrt K\log K)$ bits per tuple and allow
$K^{O(\sqrt K)}$ tuples. Section~\ref{p:runtime} includes the remaining
coordinates in its bound for the full state.
\end{proof}

\paragraph{Assigning the jobs of one density interval.}
Fix a stage $t$ of Algorithm A with current density interval $[r,2r)$.
Write $p_j,w_j,d_j=w_j/p_j$ for the processing time, weight and density
of a job in $J_B^A$. The earlier jobs have $d_j\ge2r$, the current
jobs $J_t$ have $r\le d_j<2r$, and the later jobs have $d_j<r$.
Use the scale $A_0(r)$ of~\eqref{eq:average-scale}, computed
from the rounded block $J'_B$ before small-job replacement.

Fix an earlier partial schedule $S$ stored in $\mathcal T_{t-1}$.
Let $L_i=P(S_i)$ and order the machines by increasing load using
the permutation $\pi$ of Section~\ref{sec:extending-prefix}.
For each cell $[b,e]$ (an interval of positions in this sorted list),
A2 uses the starting time
$x_{\pi(h)}=(e-b+1)^{-1}\sum_{u=b}^e L_{\pi(u)}$ for $b\le h\le e$.
At the first stage all starts are zero.

For the proof fix one optimal Smith-ordered schedule of $J_B^A$.
Let $T_a$ be the ordered list of its later jobs on machine $a$,
including an empty list if there are none. These lists are used only
in the proof. Partition the current jobs into Smith-ordered lists
$Q_1,\ldots,Q_m$ and choose a permutation $\sigma$ of the later lists.
Machine $i$ starts $Q_i$ at time $x_i$ and then processes $T_{\sigma(i)}$.
Put $P_i=P(Q_i)$ and $v_i=W(T_{\sigma(i)})$. Among these finitely many
choices minimize
\begin{equation}\label{eq:local-min-assignment}
 \sum_{i=1}^m\bigl(F(Q_i)+x_iW(Q_i)+(x_i+P_i)v_i\bigr).
\end{equation}
The last term gives the delay of the later jobs. Their internal costs
sum to $\sum_a F(T_a)$ independently of the permutation.

Write $Q_i=(j_{i,1},\ldots,j_{i,n_i})$. After the first $k$ current
jobs, the preceding time and remaining weight are respectively
\[
 X_{i,k}=x_i+\sum_{a=1}^k p_{j_{i,a}},\qquad
 V_{i,k}=v_i+\sum_{a=k+1}^{n_i}w_{j_{i,a}}\qquad(0\le k\le n_i).
\]
In particular $X_{i,0}=x_i$ and $V_{i,n_i}=v_i$. Set $A=C_0A_0(r)$
as in A3. In units $A$ for time and $rA$ for weight define
\[
 f(u)=\min_{a,b}\{uX_{a,b}/A+V_{a,b}/(rA)\}\quad(1\le u\le2),
\]
where $1\le a\le m$ and $0\le b\le n_a$.
A3 uses the next lemma to restrict the machines receiving current
jobs; Proposition~\ref{prop:transition} uses it to compare positions
of active jobs.

\begin{lemma}[Assigning one density interval]\label{lem:p-local}
Every minimizer of~\eqref{eq:local-min-assignment} satisfies the following.
\begin{enumerate}
\item For any two machines $i,i'$ and positions $k,k'$ on them,
$(X_{i,k}-X_{i',k'})(V_{i,k}-V_{i',k'})\le0$.
\item For each $j\in Q_i$,
\begin{equation}\label{eq:local-other}
 x_i+v_i/r+P_i-p_j\le2A_0(r).
\end{equation}
If $v_i>2rA_0(r)$ then $Q_i$ is empty. If $p_j>2A_0(r)$, then $j$
is the only current job on its machine.
\item For $j=j_{i,k}$ put $t_j=w_j/(rp_j)$. Then
\[
 t_j X_{i,k-1}/A+V_{i,k}/(rA)\le f(t_j),\qquad
 f(u)\le uX_{i,k-1}/A+V_{i,k}/(rA)+up_j/A\quad(1\le u\le2).
\]
Here $X_{i,k-1}$ precedes $j$ and $V_{i,k}$ follows $j$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{1. Exchange the remaining lists.}
On distinct machines $i,i'$ keep the first $k,k'$ current jobs,
respectively, and exchange the complete lists following them.
On $i$ the list moved consists of $j_{i,k+1},\ldots,j_{i,n_i}$
followed by the entire later list $T_{\sigma(i)}$. Its weight is
$V_{i,k}$. This exchanges the attached later lists without changing
their internal orders.

If the claimed product were positive, relabel the machines so that
$\Delta=X_{i,k}-X_{i',k'}>0$ and $V_{i,k}>V_{i',k'}$.
Every job moved from $i$ finishes $\Delta$ earlier, including each
job of $T_{\sigma(i)}$, saving $\Delta V_{i,k}$ in total. Every job
moved from $i'$ finishes $\Delta$ later, costing $\Delta V_{i',k'}$.
The resulting saving $\Delta(V_{i,k}-V_{i',k'})$ is positive.
This is the two-term rearrangement argument~\cite[Theorem~368]{hlp};
it also applies when the list moved consists only of later jobs.
Restore Smith order among the current jobs on each machine. This can
only decrease their cost and preserves their total processing time,
so the attached later list keeps its new starting time. The saving
contradicts minimality.

For $i=i'$ and $k<k'$, the increase in $X_{i,k}$ is the total
processing time of jobs $j_{i,k+1},\ldots,j_{i,k'}$, while the
decrease in $V_{i,k}$ is their total weight. The later weight $v_i$
cancels in this difference. Thus the product is nonpositive.
It is zero for $k=k'$ and unchanged if $k,k'$ are exchanged.

\emph{2. Delete one job and compare reinsertions.}
We first claim
\begin{equation}\label{eq:local-aggregate}
 m^{-1}\sum_a(x_a+P_a+v_a/r)\le A_0(r).
\end{equation}
On a cell $[b,e]$ we have $\sum_{h=b}^e x_{\pi(h)}
=\sum_{h=b}^e L_{\pi(h)}$, since the cell mean occurs $e-b+1$ times.
Thus $\sum_a x_a$ is the total processing time of the earlier jobs;
$\sum_a P_a$ is the processing time of the current jobs alone.
Also $\sum_a v_a=\sum_b W(T_b)$ is exactly the total later weight
for every $\sigma$. Their contributions therefore sum to
$\sum_{j\in J_B^A:d_j\ge r}p_j+r^{-1}\sum_{j\in J_B^A:d_j<r}w_j$.
Setting jobs aside only decreases the corresponding totals of $J'_B$.
The replacements preserve processing time and weight within each retained
density interval (Section~\ref{sec:small-marks} and
Lemma~\ref{lem:small-inventory}). Since $r$ is an interval endpoint,
this sum is at most $mA_0(r)$, proving~\eqref{eq:local-aggregate}.

Fix $j\in Q_i$, and write $p=p_j$, $w=w_j$. Let $Q_i^-,Q_i^+$
be the current jobs before and after $j$ in their list order.
Deletion removes the contribution $w(x_i+P(Q_i^-)+p)$ of $j$ itself
and advances all jobs of $Q_i^+$ and $T_{\sigma(i)}$ by $p$.
The exact deletion saving beyond the common term $pw$ is therefore
\[
 D=w(x_i+P(Q_i^-))+p(W(Q_i^+)+v_i).
\]
Since $w\ge rp$ and $W(Q_i^+)\ge rP(Q_i^+)$,
\[
 D\ge pr\bigl(x_i+P(Q_i^-)+P(Q_i^+)+v_i/r\bigr)
    =pr(x_i+P_i-p+v_i/r).
\]
For insertion in Smith order on machine $a$, let $P^-$ be the current
processing time before the insertion and $P^+,W^+$ the current time
and weight following it. The cost beyond $pw$ is
$w(x_a+P^-)+p(W^++v_a)\le p(2rx_a+2rP_a+v_a)$, since $w\le2rp$,
$W^+\le2rP^+$ and $P^-+P^+\le P_a$ even when $a=i$.
Minimality implies that every insertion costs at least the deletion
saving. Averaging over the $m$ choices and using~\eqref{eq:local-aggregate},
\[
 pr(x_i+P_i-p+v_i/r)
 \le \frac p m\sum_a(2rx_a+2rP_a+v_a)
 \le 2prA_0(r).
\]
Division by $pr$ proves~\eqref{eq:local-other}. If $Q_i$ contains
a job, applying that bound to it gives $v_i/r\le2A_0(r)$ because
the other terms are nonnegative. If $p_j>2A_0(r)$ and a second job
$k$ shares its current list, apply the bound to $k$:
$p_j\le P_i-p_k\le2A_0(r)$, a contradiction.

\emph{3. Compare individual positions.}
For $j=j_{i,k}$ the exact deletion saving beyond $pw$ derived above is
$D=wX_{i,k-1}+pV_{i,k}$. Choose an original position $(a,b)$,
after the first $b$ current jobs on machine $a$. If $a\ne i$, deletion
has no effect there. Reinsertion costs exactly $wX_{a,b}+pV_{a,b}$
beyond $pw$.

If $a=i$, use the corresponding position with $j$ removed. For $b<k$,
the original following weight includes $w$, so the exact reinsertion
cost beyond $pw$ is $wX_{i,b}+p(V_{i,b}-w)$. For $b\ge k$, the
original preceding time includes $p$, so this cost is
$w(X_{i,b}-p)+pV_{i,b}$. In both cases the exact cost is
$I_b=wX_{i,b}+pV_{i,b}-pw$. Thus
\[
 \underbrace{D}_{\text{deletion saving beyond }pw}
 \ \le\ \underbrace{I_b}_{\text{reinsertion cost beyond }pw}
 \ \le\ wX_{i,b}+pV_{i,b}.
\]
The first inequality follows from minimality: if $I_b<D$, deletion
and reinsertion decrease the cost by $D-I_b$, and restoring Smith
order can only decrease it further. The second follows from $pw\ge0$.
For example, reinserting at the original position ($b=k-1$) gives
$I_{k-1}=D$ since $V_{i,k-1}=w+V_{i,k}$.

Consequently $D\le wX_{a,b}+pV_{a,b}$ for every $a,b$. Dividing by
$prA$, substituting $t_j=w/(rp)$, and minimizing over $a,b$ proves
the first inequality in part~3. For the second, evaluate the minimum
defining $f(u)$ at $(i,k)$, immediately after $j$. Its time is
$X_{i,k}=X_{i,k-1}+p$ and its remaining weight is $V_{i,k}$.
This gives the stated upper bound for every $1\le u\le2$.
\end{proof}

\paragraph{From the cell means to the actual starting times.}
Fix one stage and its earlier partial schedule $S$, of cost $F(S)$.
Recall from Section~\ref{sec:extending-prefix} that a cell $I$ is
an interval of positions in the sorted list of machine loads. Write
$\mathcal I$ for the set of cells. In a cell of size $h_I$ number
the machines locally by $0,\ldots,h_I-1$. If $L_{I,a}$ is the actual
load of machine $a$ in this cell, A3 uses the mean
$\bar L_I=h_I^{-1}\sum_{a=0}^{h_I-1}L_{I,a}$.

Fix one collection of current lists generated in A3. The lists
$Q_{I,0},\ldots,Q_{I,h_I-1}$ belong to cell $I$, including any
empty lists. A4 must assign them to its machines. For the proof fix
also the $m$ later lists $T_1,\ldots,T_m$ from Lemma~\ref{lem:p-local}.
A pairing $\sigma$ specifies which later list $T_{\sigma(I,b)}$
follows each $Q_{I,b}$, using each later list once. Recall that $P(Q)$,
$W(Q)$ and $F(Q)$ are the processing time, weight and cost at time
zero of $Q$. Starting $Q$ at $x$ and its paired list $T$ at $x+P(Q)$
gives combined cost
\[
 c(Q,T;x)=F(Q)+xW(Q)+F(T)+(x+P(Q))W(T).
\]
Define the comparison value at the means by
\[
 C_{\rm mean}=F(S)+\min_\sigma\sum_{I\in\mathcal I}\sum_{b=0}^{h_I-1}
 c(Q_{I,b},T_{\sigma(I,b)};\bar L_I).
\]

\begin{lemma}[Attaching lists to the actual machine loads]\label{lem:rotate}
For $0\le\theta<1$ let $a_I(b,\theta)=(b+\lfloor h_I\theta\rfloor)\bmod h_I$
be the local machine receiving $Q_{I,b}$ under the rotation in A4. Put
\[
 \Theta=\{0\}\cup\bigcup_{I\in\mathcal I}\{j/h_I:1\le j<h_I\}.
\]
Then $|\Theta|\le m$. For every minimizing pairing $\sigma^\star$ at
the means, some common $\theta^\star\in\Theta$ satisfies
\begin{equation}\label{eq:rotation-target}
 F(S)+\sum_{I\in\mathcal I}\sum_{b=0}^{h_I-1}
 c(Q_{I,b},T_{\sigma^\star(I,b)};L_{I,a_I(b,\theta^\star)})
 \le C_{\rm mean}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{1. Change the start of one pair.}
Fix $\sigma^\star$ and one pair $Q=Q_{I,b}$, $T=T_{\sigma^\star(I,b)}$.
In subtracting the costs at $L_{I,a}$ and $\bar L_I$, the terms
$F(Q),F(T)$ and $P(Q)W(T)$ cancel. Hence
\begin{align*}
 c(Q,T;L_{I,a})-c(Q,T;\bar L_I)
 &= (L_{I,a}-\bar L_I)W(Q)+(L_{I,a}-\bar L_I)W(T)\\
 &= (L_{I,a}-\bar L_I)(W(Q)+W(T)).
\end{align*}
Both weights occur because the completion times of both lists change
by the same amount.

\emph{2. Average the starting time of this list.}
Write $h=h_I$. For fixed $\theta$, the cyclic permutation of A4
assigns one list to each machine. Now hold the list number $b$ fixed
and vary $\theta$. On $[j/h,(j+1)/h)$ we have $\lfloor h\theta\rfloor=j$,
so this list stays on local machine $(b+j)\bmod h$. Therefore
\begin{align*}
 \int_0^1 L_{I,a_I(b,\theta)}\,d\theta
 &=\sum_{j=0}^{h-1}\int_{j/h}^{(j+1)/h}L_{I,(b+j)\bmod h}\,d\theta\\
 &=\sum_{j=0}^{h-1}\left((j+1)/h-j/h\right)L_{I,(b+j)\bmod h}\\
 &=h^{-1}\sum_{j=0}^{h-1}L_{I,(b+j)\bmod h}
 =h^{-1}\sum_{a=0}^{h-1}L_{I,a}=\bar L_I .
\end{align*}
The first equality partitions the integration interval. The integrand
on each part is constant and its interval has length $1/h$. The
indices $(b+j)\bmod h$ run through $b,\ldots,h-1,0,\ldots,b-1$,
so reordering the sum counts every load exactly once. The last
equality is the definition of the cell mean.

\emph{3. Sum the cost changes over all pairs.}
For the fixed pair the average cost change from Step~1 is
\[
 (W(Q)+W(T))\left(\int_0^1 L_{I,a_I(b,\theta)}\,d\theta
                         -\int_0^1\bar L_I\,d\theta\right)=0.
\]
The first integral equals $\bar L_I$ by Step~2; the second integrates
the constant $\bar L_I$ over an interval of length one. Write
$T^\star_{I,b}=T_{\sigma^\star(I,b)}$, and denote the total cost at
the actual loads by $C(\theta)$. With both sums over all cells and
their lists,
\begin{align*}
 C(\theta)&=F(S)+\sum_{I,b}c(Q_{I,b},T^\star_{I,b};L_{I,a_I(b,\theta)}),\\
 C_{\rm mean}&=F(S)+\sum_{I,b}c(Q_{I,b},T^\star_{I,b};\bar L_I).
\end{align*}
The second line holds because $\sigma^\star$ attains the defining
minimum. Subtracting cancels $F(S)$ and leaves one difference for each
pair. Integrating this finite sum gives
\[
 \int_0^1(C(\theta)-C_{\rm mean})\,d\theta
 =\sum_{I,b}\int_0^1
 \bigl(c(Q_{I,b},T^\star_{I,b};L_{I,a_I(b,\theta)})
       -c(Q_{I,b},T^\star_{I,b};\bar L_I)\bigr)\,d\theta=0,
\]
because each integral on the right is zero. Consequently
$\int_0^1 C(\theta)\,d\theta=C_{\rm mean}$.

\emph{4. Restrict to the assignments generated by A4.}
With $d$ cells, their interior breakpoints and zero give
$|\Theta|\le 1+\sum_I(h_I-1)=1+m-d\le m$. Write them in order as
$0=\theta_0<\cdots<\theta_{q-1}<1$ and set $\theta_q=1$.
Within $[\theta_j,\theta_{j+1})$ none of the integers
$\lfloor h_I\theta\rfloor$ changes. Every list therefore has the
same start as at $\theta_j$, giving $C(\theta)=C(\theta_j)$. Hence
\begin{align*}
 C_{\rm mean}&=\int_0^1 C(\theta)\,d\theta
 =\sum_{j=0}^{q-1}\int_{\theta_j}^{\theta_{j+1}} C(\theta_j)\,d\theta\\
 &=\sum_{j=0}^{q-1}(\theta_{j+1}-\theta_j)C(\theta_j).
\end{align*}
Choose $j^\star$ minimizing these costs. The positive interval lengths
sum to $\theta_q-\theta_0=1$, so
\[
 C(\theta_{j^\star})
 =\sum_j(\theta_{j+1}-\theta_j)C(\theta_{j^\star})
 \le\sum_j(\theta_{j+1}-\theta_j)C(\theta_j)=C_{\rm mean}.
\]
Taking $\theta^\star=\theta_{j^\star}$ gives~\eqref{eq:rotation-target}
by the definition of $C(\theta)$. A4 generates all of $\Theta$ and
therefore includes this assignment without knowing the later lists.
\end{proof}

\begin{lemma}[Adjusting the prefix loads]\label{lem:repair-prefix}
At the end of stage $t$, the adjustment in A4 terminates after at
most one move per processed job. The resulting loads satisfy
$L_i\le8A+p_{\max,i}$. For any fixed multiset of later lists its
minimum completion cost does not increase, provided their total
weight is at most $2mrA$ and the total processed length is at most
$2mA$.
\end{lemma}
\begin{proof}
Before each move, pair the later lists optimally with the current
loads. At least half the machines have load at most $4A$, by the
bound on total processed length. Select a machine of greatest load
among these, breaking ties in the pairing so that it is last among
them. Its assigned later weight is at most $4rA$: at least $m/2$
assigned weights are at least as large and their total is at most
$2mrA$. This is an analysis pairing; the algorithm only needs the load
order and a fixed tie-breaking rule.

Take the last job $j$ in Smith order from a source with
$L_i>8A+p_{\max,i}$ and append it to the destination of load $L\le4A$.
The prefix cost decreases by $w_j(L_i-p_j-L)>4rAp_j$ since
$w_j\ge rp_j$. Keeping the later lists on the same machines increases
their delay by at most $4rAp_j$ (the source delay decreases).
Restoring Smith order and reoptimizing the pairing cannot increase
the cost. The destination after this receipt has load at most
$4A+p_j\le4A+p_{\max,\mathrm{dest}}$. It cannot become a source
until it receives another job, and the same bound holds after each
receipt. Thus a job that has moved cannot move a second time.
The process terminates and the stopping condition is the required
load bound.
\end{proof}

The next lemma connects the two tables in Algorithm A. Step A3 is allowed
an additive error in one interval. Step A4 keeps just one schedule per
index. We must account for both losses when we extend this schedule
through the remaining intervals.
\begin{lemma}[A transition of the outer table]\label{lem:p-outer}
Consider each occupied interval $[r,2r)$ with $A=C_0A_0(r)$.
Fix its cell means and the rank intervals prescribed in A3 from the minimizing
assignment of Lemma~\ref{lem:p-local}. Suppose the interval
calculation produces lists whose total score~\eqref{eq:interval-score}
on the low-weight machines exceeds the corresponding comparison score
by at most $O(mrA^2/K)$. High-weight machines stay
idle and their starts are tested against the inequalities for the first sequence in A3. Regular
starts and current list lengths are $O(A)$, with longer jobs
treated as singletons. Under these conditions the final table of
Algorithm A contains a schedule within $O(Z/K)$ of the optimum
for its block job set.
\end{lemma}

\begin{proof}
\emph{Induction invariant.}
Fix an optimum for the job set $J_B^A$. After stage $t$, let
$\mathcal V_t$ be its $m$ machine lists restricted to the unprocessed
jobs, including empty lists. Let $v_t$ be their weights in nonincreasing
order. For a schedule $S$ of the processed jobs and its load vector $L$,
define
\[
 \mathcal C_t(S)=F(S)+\sum_{V\in\mathcal V_t}F(V)+\phi_{v_t}(L).
\]
Here $\phi_v(L)=\sum_i L_{(i)}v_i$ is the minimum over attachments,
by the rearrangement inequality. In particular $\mathcal C_0(S_0)$
is the optimum and $\mathcal C_T(S)=F(S)$ for a full schedule.
The invariant is that after stage $t$ a retained entry $S_t$ satisfies
$\mathcal C_t(S_t)\le\mathcal C_0(S_0)+\sum_{a=1}^t e_a$, where
$e_a$ is specified below. The reference lists are used only in the
analysis.

Fix the entry $S=S_{t-1}$ given by the invariant. Put $r=r_t$,
$g=|H|$ for the high-weight group in the comparison assignment, and
$d=m-g$. Let $B_{t-1}$ be the preceding index scale; at $t=1$ the
starts are all zero and the corresponding error is zero. Let $C$
denote the absolute constant in Lemma~\ref{lem:prefix-replacement}.

\emph{1. Pass from actual starts to their cell means.}
Attach the lists of $\mathcal V_{t-1}$ optimally to the actual starts.
The minimum delay changes by at most
$C\sqrt m B_{t-1}\|v_{t-1}\|_2/K$ when the starts are replaced
by their cell means (Lemma~\ref{lem:prefix-replacement}, with
$g=m$, scale $B_{t-1}$ and test vector $v_{t-1}$).
At the means, free the current jobs and allow an arbitrary permutation
of $\mathcal V_t$. This cannot increase the cost: the assignment just
constructed is feasible for this minimization. Let $Q_i^*$ denote
its minimizing current lists and $v_i^*$ its assigned later weights.
By Lemma~\ref{lem:p-local}, $Q_i^*=()$ whenever $v_i^*>C_1rA$.

\emph{2. Replace the low-weight lists at the means.}
Choose in A3 the counts of high-weight starts in each predecessor cell
and the second sequence from the minimizing assignment after rounding
the low weights down to multiples of $rA/K$. These choices occur in
the enumeration. The high group has exactly the same multiset of
starts as in the comparison assignment, because its cell counts
are fixed. Pairing those starts with the true high weights in reverse
order is therefore no more expensive than the original pairing.
In particular this group contributes no replacement error: we
do not change its starting times at the cell means or approximate
its later-list weights.

For the low group, the hypothesis gives a set of current lists and
rounded ending weights with score at most the rounded comparison
score plus $c_{\ell}mrA^2/K$, for an absolute constant $c_{\ell}$.
Write $y=(y_i)_{i\notin H}$ for their ending times at the cell
means, so $y_i=x_i+P(Q_i)$ for the newly selected list $Q_i$.
This vector has $d$ coordinates.
Reassign the selected rounded ending weights in reverse order to
$y$; this can only decrease their scalar product. Both the selected
weights and the rounded comparison weights are compatible with
the same second sequence. Use Lemma~\ref{lem:prefix-replacement}
with $d$ coordinates, scale $B_W=\lceil C_1rA\rceil_2$, and the
test vector $y$ in decreasing order (the roles of times and weights
are interchanged). Thus replacing the selected rounded weights by
the comparison rounded weights costs at most
$C\sqrt d B_W\|y\|_2/K$. Restore the true comparison weights in
the same order: each increases by less than $rA/K$, so the additional
cost is at most $(rA/K)\sum_{i\notin H}y_i$. The sum is at most
$mA_0(r)$ because the means preserve total previous processing time
and the current jobs are assigned exactly once. The rounded comparison
score itself was no larger than its true score. Combining the two groups
now gives a feasible attachment of exactly the lists of $\mathcal V_t$;
allowing the groups to pair freely can only improve it.

\emph{3. Return to actual loads and update the table.}
Lemma~\ref{lem:rotate} supplies a tried rotation of the new lists onto
the actual starts with no larger best completion cost than at the means.
Let $L^{\rm rot}$ denote the $m$ actual ending loads after this
rotation, and $L'$ the $m$ actual loads after the adjustment in A4.
The load adjustment does not increase this cost by
Lemma~\ref{lem:repair-prefix}: preservation of length and weight
at the density boundary gives total processed length at most $mA_0(r)$
and total later weight at most $mrA_0(r)$, and $C_0\ge1$. For the adjusted vector $L'$,
updating the index can only reduce the stored prefix cost. If the
stored representative has different loads, one final application of
Lemma~\ref{lem:prefix-replacement}, with $m$ coordinates, scale $B_t$
and test vector $v_t$, costs at most $C\sqrt m B_t\|v_t\|_2/K$.
Consequently the invariant advances with
\begin{equation}\label{eq:outer-stage-error}
\begin{aligned}
 e_t={}&\frac{C}{K}\left(
 \sqrt m B_{t-1}\|v_{t-1}\|_2+
 \sqrt d B_W\|y\|_2+
 \sqrt m B_t\|v_t\|_2\right)\\
 &+\frac{rA}{K}\sum_{i\notin H}y_i+
      c_{\ell}\frac{mrA^2}{K}.
\end{aligned}
\end{equation}
The terms involving $d$ are zero when $d=0$; the preceding-scale term is zero at $t=1$. Every term has units of weighted completion cost.

\emph{Sum the errors over the intervals.}
Consider the transition for $D_t=[r,2r)$. At its end write $E_r=E_t$ and
$B_r=B_t=\lceil8A+\sqrt{E_r/m}\rceil_2$, as in Algorithm A.
The adjusted load vector satisfies $\|L'\|_2\le\sqrt m B_r$
by the definition of $B_r$. We still need a bound for $y$, whose
coordinates refer instead to the available machines at their cell
means. Let $\bar y$ be the vector obtained from $y$ by including the reserved
starts, and let $b=b^{\rm reg}+b^{\rm sing}$ be the vector of lengths
of the selected current lists, with zero lengths at reserved starts.
The two terms describe regular lists and exceptional singletons. By the path-length bound
\eqref{eq:active-path-total} and the end- and direct-arc restrictions,
each regular list has length at most $9B_0A$. Each exceptional
singleton contains a different current job, so
$\|b^{\rm sing}\|_2^2\le E_t$ and
$\|b^{\rm reg}\|_2\le9B_0A\sqrt m$.
The predecessor cell means have norm at most $\sqrt m B_{t-1}$ (with zero starts at $t=1$).
The triangle inequality gives
$\|y\|_2\le\|\bar y\|_2\le\sqrt m B_{t-1}+9B_0A\sqrt m+\sqrt{E_t}
=O(\sqrt m B_r)$. For $L^{\rm rot}$ the same estimate follows by applying the
triangle inequality to the true predecessor loads and a permutation
of $b$. Thus the bound holds before rounding the index, with no
assumption that $y$ itself is an indexed vector.
The preceding scale is at most $B_r$ since the cumulative sum of
squares and $A_0(r)$ increase as $r$ decreases. In the fixed reference
optimum remove the first job $j$ of each nonempty future list.
Its original interaction divided by $p_j$ covers the remaining
weight on that list and is bounded by the mean cost of reinsertion
divided by $p_j$. Since $d_j<2r$ at both ends of this stage, the
latter is at most
$m^{-1}\sum_{k\in J_B^A}\min\{2rp_k,w_k\}\le 2r A_0(2r)\le2rA_0(r)$.
The first inequality uses preservation at the dyadic boundary $2r$.
Therefore
$\|v\|_2^2=O(mr^2A^2+\sum_{\rm future}w_j^2)$. These estimates
apply at either end of an interval. By~\eqref{eq:p-gram},
\[
 \sum_r mr B_r^2=O(Z),\qquad \sum_r\|v\|_2^2/r=O(Z):
\]
a job's contributions to the two extra square sums have geometric
coefficient sums $O(d_j)$ for $p_j^2$ and $O(1/d_j)$ for $w_j^2$.
The low weights use $B_W=O(rA)$, and $d\le m$.
Thus, with $h=1/K$, Cauchy--Schwarz shows that the three replacement
errors, of total size
$O(h\sqrt m B_r\|v\|_2+h\sqrt m rA\|y\|_2)$
and local errors $O(mrA^2/K)$ per interval sum to $O(Z/K)$.

For example, the first sum of products is bounded by
\[
 \sum_r \sqrt m B_r\|v\|_2
 \le \left(\sum_r mrB_r^2\right)^{1/2}
      \left(\sum_r\|v\|_2^2/r\right)^{1/2}=O(Z).
\]
The second uses $\|y\|_2=O(\sqrt m B_r)$ and
$\sum_r mrA^2=O(Z)$ in the same inequality. Each product sum has
coefficient $1/K$. Let $T$ be the number of stages. The sum of those errors is $O(Z/K)$.
At $t=0$ the invariant holds by equality. Step 3 proves the induction
step for at least one of the retained entries, and at $t=T$ it yields
$F(S_T)\le\mathcal C_0(S_0)+\sum_t e_t$, as claimed.
\end{proof}

\subsection{The dynamic program for one density interval}\label{p:band}
We prove that Step A3 of Algorithm A meets the assumptions of
Lemma~\ref{lem:p-outer} with an additive error of $O(mrA^2/K)$.

Fix a stage $t$, its interval $D_t=[r,2r)$ and
$J_t=\{j\in J_B^A:r\le w_j/p_j<2r\}$. Here $p_j,w_j$ are the data of
the instance used by Algorithm A. For a schedule $S$ stored in row $t-1$,
A2 assigns machine $i$ the mean $x_i$ of the loads in its predecessor
rank interval. Recall from Section~\ref{sec:small-marks} and A3 that
$A=C_0A_0(r)$, with $A_0(r)$ defined in~\eqref{eq:average-scale}.

Consider the minimizer of~\eqref{eq:local-min-assignment} used in
Lemma~\ref{lem:p-outer}. As in Lemma~\ref{lem:p-local}, $Q_i$ is the list
of current jobs on machine $i$ and $T_{\sigma(i)}$ is its list of later
jobs, of weight $v_i=W(T_{\sigma(i)})$. The lists $T_1,\ldots,T_m$ are
obtained by restricting a fixed optimum of $J_B^A$ to the later intervals.
Recall that $P(Q),W(Q),F(Q)$ are the total processing time, total weight
and weighted completion cost of a list $Q$ starting at zero.

By Lemma~\ref{lem:p-local}(2), $Q_i$ is empty for $i\in H=\{i:v_i>C_1rA\}$.
For $i\notin H$ put $\widehat v_i=(rA/K)\lfloor Kv_i/(rA)\rfloor$.
Summing~\eqref{eq:interval-score} over these machines gives
\[
 \Phi(Q,\widehat v)=\sum_{i\notin H}
 \bigl(F(Q_i)+x_iW(Q_i)+(x_i+P(Q_i))\widehat v_i\bigr).
\]
The first two terms give the cost of the current jobs starting at $x_i$.
The last term accounts for the delay of the later jobs.

Only the proof uses the minimizer. A3 enumerates its numbers of machines
in $H$ in each predecessor rank interval. Machines within such an interval
have equal starts and can be renumbered accordingly. The first sequence
of pairs describes these reserved starts. For the second sequence A3
enumerates the partition and lower bounds for the rounded later weights
outside $H$. The sums at the root determine the second sequence itself.

\begin{proposition}[Accuracy of Step A3]\label{prop:transition}
For these choices, A3 produces current lists $Q'_i$ and rounded later
weights $\widehat v'_i$ for $i\notin H$ with the following properties.
\begin{enumerate}
\item Every job of $J_t$ occurs exactly once and $Q'_i$ is empty for $i\in H$.
\item The starts and rounded later weights satisfy the tests for the same
two sequences of pairs as the minimizer.
\item Nonempty lists start at $O(A)$ and have processing time $O(A)$,
except that a job longer than $C_2A$ forms a list of its own.
\item $\Phi(Q',\widehat v')\le\Phi(Q,\widehat v)+O(mrA^2/K)$.
\end{enumerate}
\end{proposition}

\paragraph{Proof roadmap.}
The following five steps establish Proposition~\ref{prop:transition}.
The first four steps prove the existence of comparison choices; the
algorithm enumerates the corresponding finite descriptions, checks
feasibility and reconstructs the lists in the final step.
\begin{enumerate}
\item \emph{Structure of a comparison assignment.}
Lemma~\ref{lem:p-local} bounds the preceding times and remaining
weights at positions occupied by current jobs.
Section~\ref{p:adjusted} introduces a position coordinate that permits
the comparison of jobs using Lemma~\ref{lem:compare-positions}.
\item \emph{Partition the active jobs.}
An active job has $cs_0A\le p_j\le C_2A$, with
$s_0=1/\lceil\sqrt K\rceil_2$.
Longer jobs get their own lists; smaller jobs are counted using
Lemma~\ref{lem:small-inventory}. At a node $N$, the active jobs staying
there and the two child sets partition the incoming job set.
Different children may contribute jobs to the same machine.
Lemma~\ref{lem:finite-average}, Lemma~\ref{lem:job-division}
and Appendix~\ref{app:division} show that a short description of
these choices suffices and bound the changes in the job coordinates.
\item \emph{Represent the assignment by graph arcs.}
Section~\ref{p:graph} constructs a comparison family of admissible
arc occurrences in the graph of A3.3.
The endpoints are fixed using the original positions, not the
permuted jobs.
\item \emph{Join the arcs and bound the cost.}
Section~\ref{p:mix}, in particular Lemmas~\ref{lem:mean},
\ref{lem:grid-shift} and~\ref{lem:fixed-occurrences}, bounds
the cost of joining the rounded segments and replacing the
jobs. The probability distributions establish existence; the
algorithm uses deterministic choices of arcs and joins.
\item \emph{Choose the best feasible entry.}
Step A3.3 checks the job multiplicities, start counts, ending
counts, vertex balances and mean tests. A comparison entry
survives all these tests. The table minimizes its score, and
the deterministic reconstruction delivers the stated guarantee.
Section~\ref{p:runtime} bounds the work of extending one entry.
\end{enumerate}
Write $\ell=\lceil\log_2(2K)\rceil$ below.

\paragraph{Changing the units of processing times and weights.}
Put $\widetilde p_j=p_j/A$, $\widetilde w_j=w_j/(rA)$,
$\widetilde x_i=x_i/A$ and $\widetilde v_i=v_i/(rA)$.
Dividing the defining inequalities for $J_t$ by $r$ gives
\begin{equation}\label{eq:stage-density}
 1\le\widetilde w_j/\widetilde p_j=w_j/(rp_j)<2\qquad(j\in J_t).
\end{equation}
Each completion time is a starting time plus a sum of processing times,
so it is divided by $A$. Each product of a time and a weight is therefore
divided by $rA^2$. It suffices to prove an additive error of $O(m/K)$
in these units.

\subsubsection{Comparing positions of active jobs}\label{p:adjusted}
In the minimizing assignment, a position specifies a machine and an
index in its current list. We name each position after the job initially
occupying it. If active job $j$ is the $k$th job of $Q_i$, put
$\widetilde X_j=X_{i,k-1}/A$ and $\widetilde V_j=V_{i,k}/(rA)$ as in
Lemma~\ref{lem:p-local}. These are the time preceding $j$, including
the start, and the weight following $j$, including the actual later
weight. Both exclude $j$ and refer to the assignment before any changes.

\paragraph{The cost of inserting a job.}
A job with data $\widetilde p,\widetilde w$ inserted at this position
costs $\widetilde w(\widetilde X_j+\widetilde p)$ and delays the following
jobs by $\widetilde p$. Its total contribution is
$\widetilde p\widetilde w+\widetilde w\widetilde X_j+\widetilde p\widetilde V_j$.
Only the last two products depend on the position.

For each power of two $s$ let $J(s)$ consist of the active jobs with
$s\le\widetilde p_j<2s$. Write $s(j)$ for the unique such $s$ for job $j$.
A position initially occupied by a job in $J(s)$ may receive any job
of this class. For a job in $J(s)$ define its vector $u=(\xi,\eta)$ by
\begin{equation}\label{eq:job-vector}
 \xi=(\widetilde p+\widetilde w)/(2s),\qquad
 \eta=(\widetilde w-\widetilde p)/(2s).
\end{equation}
Conversely, $\widetilde p=s(\xi-\eta)$ and $\widetilde w=s(\xi+\eta)$.
By~\eqref{eq:stage-density}, $\widetilde p\le\widetilde w<2\widetilde p$,
so $2s\le\widetilde p+\widetilde w<6s$. Hence
\begin{equation}\label{eq:vector-range}
 1\le\xi<3,\qquad
 0\le\frac{\eta}{\xi}=\frac{\widetilde w-\widetilde p}
 {\widetilde w+\widetilde p}\le\frac13 .
\end{equation}
The last inequality follows since
$3(\widetilde w-\widetilde p)\le\widetilde w+\widetilde p$ is equivalent
to $\widetilde w\le2\widetilde p$.

Put $Z_j=\widetilde X_j-\widetilde V_j$ and
$h_j=(\widetilde X_j+\widetilde V_j,Z_j)$. Substitution gives
\begin{equation}\label{eq:insert-vector}
 \widetilde w\widetilde X_j+\widetilde p\widetilde V_j
 =s\big((\widetilde X_j+\widetilde V_j)\xi+
        (\widetilde X_j-\widetilde V_j)\eta\big)=s\,h_j\cdot u .
\end{equation}
For two positions $j,l$ of the same class, inserting the job at $j$
costs at most as much as inserting it at $l$ exactly when
$(h_j-h_l)\cdot u\le0$. For fixed $h_j\ne h_l$ the solutions $(\xi,\eta)$
form a closed half-plane. If $h_j=h_l$, the two costs agree for every job.

\paragraph{Changing several jobs simultaneously.}
Let $\mathcal J$ be the set of active jobs in $J_t$. Consider a permutation
$\pi$ of $\mathcal J$ with $\pi(j)\in J(s(j))$ for every $j$.
Position $j$ now contains job $\pi(j)$. A job may move to another
machine or to another position on the same machine. All other jobs,
the starts and the later lists stay fixed. We evaluate the new order
before restoring Smith order.

At an active position $j$ the changes are
$\Delta p_j=\widetilde p_{\pi(j)}-\widetilde p_j$ and
$\Delta w_j=\widetilde w_{\pi(j)}-\widetilde w_j$.
Either difference may have either sign. Set both differences to zero
at every other current position.

Write $j\prec_i l$ if position $j$ precedes position $l$ on machine $i$.
The completion time at $l$ includes the processing time at $j$, so its
weighted cost contains $\widetilde p_j\widetilde w_l$. Equivalently,
split the list between the two positions. In the notation of
Section~\ref{sec:load-identity}, expanding $P(A)W(B)$ in
$F(A\circ B)=F(A)+F(B)+P(A)W(B)$ gives one such product for every
$j\in A,l\in B$. The completion-time calculation holds in any order.
After the permutation the positions are unchanged, so for two active
positions the product becomes $\widetilde p_{\pi(j)}\widetilde w_{\pi(l)}$.
Its change is
\begin{equation}\label{eq:pair-change}
 (\widetilde p_j+\Delta p_j)(\widetilde w_l+\Delta w_l)
 -\widetilde p_j\widetilde w_l
 =\widetilde w_l\Delta p_j+\widetilde p_j\Delta w_l+
   \Delta p_j\Delta w_l .
\end{equation}
The same formula holds when either position is unchanged.

\paragraph{Deriving the change in total cost.}
Let $\Delta F$ be the cost after the permutation minus the cost before it,
in the new units. We include the completion cost of all current jobs and
the delay of the later lists at their actual weights. The cost of each
later list started at zero cancels.

\emph{1. Write the cost on one machine.}
Let $\mathcal P_i$ be all current positions on machine $i$, including
the inactive ones. Before the permutation the completion time at $l$ is
$\widetilde x_i+\sum_{j\prec_i l}\widetilde p_j+\widetilde p_l$.
Multiply by $\widetilde w_l$, sum over $l\in\mathcal P_i$ and add the
delay of the later list. The result is
\[
 \sum_{l\in\mathcal P_i}\widetilde p_l\widetilde w_l+
 \widetilde x_i\sum_{l\in\mathcal P_i}\widetilde w_l+
 \sum_{j\prec_i l}\widetilde p_j\widetilde w_l+
 \left(\widetilde x_i+\sum_{j\in\mathcal P_i}\widetilde p_j\right)\widetilde v_i .
\]

\emph{2. Subtract the old cost from the new cost.}
The first sums cancel over all machines because
$\sum_{j\in\mathcal J}\widetilde p_{\pi(j)}\widetilde w_{\pi(j)}
=\sum_{j\in\mathcal J}\widetilde p_j\widetilde w_j$ and all other jobs
are fixed. This cancellation need not hold on one machine.
The second and fourth terms change by
$\widetilde x_i\sum_{l\in\mathcal P_i}\Delta w_l$ and
$\widetilde v_i\sum_{j\in\mathcal P_i}\Delta p_j$, respectively.
For the third term use~\eqref{eq:pair-change}.

\emph{3. Collect the coefficients at each position.}
For a change in weight at $l$, the starting time and all preceding
processing times occur once each. For a change in processing time at $j$,
all following weights and the later weight occur once each. Explicitly,
\[
\begin{aligned}
 \widetilde x_i\sum_{l\in\mathcal P_i}\Delta w_l+
 \sum_{j\prec_i l}\widetilde p_j\Delta w_l
 &=\sum_{l\in\mathcal P_i}
 \left(\widetilde x_i+\sum_{j\prec_i l}\widetilde p_j\right)\Delta w_l,\\
 \widetilde v_i\sum_{j\in\mathcal P_i}\Delta p_j+
 \sum_{j\prec_i l}\widetilde w_l\Delta p_j
 &=\sum_{j\in\mathcal P_i}
 \left(\widetilde v_i+\sum_{j\prec_i l}\widetilde w_l\right)\Delta p_j .
\end{aligned}
\]
At active positions the parentheses are exactly $\widetilde X_l$ and
$\widetilde V_j$, respectively. Inactive positions have zero changes.
Every active position occurs on exactly one machine. Adding the two
expressions over the machines and including the last product
in~\eqref{eq:pair-change} gives
\begin{equation}\label{eq:full-change}
 \Delta F=\sum_{j\in\mathcal J}
 (\widetilde X_j\Delta w_j+\widetilde V_j\Delta p_j)
 +\sum_{i=1}^m\sum_{j\prec_i l}\Delta p_j\Delta w_l .
\end{equation}

\paragraph{Expressing the change by the job vectors.}
At position $j$ the old vector is $u_j=(\xi_j,\eta_j)$ and the new
one is $u'_j=u_{\pi(j)}$. Write
$\Delta u_j=u'_j-u_j=(\Delta\xi_j,\Delta\eta_j)$. Both jobs belong
to $J(s(j))$, so the inverse of~\eqref{eq:job-vector} gives
$\Delta p_j=s(j)(\Delta\xi_j-\Delta\eta_j)$ and
$\Delta w_j=s(j)(\Delta\xi_j+\Delta\eta_j)$. Thus
\[
 \widetilde X_j\Delta w_j+\widetilde V_j\Delta p_j
 =s(j)\big((\widetilde X_j+\widetilde V_j)\Delta\xi_j+
           (\widetilde X_j-\widetilde V_j)\Delta\eta_j\big)
 =s(j)h_j\cdot\Delta u_j .
\]
Consequently~\eqref{eq:full-change} becomes
\begin{equation}\label{eq:linear-remainder}
 \Delta F=\sum_{j\in\mathcal J}s(j)h_j\cdot\Delta u_j+R,\qquad
 R=\sum_{i=1}^m\sum_{j\prec_i l}\Delta p_j\Delta w_l .
\end{equation}

\paragraph{A fixed correction for density.}
Write $\alpha=\eta/\xi$ and put $P(u)=C_P\eta^2/\xi$ for an absolute
constant $C_P>0$. We will choose $C_P$ in Section~\ref{p:mix}.
At the original position $j$ define
\[
 a_j=h_j-\nabla P(u_j)
   =(\widetilde X_j+\widetilde V_j+C_P\alpha_j^2,\,
                 Z_j-2C_P\alpha_j).
\]
Throughout the division these coefficients refer to the original jobs.
For a final vector $u'_j=(\xi'_j,\eta'_j)$ let $\alpha'_j=\eta'_j/\xi'_j$.
Direct expansion gives
\[
 P(u'_j)-P(u_j)-\nabla P(u_j)\cdot(u'_j-u_j)
   =C_P\xi'_j(\alpha'_j-\alpha_j)^2.
\]
Within a class the $P$ values cancel upon summation. Consequently
\begin{equation}\label{eq:density-correction}
 \sum_j s(j)h_j\cdot\Delta u_j
  =\sum_j s(j)a_j\cdot\Delta u_j-C_P G_\alpha,
 \qquad G_\alpha=\sum_j s(j)\xi'_j(\alpha'_j-\alpha_j)^2 .
\end{equation}
This pays for changes in density. Changes of $\xi$ will be charged
separately at each division. The distinction matters because a machine
can receive jobs from many nodes at the same depth.

\paragraph{Ordering the positions in the binary tree.}
For $t_j=\widetilde w_j/\widetilde p_j$, formula~\eqref{eq:job-vector}
gives $\alpha_j=(t_j-1)/(t_j+1)$. Write $b_j$ for the second
coordinate of $a_j$. Thus

\begin{equation}\label{eq:position-b}
 b_j=Z_j-\chi(t_j),\qquad \chi(t)=2C_P(t-1)/(t+1).
\end{equation}
The correction to $Z_j$ depends only on the density.

\emph{Bounding the range of $b_j$.}
By Lemma~\ref{lem:p-local}(2), A3.3 can choose $B_0$ with
$0\le\widetilde X_j,\widetilde V_j\le B_0$ for every active position.
Hence $-B_0\le Z_j\le B_0$. Since $j\in J_t$, dividing
$r\le w_j/p_j<2r$ by $r$ gives $1\le t_j<2$ as in~\eqref{eq:stage-density}.
Thus $t_j-1\ge0$ and $3(t_j-1)\le t_j+1$, so $0\le\chi(t_j)\le2C_P/3$.
We obtain $-B_0-2C_P/3\le b_j\le B_0$. Choosing
$M=\lceil B_0+2C_P/3+1\rceil_2$ places all $b_j$ in $[-M,M)$.

\emph{The relation to the tree.}
In the proof we divide the positions by comparing $b_j$ with the
midpoint $c$, allowing either child near $c$ as specified in
Section~\ref{p:selector}. The algorithm knows the jobs but not these
positions. It enumerates partitions of the jobs instead.
The graph in A3.3 uses preceding times and remaining weights.
The next lemma relates the order by $b_j$ to the order by $Z_j$.
Section~\ref{p:runtime} uses it to bound the number of graph vertices
shared by two subproblems.

\begin{lemma}[Comparing two positions]\label{lem:compare-positions}
For active positions $j,l$ in the minimizer of Lemma~\ref{lem:p-local}
with $s(j),s(l)\le v$ and every $h\ge0$,
\begin{equation}\label{p:inversion}
 b_j\le b_l+h\quad\Longrightarrow\quad Z_j\le Z_l+h+\sqrt{28C_Pv}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{1. Applying Lemma~\ref{lem:p-local}(3).}
Recall that $Q_i=(j_{i,1},\ldots,j_{i,n_i})$ and
$X_{i,k}=x_i+\sum_{a=1}^k p_{j_{i,a}}$,
$V_{i,k}=v_i+\sum_{a=k+1}^{n_i}w_{j_{i,a}}$.
Immediately before that lemma we defined
$f(u)=\min_{a,b}\{uX_{a,b}/A+V_{a,b}/(rA)\}$ for $1\le u\le2$,
over machines $1\le a\le m$ and boundaries $0\le b\le n_a$.
For $j=j_{i,k}$ and $l=j_{i',k'}$, possibly on the same machine,
\[
 \widetilde X_j=X_{i,k-1}/A,\quad\widetilde V_j=V_{i,k}/(rA),\qquad
 \widetilde X_l=X_{i',k'-1}/A,\quad\widetilde V_l=V_{i',k'}/(rA).
\]
The preceding time ends before the job and the remaining weight starts
after it. For $a\in\{j,l\}$ abbreviate
$H_a(u)=u\widetilde X_a+\widetilde V_a$.
With the same $t_a=w_a/(rp_a)$ as in Lemma~\ref{lem:p-local}(3),
its two inequalities read $H_a(t_a)\le f(t_a)$ and
$f(u)\le H_a(u)+u\widetilde p_a$.
Use the lower bound for $j$ and the upper bound for $l$ at $u=t_j$,
then interchange $j$ and $l$:
\[
\begin{aligned}
 H_j(t_j)&\le f(t_j)\le H_l(t_j)+t_j\widetilde p_l,\\
 H_l(t_l)&\le f(t_l)\le H_j(t_l)+t_l\widetilde p_j .
\end{aligned}
\]
For $a\in\{j,l\}$, $s(a)\le\widetilde p_a<2s(a)\le2v$.
Since $1\le t_j,t_l<2$, both final products are at most $4v$.

\emph{2. Comparing times and weights.}
Put $\Delta X=\widetilde X_j-\widetilde X_l$ and $z=Z_j-Z_l$.
Expanding the first inequality gives
$t_j\widetilde X_j+\widetilde V_j\le t_j\widetilde X_l+\widetilde V_l+4v$.
The second gives
$t_l\widetilde X_l+\widetilde V_l\le t_l\widetilde X_j+\widetilde V_j+4v$.
Moving the terms to the left gives
\[
 t_j\Delta X+\widetilde V_j-\widetilde V_l\le4v,\qquad
 -t_l\Delta X+\widetilde V_l-\widetilde V_j\le4v.
\]
Adding cancels the weights. The second inequality alone gives
$\widetilde V_l-\widetilde V_j\le t_l\Delta X+4v$. Thus
\begin{equation}\label{eq:two-position-estimates}
 (t_j-t_l)\Delta X\le4v+4v=8v,\qquad
 z=\Delta X+\widetilde V_l-\widetilde V_j\le(1+t_l)\Delta X+4v .
\end{equation}
No sign assumption on $\Delta X$ is needed.

\emph{3. Using the order by $b_j$.}
If $z\le h$ we are done. Otherwise, by~\eqref{eq:position-b},
$Z_j-\chi(t_j)=b_j\le b_l+h=Z_l-\chi(t_l)+h$.
Add $\chi(t_j)$ and subtract $Z_l+h$ to get
\[
\begin{aligned}
 0<z-h&\le\chi(t_j)-\chi(t_l)\\
 &=2C_P\frac{(t_j-1)(t_l+1)-(t_l-1)(t_j+1)}
                   {(1+t_j)(1+t_l)}
 =\frac{4C_P(t_j-t_l)}{(1+t_j)(1+t_l)} .
\end{aligned}
\]
The numerator inside the first fraction simplifies to $2(t_j-t_l)$.
Positivity implies $t_j>t_l$. Since $1\le t_j,t_l<2$, the denominator
is at least $2\cdot2=4$. Hence $0<z-h\le C_P(t_j-t_l)$.

\emph{4. Combining the estimates.}
Multiply the second inequality in~\eqref{eq:two-position-estimates}
by $t_j-t_l>0$. Use the first inequality there to bound
$\Delta X(t_j-t_l)$ by $8v$. Since $1+t_l\le3$ and $t_j-t_l\le1$,
\[
 z(t_j-t_l)\le(1+t_l)\Delta X(t_j-t_l)+4v(t_j-t_l)
 \le(1+t_l)8v+4v(t_j-t_l)\le28v.
\]
Since $0<z-h\le z$, Step 3 now gives
$(z-h)^2\le z(z-h)\le C_Pz(t_j-t_l)\le28C_Pv$.
Taking square roots and substituting $z=Z_j-Z_l$ proves the assertion.
\end{proof}

\subsubsection{Dividing the active jobs}\label{p:selector}

\paragraph{The tree and the positions.}
Write $\lfloor x\rfloor_2=2^{\lfloor\log_2 x\rfloor}$ for $x>0$.
Let $\lambda=2^{-h}$ be the node scale at depth $h$. The root is
$[-2M+\sigma,2M+\sigma)$, where $0\le\sigma<M$ is a multiple of
$K^{-1}$. The algorithm tries every such shift.
Bisecting gives intervals of width $4M\lambda$.
Stop the tree at the first depth with $\lambda^2\le cs_0/2$, using the
constant $c$ of the active-job threshold. Its last scale is
$\Theta(K^{-1/4})$ and its depth is $O(\ell)$.

Class $s$ stops at the first node on its route with $s\ge \lambda^2$.
There its jobs choose arcs directly. This happens by the last depth
since $s>\widetilde p_j/2\ge cs_0/2$.
For positions in continuing classes use the midpoint $c_N$ of node
$N=[L,R)$ and let $r_s=\lfloor\sqrt{s}\rfloor_2$.
A position with $b_j<c_N-r_s$ goes left and one with $b_j>c_N+r_s$
goes right. Either child is permitted in between.
All positions at $N$ therefore satisfy
\begin{equation}\label{eq:node-positions}
 L-r_s\le b_j\le R+r_s,\qquad s=s(j)=O(\lambda^2).
\end{equation}
The first assertion follows by induction. The second follows from
the parent's stopping rule, with $s\le C_2$ at the root.

For later use, positions with $b$ in an interval of length $O(D)$
and $s=O(D^2)$, where $D$ is bounded, have $Z$ in an interval of
length $O(D)$ by~\eqref{p:inversion}. The same holds for
$\widetilde X,\widetilde V$ individually. Indeed the boundary just
after a job has coordinates $(\widetilde X+\widetilde p,\widetilde V)$,
and the two coordinates of boundaries vary in opposite directions by
Lemma~\ref{lem:p-local}(1). Each coordinate difference in absolute
value is thus at most the difference of the two boundary $Z$ values
in absolute value. Also $2C_P\alpha=Z-b$. It follows that
$a_{j,1}$ at $N$ has range $O(\lambda)$.
On each original machine the sum of $s(j)$ in such an interval is
$O(D)$, since the jobs have disjoint processing intervals with starts
in a range of length $O(D)$ and lengths $O(D^2)$.

\paragraph{The two costs of moving processing time.}
At a split of a single continuing class, let $u_j^\circ$ denote the
job vector currently at position $j$, and $u_j^+$ the one there
immediately after the split. Subsequent splits may change it again.
Put
\[
  \beta=\beta_\lambda=\lambda^{1/32},\qquad
  x_j=\xi_j^+-\xi_j^\circ,\qquad
  \mu_j=\mathbb E[x_j\mid\text{all earlier decisions}].
\]
We use distributions only in the analysis. There is a larger charge
on a nonzero mean than on a centered change. Centered changes from
different decisions are orthogonal in expectation. Changes within
one decision affect only a short part of each path.

For the comparison at distance $d$ from $c_N$, use
\begin{equation}\label{eq:tolerance}
 e_d=\left\lfloor K^{-1} \lambda^{1/64}(\lambda/d)^{1/2}\right\rfloor_2,\qquad
 d_j^*=\left\lfloor\max\{r_s,|b_j-c_N|\}\right\rfloor_2 .
\end{equation}
The possible $d$ are dyadic from $r_s$ to $O(\lambda)$.
Smaller distances have larger tolerances. We can afford this because
few positions on one machine can be so close to the midpoint.

\begin{lemma}[A finite convex averaging argument]\label{lem:finite-average}
Let $\mathcal A$ be a nonempty finite set of outcomes, with a real
cost $f(a)$ and vector $x(a)\in[-2,2]^b$ for each $a\in\mathcal A$.
For $\beta,T_*>0$, suppose that for every
$y\in[-4T_*/\beta,4T_*/\beta]^b$,
\[
 \min_{a\in\mathcal A}
 \{f(a)+y\cdot x(a)-\beta\|y\|_2^2/(4T_*)\}\le E_0 .
\]
Then a probability distribution on $\mathcal A$ satisfies
$\mathbb E f(a)+(T_*/\beta)\|\mathbb E x(a)\|_2^2\le E_0$.
\end{lemma}
\begin{proof}
Minimize $G(P)=\mathbb E_P f+(T_*/\beta)\|\mathbb E_P x\|_2^2$
over the probability simplex. A minimizer $P^*$ exists by compactness.
Put $\bar x=\mathbb E_{P^*}x$ and $y=2T_*\bar x/\beta$, which
belongs to the stated box. For each outcome $a$, the right derivative
of $G((1-t)P^*+t\delta_a)$ at $t=0$ is nonnegative. Expanding the
square gives
\[
 f(a)-\mathbb E_{P^*}f+y\cdot(x(a)-\bar x)\ge0.
\]
Therefore $P^*$ minimizes the expectation of the linear objective
$f(a)+y\cdot x(a)$. Its expected value equals the minimum over
point masses. Subtracting $\beta\|y\|_2^2/(4T_*)$ from both sides
and substituting $y$ gives exactly $G(P^*)\le E_0$ by the hypothesis.
\end{proof}

\begin{lemma}[Dividing jobs at one node]\label{lem:job-division}
Fix an absolute $T_*\ge1$. At scale $\lambda$ the algorithm enumerates
partitions of the continuing jobs into two sets, with at most
\begin{equation}\label{eq:node-bits}
 B(\lambda)=O\bigl(\ell\sqrt K\,\lambda^{1/128}+\ell^3+\ell^2 \lambda^{-1/4}\bigr)
\end{equation}
bits per description. For every current assignment respecting the
classes, there exists a probability distribution on permutations
within the continuing classes and permitted divisions of their positions
that induce enumerated job partitions and satisfy
\begin{equation}\label{eq:node-cost}
 \mathbb E\sum_j s(j)\bigl[a_j\cdot(u_j^+-u_j^\circ)
                   +T_*\beta x_j^2\bigr]
       +\frac{T_*}{\beta}\sum_j s(j)\mu_j^2
       \le C\sum_j s(j)e_{d_j^*}.
\end{equation}
Here the sums range over the continuing positions at this node and the
expectations are conditional on the current assignment. The constant
$C$ may depend on the fixed algorithm constants.
\end{lemma}
\begin{proof}
Work in one class, suppressing the common multiplier $s$.
The family of allowed outcomes consists of all permutations whose
job sets fit an enumerated split with a permitted routing of positions.
We describe the enumeration below. For a fixed vector $y$ with
$|y_j|\le4T_*/\beta$, consider the objective
\[
 \sum_j\left[a_j\cdot(u_j^+-u_j^\circ)+T_*\beta x_j^2+y_jx_j
                         -\frac{\beta}{4T_*}y_j^2\right].
\]
In a permutation the sums of squared first coordinates before and
after agree. Up to constants independent of the permutation this is
a linear assignment with coefficients
\begin{equation}\label{eq:tilt}
  \left(a_{j,1}-2T_*\beta\xi_j^\circ+y_j,\ b_j\right).
\end{equation}
Take a minimum assignment of these costs to all the positions in the
class. The unchanged assignment gives objective
$-\beta\sum_j y_j^2/(4T_*)$, so the minimum is at most this value.
Send its flexible positions to either permitted child.

\emph{Positions with large $|y_j|$.}
For $|y_j|>\beta$, we can spend $\beta^3/(4T_*)$ per such position.
Partition the bounded job rectangle into squares of side comparable
to $\kappa\beta^4$, using a dyadic mesh with sufficiently small
constant $\kappa>0$. For each square enumerate two counts, the jobs
assigned to these positions on the left and on the right. Reserve
the first and then the next jobs of that square in identifier order
accordingly. There is a choice giving the true counts. Map the
reserved jobs to the designated positions on their side, retaining
other matches where possible. In each square with $q$ designated
positions this changes at most $2q$ assignments, as any displaced
job can take a vacated place in that square. Each cost changes by at most $C_g\kappa\beta^3$, with a fixed
constant $C_g$ depending on the coefficient bound in~\eqref{eq:tilt}.
Choose $0<\kappa\le1/(8T_*C_g)$. For the $q$ designated positions
in this square the additional cost is therefore at most
$2qC_g\kappa\beta^3\le q\beta^3/(4T_*)$, paid for by their negative
terms in the tilted objective. No position identifiers or values of $y$ are transmitted.

\emph{The remaining positions.}
If no jobs remain, use the empty split. Otherwise reoptimize
the linear assignment on the remaining jobs and positions.
The first coefficient of~\eqref{eq:tilt} now has range $O(\lambda+\beta)
=O(\beta)$. Apply Lemma~\ref{lem:cheap-split} in
Appendix~\ref{app:division}, with $c=c_N$, to enumerate the remaining
partition. It charges at most $O(\sum_j e_{d_j^*})$ above this minimum.
The enumeration depends only on the remaining jobs and the public
parameters. This proves that for every $y$ in the stated box the
minimum of the displayed objective over allowed outcomes is at most
$C\sum_j e_{d_j^*}$.

\emph{One distribution for all coordinates.}
Apply Lemma~\ref{lem:finite-average} to the finite family of allowed
outcomes of this class, with
$f=\sum_j[a_j\cdot(u_j^+-u_j^\circ)+T_*\beta x_j^2]$
and $E_0=C\sum_j e_{d_j^*}$. We have $|x_j|\le2$, and the preceding
two steps verify its hypothesis for every $y$ in the required box.
The distribution supplied by that lemma proves~\eqref{eq:node-cost}
after multiplication by the class scale $s$ and summation over classes.

\emph{Description length.}
The grid uses $O(\beta^{-8}\ell)$ bits per class. By
Lemma~\ref{lem:cheap-split}, the remaining partition uses
\[
 O\left(\ell^2+\sum_d\sqrt{\beta/e_d}\right)
   =O\left(\ell^2+\sqrt K\,\lambda^{1/128}\right)
\]
bits, using $\sum_{d\le O(\lambda)}(d/\lambda)^{1/4}=O(1)$ over dyadic distances.
There are $O(\ell)$ classes. This gives~\eqref{eq:node-bits}.
\end{proof}

\paragraph{Summing the charges through the tree.}
Take the original assignment at the root. Process nodes in order of
increasing depth, sampling as in Lemma~\ref{lem:job-division}
conditionally on everything sampled so far. Index decisions by $N$
and write $x_{Nj},\mu_{Nj}$ for their changes and conditional means,
zero outside the continuing positions of that decision. The realized
set of these positions is known before the decision. Put
\[
 H_x=\sum_{N,j}s(j)\beta_{\lambda_N}\mathbb E x_{Nj}^2,\qquad
 H_\mu=\sum_{N,j}s(j)\,\mathbb E\mu_{Nj}^2/\beta_{\lambda_N}.
\]
At a node the positions charged at common $d_j^*=d$ have
$|b_j-c_N|\le2d$ and $s(j)<4d^2$. The observation following
\eqref{eq:node-positions} bounds their total class mass by $O(md)$.
There are $1/\lambda$ nodes at scale $\lambda$. Thus the charge at this depth is at most
\[
 O\left(\frac{m}{\lambda K} \lambda^{1/64}
                 \sum_{d\le O(\lambda)} d(\lambda/d)^{1/2}\right)
     =O(m \lambda^{1/64}/K).
\]
These estimates hold for every realization. The coefficients $a_j$
stay fixed, so the linear terms telescope as we sum over the tree.
The distribution of the final permutation therefore satisfies
\begin{equation}\label{eq:good-division}
 \mathbb E\sum_j s(j)a_j\cdot\Delta u_j+T_*(H_x+H_\mu)
 \le O(m/K).
\end{equation}
Every outcome routes its job sets by enumerated descriptions. In
Section~\ref{p:mix} we show that one outcome has low cost after the
graph paths are joined.

\subsubsection{Representing the assignment by directed paths}\label{p:graph}
In A3.3, Part~2, the algorithm constructs the graph $G_t=(\mathcal V_t,\mathcal E_t)$
before it selects any arcs. It knows neither the minimizing assignment of
Lemma~\ref{lem:p-local} nor the permutation obtained in Section~\ref{p:selector}.
We prove that this graph contains paths representing the assignment obtained
by applying that permutation to the minimizing assignment.

Recall from the beginning of Section~\ref{p:band} that $Q_i$ is the list of
jobs of $J_t$ assigned to machine $i$ in the minimizing assignment, $x_i$ is
its starting time and $v_i=W(T_{\sigma(i)})$ is the weight of its later jobs.
We identify the vertices using these lists \emph{before} the permutation.
We then verify the arc conditions for the lists \emph{after} the permutation.

\paragraph{1. Dividing the machine lists.}
Consider a machine $i\notin H$ containing $d_i\ge1$ active jobs.
Recall from A3.3, Part~1, that $j$ is active if $cs_0A\le p_j\le C_2A$.
As specified there, divide $Q_i$ immediately after each active job to obtain
\[
 Q_i=Q_{i,1}\Vert Q_{i,2}\Vert\cdots\Vert Q_{i,d_i}\Vert Q_{i,d_i+1}.
\]
For $1\le k\le d_i$, the list $Q_{i,k}$ consists of zero or more smaller
jobs and one active job at the end. The final list $Q_{i,d_i+1}$ contains
only smaller jobs and may be empty. Use the fixed order of A3.3 for ties
among smaller jobs. Let $Q'_{i,k}$ be the corresponding list after the
permutation. Only the last job of $Q_{i,k}$ can change for $1\le k\le d_i$,
and $Q'_{i,d_i+1}=Q_{i,d_i+1}$.

\paragraph{2. Verifying the bounds $U_*$ and $B_0$.}
Recall the constants fixed in A3.3, Part~2,
\[
 U_*=\left\lceil\max\{1,2/C_0+C_2\}\right\rceil_2,\qquad
 B_0=\max\{C_1,2U_*\}.
\]
By Lemma~\ref{lem:p-local}(2), every $j\in Q_i$ satisfies
$x_i+v_i/r+P(Q_i)-p_j\le2A_0(r)$. Choose an active job $j\in Q_i$.
Adding $p_j$ to both sides, dividing by $A=C_0A_0(r)$ and using
$p_j\le C_2A$ gives
\begin{equation}\label{eq:path-time-range}
 \frac{x_i}{A}+\frac{v_i}{rA}+\frac{P(Q_i)}A
 \le\frac{2A_0(r)+p_j}{A}\le\frac2{C_0}+C_2\le U_*.
\end{equation}
All terms on the left are nonnegative. Thus $(x_i+P(Q_i))/A\le U_*$
and $P(Q_{i,k})/A\le U_*$ for $1\le k\le d_i+1$.
Furthermore, $w_j<2rp_j$ for every $j\in J_t$, so $W(Q_i)\le2rP(Q_i)$.
Consequently,
\begin{equation}\label{eq:path-weight-range}
 \frac{v_i+W(Q_i)}{rA}
 \le\frac{v_i}{rA}+2\frac{P(Q_i)}A
 \le2\left(\frac{v_i}{rA}+\frac{P(Q_i)}A\right)
 \le2U_*\le B_0.
\end{equation}
These inequalities bound all preceding times divided by $A$ and all
remaining weights divided by $rA$ on this machine.

\paragraph{3. Identifying the vertices.}
For $k=0,\ldots,d_i$, let $z_{i,k}=(u_{i,k},\xi_{i,k},\nu_{i,k})$
represent the time and weight immediately after the first $k$ lists.
Thus $z_{i,0}$ precedes the first current job and $z_{i,d_i}$ follows
the last active job, before $Q_{i,d_i+1}$. We verify that $u_{i,k}\in
\mathcal U$ and $\xi_{i,k},\nu_{i,k}\in\Gamma_{u_{i,k}}$.

\begin{figure}[htbp]
\centering
\[
\underbrace{s_{\rm src}\longrightarrow z_{i,0}}_{\text{start}}
\xrightarrow{\ Q_{i,1}\ }z_{i,1}
\xrightarrow{\ Q_{i,2}\ }\cdots
\xrightarrow{\ Q_{i,d_i}\ }z_{i,d_i}
\xrightarrow{\ Q_{i,d_i+1},\ \widehat v_i\ }z .
\]
\[
 \boxed{\displaystyle
 z_{i,k}=\left(u_{i,k},D,\,
 R_{u_{i,k}}(\widetilde X_{i,k}),\,
 R_{u_{i,k}}(\widehat V_{i,k})\right)}
\]
\caption{One machine path with $d_i$ active jobs. Each active arc
contains smaller jobs followed by its active job. The start executes
no job; the end executes the remaining smaller jobs and records the
rounded later weight. The boxed tuple identifies an intermediate
vertex, including its tree label $D$ and rounded time and weight.}
\label{fig:machine-path}
\end{figure}

\emph{The first coordinate.}
Set $u_{i,0}=u_{i,d_i}=U_*$. For $1\le k<d_i$, put
\[
 u_{i,k}=\left\lceil\max\left\{s_0,\frac{P(Q_{i,k})}{A},
                       \frac{P(Q_{i,k+1})}{A}\right\}\right\rceil_2.
\]
By~\eqref{eq:path-time-range}, the two processing times divided by $A$
are at most $U_*$. Also $s_0\le1\le U_*$. Since $U_*$ is a power of two,
rounding the maximum up to a power of two gives $s_0\le u_{i,k}\le U_*$.
Hence $u_{i,k}\in\mathcal U$.

\emph{Choosing the node label before any job moves.}
For each original active position $j$, let $\mathcal N_j$ be the
nonempty set of nodes at which its class could stop following
\emph{any} of the permitted routes of Section~\ref{p:selector}.
This set depends only on the original positions and the tree shift.
At an interior boundary of scale $u$, let $j,l$ be the active
positions on its two incident lists. Find the lowest common ancestor
of all nodes in $\mathcal N_j\cup\mathcal N_l$, allowing a node to
be its own ancestor. If its scale is below $\lambda_0(u)$, move up to
the ancestor at scale $\lambda_0(u)$. Use the resulting node $D$ as the
label of the boundary. Label the two end boundaries by the root.

The label is an ancestor, possibly equal, of every node where either
incident arc can be selected. This holds simultaneously for every
outcome in Lemma~\ref{lem:job-division}. In particular the vertices
and the incidences of the arc occurrences are fixed before sampling
those outcomes. Only the jobs carried on the arcs will change.

\emph{Preceding time and remaining weight.}
Evaluate the quantities defined before Lemma~\ref{lem:p-local} after
the first $k$ lists, using the units of Section~\ref{p:band}. They are
\[
 \widetilde X_{i,k}=\frac{x_i+\sum_{a=1}^k P(Q_{i,a})}{A},\qquad
 \widetilde V_{i,k}=\frac{v_i+\sum_{a=k+1}^{d_i+1} W(Q_{i,a})}{rA}.
\]
Both belong to $[0,B_0]$ by~\eqref{eq:path-time-range}
and~\eqref{eq:path-weight-range}. Recall from A3.2 that the algorithm
enumerates $\widehat v(a)=arA/K$ for $0\le a\le\lfloor C_1K\rfloor$.
Since $i\notin H$, we have $v_i\le C_1rA$. The enumeration thus includes
\[
 a_i=\left\lfloor\frac{Kv_i}{rA}\right\rfloor,\qquad
 \widehat v_i=\widehat v(a_i)=\frac{rA}{K}\left\lfloor\frac{Kv_i}{rA}\right\rfloor.
\]
At $t=T$ we have $v_i=0$, so $a_i=0$ as required.
Only the proof uses $v_i$ to identify this particular choice.
Replacing $v_i$ by $\widehat v_i$ gives the remaining weight
\[
 \widehat V_{i,k}=\frac{\widehat v_i+\sum_{a=k+1}^{d_i+1}W(Q_{i,a})}{rA}.
\]
Since $0\le\widehat v_i\le v_i$, we have
$0\le\widehat V_{i,k}\le\widetilde V_{i,k}\le B_0$.

\emph{The second and third coordinates.}
For $u=u_{i,k}$ put $\xi_{i,k}=R_u(\widetilde X_{i,k})$ and
$\nu_{i,k}=R_u(\widehat V_{i,k})$. Recall from A3.3, Part~2, that
\[
 R_u(y)=\frac{\lfloor q_uy\rfloor}{q_u},\qquad
 \Gamma_u=\{b/q_u:b\in\mathbb Z,\ 0\le b\le\lfloor B_0q_u\rfloor\}.
\]
The definition of the floor gives $R_u(y)\in\Gamma_u$ and
$0\le y-R_u(y)<1/q_u$ for every $y\in[0,B_0]$.
Both normalized coordinates lie in this range, so the two rounded
values belong to $\Gamma_u$.
Thus $z_{i,k}\in\mathcal V_t$.

\paragraph{4. Bounding the rounding errors.}
By the definition of the floor function,
$\lfloor q_uy\rfloor\le q_uy<\lfloor q_uy\rfloor+1$.
Subtracting $\lfloor q_uy\rfloor$ from all three expressions gives
$0\le q_uy-\lfloor q_uy\rfloor<1$. Dividing by $q_u>0$ gives
\begin{equation}\label{eq:path-floor}
 0\le y-\frac{\lfloor q_uy\rfloor}{q_u}
     =y-R_u(y)<\frac1{q_u}.
\end{equation}
Applying~\eqref{eq:path-floor} to $y=\widetilde X_{i,k}$ bounds the
error in the preceding time by $1/q_u$.

For the remaining weight there are two rounding operations.
First, A3.2 includes the choice
$\widehat v_i=(rA/K)\lfloor Kv_i/(rA)\rfloor$.
By the definition of the floor function,
\[
 0\le\frac{Kv_i}{rA}-\left\lfloor\frac{Kv_i}{rA}\right\rfloor<1.
\]
Multiplying by $rA/K$ gives $0\le v_i-\widehat v_i<rA/K$.
The remaining current jobs contribute the same weight to
$\widetilde V_{i,k}$ and $\widehat V_{i,k}$. Therefore
\[
 0\le\widetilde V_{i,k}-\widehat V_{i,k}
   =\frac{v_i-\widehat v_i}{rA}<\frac{rA/K}{rA}=\frac1K.
\]
Second, applying~\eqref{eq:path-floor} to $y=\widehat V_{i,k}$ gives
$0\le\widehat V_{i,k}-\nu_{i,k}<1/q_u$.
Adding the two differences gives
\[
 \widetilde V_{i,k}-\nu_{i,k}
 =(\widetilde V_{i,k}-\widehat V_{i,k})+(\widehat V_{i,k}-\nu_{i,k})
 <1/K+1/q_u .
\]
Thus the two bounds used in Section~\ref{p:mix} are
\begin{equation}\label{eq:graph-width}
 0\le\widetilde X_{i,k}-\xi_{i,k}<1/q_u,\qquad
 0\le\widetilde V_{i,k}-\nu_{i,k}<1/q_u+1/K .
\end{equation}

\paragraph{5. Verifying the arcs and their weights.}
We show that $G_t$ contains the path
\[
 s_{\rm src}\longrightarrow z_{i,0}\longrightarrow z_{i,1}
 \longrightarrow\cdots\longrightarrow z_{i,d_i}\longrightarrow z.
\]
Recall the four-component weight $w(e)=(I(e),Q(e),a(e),k(e))$
of A3.3, Part~2. Let $I$ be the predecessor rank interval containing
the rank of machine $i$, so $x_i=x_I$.

\emph{Choosing the interval number for the later weight.}
Recall from A3.2 that $q(a_i)=\lceil a_irA/B_W\rceil$.
Sort these integers for machines outside $H$ in nondecreasing order,
resolving ties in a fixed order. Use the partition obtained in
Section~\ref{sec:extending-prefix} for this second sequence. Let $\kappa_i$
be the number of the interval containing the rank of $q(a_i)$.
We verify $\kappa_i\in\mathcal K(a_i)$.

As in Step~5 of the proof of Lemma~\ref{lem:p-record}, take $\lambda_\nu$
to be the smallest integer in interval $I_\nu=[l_\nu,j_\nu]$ of length
$h_\nu=j_\nu-l_\nu+1$. For $\nu=\kappa_i$, write $q_{\min},q_{\max}$
for the extreme values in this interval. Then
$\lambda_\nu=q_{\min}\le q(a_i)\le q_{\max}$. The stopping condition
in Section~\ref{sec:extending-prefix} gives
$h_\nu(q_{\max}-q_{\min})\le\tau_{l_\nu}$.
Dividing by $h_\nu$ and using integrality of $q_{\max}-q_{\min}$ gives
\[
 \lambda_\nu\le q(a_i)\le q_{\max}
 \le\lambda_\nu+\lfloor\tau_{l_\nu}/h_\nu\rfloor.
\]
If $\nu<s$, the sorted order also gives
$q(a_i)\le q_{\max}\le\lambda_{\nu+1}$, the minimum in the next interval.
These are the two conditions defining $\mathcal K(a_i)$ in A3.3.

\emph{(i) Start arc.}
Machine $i$ is available, so $m_I>0$. By~\eqref{eq:path-time-range},
$x_I\le B_0A$, and Step~3 gives $\nu_{i,0}\in\Gamma_{U_*}$.
Hence A3.3, Part~2(i), contains
\[
 e:s_{\rm src}\longrightarrow z_{i,0}
   =(U_*,R_{U_*}(x_I/A),\nu_{i,0}),\qquad w(e)=(I,(),\bot,\bot).
\]

\emph{(ii) Active-job arcs.}
Fix $1\le k\le d_i$. In the notation of A3.3, Part~2(ii), the proposed
arc $e:(u,\xi,\nu)\longrightarrow(u',\xi',\nu')$ has endpoints
\[
 \begin{aligned}
 (u,\xi,\nu)&=z_{i,k-1}=(u_{i,k-1},\xi_{i,k-1},\nu_{i,k-1}),\\
 (u',\xi',\nu')&=z_{i,k}=(u_{i,k},\xi_{i,k},\nu_{i,k}).
 \end{aligned}
\]
The list $Q'_{i,k}$ consists of smaller jobs and one active job at the end,
so it has the form $Q(j,\mathbf d)$ of A3.3, Part~1. Put
$p=P(Q'_{i,k})/A$ and $w=W(Q'_{i,k})/(rA)$.
We must verify $\min\{u,u'\}\ge c_4p$ and the two inequalities
in~\eqref{eq:admissible-segment}.

The active jobs before and after the permutation belong to the same
class $J(s)$, so their processing times differ by at most a factor of two.
Their densities belong to $[r,2r)$, so their weights differ by at most
a factor of four. Adding the same processing time and weight of the
smaller jobs to both lists preserves these bounds. Hence
\begin{equation}\label{eq:path-list-ratios}
 \frac p2\le\frac{P(Q_{i,k})}A\le2p,\qquad
 \frac w4\le\frac{W(Q_{i,k})}{rA}\le4w .
\end{equation}

\emph{First condition.}
Recall that $c_4$ is the absolute constant in A3.3, Part~2(ii),
with $0<c_4\le1/2$. Step~3 includes $P(Q_{i,k})/A$ in the maximum
at each interior endpoint. At the first and last endpoints $U_*$
bounds this quantity by~\eqref{eq:path-time-range}. Thus
\[
 \min\{u,u'\}\ge P(Q_{i,k})/A\ge p/2\ge c_4p.
\]

\emph{Second condition.}
Here $\xi=R_u(\widetilde X_{i,k-1})$ and
$\xi'=R_{u'}(\widetilde X_{i,k})$. The difference of the two unrounded
times equals $P(Q_{i,k})/A$. Since $u,u'\in\mathcal U$ by Step~3,
both $1/q_u$ and $1/q_{u'}$ occur in the maximum
$\delta=\max_{a\in\mathcal U}1/q_a$ of A3.3, Part~2(ii).
By~\eqref{eq:graph-width} and the triangle inequality,
\[
 \begin{aligned}
 \left|(\xi'-\xi)-P(Q_{i,k})/A\right|
 &\le|\xi'-\widetilde X_{i,k}|+|\widetilde X_{i,k-1}-\xi|\\
 &\le1/q_{u'}+1/q_u\le2\delta.
 \end{aligned}
\]
Together with~\eqref{eq:path-list-ratios} this gives
$p/4-2\delta\le p/2-2\delta\le\xi'-\xi\le2p+2\delta\le4p+2\delta$.

\emph{Third condition.}
Here $\nu=R_u(\widehat V_{i,k-1})$ and $\nu'=R_{u'}(\widehat V_{i,k})$.
Both remaining weights contain the same rounded later weight. Indeed,
\[
 \begin{aligned}
 \widehat V_{i,k-1}-\widehat V_{i,k}
 &=\frac{\widehat v_i+\sum_{a=k}^{d_i+1}W(Q_{i,a})}{rA}
  -\frac{\widehat v_i+\sum_{a=k+1}^{d_i+1}W(Q_{i,a})}{rA}\\
 &=W(Q_{i,k})/(rA).
 \end{aligned}
\]
The error from rounding $v_i$ therefore cancels. Using~\eqref{eq:path-floor}
at both endpoints gives
\[
 \begin{aligned}
 \left|(\nu-\nu')-W(Q_{i,k})/(rA)\right|
 &\le|\nu-\widehat V_{i,k-1}|+|\widehat V_{i,k}-\nu'|\\
 &\le1/q_u+1/q_{u'}\le2\delta .
 \end{aligned}
\]
By~\eqref{eq:path-list-ratios}, $w/4-2\delta\le\nu-\nu'\le4w+2\delta$.
All three conditions hold. Hence the graph contains the arc
$e:z_{i,k-1}\to z_{i,k}$ with weight $w(e)=(\bot,Q'_{i,k},\bot,\bot)$.

\emph{(iii) End arc.}
The final list contains only smaller jobs and
$P(Q_{i,d_i+1})\le B_0A$ by~\eqref{eq:path-time-range}. Moreover,
\[
 \nu_{i,d_i}=R_{U_*}(\widehat V_{i,d_i})
 =R_{U_*}\left(\frac{W(Q_{i,d_i+1})+\widehat v(a_i)}{rA}\right).
\]
This is $\nu_{\rm end}$ in A3.3, Part~2(iii). Since
$\xi_{i,d_i},\nu_{i,d_i}\in\Gamma_{U_*}$ and $\kappa_i\in\mathcal K(a_i)$,
the graph contains
\[
 e:(U_*,\xi_{i,d_i},\nu_{i,d_i})\longrightarrow z,\qquad
 w(e)=(\bot,Q_{i,d_i+1},a_i,\kappa_i).
\]

\emph{(iv) Direct arcs.}
Suppose $i\notin H$ has no active job. We check membership in
$\mathcal D_I$ of A3.3, Part~2(iv). The empty list belongs to
$\mathcal D_I$ for every $x_I$. For a nonempty list of smaller jobs,
any $j\in Q_i$ satisfies $p_j\le C_2A$, so the proof
of~\eqref{eq:path-time-range} gives $x_I,P(Q_i)\le B_0A$.
Finally, if $p_j>C_2A$, then $p_j>2A_0(r)$ since $C_2\ge2/C_0$.
Lemma~\ref{lem:p-local}(2) gives $Q_i=(j)$ and
$x_I+v_i/r\le2A_0(r)$, so again $x_I\le B_0A$.
In all three cases $Q_i\in\mathcal D_I$. Thus the graph contains
$e:s_{\rm src}\to z$ with weight $w(e)=(I,Q_i,a_i,\kappa_i)$.

\paragraph{6. Consequences for the dynamic program.}
We have identified one path for each machine outside $H$.
Let $f_e$ be the number of occurrences of arc $e$ on these paths.
We check the requirements of A3.3, Part~4.

\emph{Job multiplicities.}
The permutation is a bijection within each processing-time class of
active jobs. Each active job therefore occurs exactly once, on an arc
of Part~2(ii). Each job longer than $C_2A$ occurs alone on a direct arc.

Recall from A3.3, Part~1, that $n_h$ is the multiplicity of the smaller
pair $(p^{(h)},w^{(h)})$ in $J_t$. Write $n_h(Q)$ for the number of
jobs of this pair in a list $Q$. The permutation acts only on active
jobs. Thus $n_h(Q'_{i,k})=n_h(Q_{i,k})$ for each list in Step~1.
Lists without active jobs are unchanged as well. Since the original
lists partition $J_t$, and machines in $H$ have empty current lists,
\[
 \sum_{e\in\mathcal E_t}f_e\,n_h(Q(e))
 =\sum_{i=1}^m n_h(Q_i)=n_h\qquad(1\le h\le u_0).
\]
These are exactly the multiplicities tested at the root.

\emph{Arc occurrences.}
Each visit to an intermediate vertex $v$ contributes one entrance
and one exit. Hence
$\sum_{e:\,{\rm head}(e)=v}f_e=\sum_{e:\,{\rm tail}(e)=v}f_e$.
Each available machine contributes one start or direct arc, giving
$m_I=|I|-k_I$ such occurrences for each $I$. Each path beginning with
a start arc uses one end arc.

\emph{The two sequences of pairs.}
The machines in $H$ retain their starting times and receive empty
current lists, preserving the first sequence. For each machine outside
$H$, the end or direct arc uses $a_i$ and $\kappa_i$ from Step~5.
Each interval of the second sequence therefore receives exactly its
original multiset of integers $q(a_i)$. This preserves its number
$N_\nu$ and sum $U_\nu$, and hence every cumulative sum used to
compute the second sequence at the root.

Thus the graph already constructed by the algorithm contains paths
satisfying the multiplicity, balance and sequence tests.
Lemma~\ref{lem:job-division} supplies the corresponding divisions of
the active jobs. Only the analysis uses the minimizing assignment to
identify these choices. Section~\ref{p:mix} verifies the tests on mean
starting times and bounds the cost of the recovered lists.

\paragraph{7. Bounding the processing time of a directed path.}
The following bound holds for every joining of the selected arcs
in A3.3, Part~5. For an active-job arc $e:(u,\xi,\nu)\to(u',\xi',\nu')$
write $p_e=P(Q(e))/A$ and $w_e=W(Q(e))/(rA)$.
Inequality~\eqref{eq:arc-progress} gives $\xi'-\xi\ge p_e/4-2\delta\ge p_e/8$.
Multiplication by eight yields $p_e\le8(\xi'-\xi)$.

Consider a source-to-sink path with successive intermediate time
coordinates $\xi_0,\ldots,\xi_h$ and active-job arcs $e_1,\ldots,e_h$
between them. Summing the inequality for each arc gives
\begin{equation}\label{eq:active-path-total}
 \begin{aligned}
 \sum_{k=1}^h p_{e_k}
 &\le8\sum_{k=1}^h(\xi_k-\xi_{k-1})\\
 &=8\bigl((\xi_1-\xi_0)+\cdots+(\xi_h-\xi_{h-1})\bigr)\\
 &=8(\xi_h-\xi_0)\le8B_0 .
 \end{aligned}
\end{equation}
Each intermediate coordinate occurs once with each sign, and
$0\le\xi_0,\xi_h\le B_0$. For a path without active jobs the sum is zero.
An end arc contributes at most $B_0$ additional processing time in these
units by A3.3, Part~2(iii). If $j$ is the active job on $e_k$, its class
in Section~\ref{p:adjusted} satisfies
$s(j)\le\widetilde p_j=p_j/A\le P(Q(e_k))/A=p_{e_k}$.
Thus the sum of $s(j)$ over active jobs on the path is at most $8B_0$,
as needed in Section~\ref{p:mix}.

\subsubsection{Joining the arcs and bounding the cost}\label{p:mix}
Fix integral arc multiplicities satisfying the tests of A3.3 and
distinguish repeated occurrences of an arc. At each intermediate vertex
there are equally many entering and outgoing occurrences. A bijection
between them determines how the lists continue. For the analysis choose
each bijection uniformly and independently at each vertex. We give
the deterministic reconstruction at the end.

\paragraph{Mean starting times.}
At an occupied vertex $v$ let $n_v$ be its number of entrances,
$S_v$ the multiset of starting times from start arcs and $E_v$ the
multiset of entering active-job arcs. Write $u(e)$ for the initial
vertex of $e$.

\begin{lemma}[Mean starting time]\label{lem:mean}
Every outgoing occurrence at $v$ has the same expected starting time
\begin{equation}\label{eq:path-mean}
 \mu_v=\frac{\sum_{x\in S_v}x+
          \sum_{e\in E_v}(\mu_{u(e)}+p_e)}{n_v}.
\end{equation}
A list of weight $w$ and cost $c$ at time zero has expected cost
$c+\mu_vw$ there.
\end{lemma}
\begin{proof}
The entering times depend only on choices at predecessors, since the
graph is acyclic. The independent bijection at $v$ is therefore still
uniform when these times are known. Condition on the entering times $t_1,\ldots,t_{n_v}$.
For a fixed exit each entrance occurs in $(n_v-1)!$ of the $n_v!$
bijections. Its conditional mean starting time is therefore
$\sum_i t_i/n_v$. A start contributes $x$ and an arriving arc $e$
contributes its starting time plus $p_e$. For a fixed entering occurrence $e$ the expected arrival time is
$\mu_{u(e)}+p_e$ by induction in topological order. At a vertex without
entering active-job arcs only the fixed starts occur. Linearity of
expectation now gives
\eqref{eq:path-mean}. Starting at time $t$ adds $tw$ by
Section~\ref{sec:load-identity}. Averaging gives $c+\mu_vw$.
\end{proof}

\paragraph{Accuracy of the integer tests in A3.3.}
In these units the step $A/K^4$ becomes $\gamma=K^{-4}$.
Write $[x]_\gamma=\gamma\lfloor x/\gamma\rfloor$.
Here $b_v$ denotes the candidate mean at a graph vertex in A3.3.
The test is
\begin{equation}\label{eq:mean-accuracy}
 \left|\sum_{x\in S_v}[x]_\gamma+
 \sum_{e\in E_v}(b_{u(e)}+[p_e]_\gamma)-n_vb_v\right|
 \le3\gamma n_v .
\end{equation}
The choices $b_v=[\mu_v]_\gamma$ are in range since the start is at most
$B_0$ and~\eqref{eq:active-path-total} adds at most $8B_0$.
To check the tolerance, subtract $n_v\mu_v$ from the exact sum of
arrivals in~\eqref{eq:path-mean}. The result is zero. Rounding a start
changes one summand by less than $\gamma$. For an entering active-job
arc we round both its starting time and its length, changing its
summand by less than $2\gamma$. Rounding the mean on the other side
changes $n_v\mu_v$ by less than $n_v\gamma$. Thus the absolute residual
is at most $\gamma|S_v|+2\gamma|E_v|+n_v\gamma\le3n_v\gamma$.
This proves that at least one choice of means passes all tests.

Conversely, we must bound the error for \emph{every} accepted choice,
since the table may select different means. Let $r_v$ denote the signed
expression inside the absolute value in~\eqref{eq:mean-accuracy}, and
put $\epsilon_v=b_v-\mu_v$. Subtraction of~\eqref{eq:path-mean} gives
\[
 n_v\epsilon_v=
 \sum_{e\in E_v}\epsilon_{u(e)}
 +\sum_{x\in S_v}([x]_\gamma-x)
 +\sum_{e\in E_v}([p_e]_\gamma-p_e)-r_v .
\]
The two rounding sums together have absolute value at most
$n_v\gamma$, since $|S_v|+|E_v|=n_v$. The test gives
$|r_v|\le3n_v\gamma$. Dividing by $n_v>0$ yields
\[
 |\epsilon_v|\le4\gamma+\frac1{n_v}\sum_{e\in E_v}|\epsilon_{u(e)}|
 \le4\gamma+\max_{e\in E_v}|\epsilon_{u(e)}|,
\]
where the empty maximum is zero. If $h_v$ is the largest number of
active-job arcs on a path reaching $v$, then $|\epsilon_v|\le
4\gamma(h_v+1)$. Indeed, the bound is $4\gamma$ for $h_v=0$, and
each predecessor in the maximum has depth at most $h_v-1$.
Lemma~\ref{lem:active-paths} gives $h_v=O(1/s_0)$.

By Lemma~\ref{lem:mean}, replacing $\mu_v$ by $b_v$ changes an arc's
expected cost by $\epsilon_v$ times the weight of its own list, plus
$\epsilon_v$ times the rounded later weight for an end arc. Direct
arcs use exact starts. By~\eqref{eq:active-path-total} the active-job
arcs on a path have total length at most $8B_0$. An end arc adds at
most $B_0$. By~\eqref{eq:stage-density} the corresponding current
weight is at most $2(8B_0+B_0)$, and the rounded later weight is at
most $C_1$. Summing over at most $m$ paths, the absolute difference
between stored and expected rounded cost is at most
\begin{equation}\label{eq:stored-accuracy}
 m(18B_0+C_1)\max_v|\epsilon_v|=O(m\gamma/s_0)=O(m/K).
\end{equation}
The maximum is zero if all arcs are direct. The last estimate uses
$\gamma=K^{-4}$ and $1/s_0=O(\sqrt K)$.

\paragraph{Rounding errors at the vertices.}
For all outcomes in~\eqref{eq:good-division}, first evaluate the paths
with the original jobs at their original positions and the actual
later weights. Keep the graph and its arc occurrences fixed. For an
active-job occurrence $e$ corresponding to position $k$ on machine
$i$, denote the original length and weight by
$p_e^0=P(Q_{i,k})/A$ and $w_e^0=W(Q_{i,k})/(rA)$. In contrast,
$p_e,w_e$ in~\eqref{eq:active-path-total} and the table refer to
the selected list $Q'_{i,k}$ after permutation. We use $p_e^0,w_e^0$
until we apply the permutation. Each visit to a vertex $(u,\xi,\nu)$ contributes once to
\begin{equation}\label{eq:visit-error}
 E=\sum_{\text{visits}}\bigl(q_u^{-2}+(1/q_u+1/K)^2\bigr).
\end{equation}
These terms are the squared widths in~\eqref{eq:graph-width}.
For $N$ visits, $(a+b)^2\le2a^2+2b^2$ gives
$E\le3\sum_{\text{visits}}q_u^{-2}+2N/K^2$.

It remains to show that some shift gives $E=O(m/K)$. There are at most
$m(1+8B_0/(cs_0))=O(m\sqrt K)$ visits, so the $2N/K^2$ term is
$O(m/K)$. Each endpoint contributes $O(1/K)$ and there are at most
$2m$ endpoints. For an interior boundary the larger adjacent list has
normalized length at least $cs_0$. Consequently $u$ is bounded by
$2\max\{1,1/c\}$ times this length. Charging to that list and using
\eqref{eq:local-aggregate} gives $\sum_{\rm interior}u=O(m)$.

Consider the shift $\sigma$ uniformly distributed on the grid of
Section~\ref{p:selector}. For two consecutive active positions $j,l$
of one original list let $g=b_l-b_j$. Smith order gives $t_j\ge t_l$,
and $Z$ is increasing on this list. Thus $g\ge0$ and all such gaps
sum to $O(m)$ by telescoping. Both class scales are at most $u$.
For their boundary with label $D$, the following elementary count is
the only probabilistic property of the shift needed here.

\begin{lemma}[Grid shifts and the boundary label]\label{lem:grid-shift}
For fixed adjacent active positions $j,l$, gap $g=b_l-b_j\ge0$
and boundary scale $u$, a uniform shift on the $K^{-1}$-grid of
$[0,M)$ satisfies, for every dyadic $v\ge\lambda_0(u)$,
\begin{equation}\label{eq:label-tail}
 \Pr(\lambda_D\ge v)\le C\min\{1,(\sqrt u+g)/v\}.
\end{equation}
\end{lemma}
\begin{proof}
For $v\le2\sqrt u$ increase $C$ to make the bound trivial.
Otherwise neither incident position can stop at scale $v$ or above,
and lifting the label to $\lambda_0(u)$ cannot cause the event.
If it occurs, some two possible routes diverge at a node of
scale $v'\ge v$. Its midpoint lies in the fixed interval
$[b_j-\sqrt u,b_l+\sqrt u]$: both classes have scale at most $u$,
so an allowed left route requires $b\le c_N+\sqrt u$ and an allowed
right route requires $b\ge c_N-\sqrt u$.

At depth scale $v'$ the midpoints are contained in a translate,
by the random shift, of a lattice of spacing $a=4Mv'$. Let
$D_0=g+2\sqrt u$ be the length of the fixed interval.
If $D_0\ge a$, the claimed per-depth upper bound is trivial.
Otherwise, the set of shifts in $[0,M)$ that place a lattice point
there is a union of at most $M/a+2$ intervals, each of length at most
$D_0$. An interval of length $D_0$ contains at most $KD_0+1$ grid
points (or $KD_0+2$ if both endpoints are included). Dividing by the
$MK$ equally likely shifts bounds the probability by
\[
 \frac{(M/a+2)(KD_0+2)}{MK}
 = O\bigl((g+\sqrt u+1/K)/v'\bigr).
\]
Here $a=4Mv'$, $v'\le1$, and $M$ is an absolute power of two.
Since $1/K\le\sqrt u$, summing over the dyadic scales $v'\ge v$
uses $\sum_{v'\ge v}1/v'\le2/v$ and yields~\eqref{eq:label-tail}.
The bound may always be capped at one.
\end{proof}

Summing $v^{1/2}\Pr(\lambda_D\ge v)$ over dyadic $v\ge \lambda_0(u)$, splitting at
$v=\sqrt u+g$, gives $\mathbb E\sqrt{\lambda_D}=O((\sqrt u+g)^{1/2})$.
By~\eqref{eq:adaptive-grid},
\[
 \mathbb E\,q_{u,D}^{-2}
 \le \frac{u+u^{3/4}\mathbb E\sqrt{\lambda_D}}{K}
 =O\left(\frac{u+g}{K}\right).
\]
Here $u$ is bounded and $u^{3/4}\sqrt g\le(u^{3/2}+g)/2$.
Summing proves $\mathbb E_\sigma E=O(m/K)$. Fix a shift attaining
this upper bound. The algorithm tries it, and all division estimates
hold for this fixed shift. No subsequent random choice changes $E$.

\paragraph{The cost of joining the lists.}
Process the vertices in topological order, leaving subsequent
continuations as in the original paths until their vertices are processed.
At a vertex with $n$ visits let $L_i,W_i$ be the original preceding time
and remaining weight at visit $i$. Write $L_i+d_i$ for the expected
arriving time after the preceding vertices have been processed.
Bars denote means over the $n$ visits at this vertex.

Before processing the vertex each arrival continues along its original
exit. Afterwards every exit has mean starting time $\bar L+\bar d$ by
Lemma~\ref{lem:mean}. Its difference from its original time is
$d'_i=\bar d-(L_i-\bar L)$. Squaring and using
$\sum_i(L_i-\bar L)=0$ gives
$\sum_i(d'_i)^2=n\bar d^2+\sum_i(L_i-\bar L)^2$.
Subtract $\sum_i d_i^2=n\bar d^2+\sum_i(d_i-\bar d)^2$ to obtain
\begin{equation}\label{p:diss}
 \sum_i(d'_i)^2-\sum_i d_i^2
 =\sum_i(L_i-\bar L)^2-\sum_i(d_i-\bar d)^2 .
\end{equation}
\emph{Summing over the vertices.}
For this calculation add the vertex as a subscript. Consider one
occurrence of an active-job arc $e=(u,v)$, used as exit $i$ at $u$
and entrance $j$ at $v$ on the original path. Its original starting
time is $L_{u,i}$ and its expected starting time after joining at $u$
is $L_{u,i}+d'_{u,i}$. Both increase by the same $p_e^0$ on the arc.
Consequently
\[
 d_{v,j}=(L_{u,i}+d'_{u,i}+p_e^0)-(L_{u,i}+p_e^0)=d'_{u,i}.
\]
Thus $+(d'_{u,i})^2$ at $u$ cancels $-d_{v,j}^2$ at $v$ in the sum
of~\eqref{p:diss}. This applies separately to every occurrence.
A start arc has fixed starting time, so its negative term is zero.
An end arc leaves a positive square with no corresponding entrance
at an intermediate vertex. Direct arcs contribute no terms.
Writing $d'_e$ for the outgoing difference on an end occurrence,
we therefore obtain
\[
 \sum_v\sum_i(d_{v,i}-\bar d_v)^2
 +\sum_{e\ {\rm end}}(d'_e)^2
 =\sum_v\sum_i(L_{v,i}-\bar L_v)^2 .
\]
Dropping the nonnegative end terms and suppressing the vertex
subscripts within each inner sum gives
\[
 \sum_v\sum_i(d_i-\bar d)^2
 \le\sum_v\sum_i(L_i-\bar L)^2\le E,\qquad
 \sum_v\sum_i(W_i-\bar W)^2\le E.
\]
Indeed each mean belongs to the same interval as its values, so the
squared widths in~\eqref{eq:visit-error} bound the squared deviations.

At this step the continuation of each exit is still its original
suffix. Its total weight $W_i$ therefore includes its actual later
weight and is fixed. The expected starting time of this suffix changes
from $L_i+d_i$ to $\bar L+\bar d=L_i+d'_i$. Changing the starting time of continuation $i$ by $d'_i-d_i$ changes
its expected cost by $(d'_i-d_i)W_i$. Since $\sum_i d'_i=n\bar d=\sum_i d_i$, the term
$\bar W\sum_i(d'_i-d_i)$ vanishes. Thus
we can subtract $\bar W$ from each weight. Substituting $d'_i$ gives
\[
 \sum_i(d'_i-d_i)W_i
 =-\sum_i(L_i-\bar L)(W_i-\bar W)
  -\sum_i(d_i-\bar d)(W_i-\bar W).
\]
Sum over all vertices. These successive changes telescope from the
original paths to the random joining. For $a_i=L_i$ or $a_i=d_i$,
Cauchy--Schwarz over all visits gives
\[
 \left|\sum_v\sum_i(a_i-\bar a)(W_i-\bar W)\right|
 \le\left(\sum_v\sum_i(a_i-\bar a)^2\right)^{1/2}
     \left(\sum_v\sum_i(W_i-\bar W)^2\right)^{1/2}\le E .
\]
Both factors use the bounds following~\eqref{p:diss}. Adding the two
estimates gives an expected increase of at most $2E$.

\paragraph{Differences in preceding times at the active jobs.}
We need the differences at all active positions, including those
inside a path. Multiply~\eqref{p:diss} at $v$ by $B_0-\xi_v\ge0$.
For $e=(v,v')$ let $d_e$ be the difference between its expected and
original starting times. Its square occurs once with each sign, now
with different coefficients. Its net contribution is
\[
 (B_0-\xi_v)d_e^2-(B_0-\xi_{v'})d_e^2
 =(\xi_{v'}-\xi_v)d_e^2 .
\]
Start arcs contribute zero. Each end occurrence contributes
$(B_0-\xi_v)(d'_e)^2\ge0$. Discard these end terms on the left and
the negative squares on the right of the summed identity. The remaining
right side is at most $B_0\sum_v\sum_i(L_i-\bar L)^2\le B_0E$.
To bound the coefficient on the left, the original preceding times
at the two endpoints differ by $p_e^0$. By~\eqref{eq:graph-width}
each coordinate differs from its original time by at most $\delta$.
Since $\delta\le s_0/C_4\le cs_0/16$ and $p_e^0\ge cs_0$, we have
$\xi_{v'}-\xi_v\ge p_e^0-2\delta\ge p_e^0/8$.
Thus, summing over active-job occurrences,
\begin{equation}\label{eq:weighted-forward}
 \tfrac18\sum_e p_e^0d_e^2
 \le\sum_e(\xi_{v'}-\xi_v)d_e^2\le B_0E .
\end{equation}
The smaller jobs preceding active job $j$ on arc $e$ add the same
time in both orders. Thus $d_e=\widehat X_j-\widetilde X_j$, where
$\widehat X_j$ is its expected preceding time. Since $s(j)\le p_e^0$,
$\sum_j s(j)(\widehat X_j-\widetilde X_j)^2\le8B_0E$.

\paragraph{Differences in remaining weights.}
Traverse the paths backwards, measuring accumulated weight instead of
elapsed time. The inverse of a uniform bijection is uniform, and
inverting the bijections separately preserves independence.
The initial weight consists of the smaller jobs on the end arc and
the actual later weight attached to that occurrence. It is fixed.
On traversing $e=(v,v')$ from $v'$ to $v$ we add $w_e^0$ to both the
expected and the original accumulated weight. Their difference,
denoted by $g_e$ at the start of this reverse traversal, is unchanged
along the arc.

The original accumulated weights at a vertex are the $W_i$ above.
Thus~\eqref{p:diss} holds with $W_i$ in place of $L_i$ and with the
differences in reverse traversal. Multiply by $B_0-\nu_v$ at vertex
$v$. Now the positive term occurs at $v'$ and the negative one at $v$.
Their sum is $(\nu_v-\nu_{v'})g_e^2$. The remaining positive squares
on the right sum to at most $B_0\sum_v\sum_i(W_i-\bar W)^2\le B_0E$.

The same rounded later weight occurs at both boundaries of the
original list $Q_{i,k}$. It cancels when subtracting their remaining
weights, so before rounding the two vertex coordinates their difference
is exactly $w_e^0$. Each coordinate rounding costs at most $\delta$
by~\eqref{eq:path-floor}. Since $w_e^0\ge p_e^0\ge cs_0$, we obtain
\[
 \nu_v-\nu_{v'}\ge w_e^0-2\delta\ge w_e^0/8,\qquad
 \tfrac18\sum_e w_e^0g_e^2\le\sum_e(\nu_v-\nu_{v'})g_e^2\le B_0E .
\]
Job $j$ is last on its original arc. The weight already accumulated
when reaching that arc in reverse is exactly the weight following $j$.
Writing $\widehat V_j$ for its expectation with actual later weights,
we have $g_e=\widehat V_j-\widetilde V_j$. Each active position occurs
once, so $s(j)\le p_e^0\le w_e^0$ implies
$\sum_j s(j)(\widehat V_j-\widetilde V_j)^2\le8B_0E$.

Set $\widehat h_j=(\widehat X_j+\widehat V_j,\widehat X_j-\widehat V_j)$.
The two coordinate errors are $a+b$ and $a-b$, where
$a=\widehat X_j-\widetilde X_j$ and $b=\widehat V_j-\widetilde V_j$.
The weighted sums of $a^2$ and $b^2$ are each bounded by $8B_0E$ above.
Using $(a+b)^2+(a-b)^2=2a^2+2b^2$ for the two differences gives
\begin{equation}\label{p:grad}
 \sum_j s(j)\|\widehat h_j-h_j\|_2^2
 =2\sum_j s(j)\bigl((\widehat X_j-\widetilde X_j)^2+
                     (\widehat V_j-\widetilde V_j)^2\bigr)
 \le32B_0E .
\end{equation}

\paragraph{Applying the permutation.}
Use two independent random experiments. Let $\pi$ denote all the
division decisions producing the permutation in~\eqref{eq:good-division},
and let $\omega$ denote the bijections at the graph vertices.
Fix the shift and original assignment before sampling either experiment.

\begin{lemma}[Joining fixed arc occurrences]\label{lem:fixed-occurrences}
The same set of vertex bijections $\omega$ is available for every
permitted outcome $\pi$. In particular $\omega$ can be sampled
independently of $\pi$.
\end{lemma}
\begin{proof}
Index each occurrence by its original list segment and distinguish
all occurrences, even those with equal endpoints. The scale of each
endpoint, the possible stopping nodes and their common-ancestor label
are defined from the original segments and positions, before any
division. The two rounded coordinates of each endpoint are also
computed from the original lists and the fixed rounded later weights,
not from the changed job data. The eligibility proof in
Section~\ref{p:graph} shows that the arc with these fixed endpoints
remains admissible when the final active job is replaced by any
permitted job of the same class. Its smaller jobs are unchanged.
Direct, start and end occurrences remain unchanged as well.
Hence the sets of entering and outgoing occurrence identifiers
at every vertex are identical for every outcome. The products of
the finite sets of bijections between these identifier sets are
therefore identical, so choosing the uniform product distribution on
them independently of $\pi$ has the required meaning.
\end{proof}

Write $s_j=s(j)$ and $B=8B_0$. On any path $P$ of any fixed joining,
$\sum_{j\in P}s_j\le B$ by~\eqref{eq:active-path-total}, where
$j\in P$ refers to the original active position of an arc occurrence.
We also need the local bound
\begin{equation}\label{eq:node-path-mass}
 \sum_{j\in P\cap I_N}s_j\le C_0' \lambda_N
\end{equation}
for the continuing positions $I_N$ of any division $N$ at scale
$\lambda_N$, in every realization of the earlier decisions.
Indeed, their original preceding times lie in an interval of length
$O(\lambda_N)$ by the observation following~\eqref{eq:node-positions}.
The active job is last on its arc. The stored time at its head thus
differs from that preceding time by at most
$\widetilde p_j+\delta=O(\lambda_N^2)$, using $s_j<\lambda_N^2$ and
$\delta=O(s_0)=O(\lambda_N^2)$. These head times on $P$ therefore span
$O(\lambda_N)$. The first such arc contributes $s_j<\lambda_N^2$.
For the others, sum $s_j\le p_e\le8(\xi'-\xi)$ between the first
and last such heads, using monotonicity on the path. This proves
\eqref{eq:node-path-mass} with a constant that may depend on $C_P$
but is independent of $T_*$.

\emph{1. Centered changes.}
Write $z_{Nj}=x_{Nj}-\mu_{Nj}$ and put
\[
 Z_j^*=\sum_N z_{Nj},\qquad U_j=\sum_N\mu_{Nj},\qquad
 \tau_j=\xi'_j(\alpha'_j-\alpha_j).
\]
The first-coordinate change is $\Delta\xi_j=Z_j^*+U_j$.
For each decision $N$, condition on all decisions before it.
The set $I_N$ is then known and each $z_{Nj}$ has conditional mean
zero. Thus products of centered changes at distinct decisions have
expectation zero, even when the later set of positions depends on the
earlier decision. Within one decision the changes may be dependent.

Keep $\omega$ fixed. For any fixed subset $A$ of the positions on a
path $P$ and fixed coefficients $|q_j|\le2$, orthogonality and
Cauchy--Schwarz give
\begin{align}
 \mathbb E_\pi\left(\sum_{j\in A}s_jq_j Z_j^*\right)^2
 &=\sum_N\mathbb E_\pi\left(\sum_{j\in A\cap I_N}s_jq_j z_{Nj}\right)^2
 \notag\\
 &\le4C_0'\sum_N \lambda_N\sum_{j\in P}s_j\mathbb E_\pi z_{Nj}^2
 \le 4C_0' H_x(P),\label{eq:centered-path}
\end{align}
where $H_x(P)=\sum_N\sum_{j\in P}s_j\beta_{\lambda_N}\mathbb E_\pi x_{Nj}^2$,
with the sum over all decisions and all $j$ on $P$.
Here we used~\eqref{eq:node-path-mass}, $\lambda_N\le\beta_{\lambda_N}$ and
$\mathbb E_\pi z_{Nj}^2\le\mathbb E_\pi x_{Nj}^2$.
In particular~\eqref{eq:centered-path} holds for any prefix or suffix
of $P$, and $\sum_P H_x(P)=H_x$.

\emph{2. The means and the changes of density.}
Put $q_j^-=1-\alpha_j$ and $q_j^+=1+\alpha_j$. The changes in
processing time and weight satisfy
\[
 \frac{\Delta p_j}{s_j}=q_j^- Z_j^*+D_j^-,
 \quad
 \frac{\Delta w_j}{s_j}=q_j^+ Z_j^*+D_j^+,
 \qquad D_j^\pm=q_j^\pm U_j\pm\tau_j .
\]
This uses $\Delta\eta_j=\alpha_j\Delta\xi_j+\tau_j$.
Let $L_\beta=\sum_{h\ge0}2^{-h/32}<\infty$. Each position
participates in at most one decision per depth, so
$U_j^2\le L_\beta\sum_N\mu_{Nj}^2/\beta_{\lambda_N}$ by
Cauchy--Schwarz along its realized branch. Since
$0\le\alpha_j\le1/3$ and $\xi'_j<3$, we get
\begin{equation}\label{eq:predictable-mass}
 J:=\sum_j s_j\mathbb E_\pi\bigl[(D_j^-)^2+(D_j^+)^2\bigr]
 \le8L_\beta H_\mu+12\mathbb E_\pi G_\alpha .
\end{equation}
Indeed, the sum of the two squares is at most
$8U_j^2+4\tau_j^2$, and
$\tau_j^2\le3\xi'_j(\alpha'_j-\alpha_j)^2$.

\emph{3. The quadratic remainder.}
For the fixed joining use~\eqref{eq:linear-remainder} on the joined
paths. On $P$ the remainder sums $\Delta p_j\Delta w_l$ over
$j\prec_P l$. The terms with two $D$ factors have expected absolute
sum at most
\[
 \frac B2\sum_{j\in P}s_j\mathbb E_\pi
                \bigl[(D_j^-)^2+(D_j^+)^2\bigr]
\]
by $2|ab|\le a^2+b^2$ and the path bound. For the terms containing
$D_l^+$ and a centered change before $l$, apply the same inequality
to $D_l^+$ and the prefix sum
$\sum_{j\prec_P l}s_jq_j^- Z_j^*$. Their contribution in expectation
is at most
\[
 \frac12\sum_{l\in P}s_l\mathbb E_\pi(D_l^+)^2
                  +2BC_0'H_x(P)
\]
by~\eqref{eq:centered-path}. The suffix estimate for $D_j^-$ is
identical. This step requires no independence between $D$ and the
centered changes.

For the product of two centered changes only equal decisions $N$
contribute in expectation. For each such decision bound the absolute
sum on $P$ by
$4(\sum_{j\in P\cap I_N}s_j|z_{Nj}|)^2$.
The same Cauchy--Schwarz bound as in~\eqref{eq:centered-path} gives
at most $4C_0'H_x(P)$ after taking expectations and summing over $N$.
Summing over paths proves, uniformly in $\omega$,
\begin{equation}\label{eq:mart-remainder}
 \mathbb E_\pi R\le \tfrac{B+1}{2}J+4(B+1)C_0'H_x .
\end{equation}

\emph{4. The linear term and the constants.}
The expected coefficient on the joined original paths is
$\widehat h_j$ by definition. Independence allows us to evaluate the
effect of $\widehat h_j-h_j$ on $\mathbb E_\pi\Delta u_j$.
As $\mathbb E_\pi Z_j^*=0$, the preceding decomposition and
$(a-b)^2+(a+b)^2=2(a^2+b^2)$ imply
$\sum_j s_j\|\mathbb E_\pi\Delta u_j\|_2^2\le J/2$.
Thus by~\eqref{p:grad},
\[
 \left|\sum_j s_j(\widehat h_j-h_j)\cdot
                 \mathbb E_\pi\Delta u_j\right|
 \le\sqrt{16B_0 E J}\le J+4B_0 E .
\]
Let $\Delta$ be the cost increase from the original assignment to the
joined, permuted one, with actual later weights. Joining the original
jobs costs at most $2E$ in expectation. Adding the two terms
of~\eqref{eq:linear-remainder} and using~\eqref{eq:density-correction}
and~\eqref{eq:mart-remainder} gives
\[
\begin{aligned}
 \mathbb E_{\pi,\omega}\Delta
 &\le (2+4B_0)E+\mathbb E_\pi\sum_j s_ja_j\cdot\Delta u_j
          -C_P\mathbb E_\pi G_\alpha\\
 &\qquad +(B+2)J+4(B+1)C_0'H_x .
\end{aligned}
\]
Choose $C_P\ge12(B+2)$ first. This fixes $M$ and the constant $C_0'$
in~\eqref{eq:node-path-mass}. Then choose
$T_*\ge\max\{1,8(B+2)L_\beta,4(B+1)C_0'\}$.
By~\eqref{eq:predictable-mass}, the last three terms together are
at most $T_*(H_x+H_\mu)$. Consequently
\begin{equation}\label{eq:path-excess}
 \mathbb E_{\pi,\omega}\Delta
 \le (2+4B_0)E+
       \mathbb E_\pi\sum_j s_ja_j\cdot\Delta u_j
       +T_*(H_x+H_\mu)=O(m/K)
\end{equation}
by~\eqref{eq:good-division} and the bound on $E$.
By averaging, fix a single outcome of the divisions and its
permutation with $\mathbb E_\omega\Delta\le O(m/K)$.
All its job partitions are enumerated by the algorithm. From here on
the only random choices are the bijections at the graph vertices.

\paragraph{Returning to rounded later weights.}
Let $Q$ be the minimizing assignment considered at the beginning of
Section~\ref{p:band}. For each $i\notin H$, let $v_i$ be the actual
later weight and $\widehat v_i$ the rounded later weight chosen in A3.2.
We write
\[
 \Phi_{\rm act}(Q)=\frac{\Phi(Q,v)}{rA^2},\qquad
 \Phi_{\rm rnd}(Q)=\frac{\Phi(Q,\widehat v)}{rA^2}.
\]
Recall that we divide processing times by $A$, weights by $rA$, and
costs by $rA^2$.

Since $v_i\le C_1rA$, the enumeration in A3.2 includes the choice
\[
 a_i=\left\lfloor\frac{Kv_i}{rA}\right\rfloor,\qquad
 \widehat v_i=\frac{a_irA}{K}.
\]
Hence
\[
 0\le\frac{v_i-\widehat v_i}{rA}
 =\frac1K\left(\frac{Kv_i}{rA}
 -\left\lfloor\frac{Kv_i}{rA}\right\rfloor\right)<\frac1K.
\]

Put $y_i=x_i+P(Q_i)$. The contribution of machine $i\notin H$ to
$\Phi(Q,v)$ is
\[
 F(Q_i)+x_iW(Q_i)+y_iv_i.
\]
Replacing $v_i$ by $\widehat v_i$ leaves the first two terms unchanged.
Thus
\[
\begin{aligned}
0\le\Phi_{\rm act}(Q)-\Phi_{\rm rnd}(Q)
&=\frac1{rA^2}\sum_{i\notin H}y_i(v_i-\widehat v_i)\\
&=\sum_{i\notin H}\frac{y_i}{A}\frac{v_i-\widehat v_i}{rA}\\
&\le\frac1{KA}\sum_{i\notin H}y_i.
\end{aligned}
\]
By~\eqref{eq:local-aggregate} in the proof of Lemma~\ref{lem:p-local},
\[
\sum_{i\notin H}y_i
\le\sum_{i=1}^m\left(x_i+P(Q_i)+\frac{v_i}{r}\right)
\le mA_0(r).
\]
Using $A=C_0A_0(r)$, we obtain
\begin{equation}\label{eq:later-gap}
0\le\Phi_{\rm act}(Q)-\Phi_{\rm rnd}(Q)
\le\frac{mA_0(r)}{KA}=\frac{m}{C_0K}.
\end{equation}

Let $\mathcal Q$ denote the random collection of lists obtained by
joining the arcs and applying the permutation of the active jobs.
We next show that
\[
 \E\Phi_{\rm rnd}(\mathcal Q)\le\E\Phi_{\rm act}(\mathcal Q).
\]

Recall from Section~\ref{p:graph} that each machine $i\notin H$
contributes one end or direct arc occurrence. Associate this occurrence
with the two weights $v_i$ and $\widehat v_i$. Joining the arcs preserves
each such occurrence, although it may change the path containing it.

Fix an outcome $\omega$ of the random bijections. Let $Y_i(\omega)$ be
the completion time of the current list on the path containing the
ending associated with $i$, measured in the original units. In general,
$Y_i(\omega)\ne y_i$. As above, the contributions of the current jobs
cancel when subtracting the two costs. Hence
\[
\begin{aligned}
&\Phi_{\rm act}(\mathcal Q(\omega))-\Phi_{\rm rnd}(\mathcal Q(\omega))\\
&\qquad=\sum_{i\notin H}\frac{Y_i(\omega)}A
\frac{v_i-\widehat v_i}{rA}\ge0,
\end{aligned}
\]
since $Y_i(\omega)\ge0$ and $v_i\ge\widehat v_i$. Taking expectations
gives the claimed inequality.

By~\eqref{eq:path-excess}, the expected increase in cost with actual
later weights is at most $c_pm/K$ for some absolute constant $c_p$.
Combining this bound with~\eqref{eq:later-gap} gives
\begin{equation}\label{eq:constructed-rounded}
\begin{aligned}
\E\Phi_{\rm rnd}(\mathcal Q)
&\le\E\Phi_{\rm act}(\mathcal Q)\\
&\le\Phi_{\rm act}(Q)+c_p\frac mK
&&\text{by \eqref{eq:path-excess}}\\
&\le\Phi_{\rm rnd}(Q)+\frac{m}{C_0K}+c_p\frac mK
&&\text{by \eqref{eq:later-gap}}\\
&=\Phi_{\rm rnd}(Q)+\left(c_p+\frac1{C_0}\right)\frac mK.
\end{aligned}
\end{equation}

\paragraph{Completing the proof of Proposition~\ref{prop:transition}.}
We first compare the constructed choice with a minimum-cost entry of
the dynamic program. We then show that the deterministic reconstruction
in A3.3, Part~5, produces machine lists of cost at most the expected
cost of this entry.

\emph{1. Comparing the stored costs.}
Fix the enumerated data corresponding to the minimizing assignment
$Q$, including the two sequences of pairs considered at the beginning
of Section~\ref{p:band}.

By Lemma~\ref{lem:job-division}, the algorithm enumerates the required
divisions of the active jobs. Step~6 of Section~\ref{p:graph} verifies
the multiplicities, the balance conditions and the tests for both
sequences of pairs. Moreover, the candidate means $b_v=[\mu_v]_\gamma$
belong to the permitted range and satisfy~\eqref{eq:mean-accuracy}.
Thus the constructed choice satisfies all conditions of the dynamic
program in A3.3, Part~4.

Let $\mathcal F$ denote the set of feasible choices of arc occurrences
and candidate means for these enumerated data and the prescribed
sequences. For $F\in\mathcal F$, let $D(F)$ denote the sum of the arc
costs computed in A3.3, Part~4, divided by $rA^2$.

Let $F_0$ be the constructed choice and let $F^*$ be a minimizing
choice returned by the dynamic program. At the root, A3.3 retains a
minimum separately for each attained second sequence. Thus $F_0$
is among the feasible choices for the minimum defining $D^*$, even if
a cheaper choice replaces it in a table. We have
\[
 D^*=D(F^*)=\min_{F\in\mathcal F}D(F)\le D(F_0)=D.
\]

Recall that $\mathcal Q$ denotes the random collection of lists associated
with $F_0$. Similarly, let $\mathcal Q^*$ denote the random collection
of lists associated with $F^*$. In both cases, the bijections at the
occupied intermediate vertices are chosen independently and uniformly.

By~\eqref{eq:stored-accuracy}, the absolute difference between the
stored cost and the expected rounded cost is at most $\eta=c_sm/K$
for some absolute constant $c_s$. Applying~\eqref{eq:stored-accuracy}
to $F_0$ and $F^*$, respectively, yields
\[
\begin{aligned}
 |D-\E\Phi_{\rm rnd}(\mathcal Q)|&\le\eta,\\
 |D^*-\E\Phi_{\rm rnd}(\mathcal Q^*)|&\le\eta.
\end{aligned}
\]
Consequently,
\begin{equation}\label{eq:minimum-rounded}
\begin{aligned}
\E\Phi_{\rm rnd}(\mathcal Q^*)
&\le D^*+\eta\\
&\le D+\eta\\
&\le\E\Phi_{\rm rnd}(\mathcal Q)+2\eta\\
&\le\Phi_{\rm rnd}(Q)+\left(c_p+\frac1{C_0}\right)\frac mK+2\eta\\
&=\Phi_{\rm rnd}(Q)+\left(c_p+\frac1{C_0}+2c_s\right)\frac mK,
\end{aligned}
\end{equation}
where the fourth inequality follows from~\eqref{eq:constructed-rounded}.

\emph{2. Computing the expected remaining weights.}
Fix the arc occurrences of $F^*$. Let $\mathcal I(v)$ and $\mathcal O(v)$
denote the multisets of entering and outgoing occurrences at an occupied
intermediate vertex $v$. By the balance condition,
$|\mathcal I(v)|=|\mathcal O(v)|=n_v$.

For each active-job or end arc occurrence $e$, let $w_e$ denote the
weight of its current jobs in the normalized units. For an end arc,
include also the rounded later weight in $w_e$. Thus
\[
w_e=
\begin{cases}
W(Q(e))/(rA),&e\text{ is an active-job arc},\\[2pt]
\bigl(W(Q(e))+\widehat v(a(e))\bigr)/(rA),&e\text{ is an end arc}.
\end{cases}
\]
Let $R_e$ be the expected total remaining weight from the beginning
of $e$ to the end of its path, including the rounded later weight.
Put $\overline R_v=n_v^{-1}\sum_{e\in\mathcal O(v)}R_e$.

For an end arc $e$, we have $R_e=w_e$. For an active-job arc $e=(v,u)$,
each outgoing occurrence at $u$ is chosen with probability $1/n_u$,
by the counting argument of Lemma~\ref{lem:mean}. The continuation from
each such occurrence depends only on bijections at subsequent vertices,
which are independent of the bijection at $u$. Therefore
$R_e=w_e+\overline R_u$. Equivalently,
\begin{equation}\label{eq:reverse-weights}
w_e=
\begin{cases}
R_e-\overline R_u,&e=(v,u)\text{ is an active-job arc},\\
R_e,&e\text{ is an end arc}.
\end{cases}
\end{equation}
Since the graph is acyclic by Lemma~\ref{lem:active-paths}, all values
$R_e$ and $\overline R_v$ can be computed in reverse topological order.

\emph{3. Deterministic reconstruction.}
Process the occupied intermediate vertices in topological order.
At a vertex $v$, let $L_1,\ldots,L_{n_v}$ be the arrival times of its
entering occurrences in units of $A$. These times are known, since all
bijections at predecessors of $v$ have already been fixed.

Order the entering occurrences and the outgoing occurrences
$e_1,\ldots,e_{n_v}$ such that
\[
 L_1\le\cdots\le L_{n_v},\qquad
 R_{e_1}\ge\cdots\ge R_{e_{n_v}}.
\]
Pair entering occurrence $i$ with outgoing occurrence $e_i$, breaking
ties in a fixed order. If $e_i=(v,u)$ is an active-job arc, its arrival
time at $u$ is $L_i+p_{e_i}$. An end arc completes the path.
By Chebyshev's sum inequality for oppositely ordered sequences
\cite[Theorem~43, with $r=1$ and equal weights]{hlp},
\begin{equation}\label{eq:opposite-weights}
\sum_{i=1}^{n_v}L_iR_{e_i}
\le\frac1{n_v}\left(\sum_{i=1}^{n_v}L_i\right)
\left(\sum_{i=1}^{n_v}R_{e_i}\right)
=\overline R_v\sum_{i=1}^{n_v}L_i.
\end{equation}

Recall from Lemma~\ref{lem:mean} that $\mu_v$ is the expected starting
time of each outgoing occurrence at $v$ under independent uniform
bijections. Subtracting $\mu_v\sum_i R_{e_i}=n_v\mu_v\overline R_v$
from both sides of~\eqref{eq:opposite-weights} gives
\begin{equation}\label{eq:centered-weights}
 \sum_{i=1}^{n_v}(L_i-\mu_v)R_{e_i}
 \le\overline R_v\left(\sum_{i=1}^{n_v}L_i-n_v\mu_v\right).
\end{equation}

For each active-job or end arc occurrence $e$ leaving $v$, let $t_e$
denote its starting time in the deterministic reconstruction. Write
$\Delta_e=t_e-\mu_v$. Since $t_{e_i}=L_i$, the left-hand side
of~\eqref{eq:centered-weights} equals
$\sum_{e\in\mathcal O(v)}\Delta_e R_e$.

To evaluate the right-hand side, recall that $S_v$ is the multiset of
starting times contributed by start arcs and $E_v$ is the multiset of
entering active-job arc occurrences. For $e\in E_v$, let $u(e)$ be its
initial vertex. Summing the deterministic arrival times and
applying~\eqref{eq:path-mean} to the random joining gives, respectively,
\[
\begin{aligned}
 \sum_{i=1}^{n_v}L_i
 &=\sum_{x\in S_v}x+\sum_{e\in E_v}(t_e+p_e),\\
 n_v\mu_v
 &=\sum_{x\in S_v}x+\sum_{e\in E_v}(\mu_{u(e)}+p_e).
\end{aligned}
\]
Subtracting these two equalities yields
\[
 \sum_{i=1}^{n_v}L_i-n_v\mu_v
 =\sum_{e\in E_v}(t_e-\mu_{u(e)})=\sum_{e\in E_v}\Delta_e.
\]
Substitution into~\eqref{eq:centered-weights} gives
\begin{equation}\label{eq:vertex-recovery}
 \sum_{e\in\mathcal O(v)}\Delta_e R_e
 \le\sum_{e\in E_v}\Delta_e\overline R_v.
\end{equation}

We now sum~\eqref{eq:vertex-recovery} over all occupied intermediate
vertices. Each active-job arc occurrence $e=(v,u)$ occurs once on
the left at $v$ and once on the right at $u$. Each end arc occurrence
occurs only on the left. Hence
\[
 \sum_{e=(v,u)\ {\rm active}}\Delta_e R_e
 +\sum_{e\ {\rm end}}\Delta_e R_e
 \le\sum_{e=(v,u)\ {\rm active}}\Delta_e\overline R_u.
\]
Rearranging and applying~\eqref{eq:reverse-weights}, we obtain
\begin{equation}\label{eq:recovery-sum}
\begin{aligned}
 0&\ge\sum_{e=(v,u)\ {\rm active}}\Delta_e(R_e-\overline R_u)
       +\sum_{e\ {\rm end}}\Delta_e R_e\\
  &=\sum_{e\ {\rm active\ or\ end}}\Delta_e w_e.
\end{aligned}
\end{equation}

Let $\widetilde Q$ denote the deterministic collection of lists obtained
by the preceding pairings. We show that the last sum equals
$\Phi_{\rm rnd}(\widetilde Q)-\E\Phi_{\rm rnd}(\mathcal Q^*)$.

Consider an active-job or end arc occurrence $e$ leaving $v$.
Let $c_e$ denote its normalized contribution to the rounded cost
when starting at time zero. For an active-job arc, $c_e=F(Q(e))/(rA^2)$.
For an end arc,
\[
 c_e=\frac{F(Q(e))+P(Q(e))\widehat v(a(e))}{rA^2}.
\]
By the list identity in Section~\ref{sec:load-identity}, its contribution
in the deterministic reconstruction is $c_e+t_ew_e$. By
Lemma~\ref{lem:mean}, its expected contribution under the random
bijections is $c_e+\mu_vw_e$. The difference is therefore
\[
 (c_e+t_ew_e)-(c_e+\mu_vw_e)=(t_e-\mu_v)w_e=\Delta_e w_e.
\]
Start arcs have zero cost. Direct arcs have fixed starting times and
hence the same cost in both evaluations. Summing over the remaining
arc occurrences and applying~\eqref{eq:recovery-sum} gives
\begin{equation}\label{eq:deterministic-recovery}
 \Phi_{\rm rnd}(\widetilde Q)-\E\Phi_{\rm rnd}(\mathcal Q^*)
 =\sum_{e\ {\rm active\ or\ end}}\Delta_e w_e\le0.
\end{equation}
If all paths are direct, the sum is empty and equality holds.

\emph{4. Verifying the four assertions.}
For each predecessor rank interval $I$, the root selects exactly
$m_I=|I|-k_I$ start or direct arc occurrences. By
Lemma~\ref{lem:active-paths}, these occurrences determine $m_I$ paths
starting from $I$. Together with the $k_I$ reserved empty lists, we
obtain exactly $|I|$ lists.

Each active job occurs exactly once by the construction of the local
tables. The root tests ensure the prescribed multiplicities of the
smaller jobs and exactly one occurrence of each exceptionally long job.
Pairing the arc occurrences preserves these multiplicities. Thus every
job of $J_t$ occurs exactly once, and the machines in $H$ retain their
empty current lists. This proves (1).

The first sequence of pairs is determined by the reserved starting times.
Neither $k_I$ nor $x_I$ changes during the reconstruction. For the second
sequence, each end or direct arc occurrence retains its integer $q(a)$
and its assigned cell. Hence the reconstruction preserves the number
$N_\nu$ of endings and the sum $U_\nu$ of their integers in each cell
$\nu$. In particular, it preserves all values
\[
 b_\nu=\left\lfloor\frac{\sum_{\mu=1}^{\nu}U_\mu}{\tau_{l_\nu}}\right\rfloor.
\]
Since the minimizing entry satisfies the tests for the same two
sequences as the constructed choice, assertion (2) follows.

By A3.3, Part~2, every nonempty current list starts at a time
$x_I\le B_0A$. Consider a recovered path with active-job arcs
$e_1,\ldots,e_h$ and end arc $e_{\rm end}$. By~\eqref{eq:active-path-total}
and A3.3, Part~2(iii), its total processing time is at most
\[
 A\sum_{k=1}^h p_{e_k}+P(Q(e_{\rm end}))
 \le8B_0A+B_0A=9B_0A.
\]
A direct arc assigns either a list of processing time at most $B_0A$
or a single job of processing time greater than $C_2A$. This proves (3).

Finally, restore Smith order within each recovered list. Denote the
resulting lists by $Q'_i$ and their rounded later weights by $\widehat v'_i$.
Restoring Smith order cannot increase $F(Q'_i)$. It preserves the
starting time, processing time, total weight and rounded later weight
of each list. Hence the terms $x_iW(Q'_i)$ and
$(x_i+P(Q'_i))\widehat v'_i$ remain unchanged. Combining
\eqref{eq:deterministic-recovery} and~\eqref{eq:minimum-rounded}, we obtain
\[
\begin{aligned}
 \frac{\Phi(Q',\widehat v')}{rA^2}
 &\le\Phi_{\rm rnd}(\widetilde Q)\\
 &\le\E\Phi_{\rm rnd}(\mathcal Q^*)\\
 &\le\Phi_{\rm rnd}(Q)+\left(c_p+\frac1{C_0}+2c_s\right)\frac mK\\
 &=\frac{\Phi(Q,\widehat v)}{rA^2}
   +\left(c_p+\frac1{C_0}+2c_s\right)\frac mK.
\end{aligned}
\]
Multiplying by $rA^2$ gives
\[
 \Phi(Q',\widehat v')\le\Phi(Q,\widehat v)+O\left(\frac{mrA^2}{K}\right).
\]
This proves (4) and completes the proof of Proposition~\ref{prop:transition}.
\hfill$\square$

\subsection{Putting the approximation bounds together}
We first bound the cost of the schedule computed for a single rounded
block. We then reverse the rounding, restore the omitted jobs and combine
the schedules of the individual blocks. Finally, we apply the bound on
the choice of the offset from Lemma~\ref{lem:block}.

\begin{theorem}[Block reconstruction and assembly]\label{th:ratio}
If each modified block $\widehat I_B$ is scheduled with cost at most
$\OPT(\widehat I_B)+O(Z/K)$, recovery and offset selection return a
$(1+\varepsilon)$-approximation for sufficiently large absolute
$C_{\rm alg}$. Algorithm A satisfies this premise for
$\sqrt K\le m<K^2$.
\end{theorem}
\begin{proof}
For Algorithm A, Proposition~\ref{prop:transition} gives the local
extension error $O(mr(C_0A_0(r))^2/K)$. The compatibility properties
and recovery of actual lists in that proposition meet the hypotheses
of Lemma~\ref{lem:p-outer}. By that lemma and~\eqref{eq:p-gram},
the final table has a schedule $S^A$ with
$F(S^A)\le\OPT(J_B^A)+O(Z/K)$.
Write $F(S)=D(U)+\Psi(S)$ for a schedule on job set $U$, where
$D(U)=\tfrac12\sum_{j\in U}p_jw_j$ and
$\Psi(S)=\tfrac12\sum_i\|H_i^S\|_2^2$. The term $D(U)$ is
constant on each instance. Apply Lemma~\ref{lem:p-small} first
to an optimum $\widehat S^*$ of $\widehat I_B$ and then in reverse
to $S^A$. The resulting assignment $\widehat S$ satisfies
\[
 \Psi(\widehat S)\le\Psi(S^A)+O(Z/K)
                  \le\Psi(\widehat S^*)+O(Z/K).
\]
Adding $D(\widehat J_B)$ proves the premise for Algorithm A.

Now suppose the premise holds. The transfer from $\widehat I_B$
to $J^-$ costs $O(Z/K)$ by Lemma~\ref{lem:p-population}, and
\eqref{eq:modified-block-opt} bounds its starting cost.
Restoring $\mathcal L$ uses at most $D_{\mathcal L}(1+1/K)$ by
\eqref{eq:avg-rounded-interaction}. Since $Z^-\le Z-D_{\mathcal L}$,
the resulting rounded schedule has cost $F_B\le Z+O(Z/K)$.

For an offset $h$ let $Z_{h,B}$ be the optimum for all jobs of block
$B$ in the inflated data of Lemma~\ref{lem:block}. On the retained
jobs, Lemma~\ref{lem:round-count} and deletion from an inflated
optimum give $s_ps_w Z\le(1+1/K)^4 Z_{h,B}$. Reversing the
rounding incurs inflated cost at most $U_B=s_ps_w F_B$.
For a singleton block use the sum of its inflated own costs as $U_B$.
We have $U_B\le(1+O(1/K))Z_{h,B}$.
For an ordinary block $U_B\ge z_*^2$ because the maximum-energy
job was retained. The omitted jobs have total energy
$e\le z_* /(16K)$, and~\eqref{eq:restore-difference} bounds the
increase due to restoring them by $\sqrt{2U_B}\,e+e^2=O(U_B/K)$.
For a singleton block there is nothing to restore.

Thus concatenation for any offset has cost at most
$(1+O(1/K))\sum_{B}U_B$ by Lemma~\ref{lem:block}.
That lemma also gives an offset $h_*$ with
$\sum_B Z_{h_*,B}\le(1+16/K)\OPT$. Selecting an offset of minimum
score to relative precision $1+O(1/K)$ therefore gives
\[
 F(S_{\rm alg})\le (1+O(1/K))\sum_B U_B(h_*)
                  \le(1+O(1/K))\OPT .
\]
The surrogate input rounding of Section~\ref{sec:bit-wrapper}
adds another factor $1+O(1/K)$, which does not change this form.
Choosing the absolute power of two $C_{\rm alg}$ sufficiently large
makes the combined ratio at most $1+\varepsilon$.
\end{proof}

\section{Running time}\label{sec:running}
We bound the inner table of Section~\ref{sec:forward} and then sum
the work over the recursion, the outer table, and the density blocks.

\subsection{Counting the states of one transition}\label{p:runtime}
Each child handles the segments of the jobs in its subtree.
The parent sees the vertices whose equations are checked at the parent
or higher up, the uses of smaller pairs and the trial counters.
List starts and ends, idle machines and direct lists are chosen at
the root. We first bound the number of vertices needed at a join.

\paragraph{Counting vertices at a node.}
Call an intermediate vertex relevant at $N$ if an arc selected
in the subtree of $N$ uses it and its label is $N$ or an ancestor.
Count these vertices for the comparison paths of
Section~\ref{p:graph}, including those checked at $N$.
Let $\lambda=2^{-\operatorname{depth}(N)}$. For each scale $u$ and
label scale $v\ge\max\{\lambda,\lambda_0(u)\}$ there is at most one possible
label, the ancestor of $N$ at scale $v$. Write $q$ for its precision.

Put $z=\xi-\nu$ at a vertex. With the actual later weight used for
rounding, the two rounded coordinates of boundaries vary in opposite
directions by Lemma~\ref{lem:p-local}(1). Distinct coordinate pairs
then have $z$ values separated by at least $1/q$. Replacing the later
weight by its rounded value changes the remaining-weight coordinate
by at most $\lceil q/K\rceil/q=O(1/q)$, with only $O(1)$ possibilities,
as $q=O(K)$. Thus a $z$ interval of length $L$ contains $O(1+Lq)$
vertices for fixed $u$ and label. Vertices of scale $U_*$ use
only the root and contribute $O(\sqrt K)$ over the entire rectangle.

For every interior visit at scale $u$ the adjacent active positions
$j,l$ have $s(j),s(l)\le u$ and
\begin{equation}\label{eq:incident-z}
 |z-Z_j|+|z-Z_l|=O(u).
\end{equation}
Indeed, both segments have lengths at most $u$, their weights are
at most twice their lengths, and the coordinate errors are $O(s_0)$.
Consider $u\le \lambda^2$. If the label scale $v$ is at most $2\sqrt u$,
then all adjacent positions at this label lie in a $b$ interval of
length $O(\sqrt u)$ by~\eqref{eq:node-positions}. Otherwise the
label must be the lowest common ancestor itself. The two sets of
possible routes taken together meet both children. At every such
visit there is an adjacent position with $b$ at most the midpoint
plus $\sqrt u$, and one with $b$ at least the midpoint minus $\sqrt u$.
They may be the same position. At the maximum $z$ choose the former,
at the minimum choose the latter. In either case
\eqref{p:inversion} and~\eqref{eq:incident-z} give a range $O(\sqrt u)$
for $z$.

For $u>\lambda^2$ use only the incidence inside the subtree of $N$.
Its active position has class $O(\lambda^2)$ and $b$ lies in the interval
of $N$ enlarged by $O(\lambda)$ at each end. Equation~\eqref{p:inversion}
bounds the range of its $Z$ by $O(\lambda)$. This gives the sharper
bound $O(\lambda+u)$ for the range of the incident $z$.

Since $u\le U_*=O(1)$, $v\le1$ and $s_0^{-1}=O(\sqrt K)$,
\eqref{eq:adaptive-grid} gives
\[
 q=O\left(\sqrt{K/u}\,(\sqrt u/v)^{1/4}\right).
\]
Its sum over the possible dyadic $v$ is dominated by the term at
the smallest allowed $v$. The additive ones in $O(1+Lq)$ contribute
$O(\ell^2)$. The number of relevant vertices is therefore at most
\[
 O\left(\ell^2+\sqrt K+
 \sqrt K\sum_{u\le \lambda^2}(\sqrt u/\lambda)^{1/4}
 +\sqrt K\sum_{u>\lambda^2}(\lambda/\sqrt u+\sqrt u)\right)=O(\sqrt K).
\]
All three sums over dyadic scales are geometric. This estimate holds
for every outcome of the job divisions applied to the comparison
paths. The algorithm need only keep tables with at most $C_V\sqrt K$
relevant vertices for a sufficiently large absolute $C_V$.

\paragraph{State information passed to a parent.}
At every division retain the possible start and end positions so
they can be matched to machines at the root. For each shared vertex
store its coordinates and precision, the trial mean preceding time,
the partial numbers of entrances and exits, and the rounded sum of
arriving times. Also retain how many jobs of each small pair have
been used and the partial sums for the trial indices. The node label
determines when the vertex is discarded.

At each node, each job staying there chooses an arc specifying its
endpoints and preceding small jobs. At the root, every incoming
machine is assigned to one of four uses: start a path, take only small
jobs, stay idle with a high later weight, or take an exceptional
singleton. For the last use it suffices to count the machines reserved
in each incoming cell. Process exceptional jobs one per layer.
Each chooses a cell and a later weight. The cell must assign exactly
as many machines as the number of these choices. No separate row
per exceptional job is used. Up to $m$ final segments close the other paths.
Each direct low-weight choice and each path ending supplies one low
weight. An idle high-weight machine supplies one incoming load.
These conditions account for every machine and every small pair.

For fixed rows use the recurrence in Algorithm A, Step A3.3. An option specifies
the multiplicity of each of $O(\sqrt K)$ smaller pairs on one segment,
with $K^{O(1)}$ choices per multiplicity. Its other fields have
polynomial range. In the mean equations divide by $\gamma=K^{-4}$.
All coefficients, multiplicities and the integers in the index tests
of Lemma~\ref{lem:p-record} are $K^{O(1)}$. Thus every signed partial
sum has polynomial range. For the $O(\sqrt K)$ rows at any node,
enumerating these sums and trying each option takes $K^{O(\sqrt K)}$
times polynomial bit arithmetic.

To join the tables, enumerate compatible entries, require agreement of
the mean at each common vertex, and add their contributions. Include
the choices made locally at this node. Check balance and the mean
equation at every vertex labelled by the node, then discard these
vertices. All future choices are outside its subtree, so none can use
them. The remaining entries describe contributions to ancestors.
There is one such computation for each division under consideration.

\paragraph{Time along a branch.}
The order of enumeration matters here. For a specified division
compute both complete child tables, each for its own set of jobs,
\emph{before} enumerating pairs of entries or choosing any mean at
the parent. Return all possible boundary data from each child, keeping
a cheapest realization for identical data. This is valid because
exterior arcs interact with the processed choices only through the
recorded sums and means. In particular a choice of partial sums
never causes a new recursive call.

Let $T_h$ bound the time for a call at depth $h$, including all entries
returned, and let $L_{\rm enc}$ be the local encoding length. The
vertex bound just proved, the $O(\sqrt K)$ smaller pairs and the
bounds of Lemma~\ref{lem:p-record} give a nonrecursive cost
$P=2^{O(\sqrt K\,\ell)}L_{\rm enc}^{O(1)}$ per division, including
the product of the two tables and the local table.
With $B(\lambda)$ from~\eqref{eq:node-bits}, the recurrence is
\[
 T_h\le 2^{B(2^{-h})}(2T_{h+1}+P),\qquad T_{h_{\max}}\le P .
\]
Indeed the child job sets are specified by the division alone.
Since $h_{\max}=O(\ell)$ and $2^{-h_{\max}}=\Theta(K^{-1/4})$,
\[
 \sum_{h=0}^{h_{\max}} B(2^{-h})
 =O\left(\ell\sqrt K\sum_{h\ge0}2^{-h/128}
                   +\ell^4+\ell^2 K^{1/16}\right)
 =O(\sqrt K\,\ell).
\]
Unrolling gives $2^{O(\sqrt K\,\ell)}L_{\rm enc}^{O(1)}$ per
transition. This also covers the polynomial number of tree shifts,
the outer load indices and the at most $m$ rotations of each selected
extension. Backward and forward averages have polynomial bit length
since a common denominator divides the product of the positive vertex
populations and input denominators. Section~\ref{sec:bit-wrapper}
sums these bounds in the bit model.

\subsection{Bit time and reconstruction}\label{sec:bit-wrapper}\label{sec:nearlinear}\label{sec:additive}
Write $L=|I|$ and $N=n+m+2$. For the rational implementation in this section we charge bit operations on a random-access machine with ordinary binary rational input. Section~\ref{sec:bounded} specifies a sequential implementation for the additional bound on integer magnitudes. Two scans obtain integer lengths and leading bits. Take $C=C_{\rm alg}$ to be a power of two and write
$\varepsilon=P/Q$ with positive integer numerator and denominator.
Let $d$ be the bit length of $Q$ minus that of $P$.
Then $2^{d-1}<Q/P<2^{d+1}$. A comparison of $Q$ with $2^dP$
determines whether $\lceil\log_2(Q/P)\rceil$ is $d$ or $d+1$.
This gives exactly the $K$ specified in Section~\ref{sec:round-instances}.
Keeping $t+4$ leading bits of each numerator and denominator and dividing the short significands gives a $t$-bit dyadic significand and a signed binary exponent, for $t=\lceil\log_2(1000K(N+1))\rceil$. Exponents need $O(\log(2L))$ bits. Every datum changes by $1+O(2^{-t})$ and every fixed schedule cost by $1+O(1/K)$ in either direction. This applies even if the order optimum for the surrogate has a tie on the original data or conversely.

\paragraph{Block data and comparisons.}
All density comparisons and tests against energy cutoffs can use short significands and binary exponents, squaring for comparisons involving $z$. The two summands in each inflated coordinate have exponent difference $O(H+t)$ and can be added exactly before local normalization. The bounded spreads and geometric grids of Section~\ref{sec:round-instances} give $O(K)$ dyadic density intervals, $O(K)$ fine densities per interval, and $\poly(K,\log(2N))$ distinct job types. Their grid powers and denominators have polynomial bit length in $K,\log(2N)$. Store binary multiplicities as in Lemma~\ref{lem:work-count}. Keep identifier queues for individual jobs and the original jobs for each replaced set, so they can be restored by cumulative processing-time targets. Sort the $O(n)$ input job descriptions for each offset on these short fields. For the intermediate-machine rational computation, the block scores of Theorem~\ref{th:ratio} can be evaluated by scanning the restored rounded lists in their block units. Accumulate their costs in the inflated scale with $t$ significant bits. Their relative errors are $(1+O(2^{-t}))^{O(N)}=1+O(1/K)$. Large exponent differences require only a comparison with $t$ before discarding digits. Scanning and sorting for all $H$ offsets cost $N\poly(K,\log(2N),\log(2L))$ bit operations beyond the two input scans.

\paragraph{Reconstructing one block.}
For $m<K^2$, the modified block has $O(K^5)$ jobs. Store the
minimizing choices for the interval tables; a retained prefix is
an actual schedule. There are $O(K)$ intervals per block.
Expanding a solution, restoring identifiers and reinserting jobs costs
$b\poly(K,\log(2N))$ beyond its block optimization for $b$ input jobs.
For $m\ge K^2$ the compressed computation in
Section~\ref{sec:regimes} avoids expanding all the machine lists.

\paragraph{Summing over blocks and offsets.}
Let $b_h$ be the number of nonempty blocks for offset $h$ before
normalization. Choose a different representative job in each block.
If a representative uses $l_j$ input bits, its density satisfies
$|\lfloor\log_2 d_j\rfloor|\le l_j+3$, allowing for the initial
rounding. At most $2+2x/H$ blocks meet $[-x,x]$ on the logarithmic
density axis. For $b_h\ge8$, take $x=Hb_h/8$. At least $b_h/2$
representatives then have $l_j+3>x$, so $Hb_h^2=O(L)$, using
$n\le L$. Thus
\[
        b_h=O(1+\sqrt{L/H}).
\]
This bound is what permits an additive input term even if the job
densities span many blocks.

Write $G=\sqrt K\log(2K)$. One block costs
$2^{O(G)}\log^{O(1)}(2N+2L)$ beyond its per-job work. There are
$H=K$ offsets and $N=n+m+2=O(n)$ in the nontrivial case. Summing
over the occupied blocks costs at most
$2^{O(G)}(2+L)^{3/4}$. Here $\log^{O(1)}(2L)=O((2+L)^{1/4})$.
For $u,v\ge1$, Young's inequality $uv^{3/4}\le u^4/4+3v/4$
bounds this by $2^{O(G)}+O(L)$.

It remains to absorb the per-job work
$NK^a\log^b(2N)\log^d(2L)$ for fixed $a,b,d$.
Consider the largest of $\sqrt L,N,2^G$. If it is $\sqrt L$,
then $N\le\sqrt L$ and $K=O(\log^2(2L))$, so the work is
$O(\sqrt L\log^{O(1)}(2L))=O(L)$. If it is $N$, then
$L\le N^2$ and $K=O(\log^2(2N))$, yielding
$N\log^{O(1)}(2N)$. If it is $2^G$, all the factors together are
$2^{O(G)}$.

\begin{proof}[Basic running-time bound in Theorem~\ref{th:main-general}]
Theorem~\ref{th:ratio} gives feasibility and the approximation ratio
for the intermediate machine range.
Section~\ref{p:runtime} bounds the work of extending one table entry.
Summing over entries, blocks and offsets as above gives
$O(|I|+m+n\log^c(2n))+2^{O(G)}$ bit
operations for some absolute $c$, including the machine lists.
Substituting $K\in[C/\varepsilon,2C/\varepsilon)$ into $G$ yields
the claimed running time.
\end{proof}

\section{Faster bounds for small and large machine counts}\label{sec:regimes}

The preceding sections establish the intermediate-machine construction.
We now give the path-based constructions for the other two regimes.
Use the same sufficiently large
absolute constant in $K$ throughout.

\begin{theorem}[Accuracy dependence on the number of machines]\label{th:regimes}
With exact rational operations and the bit-cost accounting of
Section~\ref{sec:bit-wrapper}, the approximation scheme has accuracy term
\[
 \begin{cases}
 K^{O(\min\{m,\sqrt K\})},&m<K^2,\\
 K^{O(1)},&m\ge K^2 .
 \end{cases}
\]
The algorithm is deterministic and the additive bit cost is unchanged,
with a possibly larger absolute exponent $c$.
\end{theorem}

\paragraph{Common reduction.}
As before, use singleton lists if $n\le m$ and assume $m<n$ below.
Use the modified block $\widehat I_B$ and temporarily omit
replacement jobs shorter than $t_r/2$ as in
Section~\ref{sec:path-transitions}. Write
$W^*$ for the minimum waiting cost of the remaining jobs,
$D$ for their sum of own costs and $\widehat D$ for that of
$\widehat I_B$. Deleting the omitted replacements from a modified optimum, and then
optimizing the remaining jobs, gives
\[
 W^*+\widehat D\le\OPT(\widehat I_B)\le Z^-+O(Z/K)=O(Z).
\]
There is at most one omitted replacement per density. Reinserting them on least-interaction machines adds waiting cost at most
$\sum_r 2r A_0(r)Y_rt_r=O(Z/(mK))$.
It thus suffices to realize the remaining jobs with waiting cost
at most $W^*+O(Z/K)$. The transfers and insertions
of Lemma~\ref{lem:p-population} then apply without change. In particular
the jobs set aside for exceeding $KA_0(r)$ are restored separately.

\subsection{Few machines}\label{sec:few-machines}
When $m<\sqrt K$, process the remaining individual jobs in path-layer order.
There are polynomially many in $K$ by Lemma~\ref{lem:work-count}.
Use the vector of the $m$ stored forward loads as the index.
For each job $(p,w)$ try every machine with an allowed transition
$y\mapsto z+p$ for $z=(p/K)\lfloor Ky/p\rfloor$ and pay $wz$.
Only the chosen coordinate changes. Keep a minimum paid cost and a
predecessor for each vector at each step. The proof of
Lemma~\ref{lem:p-population} shows that an optimum is represented,
and~\eqref{eq:block-path-cost} bounds the resulting waiting cost by
$(W^*+D/K)/(1-1/K)$. There are $K^{O(1)}$ possible loads in all
layers, so the bit cost is $K^{O(m)}L_{\rm enc}^{O(1)}$ per block.
For $\sqrt K\le m<K^2$ use Algorithm A, with the bound established in Section~\ref{sec:running}.

\subsection{Many machines}\label{sec:many-machines}
Suppose $m\ge K^2$. We first solve a fractional machine path problem.
We round the numbers of path segments separately in each density
interval. The segments need to fit together, and their job counts
need to be corrected. We control both costs by bounding the time
before and the weight after each job on a fractional path.

\begin{lemma}[Rounding segments for many machines]\label{lem:band-round}
For $m\ge K^2$, the remaining modified jobs of a block can be
assigned deterministically with waiting cost at most
$W^*+O((1/K+K/m)Z)$.
\end{lemma}
\begin{proof}
\textit{A forward and a backward load.}
In the graph of Section~\ref{sec:path-transitions} use both the
forward stored time $y$ and a
backward stored weight $v$. A skip preserves both. At an occurrence
of $(p,w)$ from $[r,2r)$, write $A_r=A_0(r)$.
The forward rule rounds $y$ down to $z$ by the shared path transition, requires
$z\le C_3 A_r$, and outputs $z+p$. The backward rule takes the
weight $v'$ on the far side of the occurrence, rounds it down to
$z'=(w/K)\lfloor Kv'/w\rfloor$, requires $z'\le 2C_3 rA_r$,
and gives $v=z'+w$ on the near side. In the forward graph these are
arcs from $(y,z'+w)$ to $(z+p,v')$ within the layer.
Allow each possible backward coordinate at the source with $y=0$,
and require zero backward weight at the sink.
Use $C_3\ge1$. There are polynomially many coordinates because
$p\ge t_r/2$, $w\ge rp$, and each nonzero coordinate is a possible
output of one of the rounded rules. Skips advance the layer and
job arcs increase the forward coordinate, so this graph is acyclic.

Consider a minimum-cost fractional flow of value $m$ subject to
\eqref{eq:path-quotas}, charging $wz$ on each job arc. For this rational
construction it can be found by a polynomial-time LP algorithm
\cite{tardos}, since the constraint matrix has entries in $\{-1,0,1\}$.
Section~\ref{sec:short-flow} replaces this optimization by shortest-path
iterations that use polynomially bounded integers. In an optimum the deletion
and reinsertion argument of~\eqref{eq:avg-rounded-interaction} gives
$wX+pV\le wA_r$ for the true preceding time $X$ and following weight
$V$. Hence $X\le A_r$ and $V\le 2rA_r$. Rounding down from the two
ends represents the optimum, so the fractional charge is at most $W^*$.
On every allowed path the rounding losses in the two directions give
\[
 X\le\frac{z+p/K}{1-1/K}=O(A_r),\qquad
 V\le\frac{z'+w/K}{1-1/K}=O(rA_r).
\]
Indeed earlier time losses sum to at most $X/K$ and later weight
losses to at most $V/K$, and $p\le KA_r$, $w<2rKA_r$.
Decompose the fractional flow by successively subtracting a
source-to-sink path's bottleneck. Write $f_P$ for the resulting
positive path multiplicities and $c_P$ for the \emph{actual waiting
cost} on path $P$. There are at most as many paths as arcs, and
\begin{equation}\label{eq:real-wait}
 \sum_P f_P c_P\le \frac{W^*+D/K}{1-1/K}\le W^*+O(Z/K).
\end{equation}
The equality of the prescribed job totals is used here before rounding.

\paragraph{Segments and the cost of joining them.}
For each occupied density interval $[r,2r)$ cut every path $P$ into its part
before this interval, its segment $Q_P$ in this interval, and its
remaining suffix. Include empty segments. Abbreviate $A=A_r$ and
write $V_P$ for the true weight of the suffix. Define
\[
 U_P=W(Q_P)+V_P,\qquad
 b_P=\text{waiting cost internal to }Q_P+P(Q_P)V_P .
\]
Here $P(Q_P)$ denotes the processing time of the segment of path $P$.
Keep separate segment types for distinct path indices, even if
their job lists coincide.
The sum of the $b_P$ over the intervals of a path is $c_P$, since
each ordered pair contributes at its earlier job.

Both $U_P,V_P$ lie in $[0,C_7 KrA]$ for an absolute constant $C_7$.
Indeed, for the first job of either nonempty tail in interval $r'\le r$,
its own weight is at most $2Kr'A_{r'}$, the subsequent weight is
$O(r'A_{r'})$, and $r'A_{r'}\le rA$ by the scale formula.
The sums of the two weights with multiplicities $f_P$ are at most
$2mrA$ each by the job equalities and the same formula.
A segment containing a job of size $p>S A$, for a sufficiently
large absolute $S$, consists of just that job. Otherwise this job
would violate the forward bound at a later job or the backward
bound at an earlier job in the interval. Call such a segment large.
All other segments have length $O(A)$ by the forward bound at the
last job. For every nonempty segment $V_P=O(rA)$.

We shall round $f_P$ to integers $x_P$ separately in each interval,
keeping $\sum_P x_P=m$ and $\sum_P x_P b_P\le\sum_P f_P b_P$.
Regard a rounded occurrence of a job as a slot to be filled.
We need two further properties of the rounding. The first controls
the cost of attaching the segments, and the second lets us fill
the slots with exactly the prescribed jobs.

For a nonnegative vector $X$ of $m$ actual starting times, let
$C(X,Y)$ be the minimum scalar product with a multiset $Y$ of $m$
weights. It pairs increasing times with decreasing weights.
Write $U^x,V^x$ for the two multisets obtained by repeating each
value $x_P$ times. At the start of an interval, let $Y$ denote
the preceding interval's $V^x$. Before the first interval take
$X=0$, so no incoming comparison is needed. The first property is
\begin{equation}\label{eq:band-join}
 \left|C(X,U^x)-C(X,Y)\right|=O(KrA^2+rA\max_i X_i)
 \qquad\text{if }\ \sum_i X_i\le mA .
\end{equation}
This holds for the actual prefixes, since they use the prescribed
jobs of higher densities.

\paragraph{Rounding in phases.}
Keep every variable between the floor and ceiling of $f_P$ and
fix integral entries permanently. In a phase with $F$ fractional
entries, retain their total and the exact totals of each large
job type in this interval. At most $F/2$ large-type rows involve
fractional entries, since the nonempty supports are disjoint and
each contains at least two such entries by integrality of its total.
While $F$ exceeds an absolute constant, add the following equations,
each preserving its current left side.
\begin{enumerate}
\item For each of $U_P,V_P$ separately, let $R=rA$ for $U_P$
and $R=qA_q$ for $V_P$, where $q$ is the next occupied interval.
Skip the second order at the last interval, where $V_P=0$.
The outgoing weights are the incoming ones at $q$, so the same
maximum and mean bounds hold at the indicated scale.
Divide $[0,C_7KR]$ into the part below $8R$ and the remaining part,
increasing $C_7$ if needed. Divide each part into $\lfloor F/C_8\rfloor$ equal intervals
for a sufficiently large constant $C_8$. Within each interval order
the fractional variables by the value and split this order into
consecutive blocks of at most $C_8$ entries, using full blocks
except possibly the last. For each block keep both the count
and the sum of values, with the current multiplicities.
Thus, for example, the rows for a block $B$ of the first order
have coefficients $1$ and $U_P$ on $B$.
\item When $F\ge C_9 K$, also keep the total processing time
of the nonlarge slots at each exact density. These are $O(K)$
equations. For these same slots write
\[
 a=p/A,\qquad d=w/(rp),\qquad s\le a<2s
 \quad\text{with $s$ dyadic}.
\]
There are $O(\log(2K))$ size classes with $\sum_s s=O(1)$,
since $1/(2KY_r)\le a\le S$.
Set $h=\min\{K,\lfloor c_8\sqrt F\rfloor\}$.
For each class partition $[s,2s)$ into $\lceil sh\rceil$
equal intervals and $[1,2)$ into $h$ equal intervals.
Preserve the slot count in every product cell.
The number of rows is
$O(h^2+h\log(2K))$.
\end{enumerate}
Here are explicit sufficient inequalities for the constants.
For either weight order, there are at most $F/C_8$ full blocks
and at most $2\lfloor F/C_8\rfloor$ partial blocks, hence at most
$3F/C_8$ blocks. Two equations per block and two orders give at
most $12F/C_8$ rows. Let $a_1,a_2,a_3$ be fixed positive constants
bounding the number of density and product-cell rows by
$a_1K+a_2h^2+a_3h\log_2(2K)$. These constants depend only on the
size bound $S$ and the bounds on the number of densities and size classes.
The finite constant $D_*:=\sup_{K\ge2}\log_2(2K)/\sqrt K$ exists.
For $F\ge C_9K$ and $h\le c_8\sqrt F$, the number of extra rows,
including the total row, divided by $F$ is bounded by
\begin{equation}\label{eq:phase-row-budget}
 \frac{12}{C_8}+\frac1F+\frac{a_1}{C_9}
   +a_2c_8^2+\frac{a_3c_8 D_*}{\sqrt{C_9}}
 \le\frac14 .
\end{equation}
Choose integer $C_8\ge192$, then $c_8>0$ with
$a_2c_8^2\le1/16$, and then $C_9$ so large that the sum of its
two terms is at most $1/16$. Take the constant stopping threshold
at least $\max\{16,C_8,4/c_8^2\}$, so $1/F\le1/16$ and $h\ge1$
whenever a phase with product cells is performed. When $F<C_9K$
those cells and density rows are absent, and the first two terms
suffice.

Choose a vertex minimizing $\sum_P x_P b_P$ subject to these rows,
the large-type equations and the bounds. The current point is feasible.
At most $F/2+F/4=3F/4$ independent equations restrict the initially
fractional variables. If more than $3F/4$ entries were strictly between
their bounds at a vertex, the corresponding columns would be
linearly dependent, since the rank is at most $3F/4$.
A nonzero kernel vector supported on those entries would
give two distinct feasible points by sufficiently small perturbations
in either direction, contradicting extremality. Thus at most $3F/4$
entries remain fractional. For the last constantly many entries
keep just the total and the large-type equations. Their supports
partition the entries after including the complement, so choosing
the cheapest required roundings in each part is integral.
This completes the rounding in $O(\log(2K))$ phases.

\paragraph{Proof of the joining bound.}
For a distribution of values $y_P$ with multiplicities $z_P$ write
$H_z(t)=\sum_P z_P(t-y_P)_+$, where $u_+=\max\{u,0\}$.
For $y=U$ or $V$ with its own scale $R$, we have
\begin{equation}\label{eq:band-hinge}
 |H_x(t)-H_f(t)|=
 \begin{cases}
 O(R),&0\le t\le8R,\\
 O(KR),&t\ge0 \text{ in general}.
 \end{cases}
\end{equation}
In a phase all blocks on one side of $t$ preserve their contribution.
Only a block straddling $t$ can change it, by at most its constant
size times the interval width. This is $O(R/F)$ for the first
range and $O(KR/F)$ in general. The reciprocals of the successive
$F$ sum to $O(1)$. The final constantly many changes obey the
claimed bounds directly, using the fixed total when $t$ is beyond
the maximum value.

The initial distribution of $U$ is exactly that of the preceding
$V$ with fractional multiplicities. Thus the estimates
for $U^x$ and $Y$ are against a common distribution at the same
scale. In particular both sums of weights are at most
$2mrA+O(KrA)\le3mrA$ for $m\ge K^2$ and $K$ sufficiently large.

The sum of the $j$ smallest values is $\max_{t\ge0}(jt-H_z(t))$,
as seen by setting $t$ to the $j$th value. For $j\le m/2$ a
maximizer for either integer multiset lies in $[0,8rA]$ by its
mean bound. The two bottom sums therefore differ by $O(rA)$
for $j\le m/2$ and by $O(KrA)$ for all $j$.
With $X_{(0)}=0$, the sorted product is the sum over $i$ of
$X_{(i)}-X_{(i-1)}$ times the bottom sum of length $m-i+1$.
The increments corresponding to lengths above $m/2$ sum to at most
$2A$ by the mean bound on $X$. This proves~\eqref{eq:band-join}.

\paragraph{Matching counts and processing times.}
In this paragraph lengths are in units of $A$ and densities in units
of $r$. Large slots receive their exact types. Among the other jobs
match prescribed jobs $(a,d)$ to slots $(a',d')$ in the same class,
allowing unmatched jobs or slots. There is an integral matching with
\begin{equation}\label{eq:band-count-match}
 \sum_{\rm matched} s\bigl(|a-a'|+|d-d'|\bigr)
       +\sum_{\rm unmatched}s=O(B_m),\qquad B_m=K+m/K .
\end{equation}
To verify this, use the displayed costs as a transportation metric
within each class, with a dummy point at distance $s$ to absorb
unmatched counts. One may truncate the real distance at $2s$,
which just breaks a match into two unmatched endpoints.
In a phase preserving cells, each changed segment contains slots
of total class weight $\sum s=O(1)$. Cancel unchanged mass.
Within a cell both coordinate differences are at most $1/h$.
Thus transporting the changed counts costs $O(F/h)$.
For all consecutive initial phases with $h=K$ compare the endpoints
directly, since they preserve the very same cells. Their total cost
is $O(m/K)$, using $m$ segments. The remaining phases with cells
cost $O(\sum_{F=O(K^2)}\sqrt F)=O(K)$ by geometric decrease.
When the cell equations stop, at most $O(K)$ entries can still
change by at most one each. Sending all their changed slots to or
from dummies costs $O(K)$. Compose the transports. The endpoint
counts are integers, so minimum-cost transportation with both sides
augmented by enough dummies gives an integral matching with this
bound~\cite{amo}.

We also need a transport of \emph{processing time} on the density
line. Nonlarge processing time at each density stays exact until
$O(K)$ variables remain. Thus the sum of absolute differences of
these totals between prescribed jobs and final slots is $O(K)$.
Match as much mass as possible locally and use a dummy point at
distance one for imbalances. From each count match send
$\min(a,a')$ of its job to its slot as the primary part.
The total of these parts times their density displacements is
$O(B_m)$ by~\eqref{eq:band-count-match}. For the remaining supply
and demand a transport of cost $O(B_m)$ still exists. Indeed,
subtract the primary transport from the first transport, reverse
negative edges, and decompose the resulting flow, shortcutting in
the density metric. Include local matches for the common part
of residual supply and demand at each density at zero cost.
At a given density distribute the residual mass
among the individual jobs and slots with those residual amounts.
In particular, at most $O(B_m)$ mass is sent to or supplied by a
dummy. A dummy supply just leaves a slot partly empty.

For slot $i$ of length $a'_i$ write $u_i$ for the primary amount,
zero if unmatched. We shall use
\begin{equation}\label{eq:band-collision}
 \sum_i a'_i(a'_i-u_i)=O(B_m).
\end{equation}
For a matched slot the summand is at most $2s|a-a'|$.
For an unmatched one it is at most $4s^2=O(s)$ because $s\le S$.
Here and below large slots have $u_i=a'_i$.

\paragraph{Filling the slots.}
Attach the integer segments to the current lists by pairing increasing
$X_i$ with decreasing $U_P$, and let $V_i$ be the corresponding
outgoing suffix weight on machine $i$. Use as potential the waiting
cost already incurred plus the sorted product of the current loads
with the incoming weights. For the moment keep the outgoing weights
on their assigned machines. With the unfilled template jobs in
place, the change in potential is exactly
\[
 C(X,U^x)-C(X,Y)+\sum_P x_P b_P .
\]
Indeed the delay by the old prefix contributes $X_i U_P$, and the
second term in $b_P$ pays for the delay of the suffix by this segment.

To analyze the filling, assign every real job independently by
choosing a destination with probabilities equal to the fractions of
its processing time sent there. A part sent to a dummy goes to a
uniformly chosen machine. Also redirect to a uniformly chosen
machine every part sent to a slot on a machine with $X_i>C_{10}A$,
where $C_{10}$ is a sufficiently large absolute constant.
We bound the expected increase, continuing to charge only waiting
cost and the product with the assigned $V_i$.

First omit all redirected parts and all parts sent to dummies.
On the other machines retain slot order, breaking ties within
a slot arbitrarily. Each slot has expected processing time at most
its old length. If the total density displacement weighted by the
mass arriving at that slot in normalized units is $e$, its expected
weight exceeds the template weight by at most $rAe$.
The sum of these $e$ is $O(B_m)$.
Between distinct slots the expected pair cost is at most the
product of the two relevant expectations. Indeed the contributions
from distinct jobs factor and the same job never uses two slots.
The time preceding a slot, including $X_i$, is $O(A)$ in expectation
on the retained machines, using the template bound within a segment.
The outgoing term can only decrease in expectation. Hence the
increase from distinct slots and old prefixes is $O(rA^2B_m)$.
Within one slot every interacting pair has at least one job there
as a secondary part, since there is just one possible primary job.
By independence across jobs the expected internal interaction is
at most $2rA^2 a'_i(a'_i-u_i)$, now indexing by slots.
Equation~\eqref{eq:band-collision} bounds its sum by $O(rA^2B_m)$.

Conditional on a job of length $p$ being redirected or sent to a
dummy, its uniform placement costs at most $C_{11}rAp$ in expected
interaction, including the outgoing weight. In fact, the mean
prefix is at most $A$, the total length of all current jobs is at
most $mA$, and $\sum_i V_i\le3mrA$ by~\eqref{eq:band-hinge}
at the outgoing scale. The choices of other jobs are independent.
Counting a pair twice only increases this upper bound.
Dummy destinations therefore cost $O(rA^2B_m)$ in expectation.
For a discarded segment the prefix charge saved is at least
$C_{10}rA$ times its template length, which covers all its
redirections for $C_{10}\ge C_{11}$. This proves the claimed total
increase $O(rA^2B_m)$. Restoring Smith order inside the interval
can only improve the comparison.

\paragraph{Deterministic choice and load bound.}
Fix one job type $(p,w)$ at a time, keeping the other undecided
jobs independent with their original distributions. After Smith
ordering the dependence of the conditional expected cost on the
integer counts $N_i$ of this type is, up to a constant,
\[
 \sum_i \left(a_i N_i+pw\binom{N_i}{2}\right).
\]
Here $a_i=wX_i+pV_i$ plus the sum of
$\min(pw',p'w)$ times the fixed or expected counts of the other
current types $(p',w')$ on $i$. Choose the prescribed number of
smallest marginal costs $a_i+jpw$, $j=0,1,\ldots$, over all
machines. This minimizes the displayed expression. Its value is
at most the previous expectation, an average over feasible count
vectors. The minimization may use any machine, since the
fractional destinations were only a comparison. No random choices
are required.

Every chosen marginal costs $O(rAp)$, since before each choice the
mean marginal obeys this bound by the same total length and weight
estimates. Each unit of current processing time already fixed on
the selected machine contributes at least $rp$ to this marginal,
including the earlier copies of the type. Thus before the last
addition there the fixed current length is $O(A)$. The last job has
length at most $KA$. Each machine consequently receives $O(KA)$
processing time in this interval. Finally recompute the minimum
sorted product with $V^x$ for the new loads. This can only decrease
the potential.

\paragraph{Summing the changes.}
At the last interval the outgoing weights vanish. The initial
potential is zero. By~\eqref{eq:real-wait},~\eqref{eq:band-join}
and the linear objective used in each rounding, the final waiting
cost is at most
\[
 W^*+O(Z/K)+O\left(\sum_r
 \bigl((K+m/K)rA_r^2+rA_r\max_i X_i(r)\bigr)\right),
\]
where $X_i(r)$ denotes the load before interval $r$.
By the deterministic load bound,
$\max_i X_i(r)=O(K\sum_{q>r}A_q)$ over earlier intervals.
For $q>r$ use
\[
 rA_rA_q
 \le \tfrac12\sqrt{r/q}\,(rA_r^2+qA_q^2).
\]
The dyadic ratios give convergent geometric sums in both directions.
By~\eqref{eq:p-gram} the entire error is $O((1/K+K/m)Z)$,
which is $O(Z/K)$ for $m\ge K^2$.
\end{proof}

\subsection{Bit time and compressed reconstruction}
The network, its path decomposition, the phase programs and both
transports have polynomial size in $K$ and the local encoding length.
The path decomposition uses a common denominator of the fractional
arc flows. In each phase clear the denominators of the row coefficients
first. A common denominator of the preceding solution times the
absolute determinant of a nonsingular integer basis for the new
free variables suffices for the next vertex by Cramer's rule.
The coefficients come from the original segments, so the bit lengths
of these determinants are polynomial. There are $O(\log(2K))$ phases.
Transportation uses types and binary multiplicities. Only the two
endpoint transports are needed by the algorithm, since the phase
transports prove their cost bounds. For $b\le m$ use the direct
singleton solution.

To obtain the additive input term also for the polynomial accuracy
bound, we avoid work proportional to $K$ on every job. We give the
details because absorbing a factor $K$ per job in the exponential
term, as in Section~\ref{sec:bit-wrapper}, would lose the improvement
for large $m$.

\emph{Compress the input once.}
After the binary scans use $O(\log(2K))$ significant bits for each
processing time and weight, with a large enough constant to preserve
each within a factor $1+O(1/K)$. This suffices for every fixed schedule
by positivity. Use higher precision only for evaluations of sums.
Group jobs by the resulting pair of significands and binary exponents,
saving queues of identifiers. Write $L=|I|$ and $N=n+m+2$.
There are $O(1+L^{2/3})$ distinct exponent pairs. Indeed the number
with both absolute exponents at most $L^{1/3}$ is $O(1+L^{2/3})$,
and each remaining pair has a distinct representative whose input
requires $\Omega(L^{1/3})$ bits. Thus all offsets together require
only $(1+L^{2/3})\poly(K,\log(2L))$ work to form the blocks from
these groups, including the list of jobs omitted by the energy cutoff.
Within each block, the retained pairs have polynomially many types in
$K,\log(2N)$ by the spread bound of Section~\ref{sec:common-blocks}.
Indeed the original coordinates and the inflated ones differ by
factors between one and three. Normalization therefore leaves the
retained data, including all multiplicities, with polynomial local
encoding length. The possibly much longer list of omitted types is
handled by a scan of the groups and never enters a block optimization.

\emph{Keep repeated machine lists together.}
For $m<\sqrt K$ all modified jobs are already polynomially bounded
in number.
For the large-machine construction the start of an interval uses
runs of machines with the same current load and list. Keep the
multiset of outgoing weights separately, since it is freely sorted
at the next step. Sorting the input runs by $X_i$ and the segments
by $U_P$, keeping copies of each path contiguous when breaking ties,
then taking the union of their boundaries adds at most
the number of segment types to the run count.

In the count matching, fill each position in all copies of a
segment by consecutive batches of the matched job types. Use the
same numbering of copies at each position. The union of these
boundaries again adds only polynomially many runs, independently
of how many runs were present at the previous interval.
The residual time transport can split each slot's deficit in the
same proportions as all identical deficits at its density. Similarly
split the residual supply of each job by the proportions for its
density. This defines individual probabilities with the required
marginals. To evaluate the expected counts per machine, it suffices
to aggregate primary and residual processing amounts by job type
and machine run and divide by the job length and run multiplicity.
Uniform redirections just add a common amount on all machines.

To choose the cheapest marginal costs of a type, clear denominators
and binary search for the smallest integer threshold attaining
the required count. The number of terms below a threshold in each
arithmetic progression is obtained by integer division, multiplied
by the run length. Break ties in run order. All machines in a run
receive the same number except possibly at one boundary for the
last tied terms. This adds at most one run per type. The expected
counts used in later steps are the original ones for unfixed types
and the exact counts for fixed types, so no iterated conditioning
of rational probabilities is needed. The number of runs grows
additively over the polynomially many intervals. The omitted replacement jobs
can be inserted individually, splitting off one copy at each step.

To undo a replacement at a density $d$, put the original rounded
jobs of $S_{r,d}$ in runs by type. The targets $a_i$ of
Section~\ref{sec:recover-input} are constant within a run of machines.
Compute the cumulative allocation of that section on compressed
runs. For precision, isolate the machines whose target intervals
$(T_{i-1},T_i]$ contain a boundary of the job runs. There is at most
one such machine per boundary. For them use the given prefix formula,
evaluated from the job-run totals. Ignore zero targets.
In each remaining stretch the targets have a common value $a$ and
the cut points lie in a single run of jobs of length $p$. Consecutive
prefix floors give either $\lfloor a/p\rfloor$ or $\lceil a/p\rceil$
jobs per machine. The exact total follows from the two endpoint floors.
Give the larger quantities first. Every machine still differs from
its target by less than $t_r$ and the group total is unchanged, which
are the only properties needed in Lemma~\ref{lem:p-population}.
Compute these refinements for every density on the same initial
machine runs, then take the union of their boundaries. Their numbers
add. This proves that recovery up to this point uses polynomially many
runs even when the jobs being restored have very large multiplicity.

For a type of job set aside because $p'_j>KA_0(r)$, there are fewer
than $m/K$ copies by Lemma~\ref{lem:work-count}. Give one copy to each
of that many machines with lowest insertion interaction. The mean
interaction is at most the pre-batch average in
\eqref{eq:avg-rounded-interaction}, since the copies go to distinct
machines. The same proof of the total cost bound applies. Sort the
machine types by this key and split at most one run per batch.
This yields a compressed schedule of the rounded retained instance
$I'_B$ with cost $F_B\le (1+O(1/K))Z$.

\emph{Choose an offset before expanding any lists.}
Score an ordinary block by $U_B=s_ps_w F_B$. For a direct singleton
block score it by the sum of its inflated own costs.
For an ordinary block the retained lists have inflated cost at most
$U_B$ by rounding and $U_B\ge z_*^2$. Restoring omitted jobs increases
this cost by at most
$\sqrt{2U_B}\,e+e^2=O(U_B/K)$ by~\eqref{eq:restore-difference}
and $e\le z_* /(16K)$. Thus the full inflated cost is at most
$(1+O(1/K))U_B$ and, by Lemma~\ref{lem:round-count},
$U_B\le(1+O(1/K))Z_{h,B}$. The latter inequality also holds for
singleton blocks. Choose the offset minimizing the sum of the $U_B$
to relative precision $1+O(1/K)$. Positive sums over blocks or types
can use $O(\log(2KN))$ significant bits as in
Section~\ref{sec:bit-wrapper}. Costs on a repeated list are obtained
from the concatenation identity, using the arithmetic-series formula
for consecutive identical jobs. Lemma~\ref{lem:block} gives the same
approximation guarantee, after increasing $C_{\rm alg}$ if necessary.
Only now expand the winning machine runs and identifier queues, put
the omitted jobs on one machine per block, sort by surrogate density
and concatenate. This order also sorts the inflated densities, since
$d\mapsto(d+2\ell)/(1+2d/u)$ is increasing for the block endpoints
$\ell,u$ with $u/\ell>4$. Store only positive type counts, replacing
each occurrence by the next identifier from its queue. Empty lists
require no work until final output.

\emph{Sum the work.}
Let $F=K^{C\min\{m,\sqrt K\}}$ in the first case of the theorem
and $F=K^C$ in the second, for a sufficiently large absolute $C$.
All three ranges use the occupied-block estimate of
Section~\ref{sec:bit-wrapper} and the group bound, giving overhead at most
$F(1+L^{2/3})\log^{O(1)}(2L)=O(L)+F^{O(1)}$
by Young's inequality. Sorting the input groups and expanding the
answer have additional cost $N\log^{O(1)}(2NKL)$ beyond the scans.
For this term distinguish which of $\sqrt L,N,F$ is largest as in
Section~\ref{sec:bit-wrapper}, now using $\log K=O(\log F)$.
This gives $O(L+m+n\log^c(2n))+F^{O(1)}$ and proves
Theorem~\ref{th:regimes}.

\section{Polynomially bounded arithmetic}\label{sec:bounded}

We give an implementation of Theorem~\ref{th:regimes} in which even
the integers occurring \emph{during} arithmetic operations have
polynomial magnitude. Three issues arise. The width of a density
block is exponential in $K$ on the ordinary scale. Successive averages
can introduce unrelated denominators. Finally, exact solutions of the
path programs need only have polynomial \emph{bit length}, which
would allow exponential denominators. We address all three issues.

\begin{theorem}[Bound on integer magnitudes]\label{th:bounded}
Let $L=|I|$ be the length of the ordinary binary rational input,
$N=n+m+2$, and $K$ the accuracy parameter of
Section~\ref{sec:round-instances}. On a bit machine with sequential
input, output and a fixed number of sequential work tapes, the
deterministic $(1+\varepsilon)$ guarantee and the bit time
\[
 O(L+m+n\log^c(2n))+
 \begin{cases}
 K^{O(\min\{m,\sqrt K\})},&m<K^2,\\
 K^{O(1)},&m\ge K^2
 \end{cases}
\]
hold with integer arithmetic operands and results of magnitude
$(2+L)^{O(1)}$. In the main construction the numerical work after
input conversion uses integers of magnitude $(NK)^{O(1)}$.
This latter bound excludes input positions and raw exponent metadata.
For $K>L^2$ the stronger bound in terms of $L$ also implies the bound
in terms of $N,K$. The constants in the powers are absolute.
\end{theorem}

The output is a schedule. An input rational is supplied as a string
of bits and its value need not be polynomially bounded. We do not
request the exact value of the objective as an additional output.
Quantities such as the physical time unit of an interval, the optimum,
and real-valued expectations in a proof do not have to be formed.
The final algorithm first handles $m\ge n$ as described below, then
decides whether $K>L^2$ by the shifted-string comparison in
Section~\ref{sec:extreme-accuracy}. This comparison does not
materialize $K$. If $K>L^2$, use the trimming algorithm of that
subsection. Otherwise use the construction in
Sections~\ref{sec:local-units}--\ref{sec:short-time}.

\paragraph{Scope of the integer bound.}
Work-tape motion and access to a bit each cost a constant number
of operations. Head positions are implicit. Grouping and extraction
on the input side are implemented by sort and merge passes as
described in Section~\ref{sec:short-time}. This is a bound on the
arithmetic operands, including numerators, denominators, counters
and products before reduction. A pair of a significand and a scale
tag can denote a much larger physical quantity. For instance, an
input processing time $2^b$ already has exponential magnitude in $b$.
No polynomial space bound is asserted. On a flat random-access
machine, a single numerical address distinguishing $S$ records
requires $\lceil\log_2 S\rceil$ bits in the worst case. Such direct addresses are outside the sequential access model of the theorem.

As before we assume $m<n$ below. If $m\ge n$, emit the singleton
schedule directly. Even for a binary $m$ larger than any polynomial
in $L$, its delimiters need no large counter. For each set bit $j$
of $m$, traverse a full binary tree of height $j$, writing one
machine per leaf and using a queue for the first $n$ job identifiers.
A depth-first traversal uses a stack of return bits. Even charging
$O(\log(h+2))$ bits for a node of remaining height $h$, the cost of
one tree is $O(\sum_{h=0}^j 2^{j-h}\log(h+2))=O(2^j)$, so all
delimiters together take $O(m)$ bit operations.

The complete implementation and proof of Theorem~\ref{th:bounded}
are given in Appendix~\ref{app:bounded-proof}. That appendix treats
local scale representations, the sequential implementation of the
dynamic programs, approximate flow and elimination for the many-machine
case, recovery, and the separate extreme-accuracy case $K>L^2$.
The exact rational algorithms in Sections~\ref{sec:algorithms}--\ref{sec:regimes}
do not depend on these implementation details.

\section{Conclusion and open problems}\label{sec:conclusion}
For arbitrary positive job weights and any number of identical
machines, the accuracy term in Theorem~\ref{th:main-general} is
$2^{O(\varepsilon^{-1/2}\log(1/\varepsilon))}$.
The running time includes the individual machine lists.
The arithmetic implementation of Theorem~\ref{th:bounded} uses
polynomially bounded arithmetic integers with sequential table access.
The role of symmetry is specific: for any prescribed continuation,
sorting the available machine loads prices the best attachment of its
lists. This permits a single representative to stand for many
partial schedules, even when the number of machines grows.

\begin{proposition}[Size of the present enumeration]\label{prop:enumeration-size}
For infinitely many $K$, the particular enumeration of lower bounds in
A3.2 has $2^{\Omega(\sqrt K\log K)}$ trials, before feasibility tests.
This is not a complexity lower bound for the scheduling problem.
\end{proposition}
\begin{proof}
In A3.2 take
$m=K=4^h$, $g=0$ at a nonfinal stage and halve $[1,K]$ to $\sqrt K$
equal cells, which the enumeration allows for $C_R\ge1$.
It tries every nondecreasing tuple of $\sqrt K$ lower bounds from
$\{0,\ldots,K\}$. Already this one partition gives
\[
 \binom{K+\sqrt K}{\sqrt K}
 \ge (K/\sqrt K)^{\sqrt K}=2^{\Omega(\sqrt K\log K)}
\]
trials.\end{proof}
The conditional bound of Appendix~\ref{app:sh-direct} leaves open
whether a different algorithm can dispense with the logarithm.

Two questions remain.
\begin{enumerate}
\item Can the remaining logarithm in the exponent be removed, giving $2^{O(1/\sqrt\varepsilon)}$?
\item Can one construct the extensions of a representative directly,
with the same loss and time, using a simpler optimization than the
recursive division within a density interval?
\item In particular, can the sorted ending-weight data be represented
implicitly, or can one optimize over several compatible rank
partitions and lower-bound tuples without listing all of them?
Proposition~\ref{prop:enumeration-size} is an obstruction to the present explicit enumeration,
not to such an implicit optimization. These are open questions;
no time improvement is asserted here.
\end{enumerate}

\section*{AI methodology}
ChatGPT Astra 6.3 was used in developing algorithmic ideas, drafting and revising
the mathematical exposition, and checking selected proof steps and
typesetting. The author already checked several steps of the paper; the remaining ones will be verified soon.

\pdfbookmark[1]{References}{bibliography}

\begin{appendices}
\section{Running time of the original Skutella--Woeginger construction}\label{app:sw-direct}
In this appendix all density groups and rounding parameters are those
of Skutella and Woeginger~\cite[Sections~3--4]{lit-sw}.
Their outer group parameter is $q=\lceil36/\varepsilon^2\rceil$.
A group contains at most $q$ geometric intervals of ratio $q$, so its
density ratio is at most $q^q$. In their normalized subproblem let
$\bar L$ be the average load and let the rounded density levels be
$\beta^h$, $0\le h\le D$, where $0<\beta<1$ and
$\log(1/\beta)=\Theta(\eta)$ for the inner accuracy $\eta$.
To cover a density ratio $q^q$, the number of geometric steps of
ratio $1/\beta$ is at most $\lceil\log(q^q)/\log(1/\beta)\rceil$.
Using $\log(q^q)=q\log q$ gives $D=O(1+q\log(q)/\eta)$.
Let $k=\lceil1/\varepsilon\rceil$ only for this local comparison,
and put $B_0=k^2\log(2k)$. With inner tolerance
$\eta=\Theta(k^{-2})$, their rounded density count is
$D=O(k^4\log(2k))$, and $f=2^{O(B_0)}$.
Write $\beta^D$ for the smallest rounded density in their notation,
so $f=1+\beta^{-D}$. A safe choice in their inequality (4) is
$\lambda=\lceil C f^4(D+1)/\eta\rceil$ with an adequately large
absolute constant $C$. Indeed $\lambda\ge D+1$, and the excess
over one on its left side is bounded by a constant times
$1/\lambda+ f^3(D+1)/(\beta^D\lambda)$.
In particular $\lambda=2^{O(B_0)}$.

\paragraph{Dimensions and bounds for one rounded subproblem.}
Measure size in units $\bar L/\lambda^2$. A rounded job has integer
size $a$ with $\lambda\le a\le V=\lceil f\lambda^2\rceil$.
The smallest permitted size is that of a replacement small job.
The machine load cap in Section~3.2 of~\cite{lit-sw} becomes
$Q=\lfloor f\lambda(\lambda+2D+3)\rfloor$ in these units.
Their full table has $V(D+1)$ type coordinates. Delete coordinates of
zero demand and all configurations using them. Index the remaining
$d$ types by $t$, with size $a_t$ and demand $b_t>0$.
Also delete configurations using more copies of a type than its demand.
The precise column set after these deletions is
\[
 U=\{u\in\mathbb Z_{\ge0}^d:\ \sum_t a_t u_t\le Q,\ u_t\le b_t
       \text{ for every }t\}.
\]
The capacity is a test when constructing a column. Each column is
$(1,u)$; the right-hand side is $(m,b_1,\ldots,b_d)$, with $m$ the
machines available in this subproblem. Thus the matrix has $r=d+1$
rows and $v=|U|$ columns, including the empty configuration. Its
largest coefficient is exactly
\[
 \Delta=\max\{1,\max_t\min(b_t,\lfloor Q/a_t\rfloor)\}.
\]
Equality follows because a column consisting entirely of type $t$
is allowed up to this count. The costs and right-hand side do not
enter $\Delta$. With $J=\lfloor Q/\min_t a_t\rfloor$ each
configuration has at most $J$ jobs, giving
\[
 d\le(D+1)(V-\lambda+1),\quad
 v\le\min\{(\Delta+1)^d,\tbinom{d+J}{d}\}.
\]
Empty subproblems need no solver. For a nonempty one, enumerate the
columns by extending partial count vectors only while they satisfy the
two tests; each partial vector extends by zeros, so this costs
polynomial time per output column.

The only explicit bounds on $x_u$ are integrality and $x_u\ge0$.
The equations imply $x_u\le m$ and $x_u\le\lfloor b_t/u_t\rfloor$
whenever $u_t>0$. Omitting these redundant bounds gives precisely
the nonnegative standard form required by the few-row algorithm.
Neither their omission nor column pruning changes the optimum.
Here $r,\Delta,J=2^{O(B_0)}$ as upper bounds and
$v\le2^{2^{O(B_0)}}$.

With $c(u)$ the weighted completion cost of configuration $u$ in
Smith order, the configuration ILP is
\[
\begin{aligned}
\min\quad &\sum_{u\in U}c(u)x_u\\
\text{subject to}\quad &\sum_{u\in U}x_u=m,\\
 &\sum_{u\in U}u_tx_u=b_t &&(1\le t\le d),\\
 &x_u\in\mathbb Z_{\ge0} &&(u\in U).
\end{aligned}
\]
Applying the deterministic
optimization algorithm of Jansen and Rohwedder~\cite{jr} costs
$(r\Delta)^{O(r)}$ times a polynomial in the explicit ILP encoding.
Indeed, its exponential factor satisfies
\[
 (r\Delta)^{O(r)}=2^{O(r\log(2r\Delta))}
 \le 2^{2^{O(k^2\log(2k))}} .
\]
Column enumeration and the polynomial cost of encoding their rational
Smith costs fit this bound times $|I|^{O(1)}$. The block solves and
offsets of the original scheme fit the same full-instance bound.

\section{The fixed-power lower bound under SH}\label{app:sh-direct}
This proposition gives the conditional comparison in the introduction.
The algorithms and their approximation proofs are unconditional.
\begin{proposition}
Assume SH. For any fixed $0<\gamma<1/2$, a deterministic
$(1+\varepsilon)$-approximation for $P\|\sum_j w_jC_j$ cannot have
running time $2^{O(k^{1/2-\gamma})}|I|^{O(1)}$, even for $w_j=p_j$.
\end{proposition}
\begin{proof}
\emph{Use the published squared-load reduction.}
Theorem~2 of Chen, Tao and Verschae~\cite{lit-ctv} is stated under ETH.
We use their polynomial-time reduction for $q=2$ with the following
starting promise. Under SH, Corollary~5.1 of~\cite{mit} gives a constant
$\rho>0$ such that distinguishing a satisfiable 3CNF formula with $s$
clauses from one in which every assignment violates at least $\rho s$
clauses is impossible in $2^{O(s^{1-a})}$ time for any fixed $0<a<1$.
The bounded-occurrence and consistency reductions of~\cite[Appendix~A]{lit-ctv}
preserve satisfiability, lose at most a constant factor in the violated
fraction, and yield $t=O(s)$ variables. Thus the yes and no cases
satisfy the constant-gap promise used by the scheduling construction.

For $S=\sum_i L_i^2$, let $Y$ be their yes-case upper threshold and
$N$ their no-case lower threshold. The reduction gives $m=t^{1+o(1)}$
machines, target load $Q=t^{1+o(1)}$, $Y=\Theta(mQ^2)$, and
$N-Y=\Omega(t)$~\cite[Section~3.8.4]{lit-ctv}. Hence one can choose
$\delta$ a sufficiently small constant times $t/(mQ^2)$ so that
$(1+\delta)Y<N$ and $1/\delta=t^{2+o(1)}$.

\emph{Transfer to weighted completion time.}
Keep the machines and processing times and set $w_j=p_j$.
Write $F=\sum_jp_jC_j$ and $D=\sum_jp_j^2$. On a schedule without
idle time, expansion on each machine gives $2F=S+D$. Since $D$ is
independent of the assignment and $D\le S^*$, a schedule satisfying
$F\le(1+\varepsilon)F^*$ satisfies
\[
 S-S^*=2(F-F^*)\le\varepsilon(S^*+D)\le2\varepsilon S^*.
\]
Take $\varepsilon=\delta/2$. In a yes instance the returned
$S$ satisfies $S\le(1+\delta)S^*\le(1+\delta)Y<N$.
In a no instance every feasible schedule has $S\ge N$. Comparing
the returned value with $N$ therefore decides the promise. Now $k=t^{2+o(1)}$ and $|I|=s^{O(1)}$.
The proposed running time would be
$2^{t^{1-2\gamma+o(1)}}s^{O(1)}\le2^{O(s^{1-\gamma})}$,
contradicting the SH gap theorem.
\end{proof}
This conclusion excludes every fixed power improvement below $1/2$;
it leaves open savings such as $\sqrt{k}/\log k$ in the exponent.

\section{Partitioning the active jobs}\label{app:division}
We prove the encoding bound used in Lemma~\ref{lem:job-division}.
Section~\ref{p:selector} defines the tree and its routing rules.

The intervals $[L,R)$ of that tree concern $b_j$.
In this appendix we also subdivide the range of the first job
coordinate $\xi$ to approximate a function. These subdivisions are
independent of the rank intervals of Section~\ref{sec:extending-prefix}.

\subsection{Comparing two sets of positions}
We need a quantitative version of the representation in Kitagawa and
McCann~\cite[Corollary~2.6]{km}. We give the short calculation because
we also need a bound for a second function $T$ on the same curve.
The variable $v$ below will be a positive multiple of $\eta$.
For a continuous piecewise-linear function with finitely many pieces,
the total variation of its slopes is the sum of the absolute changes
of slope at its breakpoints.

\begin{lemma}[Comparing two minima]\label{lem:envelope-crossing}
Let $F_L(\xi,v)$ and $F_R(\xi,v)$ be the minima of two nonempty finite
families of affine functions $a\xi+bv+d$, with $|a|\le D$ and $|b|\le2$.
Suppose the smallest right coefficient of $v$ exceeds the largest
left coefficient by at least one.
For each $\xi$ there is exactly one $v=g(\xi)$ with $F_L=F_R$.
Both $g$ and
$T(\xi)=\min_i\{a_i\xi+b_i g(\xi)+d_i\}$, for any nonempty finite
family with $|a_i|\le D$, $|b_i|\le4$, are differences of two concave
piecewise-linear functions with Lipschitz constants $O(D)$.
In particular, their slopes have total variation $O(D)$.
\end{lemma}
\begin{proof}
Write $b_L$ for the largest left coefficient and $b_R$ for the
smallest right coefficient. When $v$ increases by $h>0$, $F_R$
increases by at least $b_Rh$ and $F_L$ by at most $b_Lh$.
Thus $F_R-F_L$ increases by at least $h$. It is continuous and takes
both signs, proving existence and uniqueness.

For $\lambda$ strictly between $b_L$ and $b_R$, define
$U_\lambda(\xi)=\max_v\{\min(F_L,F_R)-\lambda v\}$.
Below the crossing the smaller function is $F_R$ and the expression
increases in $v$. Above it the smaller function is $F_L$ and the
expression decreases. Thus
$U_\lambda(\xi)=F_L(\xi,g(\xi))-\lambda g(\xi)$.
This is the construction of~\cite[Section~2]{km} with signs reversed.
The set of points below the graph of $U_\lambda$ is the projection
of the polyhedron given by all the affine upper bounds, so $U_\lambda$
is concave and piecewise linear. It is $D$-Lipschitz in $\xi$ because
each function being maximized has this bound.

Choose $\lambda_1,\lambda_2$ one quarter and three quarters of the
way from $b_L$ to $b_R$. Subtracting the identities gives
$g=G_1-G_2$ with $G_i=U_{\lambda_i}/(\lambda_2-\lambda_1)$.
Each $G_i$ is $2D$-Lipschitz as $\lambda_2-\lambda_1\ge1/2$.
Furthermore,
\[
 T+4(G_1+G_2)
 =\min_i\{a_i\xi+(4+b_i)G_1+(4-b_i)G_2+d_i\}.
\]
All coefficients of the $G_i$ are nonnegative. Both this minimum
and $4(G_1+G_2)$ are concave and $O(D)$-Lipschitz. Their difference
is $T$. The slopes of a concave $D'$-Lipschitz function decrease
from at most $D'$ to at least $-D'$, giving total variation at most
$2D'$. Adding the bounds for the two components proves the claim.
\end{proof}

\subsection{Encoding a division of one processing-time class}

For $x>0$ let $\lfloor x\rfloor_2$ be the largest power of two at most
$x$, and set $\lfloor0\rfloor_2=0$. We work in the units of a single
class, so that multiplying an assignment cost by $s$ restores the
factor in~\eqref{eq:insert-vector}.

\begin{lemma}[Dividing one class]\label{lem:cheap-split}
Consider a nonempty continuing active class $s$ of $K^{O(1)}$
jobs at a node of depth $t$, with $c_{\rm act}s_0/2<s<w^2$,
where $c_{\rm act}$ denotes the active-job constant of A3.3.
Let $w=2^{-t}$, where $w=\Omega(K^{-1/4})$, and let $c$ be the cut.
The job vectors $u_k=(\xi_k,\eta_k)$ are given by~\eqref{eq:job-vector}.
There are equally many positions $j$, with unknown costs
$a_j\cdot u_k$ for $a_j=(a_{j,1},b_j)$. Suppose $|b_j-c|\le Cw$ for
a fixed constant $C$ and the $a_{j,1}$ lie in an interval of length
$O(\beta)$, where $\beta=w^{1/32}$.

Put $r_s=\lfloor\sqrt{s}\rfloor_2$. Positions with $b_j<c-r_s$ go
left, those with $b_j>c+r_s$ go right, and all others may go either
way. For a dyadic scale $d$ define
\[
 e_d=\left\lfloor K^{-1}w^{1/64}(w/d)^{1/2}\right\rfloor_2,
 \qquad d_j=\max\{r_s,\lfloor |b_j-c|\rfloor_2\}.
\]
Using $\ell=\lceil\log_2(2K)\rceil$, we can enumerate divisions of the
jobs from descriptions of length
\[
 O\left(\sum_{\substack{d\ \mathrm{dyadic}\\r_s\le d\le Cw}}
                     \bigl(\ell+\sqrt{\beta/e_d}\bigr)\right)
 \quad\text{bits}.
\]
Some enumerated division admits a bijection respecting the position
rules whose cost exceeds the unrestricted minimum by at most
$O(\sum_j e_{d_j})$. Each description can be decoded in polynomial
time in $K$ and the local encoding length.
\end{lemma}

\begin{proof}
\emph{1. The assignment and its dual.}
If $r_s>Cw$, the only division we use sends every job left.
Otherwise, subtract a common constant from the first coefficients and
subtract $c$ from the second coefficients. These changes add the same
total to every assignment. Write $a'_j$ for the resulting first
coefficient, with $|a'_j|=O(\beta)$. Fix a minimum-cost bijection.
The assignment linear program has an integral optimum~\cite{amo}.
Its dual maximizes $\sum_k\alpha_k+\sum_j\lambda_j$ subject to
$\alpha_k+\lambda_j\le a'_j\xi_k+(b_j-c)\eta_k$.
By complementary slackness the assigned position attains the minimum
at each job in
\[
 \alpha_k=\min_j A_j(\xi_k,\eta_k),\qquad
 A_j(\xi,\eta)=a'_j\xi+(b_j-c)\eta+\gamma_j,\qquad
 \gamma_j=-\lambda_j .
\]
Comparing positions $j,j'$ at the jobs assigned to each of them gives
$|\gamma_j-\gamma_{j'}|=O(\beta+w)$ by~\eqref{eq:vector-range}.
We may set one $\gamma_j$ to zero by a common shift.
Only the existence proof uses these functions.

\emph{2. Comparing groups of positions.}
Group the positions forced to each side by $d\le |b_j-c|<2d$.
Record the nonempty groups. If at most one side has a nonempty group,
send every job to that side, choosing the left if both sides are empty.
Otherwise compare each group at scale $d$ with the union of all opposite
groups at scales at most $d$, skipping empty unions. Every pair of
opposite groups occurs in a comparison. There are at most two
comparisons per scale.

For such a comparison put $v=d\eta$ and
\[
 A_j^{(d)}(\xi,v)=a'_j\xi+\frac{b_j-c}{d}v+\gamma_j .
\]
Write $F_L,F_R$ for the minima over the compared left and right
positions. The coefficients of $v$ have magnitude at most two and
the smallest right coefficient exceeds the largest left one by at
least one. Lemma~\ref{lem:envelope-crossing} gives a unique crossing
$v=g(\xi)$. Apply the same lemma to
\[
 T(\xi)=\min_{j:\,|b_j-c|\le4d} A_j^{(d)}(\xi,g(\xi)).
\]
The slopes of both $g$ and $T$ have total variation $O(\beta)$.
Also $|g|=O(1)$ on $[1,3]$ since at $v=0$ the two minima differ by
$O(1)$ and $F_R-F_L$ increases at rate at least one in $v$.

\emph{3. Approximating a crossing.}
The subdivision is motivated by the adaptive approximations of
Burkard, Hamacher and Rote~\cite{bhr} and Rote~\cite[Section~3]{rote}.
Fix one comparison and write $e=e_d$. For an interval $U$ write $3U$
for its concentric triple. Let $\mu$ put at each breakpoint the sum
of the absolute changes of slope of $g$ and $T$. Starting with $[1,3]$,
bisect $U$ precisely when
\[
 S_U=|U|\mu(3U)>e .
\]
Use closed intervals to evaluate $\mu$, assigning a job at a shared
endpoint to the right interval. For a child $V$ of $U$, $3V\subseteq
3U$ and $S_V\le S_U/2$. This gives depth $O(\ell)$, since the active
scales and tolerances have polynomially bounded reciprocals.

For $x>0$ the number of nodes with $S_U>x$ is $O(\sqrt{\beta/x})$.
Indeed, at a fixed width $h$ there are $O(1/h)$ intervals and their
triples overlap at most four times. Each qualifying interval uses
$\mu(3U)>x/h$, giving the other bound $O(h\beta/x)$. Summing the
smaller bound over dyadic widths proves the estimate. In particular,
if $U$ is internal and $\Lambda_U=\lceil S_U/e\rceil_2$, then
\begin{equation}\label{eq:split-code-sum}
 \sum_{U\ \mathrm{internal}} (1+\log_2\Lambda_U)
 =O\left(\sum_{q\ge0}\sqrt{\frac{\beta}{2^q e}}\right)
 =O(\sqrt{\beta/e}).
\end{equation}
Here the $q$th term counts nodes with $S_U>2^q e$ up to an absolute
constant.

Each of $g,T$ differs on $3U$ from some affine function by at most
$3S_U$, by extending a linear piece and integrating the slope
difference. Record the tree and the values of $g$ at subdivision
endpoints rounded to multiples of $e$. Interpolating on a leaf gives
a function $\widehat g$ with $|g-\widehat g|\le7e$, by comparison
with the affine function on that leaf. The two outer endpoint values
cost $O(\ell)$ bits. At an internal node record the integer
$\log_2\Lambda_U$ and encode the rounded midpoint value by its
difference from the average of the two rounded endpoint values.
In units of $e/2$ this difference is an integer of magnitude
$O(\Lambda_U)$, by the same affine estimate. Unary coding of the
exponent followed by a signed binary difference uses
$O(1+\log_2\Lambda_U)$ bits. The tree shape takes a constant number
of bits per node. The algorithm never needs the values of $T$.

\emph{4. Classifying jobs.}
Apply all comparisons to each job using $\xi=\xi_k$, $v=d\eta_k$.
For $v>\widehat g(\xi)+14e_d$ discard its compared right groups, since
$F_L<F_R$. For $v<\widehat g(\xi)-14e_d$ discard its compared left
groups. In every undecided comparison $|v-g(\xi)|\le21e_d$.
A group attaining the minimum over all forced positions survives
every comparison. Discard descriptions that leave a job no survivor.

If the survivors are all on one side, send the job there. Its assigned
position is either on that side or flexible. Otherwise choose a
surviving group of largest scale $d$, using a fixed order for ties.
Its comparison includes an opposite survivor and is undecided.
The assigned position $j$ is flexible or belongs to a surviving
group. In particular $|b_j-c|\le2d$ and $d_j\le2d$.
Collect the undecided jobs according to this chosen comparison.
For each such collection choose the prescribed sides for its forced
positions and fix an arbitrary side for each flexible position.

\emph{5. Cost of exchanging jobs.}
Keep one collection fixed, writing $e=e_d$. For a position $j$
assigned to a job $k$ of this collection define
\[
 D_j(\xi)=A_j^{(d)}(\xi,g(\xi))-T(\xi).
\]
It is nonnegative, since $|b_j-c|\le2d$. At $\xi_k$ it is $O(e)$,
because the position attains the minimum at $v=d\eta_k$ and moving
to the crossing changes $v$ by at most $21e$. All coefficients of
$v$ in the definition of $T$ have magnitude at most four.

Let $U$ be any subdivision node containing $\xi_k$. On $3U$ the
function $D_j$ differs from an affine function by $O(S_U)$.
That affine function is bounded below by $-O(S_U)$ on $3U$ and
has value $O(e+S_U)$ at $\xi_k$. The distance from $\xi_k$ to either
endpoint of $3U$ is at least $|U|$. Evaluating at the endpoint in the
direction of decrease bounds the absolute slope by
$O((e+S_U)/|U|)$. Thus $D_j(\xi)=O(e+S_U)$ throughout $U$.
For any other job of this collection in $U$, moving from the crossing
back to its actual second coordinate again costs $O(e)$. Its original
position also belongs to the family defining $T$. Consequently using
position $j$ instead raises its value of $A^{(d)}$ by at most
$O(e+S_U)$. Summed over a bijection, the constants $\gamma_j$ cancel.

\emph{6. Encoding counts.}
For each subdivision node $U$, let $n_U$ be the number of jobs of
this collection in $U$ and $L_U$ the number of their original positions
to be sent left. All $n_U$ can be computed once the comparisons have
been decoded. Record $L_{[1,3]}$ exactly in $O(\ell)$ bits. For each
child $V$ of an internal node $U$, record only
\[
 \left\lfloor L_V/h_V\right\rfloor,\qquad
 h_V=\max\{1,\lfloor n_V/\Lambda_U^2\rfloor\}.
\]
The quotient is at most $2\Lambda_U^2$, so both child counts use
$O(1+\log_2\Lambda_U)$ bits. The code defines an interval of allowed
integers in $[0,n_V]$. Find consistent counts $L'_V$ by intersecting
each such interval from the bottom up with the sum of its children's
intervals. A sum of integer intervals contains every integer between
its endpoints. Starting with the exact root count, choose compatible
child counts downwards, breaking ties deterministically. Reject empty
intervals. The true counts certify consistency for the description
under consideration. At a leaf send the first $L'_V$ jobs left in a
fixed identifier order and the rest right.

The count error at a child satisfies
\[
 |L'_V-L_V|\le n_V/\Lambda_U^2\le n_V(e/S_U)^2,
\]
because the count is exact when $h_V=1$. To obtain a bijection,
match jobs to positions on the same side inside each leaf as far as
possible. At every internal node match residual jobs to residual
positions on their required side across the two children. After
matching in $V$, exactly $|L'_V-L_V|$ jobs and equally many positions
remain unmatched, with opposite sides. The root has no residual.
By Step~5 matches within leaves cost $O(e)$ extra each. A match
across the children of $U$ costs $O(S_U)$ extra, since $S_U>e$.
The total extra cost above the leaf matches is bounded by
\[
 O\left(\sum_{U\ \mathrm{internal}} S_U
           \sum_{V\ \mathrm{child\ of}\ U}|L'_V-L_V|\right)
 \le O\left(e\sum_{U\ \mathrm{internal}} n_U\,e/S_U\right)
 =O(e\,n_{[1,3]}).
\]
Indeed, for each job the ratios $e/S_U$ along its internal ancestors
sum to at most two, by the halving property of $S_U$.

\emph{7. Total cost and description length.}
For each job in a collection at scale $d$ its original position has
$d_j\le2d$, whence $e_d=O(e_{d_j})$. All jobs sent directly to one
side can keep their original positions. Summing Step~6 over the
collections gives the stated excess. By~\eqref{eq:split-code-sum}
the tree, rounded heights and counts of one comparison together use
$O(\ell+\sqrt{\beta/e_d})$ bits. There are at most two comparisons
per scale, and the occupancy flags fit the same bound. The algorithm
enumerates descriptions within this bound, rejecting malformed codes.
The dyadic powers in the tolerances can be computed by raising to
fixed integer powers. All subdivision coordinates, counters and
rounded heights have polynomial encoding length, and decoding uses
only the given jobs and the description.
\end{proof}
\clearpage
\section{Proof of the bounded-arithmetic implementation theorem}\label{app:bounded-proof}
We prove Theorem~\ref{th:bounded} under the sequential-access model
specified in Section~\ref{sec:bounded}. The direct-output case
$m\ge n$ was handled there. We henceforth have $m<n$.
\paragraph{Correspondence with the exact-rational construction.}
The following table identifies which operations are replaced and why.
The structural statements about schedules, partitions and graph
paths remain the same; the extra estimates in this appendix control
the cost lost in the numerical replacements.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29\linewidth}>{\raggedright\arraybackslash}p{0.34\linewidth}>{\raggedright\arraybackslash}p{0.30\linewidth}@{}}
\toprule
Exact-rational construction & Bounded-arithmetic replacement & Purpose\\
\midrule
Separate cutoff in each block & Global cutoff before choosing the offset (\ref{sec:local-units}) & Control the energy of omitted jobs once.\\
Original density exponents & Compress gaps by multiples of $K$ (\ref{sec:local-units}) & Preserve block membership and within-block costs.\\
Geometric rounding & Dyadic rounding (\ref{sec:local-units}) & Use short significands and exponent tags.\\
Scale $A_0(r)$ & Monotone dyadic upper bound $\bar A_r$ (\ref{sec:local-units}) & Bound local numerical values.\\
Exact prefix loads and means & Projected loads and repair potential (\ref{sec:short-dp}) & Bound errors without growing denominators.\\
Exact rational arc means & Denominator-free reverse joining (\ref{sec:short-dp}) & Avoid storing successive rational averages.\\
Fractional path LP & Shortest-path averaging (\ref{sec:short-flow}) & Produce a sufficient fractional distribution.\\
LP vertex computation & Approximate elimination (Lemma~\ref{lem:short-elimination}) & Preserve exact group sums and bound auxiliary-row drift.\\
Rational slot probabilities & Integral transshipment and marginal costs (\ref{sec:short-flow}) & Restore exact job quotas deterministically.\\
Very small tolerance & Trimming and modular sign comparisons (\ref{sec:extreme-accuracy}) & Handle $K>L^2$ without forming large integers.\\
\bottomrule
\end{tabular}
\end{center}
The implementation retains the same asymptotic number of table entries;
a fixed polynomial overhead in the work of an individual block is
absorbed in its accuracy-dependent term. The input and output streams,
in contrast, are treated by separate merge passes.

\subsection{Data and local units}\label{sec:local-units}

\paragraph{One cutoff before the offsets.}
Use the initial scans and the grouping of Section~\ref{sec:regimes},
retaining $O(\log(2K))$ significant binary digits in each coordinate.
Call these surrogate coordinates $p,w$. Their relative errors
are $O(1/K)$ and the cost of every fixed schedule changes by a factor
$1+O(1/K)$ in either direction. A signed exponent and a short integer
suffice. Leading bits, lengths and products of short integers also
suffice to compare the products $pw$ and the ratios $w/p$.

Choose an energy unit $E$, a power of two, by
$E\le\max_j\sqrt{p_jw_j}<2E$. Record only its exponent.
Temporarily omit all jobs with
$\sqrt{p_jw_j}<E/(16Kn)$. This is a single cutoff before inflation
and replaces the block cutoffs of Section~\ref{sec:round-instances}.
It is tested by squaring. The omitted jobs have total
$\sum\sqrt{p_jw_j}\le E/(16K)$. By the proof of
\eqref{eq:restore-difference}, adding them to one machine of a
Smith-ordered schedule of surrogate cost $F$ increases that cost by
at most
\[
 \sqrt{2F}\,E/(16K)+E^2/(16K)^2.
\]
We have $E^2\le\OPT$ for the surrogate problem. We will apply the
offset argument to the retained jobs alone, and restore the omitted
jobs only once.

\paragraph{Compressing the exponents.}
For a retained job write $i=\lfloor\log_2(w/p)\rfloor$.
The occupied integers $i$ may be very far apart. Replace the first
by its residue modulo $K$. Preserve each successive gap smaller
than $K$, and replace a gap $g\ge K$ by $K+(g\bmod K)$.
Write $i'$ for the new index. The change $\Delta=i'-i$ is a multiple
of the even integer $K$. In the new coordinates the job represents
\[
           (p\,2^{-\Delta/2}/E,\ w\,2^{\Delta/2}/E).
\]
The exponents change by integer additions. No powers with long
expansions are formed. Every offset gives the same groups of jobs
as before, and the same $\Delta$ applies throughout each occupied
block of that offset. Both block endpoints are multiplied by
$2^\Delta$. The inflation formula consequently applies exactly the
same changes of units to the inflated coordinates. Every within-block
cost is the original cost divided by $E^2$. The composition and order
of the blocks are preserved. Apply Lemma~\ref{lem:block} in the
original surrogate units, where all cross-block costs are defined.
The modified gaps are used only to compute within-block schedules
and scores. The new indices are $O(nK)$, and the normalized energy
of every retained job lies in $[1/(16Kn),2)$. These facts bound
the new coordinate exponents by $O(nK+\log(NK))$.

\paragraph{Dyadic rounding.}
In this section $Z$ denotes the optimum of the rounded retained
block in the new units. In an occupied block form the inflated
coordinates and round each upwards to a binary significand with
$O(\log K)$ bits. In adding the two positive terms use upward
rounding, with relative error at most $1/K$. For example, round each
term up to the same mesh of size at most $1/(4K)$ times the larger
term, chosen by its leading bit. A positive term below that mesh
rounds to one unit. This handles even a gap of $K$ binary places.
Then round the processing time and the resulting density upward to
a grid with $1+\log_2 K$ significant bits, and use their product as
the weight. These operations need only small products and divisions
of significands and adjustments of exponent tags.
No evaluation of $(1+1/K)^j$ is required.

The cost of every fixed list lies between its inflated cost and
$1+O(1/K)$ times that cost, by positivity. Densities can spill over
an old endpoint, but all still lie in a range of ratio $2^{K+O(1)}$.
Use the resulting dyadic intervals $[r,2r)$ exactly as before. There
are $O(K)$ of them, $O(K)$ possible densities per interval and
$O(K\log K)$ possible rounded processing times in any range of
polynomial ratio in $K$. These are the only grid properties used
in the population bounds. For $r=2^i$ use the local time and weight
units
\[
 T_r=2^{-\lfloor i/2\rfloor},\qquad W_r=rT_r,\qquad
 T_rW_r\in\{1,2\}.
\]
The normalized lengths $p/T_r$ and weights $w/W_r$ of the rounded
jobs of this interval lie between $1/(32Kn)$ and an absolute constant.
Indeed inflation multiplies each coordinate by at most three,
the energy bounds hold up to constant factors and $w/(rp)\in[1,2)$.
All these coefficients are exact dyadics with a common denominator
$(NK)^{O(1)}$.

\paragraph{Scales and projections.}
Retain $A_0(r)$ for the true average of the rounded data. In the
algorithm replace it by a dyadic upper bound $\bar A_r$ satisfying
\[
 A_0(r)\le \bar A_r\le4 A_0(r),\qquad
 \bar A_q\le \bar A_r,\quad q\bar A_q\ge r\bar A_r\quad(q\ge r).
\]
To construct it, compute in units of $T_r$. Each summand is an
earlier or current processing time, or a later weight divided by $r$.
Both conversions shift local coefficients towards smaller values.
Round each up on the mesh
$\rho=1/\lceil 64Kn^2\rceil_2$ before adding with multiplicities.
The error in the numerator of the average is at most
$n\rho\le1/(64Kn)$.
Since an occupied interval contributes at least $1/(32Kn)$ in total,
the rounded average is at most twice the true one. Round up to a
power of two to obtain $\bar A'_r$. Use
\[
                    \bar A_r=\max_q \bar A'_q\min(1,q/r)
\]
over occupied intervals. The two monotonicity properties of the
true average imply the stated bounds. These maximum comparisons
use exponent tags alone. In particular,
\begin{equation}\label{eq:bounded-gram}
       \sum_r mr\bar A_r^2=O(Z),\qquad
       (NK)^{-O(1)}\le \bar A_r/T_r\le (NK)^{O(1)}
\end{equation}
by~\eqref{eq:p-gram}. Use $\bar A_r,r\bar A_r$ as time and weight units from
now on. A cost in these units converts by the factor
$r\bar A_r^2=(\bar A_r/T_r)^2 T_rW_r$, a dyadic with polynomially bounded
numerator and denominator.

A projection to an interval means converting an earlier length to
units of $\bar A_r$ or a later weight to units of $r\bar A_r$, rounding down
on a specified mesh. By monotonicity the ratios of the respective
units are at most one. For a shift exceeding the bit length of the
coefficient plus the mesh precision the answer is zero. Thus one
never aligns two long strings of digits. In sums over job types use
the multiplicity after the projection. A sum of at most $J$ terms
counted with multiplicity loses at most $J\rho$ on mesh $\rho$.
We always calculate such sums afresh from the jobs or runs of the
list, independently of previous projected sums.

\paragraph{Exact local data after grouping.}
Use $t_r=\bar A_r/(KY_r)$ and the upper cutoff $K\bar A_r$ in the first
replacement, and $a_r=s_0\bar A_r$ in Algorithm A. In both replacements
choose the smallest power of two at least the prescribed ratio
of total size to target size, with a minimum of one. Also take
$G=\lceil4\sqrt K\rceil_2$ in the red and blue construction.
A multiplicity grows by less than a factor two compared with an
ordinary ceiling, and whenever it is at least two the individual
length is strictly above half the target. All totals are preserved.
The population and small-pair bounds of Lemmas~\ref{lem:work-count}
and~\ref{lem:small-inventory} follow with absolute constant changes.
The insertion estimates use an upper bound on the true average,
and every sum of squared scales is covered by~\eqref{eq:bounded-gram}.
The perturbation proofs of Lemmas~\ref{lem:p-population} and
\ref{lem:p-small} therefore still give $O(Z/K)$.

Within an interval, every processing time, weight, mark and portion
now has a common dyadic mesh of inverse-polynomial size in $N,K$.
Indeed each multiplicity is polynomial in $N,K$, all divisions
creating lengths are by powers of two, and there are only two
replacement steps. A piece has weight equal to a sum of products of
portions and original rounded densities. Its mean density can be
compared as a ratio of two short integers. The weight itself is
used for sums. A nonzero integer multiple of a common mesh remains
on that mesh under addition and subtraction.

\paragraph{Precision convention.}
All arithmetic rounding meshes below are inverse powers of two.
Some geometric partitions use other denominators, for instance
$\lfloor F/C_8\rfloor$, $h$ or $\lceil sh\rceil$ in
Section~\ref{sec:regimes}. Membership is tested by integer
cross-products with a fixed tie rule. The boundaries do not become
coefficients of the phase matrix. When we specify a
mesh to have a sufficiently large fixed exponent, the preceding
grids are held fixed. A sum of polynomially many products of fixed
degree of polynomially bounded local integers has polynomial
magnitude. A division of two such integers rounded to a specified
polynomial mesh also uses only polynomial integers. We allow
different fixed exponents at successive constructions. The number
of such choices is constant. In particular, increasing the precision
of a calculation never increases the number of job types or the
number of graph states in an earlier construction.

\subsection{Short arithmetic for the dynamic programs}\label{sec:short-dp}

\paragraph{The path coordinates.}
For the few-machine algorithm and the many-machine algorithm use
the forward path rule and, when needed, the backward rule of
Lemma~\ref{lem:band-round}, with $\bar A_r$ in place of $A_r$.
A nonzero stored time is the pair consisting of a job type and an
integer $b$ denoting $(1+b/K)p$ for that type. A stored weight is
specified in the same way. All nonomitted types satisfy
\[
  \frac1{2KY_r}\le\frac p{\bar A_r}\le K,\qquad
  \frac p{\bar A_r}\le\frac w{r\bar A_r}<2\frac p{\bar A_r}.
\]
Thus $b=O(K^3)$ suffices. For a test such as
$b'=\lfloor Ky/p'\rfloor$, compare $Ky$ with $h p'$ for candidate
integers $h$ up to the allowed maximum plus one. Reject a larger
quotient. A comparison of two short integers with exponent tags first
compares leading positions. Only when they agree is a shift of at
most the longer significand length needed. The arc charge $wz$ is
$b'wp'/K$ for the current pair $(p',w)$. It is a dyadic on the
common block cost mesh. This suffices for the few-machine recurrence.
Skips just copy tags, and the graph still has size $K^{O(1)}$.
The number of possible states is independent of the number of bits
used to write one job type. When several tags have equal value one
may identify them by the preceding comparison, or retain them with
the same tests on their values.

\paragraph{Projected loads for Algorithm A.}
Consider $\sqrt K\le m<K^2$. The actual number $J$ of modified
jobs in a block, including the additional replacements of Algorithm A,
is $O(K^5)$, since the first replacement gives $O(mK^3+K^2)$
jobs and the second adds at most $O(K(m+1)\sqrt K)$ jobs.
Thus $J\le K^6$ for sufficiently large $K$. Use $A=C_0\bar A_r$,
taking the fixed $C_0$ to be a power of two.
Use a mesh $\delta_{\rm pr}=K^{-12}$ in projecting earlier processing
times into units of $A$. This projection mesh is independent of
the tolerance in~\eqref{eq:admissible-segment}.
Keep the current processing times exact. At the end of stage $t$ let
$\ell_i$ be the sum of these lengths in physical notation, so that
\begin{equation}\label{eq:short-prefix}
 0\le L_i-\ell_i\le J\delta_{\rm pr} A.
\end{equation}
Only the coefficients $\ell_i/A$ are stored.
Use the projected lengths also in $p_{\max,i}$, in the sum of
squares for $B_t$, and in the rank index. Compute the power-of-two
ceiling in $B_t$ by comparisons of squares. In particular there is no
root extraction to growing precision. The bound on this scale in
the proof of Lemma~\ref{lem:p-outer} is unchanged up to constants,
since the projected squares only decrease and~\eqref{eq:bounded-gram}
holds. A preceding scale is bounded by the current scale up to a
constant, by~\eqref{eq:short-prefix}, monotonicity of $\bar A_r$ and
$J\delta_{\rm pr}\le1$.

At A2 use the preceding projected rank cells. In each cell compute
the mean of the stored projected loads, convert to current time
units and round the mean down to the mesh $\delta_{\rm pr}$. This uses the
cell population as divisor just once. The result $x_I$ differs
from the true mean by at most $(J+1)\delta_{\rm pr} A$ and does not exceed it.
Use the very same $x_I$ in all local tests and charges.
The norm bound for the first sequence remains valid because the means
were rounded down. To compute its integers when $B_H$ has a different
scale, use short-product comparisons as for the path coordinates.
Each index is computed exactly for its specified vector.

Here is why discontinuities at a cell boundary cause no difficulty.
For any nonnegative vector $v$ and any two vectors $u,u'$,
\[
 |\phi_v(u)-\phi_v(u')|\le\|u-u'\|_\infty\sum_i v_i,
\]
by testing either minimizing permutation in the other problem.
The weight of the present and future lists together is at most
$2mr\bar A_r$ by the scale formula and the preservation of interval totals.
Consequently replacing loads by projections, using the rank lemma
on these projections, and rounding their means costs at most an
additional $O((J+1)\delta_{\rm pr} mrA^2)$ at either end of a stage.
The local minimizer of Lemma~\ref{lem:p-local} is taken at the
actual algorithmic starts $x_I$. Its proof needs only the bound on
the sum of starts and the corresponding sum for the other jobs,
which still hold because the starts decreased.
Going back to actual prefixes in Lemma~\ref{lem:rotate} takes the
true mean in the averaging identity and incurs the same additional
error. No argument assumes that perturbed values give the old ranks.

\paragraph{Repair and choice of a representative.}
Use projected lengths throughout the repair in A4. During this repair
analyze the potential $F(S)+\phi_v(\ell)$, where $F(S)$ is the true
prefix cost for the rounded instance. A source has projected load
greater than $8A$ plus its largest projected job. A destination of
greatest projected load at most $4A$ has true load at most
$(4+J\delta_{\rm pr})A$. At least half the machines are eligible destinations.
Placing the chosen destination last among the eligible ones in the
sorted pairing gives it future weight at most $2rA$, since the
\emph{strictly later} jobs have total weight at most $mr\bar A_r$.
Moving the last job $j$ saves at least $(4-J\delta_{\rm pr})Aw_j$ in true
prefix cost, even if it is simply appended at the destination before
sorting. The projected delay increases by at most $2rA p_j$, which
is covered since $w_j\ge rp_j$. Each job still moves at most once.
Use~\eqref{eq:short-prefix} at the two ends of the repair.

For replacement decisions, score a prefix by charging each job for
the time through that job projected into its own interval, keeping
same-interval lengths exact. This defines one score per candidate,
recomputed from its lists. Over any prefix its error is at most
\[
  O\left(J\delta_{\rm pr}\sum_r mr\bar A_r^2\right)=O(J\delta_{\rm pr} Z).
\]
Accumulation uses the common dyadic cost mesh. At each index the
minimum of these scores loses at most twice this error against any
one candidate, independently of the number of relaxations. There
are only $O(K)$ stages. Choosing $(J+1)\delta_{\rm pr}\le K^{-3}$ covers all
these losses by $O(Z/K)$ in Lemma~\ref{lem:p-outer}.

\paragraph{The inner table and the division descriptions.}
Normalized durations, weights, rounded starts, candidate means and
later-weight choices of A3 are dyadics with common polynomial
denominators. The coefficients in the balance and entrance tests
are integers after division by their indicated mesh. The score of a
list or a selected family of arcs is a sum of products of two such
numbers. All magnitudes and all exact numerators and denominators
are polynomial in $N,K$. The number of possibilities for the
\emph{index fields} is as before, since durations and costs are
attached to a choice or a witness and do not become new counters.
Use a flag for an unattained entry.
Use integer upper bounds for enumeration caps. For example
$C'_R(\lceil\sqrt K\rceil+1+\lceil\log_2(2m)\rceil)$ for a fixed
integer $C'_R$ suffices for A3.2, using integer squares and bit
lengths. Likewise in~\eqref{eq:node-bits} round each positive term
up using fixed integer powers. This adds only a constant factor and
$O(1)$ bits per level to the bound.

Only the decoder of Appendix~\ref{app:division} is executed.
The assignment potentials, tilts, and probability distributions in
the proof of existence are never computed. In the description search
reject depths, logarithms of subdivision bounds and individual
integer fields longer than their proved limits before expanding
them. In particular the depth and the logarithm of each
$\Lambda_U$ are $O(\log K)$, since the total variation is bounded
and every tolerance is inverse polynomial in $K$.
Cap the \emph{value} of the unary logarithm before forming a power
of two. For coded endpoint integers $a,b$ in units of $e$ and the
signed midpoint correction $z$ in units of $e/2$, require $a+b+z$
even. The new endpoint integer is $(a+b+z)/2$. Reject inconsistent
parity and heights outside the stated absolute bound.
Endpoint heights are multiples of a common dyadic tolerance for
the comparison. Interpolation on an interval of dyadic length uses
a fixed number of operations with its two endpoints and the job
coordinates. Those coordinates involve only fixed-degree rational
expressions in local job data. The grids involving fixed fractional
powers can be selected by comparing fixed powers of integers, or
by using the indicated dyadic constant-factor choices.
Thus neither a long description nor an invalid guess induces a
large integer. A description is a sequence of short fields.

\paragraph{Joining arcs without a chain of denominators.}
In the proof of Proposition~\ref{prop:transition} the exact means
$\mu_v$ suffice as comparison values. Here is a different extraction
for the selected integral table entry. Work in units $A,rA$ and put
$\gamma=K^{-4}$. Include a terminal weight as a job of zero length
at the end of each low-weight list. Process vertices in reverse
topological order. At vertex $v$ the outgoing occurrences already
have complete continuations. Pair their weights in decreasing order
with the incoming values in increasing order, where
\[
 t_e=x_I/A\quad\text{for a start},\qquad
 t_e=b_u+p_e\quad\text{for an active arc from }u .
\]
Here $b_u$ is the normalized table mean and $p_e$ the normalized
length. By~\eqref{eq:mean-accuracy}, their average is at most
$b_v+4\gamma$. Opposite pairing therefore replaces the charges
$b_v W(B)$ for the outgoing continuations $B$ by charges $t_e W(B)$
at a total increase at most $4\gamma\sum_B W(B)$.
Adding the incoming arc's own table charge now gives exactly the
cost of the concatenation at its tail mean, or at its chosen start.
This telescopes from the sink to the source. Direct arcs are already
priced exactly. Along any resulting path each weight appears in at
most $O(1/s_0)$ such continuations by Lemma~\ref{lem:active-paths}.
The sum of job and terminal weights is $O(m)$ in the indicated units.
Thus the total additional cost is $O(m\gamma/s_0)=O(m/K)$.
All remaining weights actually used are sums of dyadic coefficients.
Sorting the recovered real jobs in Smith order can only help.

\subsection{Small-job rounding on a common mesh}\label{sec:cycle-mass}
The proof of Lemma~\ref{lem:linear-relax} preserves the common mesh
of the processing amounts. Its forward application to a real-valued
fractional minimum in Lemma~\ref{lem:p-small} is existential.
For recovery we implement its cycle and pairwise moves as follows.

For recovery, if $k_{iQ}$ of the $k_Q$ equal replacements of piece
$Q$ went to machine $i$, the initial mass of old job $j$ there is
\[
                  \sum_Q x_{jQ} k_{iQ}/k_Q .
\]
This is dyadic on a common polynomial mesh because all $k_Q$ are
powers of two. A cycle endpoint moves the minimum of some current
masses and remaining capacities and so preserves that mesh.
In units of $\bar A_r,r\bar A_r$ the linear price per unit of mass is
$\int_0^{d_j}H_i(u)\,du/(r\bar A_r)$ with the integral written in
physical units. Every contributing mass $z$ of density $d$ adds
$z\min(d,d_j)/(r\bar A_r)$. Within the interval use the exact old dyadic
densities. Higher intervals contribute projected lengths times
$d_j/r$, and lower ones contribute projected weights. Precompute
these prices to absolute error at most $1/K^2$ by a sufficiently
fine projection. On one machine there are at most $J$ masses.
The mesh $K^{-12}$ suffices since the additional factor $d_j/r$
is at most two and $2JK^{-12}\le K^{-2}$. Hold the resulting
dyadic prices fixed while rounding the interval. The error is charged
once to the final mass difference, of total absolute size at most
$2m$ in units of $\bar A_r$. Thus the extra loss sums to $O(Z/K)$ by
\eqref{eq:bounded-gram}. All endpoint tests now compare sums on
common meshes of fixed product degree.

\subsection{Many machines without exact linear programming}
\label{sec:short-flow}

For every $m\ge K^2$ use the segment construction of
Lemma~\ref{lem:band-round}. We implement the path distribution
and subsequent segment rounding with time polynomial in $K,\log(2N)$
per normalized block, independently of the size of the machine population.

\paragraph{A distribution on machine paths.}
Use the two-coordinate path graph of Lemma~\ref{lem:band-round}
with the short tags already described. Put
\[
        H_*=\sum_r r\bar A_r^2,\qquad mH_*=O(Z).
\]
Ignore an empty modified problem. The sum is an exact short dyadic
in block cost units. For a path $P$ let $n_{Pj}$ be its count of
type $j$, let $n_j$ be the demand, and let $c'_P$ be its total
stored charge divided by $H_*$. Every path has polynomial length in
$K$ and every normalized charge is $K^{O(1)}$, since an arc charges
at most $O(Kr\bar A_r^2)$. Write $d$ for the number of types. Choose
a power-of-two bound $B\ge2$ polynomial in $K$ on $d$, the graph
size, the number of slots per path, every $n_j/m$, and every $c'_P$.
Such a bound can equally be found from the graph and its longest
paths, rounding individual arc charges up to integer units for
this purpose. Set $\eta=K^{-10}$ and
$\tau=\eta/(128B^3)$, an inverse power of two.

Round each arc charge divided by $H_*$ upward on the mesh
$\tau/B$, obtaining path charges $\bar c_P$ within $\tau$ of $c'_P$.
For each target $a=0,\tau,2\tau,\ldots$ through $B+2$ define
a vector $g(P)$ by the coordinates
\[
 n_{Pj}-\lceil n_j/m\rceil_\tau,\quad
 \lfloor n_j/m\rfloor_\tau-n_{Pj}\quad(1\le j\le d),
 \qquad \bar c_P-a .
\]
Here $\lceil z\rceil_\tau=\tau\lceil z/\tau\rceil$ and
$\lfloor z\rfloor_\tau=\tau\lfloor z/\tau\rfloor$.
Take $B'=10B^2$ as a bound on $\|g(P)\|_2$. With $u_0=0$ repeat
for $t=0,\ldots,T-1$, where $T$ is a power of two in
$[(B'/\tau)^2,2(B'/\tau)^2)$,
\[
   P_t\in\arg\min_P u_t\cdot g(P),\qquad
   u_{t+1}=(u_t+g(P_t))_+ .
\]
The positive part is taken coordinatewise. The minimization is a
shortest path in an acyclic graph, allowing signed arc lengths.
All path-independent terms drop out. Keep the first target for which
every component of the empirical average of $g$ is at most $\tau$.

To prove success, the optimum assignment gives a distribution of
$m$ paths with the prescribed mean counts and mean stored charge
at most $W^*/(mH_*)$. At a target at least $\tau$ above that value
there is thus a distribution with $\mathbb E g\le0$. Even if the
displayed upper bound is loose, a target at most $B+2$ suffices by
using the actual mean stored charge of these paths. At such a target
$u_t\cdot g(P_t)\le0$, and
\[
 \|u_T\|_2^2\le T(B')^2,\qquad
       \sum_{t<T}g(P_t)\le u_T .
\]
The choice of $T$ proves success. Indeed, if $a_0$ is the true mean
stored charge of the optimum paths divided by $H_*$, the first grid
point at least $a_0+\tau$ passes and is at most $a_0+2\tau$.
Acceptance permits at most one further $\tau$ of charge error.
Each type count has mean error at most $2\tau$ including the
outward rounding. With $f_P$ equal to $m$ times
the relative frequency of $P$ at the first successful target,
\begin{equation}\label{eq:short-paths}
 \sum_P f_P=m,\qquad
 \sum_j\left|\sum_P f_P n_{Pj}-n_j\right|\le 2B\tau m,\qquad
       H_*\sum_P f_P c'_P\le W^*+3\tau mH_* .
\end{equation}
All $f_P$ have common denominator $T=K^{O(1)}$.
The number of targets and the iteration count are polynomial in $K$
alone. The updates add numbers on one dyadic mesh, and the shortest
paths use products of two such numbers. Integer parts of $u_t$ are
bounded by $TB'$. The scaling by $H_*$ is a single rounded division.

A job's own cost is at most $2K^2 H_*$. By~\eqref{eq:short-paths}
the own cost with these frequencies differs from $D$ by at most
$4K^2B\tau mH_*$. Applying~\eqref{eq:block-path-cost} on the paths
therefore gives
\[
  \sum_P f_P c_P\le
  \frac{W^*+D/K+(3+4KB)\tau m H_*}{1-1/K}
       \le W^*+O(Z/K).
\]
In particular the sum of the actual segment costs $b_P$ with these
frequencies over all intervals is at most $W^*+O(Z/K)$.

\paragraph{Correcting the groups before rounding.}
For each interval separately, group the segments by large singleton
type, together with a complementary group for all other segments.
The total demand of the large types is at most $m/S$ by the length
bound, so the prescribed size of the complement is nonnegative.
Correct all group totals exactly by shifting mass from surplus to
deficit groups. For each deficit create one fresh variable, even
if the group already has positive support. It is a singleton of
the required type with outgoing weight zero, or an empty segment
with weight zero for a deficient complement. The new segments
have $b_P=0$. Withdraw the required mass from any members of
surplus groups. The total deficit including the complement is at
most the sum of absolute discrepancies of the large types alone.
This procedure removes and replaces at most $2B\tau m$ units
of segment multiplicity, still on the same mesh. It cannot increase
the linear cost. With respect to the prescribed jobs the sum of
absolute nonlarge count discrepancies is now at most
$(2B+4B^2)\tau m\le\eta m$. The absolute time discrepancies,
summed over densities in units of $\bar A_r$, are $O(\eta m)$ because
nonlarge sizes are bounded.

Write $\widetilde f^{\,r}$ for the corrected frequencies in this
interval and define the rounding bounds by
\[
  \lfloor\widetilde f^{\,r}_P\rfloor\le x_P
                  \le\lceil\widetilde f^{\,r}_P\rceil
\]
for every old and new variable. Keep these bounds throughout the
phases. The uncorrected $f$ serves as the common reference at
each join. The corrected group sums are integers, so the corrected point is
feasible for these bounds and the exact group equations.

\paragraph{Precision for the segment programs.}
In an interval write $R=r\bar A_r$ for the incoming weight scale and
use $R=q\bar A_q$ for the outgoing weights when $q$ is the next interval,
as in~\eqref{eq:band-hinge}. Compute $U_P,V_P$ in their respective
units by projection to absolute error at most $\eta$. At the last interval take the outgoing value to be zero. The projected
values for ordering and for all phases are kept fixed. Compute
$b_P/(r\bar A_r^2)$ to absolute error at most $\eta$, by a finer projection
of the outgoing weight before multiplying by the length of the
segment, which is $O(K\bar A_r)$. The number of terms is polynomial in $K$.
Thus the phase rows and linear costs can have dyadic coefficients
bounded by a polynomial in $K$ and denominators polynomial in $N,K$.
The slot count and processing-time rows are exact in local units.
Use the phase equations of Section~\ref{sec:regimes} on these data.
The following lemma implements a phase with controlled absolute drift
in each auxiliary row and in the normalized objective. Its exact
group totals are preserved.

\begin{lemma}[Approximate elimination with exact group sums]
\label{lem:short-elimination}
Fix a phase starting with $F\ge1$ fractional coordinates in intervals
between consecutive integers. All other coordinates are fixed at integer bounds.
The coordinates are partitioned into groups with integer sums.
On the $F$ coordinates suppose a matrix of at most $F+1$ rows
includes the nonempty group indicators and has rank at most $3F/4$.
Let $M\ge1$ be an integer bound on the absolute entries of the matrix
and the linear objective. Assume dyadic input data. For an
inverse power of two $0<\theta\le1$ one can leave at most $7F/8$
fractional coordinates, preserving every group sum exactly, changing
each auxiliary row by at most $\theta$ in absolute value, and
increasing the linear objective by at most $\theta$.

The number of bit operations is polynomial in $F$, the input bit lengths (with ordinary binary denominators),
$\log(2M)$ and $\log(2/\theta)$. The integer magnitudes
are polynomial in $F,M,1/\theta$, the common input mesh denominators
and the bounds on the coordinates. One coordinate mesh can be reused
throughout all phases.
\end{lemma}

\begin{proof}
\emph{Parameters and free columns.}
The following choices make the size assertion explicit. One may
replace $F$ by a common upper bound $F_*$ in the parameter choices
only, using $F_*=F$ for a single phase. Choose
\[
 \begin{split}
 B_1&=\lceil F_*(F_*+1)M^2\rceil_2,\qquad
 \lambda^{-1}=\left\lceil100(F_*+1)^4(M+1)^2/\theta\right\rceil_2,\\
 s&=\lceil16B_1/\lambda^2\rceil_2,\qquad
 D_0=\lceil16s F_* B_1/\lambda\rceil_2,\qquad
 H_0=\max\{T_0,\lambda^{-1}\}.
 \end{split}
\]
Here $T_0$ is a common power-of-two denominator of the initial
coordinates. Use the mesh $1/H_0$ for the coordinates. Omit fixed
coordinates in every move. Let $f$ denote the number of still
fractional coordinates, and $A'$ the matrix restricted to these
$f$ columns. While $f>7F/8$, its kernel is nonzero, since removing
columns cannot increase rank. Empty indicators may be deleted.
There is no need to test numerical rank.

\emph{A direction without a spectral gap assumption.}
Use $\|\cdot\|_2$ for the Euclidean vector norm and the induced
operator norm of a matrix, and $\|\cdot\|_{\mathrm F}$ for the
Frobenius norm. Set $R=I-(A')^{\mathsf T}A'/B_1$. Its eigenvalues lie in $[0,1]$
since $\|A'\|_{\mathrm F}^2\le B_1$. It fixes every kernel vector.
Consequently
\begin{equation}\label{eq:elimination-residual}
 \max_i\|R^s e_i\|_2\ge 1/\sqrt f,\qquad
 \|A'R^s\|_2^2\le B_1\max_{0\le x\le1}x(1-x)^{2s}
                       \le B_1/(2s+1).
\end{equation}
The first inequality follows from $\|R^s\|_{\mathrm F}^2\ge1$.
For the second, diagonalize $(A')^{\mathsf T}A'/B_1$ and maximize
the displayed scalar function. Even a very small positive eigenvalue
is harmless, because we need a small residual.

We specify rounded squaring to avoid $s$ separate matrix-vector
iterations. For a matrix $Z$ let $[Z]$ round each entry to the
nearest multiple of $1/D_0$, breaking ties towards $+\infty$.
Put $Y_0=[R]$, $Y_{j+1}=[Y_j^2]$, and $k=\log_2 s$.
An entrywise rounding has operator norm error at most $a=f/D_0$.
For $e_j=\|Y_j-R^{2^j}\|_2$,
\[
 e_0\le a,\qquad e_{j+1}\le 2e_j+e_j^2+a,\qquad
 1+e_j\le (1+a)^{\,2^{j+1}-1}.
\]
The last inequality follows by induction from
$1+e_{j+1}\le(1+a)(1+e_j)^2$. For $j\le k$ this gives
\[
 e_j\le \exp(2sa)-1\le4sa\le \lambda/(4B_1),
\]
since $2sa\le1$. In particular every stored iterate has norm at
most two. No unrounded matrix power is stored.

Choose a column $v$ of $Y_k$ with largest squared norm.
Equation~\eqref{eq:elimination-residual} and the uniform error bound give
\[
 \|v\|_2\ge1/\sqrt f-\lambda/(4B_1)\ge1/(2\sqrt F),
 \qquad
 \|A'v\|_2\le\sqrt{B_1/(2s+1)}+\lambda/(4\sqrt{B_1})\le\lambda .
\]
In each nonempty group subtract its sum of entries of $v$ from
one free coordinate of that group. The resulting $h$ has exact
zero group sums. Each correction is at most $\lambda$, because the
indicator of the group is a row of $A'$. The groups are disjoint.
Thus
\[
 \|h\|_\infty\ge1/(2F)-\lambda\ge1/(4F),\qquad
 \|A'h\|_\infty\le(1+FM)\lambda .
\]

\emph{Move and round back.}
Choose the sign of $h$ with nonpositive objective derivative.
Move in that direction to the first endpoint of a free interval.
The step is positive and at most $4F$ since each free interval
has width one. The new point has unchanged group sums.
In each group round the free coordinates down to the mesh $1/H_0$
and raise as many of the entries with nonzero remainders by one
mesh unit as necessary. The target free sum is an integer because
the fixed coordinates are integers. Equivalently, the deficit in
mesh units is the sum of the discarded remainders and hence an
integer smaller than the number of positive remainders whenever
there is one. Coordinates landing on a bound remain fixed.
Every move fixes at least one new coordinate.

The change of an auxiliary row per move is at most
$4F(1+FM)\lambda+FM/H_0$. The one-sided objective increase is at
most $FM/H_0$. Even after $F$ moves the two bounds are at most
$\theta$, by the parameter choices. Stop as soon as $f\le7F/8$.

\emph{Sizes before division.}
Write $A'=P/Q$ with one power-of-two denominator, also covering
the objective coefficients. For the initial matrix use the
numerator $D_0(B_1Q^2 I-P^{\mathsf T}P)$ and denominator $B_1Q^2$
to obtain $D_0Y_0$ by entrywise integer rounding. Its temporary
numerators have absolute value at most $2D_0 B_1Q^2$.
Writing $Z_j=D_0Y_j$, compute $Z_{j+1}$ by rounding
$Z_j Z_j/D_0$ to integers. Every product sum before division has
absolute value at most $4F D_0^2$, also a bound on the squared
column norms in integer units. The signed, corrected direction has
the form $h=b/D_0$ with $|b_i|\le3D_0$.
The derivative test compares one integer dot product to zero.

Write the current coordinates as $a_i/H_0$. For $b_i\ne0$ let
$\Delta_i$ be the signed distance in integer mesh units to the bound
in the direction of motion. Choose $\ell$ minimizing
$|\Delta_i|/|b_i|$ by cross-products. Since $|\Delta_i|\le H_0$,
the actual endpoint coordinates in mesh units are
\[
                  a_i+\frac{\Delta_\ell b_i}{b_\ell}.
\]
Integer division with a nonnegative remainder after making the
denominator positive suffices for the floor and the remainder flag.
The numerator of the correction has size at most $3H_0D_0$.
The deficit is computed from the target group sum and the integer
floors. The denominator $|b_\ell|$ is discarded before the next
move. Thus none of these bounds grow by a product over moves.
There are at most $F$ moves with $O(1+\log s)$ matrix products per
move. This proves the claimed bit and magnitude bounds.
\end{proof}

\paragraph{Applying the elimination lemma.}
At the start of a phase, impose all large-type group indicators
and the complementary indicator in place of the redundant total
row. Each group with a fractional entry has at least two such
entries by the exact integer sum. These rows number at most $F/2$.
In either order the two ranges together use at most $3F/C_8$
blocks, by counting full blocks and at most one partial block per
subinterval. Thus the two orders give at most $12F/C_8$ rows.
For $F\ge C_9 K$, the extra rows for densities and product cells
number $O(K+h^2+h\log(2K))$. With the choices in
Section~\ref{sec:regimes} the auxiliary rows total at most $F/4$.
This proves the rank hypothesis by counting alone. Use the projected
$U,V$ and the projected linear costs throughout the phase.
The group indicators are exact. Apply Lemma~\ref{lem:short-elimination}
to the remaining fractional coordinates at each phase.

Set $F_*=T+d+1$, $T_0=T$, and choose a common integer bound
$M=K^{O(1)}$ on coefficient magnitudes. Indeed the only coefficients
are indicators, normalized projected weights, normalized costs, slot
counts and normalized nonlarge processing times on one path.
Take the fixed tolerance for every phase to be
\begin{equation}\label{eq:phase-tolerance}
        \theta=\left\lfloor\frac{\eta}{10(F_*+1)^2}\right\rfloor_2 .
\end{equation}
The support bound $F_*$ includes the added segments and is independent
of $m$. In particular $B_1,\lambda^{-1},s,D_0,H_0$ are all $K^{O(1)}$.
Only the input coefficient denominator $Q$ and the integer parts of
the coordinates need the additional polynomial dependence on $N$.
At the start of the next phase, form the auxiliary rows at the
current point. Keep the same boxes, exact groups and coordinate mesh.
At later phases the starting denominator divides $H_0$, so taking
$T_0=H_0$ in the lemma reproduces the same mesh.
For the final constantly many fractional entries, drop the auxiliary
rows and take the cheapest projected roundings within each group.
This leaves the group sums exact and cannot increase the projected
objective.

\paragraph{Effect on the joining estimate.}
For clarity, we verify the perturbation bounds with the true weights.
First work with the fixed projected weights. Within a phase, for
a normalized threshold $t$, each block entirely
below $t$ contributes to the change in the hinge at most
$(1+t)\theta$ from the errors of its two rows. A block above $t$
contributes zero. The one straddling block contributes $O(1/F)$
for low thresholds and $O(K/F)$ in general, as in the original
proof, because the change of any variable is at most one.
It suffices to consider thresholds up to the maximum possible value
$O(K)$, since above it the total multiplicity is exact.
There are $O(F)$ blocks and the sum of the successive $F$ is
at most $8F_*$ by geometric decrease. Hence the nonstraddling
errors sum to $O(F_*\theta)=O(\eta)$ for low thresholds and
$O(KF_*\theta)=O(K\eta)$ in general. The reciprocal-$F$ sum is
bounded by a geometric series. The last constantly many entries
give a further $O(1)$ or $O(K)$ respectively. Changing between
projected and true values costs $O(m\eta)$ by the Lipschitz
property of the hinge. Replacing the corrected frequencies by the
common reference costs $O(m\eta)$ for low thresholds and $O(Km\eta)$
in general, since the moved mass is at most $2B\tau m$.
For thresholds exceeding the maximum value the fixed total makes
the difference constant. We get~\eqref{eq:band-hinge} against the
original fractional path distribution with an extra factor $1+m\eta$.

The original distribution has mean at most $2R+O(\eta R)$ at
the respective scale. In fact a job in a later interval $q\le r$
has weight at most $2Kq\bar A_q\le2Kr\bar A_r$, and the total count error
is bounded in~\eqref{eq:short-paths}. The mean of either integer
multiset is thus at most $3R$ for sufficiently large $K$, since
$m\ge K^2$. The proof using sums of the smallest weights gives
\[
 |C(X,U^x)-C(X,Y)|\le
 O\bigl((1+m\eta)(Kr\bar A_r^2+r\bar A_r\max_i X_i)\bigr).
\]
In making the actual assignment, sort the projected values of $U^x$
and projected loads accurate to $\eta \bar A_r$. These projections can
be made from the compressed lists by using per-term precision divided
by a polynomial bound on the number of terms with multiplicities.
For every pairing the product sum changes by $O(m\eta r\bar A_r^2)$,
using the two mean bounds. Hence the chosen pairing loses at most
twice this additional amount. The minimum sorted product of true
values remains the potential in the proof. Finally, the change in
linear charges from using the projected objective and approximate
phase moves is $O((m+1)\eta r\bar A_r^2)$ per interval, since there are
$m$ segments and the sum of phase tolerances is $O(\eta)$.

\paragraph{Effect on matching.}
Consider the count transport of~\eqref{eq:band-count-match} in
units $\bar A_r,r\bar A_r$. The initial discrepancy of at most $\eta m$
nonlarge slots can be sent through dummies at cost $O(\eta m)$.
In each phase cancel unchanged counts and match the changed counts
inside each cell as far as possible. Each cell has net discrepancy
at most $\theta$. Its unmatched part uses a dummy at cost $s=O(1)$
per unit. There are $O(F)$ rows. Thus the original $O(F/h)$
phase estimate has an additional $O(F\theta)$ cost. For the consecutive
initial phases with $h=K$, compare the two endpoints directly as
before, adding the net discrepancies of intermediate phases.
The middle phases still cost $O(K)$ in total, and the last $O(K)$
variables still move by at most one each.
The density-specific mass rows incur the same total additive
$O(\eta)$ before they are dropped. With the initial errors included,
both transport bounds are therefore
\[
 O(K+m/K+\eta m)=O(K+m/K).
\]
In particular the primary and secondary filling argument and
\eqref{eq:band-collision} remain valid. Only the endpoint transports
need be computed. The intermediate fractional transports certify a
cost bound.

\paragraph{Integral transport with small integers.}
For each size class use the real count edges of that class and
a single dummy vertex, connected to the terminals in both directions
at cost $s$ per edge. A real match has the cost in
\eqref{eq:band-count-match}. The size and density coordinates are
dyadic here, since in this regime we use the first replacement only,
which leaves density unchanged. All edge costs become polynomial
integers under one dyadic scaling. Take terminal balances equal
to prescribed counts or negative slot counts and let the dummy
balance their sum. The fractional transport bound is an upper
bound on the minimum cost of a feasible real flow.

For completeness, solve this uncapacitated transshipment by exposing
the binary digits of the terminal magnitudes from most to least
significant. Double the preceding optimum and for each new nonzero
digit send one unit between its terminal and the dummy in the needed
direction, using a shortest residual path. Doubling a flow preserves
the absence of negative residual cycles, since reverse edges are
present exactly for positive flows. A shortest augmentation preserves
it as well. Indeed distances from the source make all reduced costs
nonnegative, and the reverse edges introduced on the path have
zero reduced cost. All vertices are reachable through the dummy.
Starting at zero, no negative cycle is ever present, so the resulting
integral flow is optimal even among real flows, by decomposing a
feasible difference into residual cycles. Use simple shortest paths
and at most the number of vertices minus one relaxation rounds
for distances. Distances are bounded by the number of vertices times
the largest scaled edge cost. The flow on any edge is bounded by the
sum of the terminal magnitudes, by the doubling recurrence.
The number of augmentations is polynomial in $K,\log(2N)$.

Decompose this transport in batches after canceling cycles.
A path through the dummy can be treated as two unmatched endpoints.
For the remaining processing time use the local matching and signed
subtraction of Section~\ref{sec:regimes}. At each density route its
net excess to or from the dummy before subtracting the primary flow.
All amounts are sums or differences of short dyadic lengths on one
mesh. Reversing negative edges, canceling cycles and shortcutting
paths need only comparisons and subtraction. Each path subtraction
exhausts an edge or a terminal balance. At density $d$ the residual
supply $u_d$ and deficit $v_d$ may both be positive. The flow
decomposition accounts only for their difference. Explicitly include
a shipment of $\min(u_d,v_d)$ from $d$ to $d$ at zero cost and use
the decomposed paths for the net balances. This supplies both full
marginals, even if all the net balances vanish. No operation loops
through the units of a large multiplicity.

\paragraph{Marginal costs and deterministic placement.}
Use the run representation of Section~\ref{sec:regimes}. For the
redirection rule test the projected prefix at threshold $C_{10}\bar A_r$,
increasing $C_{10}$ by a fixed constant if necessary. A kept prefix
still has length $O(\bar A_r)$ and a discarded prefix still pays for the
uniform redirections. In the analysis retain the exact independent
job distributions. The algorithm only needs the expected counts of
unfixed types to evaluate marginal costs.

Here is an explicit way to evaluate those counts without taking the
common denominator of many probabilities. The primary processing
amounts in each type and run are dyadic. For a residual shipment
of amount $b$ from density $d$ to density $d'$, give source type
$j$ and destination run $I$ the amount
\[
                 b\,\frac{u_{jd}}{u_d}\,\frac{v_{Id'}}{v_{d'}} ,
\]
where the $u$'s are residual supplies by type and in total, and the
$v$'s are residual deficits by run and in total. Skip zero totals.
Use this rule also for the local shipments. Primary matches stay
one-to-one between individual jobs and slots. Only the residual
shipments are split proportionally, first within the source type
according to remaining amounts and then within the run according to
individual slot deficits. Divide by the job length and the run size for an expected
count on one machine. For a dummy destination or redirection divide
by $m$ in place of the run size, adding the result uniformly.
For a dummy destination omit the factor involving the destination
deficit. When computing counts, include primary amounts on redirected
runs in the uniform rule. A dummy supply represents unused capacity.
Every summand uses only a fixed number of ratios of polynomial
integers. Runs later split by determinization inherit the same
per-machine expectations for unfixed types.

For a type $(p,w)$ divide its marginal progression by $r\bar A_r p$.
Its initial value is a sum of the normalized prefix and suffix
contributions and the terms
$\min(pw',p'w)/(r\bar A_r p)$ times the other type counts.
The common step $w/(r\bar A_r)$ is an exact dyadic. Evaluate the initial
value to absolute error at most $1/K^2$ by rounding each of the
just described contributions before summing. The numbers of terms,
run lengths and the reciprocal of $p/\bar A_r$ are polynomially bounded
in $N,K$. Hence a fixed inverse-polynomial mesh suffices. For each
type use the same mesh for all starting values and refine it to
include the step exactly. Binary search for the required threshold
as in Section~\ref{sec:regimes}, restricting each progression to
the prescribed number of jobs of that type. No large common
denominator is used.

If the type has $n_j$ jobs, choosing by these approximations increases
the conditional cost by at most $2n_j r\bar A_r p/K^2$ above the exact
minimum, by comparing the two count vectors on the same approximate
progressions. The sum is $O(mr\bar A_r^2/K^2)$ in this interval.
The largest selected marginal still has size $O(r\bar A_r p)$ by the
same average bound with the additive error. Consequently the load
increase per machine is still $O(K\bar A_r)$.

\paragraph{Total error for many machines.}
The joining error, including the factor $1+m\eta$, sums to
\[
 O\left((1+m\eta)K\sum_r r\bar A_r^2\right)
             =O\bigl((K/m+K\eta)Z\bigr).
\]
Indeed $\max_i X_i(r)=O(K\sum_{q>r}\bar A_q)$, and the geometric overlap
estimate of Lemma~\ref{lem:band-round} applies to the $\bar A_q$.
The remaining filling error is
$O(\sum_r (K+m/K)r\bar A_r^2)$ and all additional objective and
projection errors above are covered by $O(Z/K)$. We obtain the
same bound $W^*+O(Z/K)$ when $m\ge K^2$. Both kinds of linear
program have thus been removed from the implementation.

\subsection{Recovery, arithmetic size and time}\label{sec:short-time}

\paragraph{Restoring jobs.}
The omitted replacement jobs and the jobs set aside above $K\bar A_r$ can
be inserted using the same averaging argument with projected prices.
For a job of density $d\in[r,2r)$ the insertion interaction divided
by its weight is
\[
                 \sum_{j\text{ on the machine}}\min(p_j,w_j/d).
\]
In units of $\bar A_r$ compute this to absolute error at most $1/K$
by projections, with exact comparisons in the current interval.
For this fixed $d$ the only additional divisor in a later weight
term is $d/r$. Accumulate the projected weights before dividing.
Include multiplicities when setting the per-term precision.
Thus choosing a minimum or choosing a batch of the least prices
adds at most $2w\bar A_r/K$ per job over the exact average bound.
For a batch use distinct machines as in Section~\ref{sec:regimes}.
The total extra charge in an interval is at most
$4mr\bar A_r^2/K$ by its weight bound. The cumulative allocation that
undoes replacements at a common density uses only one interval's
exact lengths. Its prefix floors, including in the run implementation,
are divisions of polynomial integers. No re-rounding is needed.

\paragraph{Scoring offsets.}
Let $F_B$ be the cost of the restored rounded jobs in a block.
For a singleton block use the sum of its rounded own costs.
For every block use the computed order in the rounded units for
scoring. Its inflated cost in the normalized units is at most $F_B$.
After sorting the output within the block by the original surrogate
density it is still at most this bound, since the inflated density
is increasing in the original density. Every $F_B$ is bounded by
$1+O(1/K)$ times the optimal inflated cost in the same units.
Use the same deterministic projection rule to compute the sum
of $F_B$ for each offset. More explicitly, on a machine in Smith
order a term of its cost is $p_jw_k$ with $j$ no later than $k$.
It is at most $\sqrt{p_jw_jp_kw_k}=O(1)$ in the normalized units.
Both the within-interval product and any earlier time projected
to the later interval can be evaluated to absolute error
$1/(Kn^2)$ per pair by a fixed inverse-polynomial mesh. Compute
a repeated list's sum on its positive type counts, including the
usual $h(h+1)/2$ for a run of $h$ identical jobs. There are at most
$n^2$ terms counted with multiplicity across an offset.
The score thus has error at most $1/K$ in units of $E^2$.
The initial maximum-energy job was retained, so this is within
$O(\OPT/K)$ in the original units.

Choose the least computed score, expand only its schedules, concatenate
and restore the globally omitted jobs as above. Lemma~\ref{lem:block}
and the two input perturbations give cost $(1+O(1/K))\OPT$.
Fix the power of two $C_{\rm alg}$ sufficiently large to obtain the
claimed ratio. All fixed numerical thresholds used in tests may be
predetermined dyadic constants, selecting the upper and lower bounds
with slack.

\paragraph{Integer size.}
The stored and temporary arithmetic values in the construction are
integers of magnitude $(NK)^{O(1)}$. This includes the products
before division or rounding. The input scans also use counters and
exponents of magnitude $O(L+\log K)$. Lengths can be counted by
ordinary amortized binary increments in a scan. Reading the
original data never requires evaluating an entire numerator or
denominator as an integer. For $m<n$ and $K\le L^2$
all these integers are bounded by $(2+L)^{O(1)}$.
\paragraph{The local table tapes.}
No single index is needed for a whole exponential table.
Use delimited record sequences, with keys consisting of the individual
fields and descriptions generated by a traversal stack. Carry an
explicit realizing schedule or list of local selections with each
entry. These witnesses have polynomial size in the parameters of
the block computation. Consecutive scans and pairwise comparisons
suffice for joins and deduplication. Use a constant number of
work tapes, marking the active records and delimiters for the current
call. Keep the recursive order of Section~\ref{p:runtime}, returning
both tables before each join. In particular a scan to compare keys
does not repeat a recursive call. A simulation using delimited lists
can even pay a fixed polynomial overhead in the entire work of
\emph{one} block, since the total length used in that block is at
most a polynomial in that work. A scan ends at a delimiter. Head
positions and the number of records are never evaluated as integers.

\paragraph{The input and output tapes.}
Do not charge such a polynomial overhead on the whole input.
In two passes write short records for the jobs with their identifiers
and exponent tags. Compute binary lengths by amortized counting,
retaining only the required leading bits. Sort the short records
by type, keep the resulting identifier stream and write one summary
per group. All initial sorts and final joins on individual jobs use
ordinary merge passes on a fixed number of tapes, with a delimiter
between runs. A pass has linear cost in the number of records times
a polynomial in the maximum record length, and at most
$O(\log(2N))$ passes are needed. In a pass over general short
records this length is $O(\log(2NKL))$.

Process the offsets on copies of the group summaries. Sort summaries
by block and work on one block at a time, appending its compressed
result and the mapping from original types to rounded types.
Compare offsets by a scan of their scores and keep the best
compressed result. Copying these streams is part of the work on
summaries. For the winner emit positive production counts with
block, rounded type and machine tags. A run with a nonempty
machine list can be expanded across its machines with work charged
to the jobs it contains. Discard empty lists at this point.
Use a block-local ordinal for a rounded type if its internal
description is long. The number of such tags needed over the winner
is at most the number of jobs. Sort and merge against the type map
and then the identifier stream, consuming the prescribed number of
identifiers for each positive count. Restored jobs of a given
rounded type are interchangeable for the rounded cost bound.
Finally merge the omitted jobs, sort by machine and original
surrogate density and emit the lists. This needs no random lookup
into an exponential table or scan of all $m$ machines per block.

\paragraph{Summing the work.}
Apart from the stated enumeration, a normalized block takes
$\poly(K,\log(2N))$ bit operations.
In particular, the number of averaging iterations and of approximate
elimination steps is polynomial in $K$ independently of $m$, and
all searches over large counts use their bit lengths. The number of
normalized input types in one block is polynomial in $K,\log(2N)$
because there are $O(K+\log(2N))$ possible local binary exponents per
coordinate and polynomially many short input significands.
Use the compressed runs of Section~\ref{sec:regimes} in the large
case. The extra splits in matching and in fixing the marginal
progressions are still additive over the intervals. With few or
intermediate machines all modified jobs are explicitly available
in polynomial count in $K$.

By the input grouping bound of Section~\ref{sec:regimes}, at most
$(1+L^{2/3})K^{O(1)}$ different surrogate pairs need be processed
before the offsets. Gap compression cannot increase this number.
Even charging a block to each such pair for each offset, the total
work after grouping and before expansion is at most
\[
       (1+L^{2/3})\log^{O(1)}(2L)\,F
              =O(L)+F^{O(1)},
\]
where $F=K^{C\min(m,\sqrt K)}$ for $m<K^2$ and $F=K^C$ otherwise,
for a sufficiently large absolute $C$. Here $m<n$ and $N=O(L)$.
The input scans, grouping and expansion add
$O(L)+N\log^{O(1)}(2NKL)$, which is absorbed as in
Section~\ref{sec:regimes}. In particular we do not perform a full
block calculation separately for every job identifier.
The constants in the powers of the polynomial-time subroutines
may increase. The stated asymptotic time bounds are unchanged.

\subsection{An integer bound independent of the tolerance parameter}
\label{sec:extreme-accuracy}

Let $L=|I|$ and $N=n+m+2$. Even when $K$ exceeds every fixed
polynomial in $L$, the arithmetic integers can be bounded by a fixed
polynomial in $L$ alone. The following alternative for $K>L^2$
preserves both running times, including the refinement for few
machines. For $K\le L^2$ the preceding polynomial bounds in $L,K$
already suffice. We may assume $m<n$, since otherwise the singleton
schedule requires no optimization. Write $\varepsilon=P/Q$ as in
the input. To detect the large-$K$ case without constructing $K$,
compare $C_{\rm alg}Q$ with $2^{\lfloor\log_2(L^2)\rfloor}P$.
The former is strictly larger exactly when $K>L^2$.
Since $C_{\rm alg}$ is a fixed power of two, a comparison of shifted
binary strings takes linear time and counters of size $O(L)$.

\paragraph{Trimming partial schedules.}
Suppose $K>L^2$. Then $m<n\le L<\sqrt K$. Order the original jobs
by Smith's rule, with ties broken by identifier. Start with the empty
schedule. For each successive job append it in turn to every possible
machine of every retained schedule. Among all resulting candidates
choose one of minimum cost, retain it and remove it and every
candidate whose loads agree with its loads within a factor
$\rho=1+\varepsilon/(4n)$ in both directions on every machine.
A zero load agrees only with zero. Repeat until the candidate list
is empty. Store the assignments themselves. At the end return a
cheapest retained schedule.

After $j$ steps the restriction of any fixed comparison schedule
in this order has a representative whose cost and each load are at
most $\rho^j$ times their respective comparison values. Indeed,
appending to the same machine preserves the previous factor since
the added cost is $w(p+x)$ for old load $x$. If that candidate is
removed, its representative has no greater cost and each load is
at most $\rho$ times the candidate's load. Induction proves the claim.
Apply it to an optimum and use
$\rho^n\le\exp(\varepsilon/4)\le 1+\varepsilon$ for $0<\varepsilon\le1$.

Each positive load lies between $2^{-L}$ and $n2^L$. Partition this
range for counting purposes into half-open intervals with consecutive
boundaries in ratio $\rho$, including an extra interval if needed
at the upper endpoint. With a separate class for zero there are
$1+O(nL/\varepsilon)$ classes. Two retained schedules cannot occupy
the same product of classes. Thus at most
$(1+O(nL/\varepsilon))^m=K^{O(m)}$ schedules survive each step.
The classes and their indices need never be computed. Sequential
scans of candidate lists, using polynomial time in $L$ per comparison,
cost $K^{O(m)}$ in total, since $L<\sqrt K$. No integer indexing
all candidates is needed.

\paragraph{Exact comparisons by small residues.}
It remains to compare densities, costs and loads without evaluating
long rationals. For a cost difference expand each cost as a sum of
terms $p_jw_k$ and clear the product of all processing-time and
weight denominators symbolically. For a test $x\le\rho y$ compare
$4nQx$ with $(4nQ+P)y$ and clear the processing-time denominators.
For densities use cross multiplication. In all cases the sign is
that of an integer $z$ with $|z|<2^B$, where $B=8(L+1)$ suffices.
Indeed there are at most $2n^2$ terms and each uses at most one
input numerator or denominator from each datum, apart from a
factor at most $4n+1$. For any small prime, compute $z$ modulo
that prime by scanning the factors and reducing after each operation.
Omit the canceled denominators before reducing, so no inverse of
an input denominator is needed. The input integers themselves are
read one bit at a time for modular reduction.

Use all primes $\pi_1,\ldots,\pi_s$ up to $T=64(B+2)^2$,
found by trial division. Their product $M$ satisfies $M>2^{B+2}$.
To see this, $\binom{T}{\lfloor T/2\rfloor}$ divides
$\operatorname{lcm}(1,\ldots,T)$, since each prime power up to
$T$ contributes at most one to the exponent of its prime in the
binomial coefficient by the factorial formula. Consequently
\[
  2^T/(T+1)\le \operatorname{lcm}(1,\ldots,T)
       \le M^{\log_2 T},
\]
which gives the claim for this $T$. Neither $z$ nor $M$ is formed.
If all residues are zero, then $z=0$. Otherwise put
\[
  d_i=\bigl(z\,(M/\pi_i)^{-1}\bmod \pi_i\bigr),
  \qquad 0\le d_i<\pi_i .
\]
Compute $M/\pi_i$ modulo $\pi_i$ by multiplying the other primes
modulo $\pi_i$, and find its inverse by trial. The fractional part of
$\sum_i d_i/\pi_i$ equals that of $z/M$, because multiplying the
sum by $M$ gives an integer congruent to $z$ modulo every prime.
It lies in $[1/M,1/4)$ for $z>0$ and in $(3/4,1-1/M]$ for $z<0$.

For the comparison only, consider truncating each fraction after
\[
 D=\sum_i\lceil\log_2 \pi_i\rceil+\lceil\log_2(s+1)\rceil+3
\]
binary places. The total downward error is at most
$s2^{-D}<1/(4M)$, so the first fractional bit of the sum of the
truncations distinguishes the two signs. Compute this bit by
scanning columns $j=D,D-1,\ldots,1$ with initial carry zero.
The bit of $d_i/\pi_i$ in column $j$ is
$\lfloor 2(2^{j-1}d_i\bmod \pi_i)/\pi_i\rfloor$, computable by
modular doubling. Add these bits to the carry, read the parity
and replace the carry by half the sum rounded down. Use only the
parity at $j=1$. The carry is bounded by $s$ and all residues can be
recomputed on demand. This takes polynomial time in $L$ and uses only
integers of magnitude $L^{O(1)}$, without storing long products,
fractions or a long binary expansion of a comparison value.

Together the two cases prove Theorem~\ref{th:bounded}, and hence Theorem~\ref{th:intro-bounded}.\hfill$\square$

\end{appendices}

\begin{thebibliography}{99}
\bibitem{amo} R. K. Ahuja, T. L. Magnanti and J. B. Orlin.
\emph{Network Flows: Theory, Algorithms, and Applications}. Prentice Hall, 1993.
\url{https://mitmgmtfaculty.mit.edu/jorlin/network-flows/}.

\bibitem{bhr} R. E. Burkard, H. W. Hamacher and G. Rote. Sandwich approximation of univariate convex functions with an application to separable convex programming. \emph{Naval Research Logistics} 38 (1991), 911--924. \url{https://doi.org/10.1002/nav.3800380609}.
\bibitem{lit-ctv} L. Chen, L. Tao and J. Verschae. Tight running times for minimum $\ell_q$-norm load balancing: Beyond exponential dependencies on $1/\varepsilon$. \emph{Mathematics of Operations Research} 51(3) (2026), 2354--2392. \url{https://doi.org/10.1287/moor.2023.0231}. Conference version in \emph{SODA 2022}, 275--315. \url{https://doi.org/10.1137/1.9781611977073.14}.

\bibitem{lit-el} L. Epstein and A. Levin. An efficient polynomial time approximation scheme for minimizing the total weighted completion time on uniformly related machines. \emph{WADS}, LIPIcs 349, article~25, 2025. \url{https://doi.org/10.4230/LIPIcs.WADS.2025.25}.

\bibitem{hlp} G. H. Hardy, J. E. Littlewood and G. P\'olya. \emph{Inequalities}, second edition. Cambridge University Press, 1952, Theorems~43 and~368.
\bibitem{hks} D. Hermelin, T. Koana and D. Shabtay. Faster minimization of total weighted completion time on parallel machines. arXiv:2502.13631, 2025. \url{https://arxiv.org/abs/2502.13631}.
\bibitem{jr} K. Jansen and L. Rohwedder. On integer programming, discrepancy, and convolution. \emph{Mathematics of Operations Research} 48 (2023), 1481--1495. \url{https://doi.org/10.1287/moor.2022.1308}.

\bibitem{km} J. Kitagawa and R. J. McCann. Free discontinuities in optimal transport. \emph{Archive for Rational Mechanics and Analysis} 232 (2019), 1505--1541. \url{https://par.nsf.gov/servlets/purl/10096151}.
\bibitem{lit-kk} D. Knop and M. Kouteck\'y. Scheduling meets $n$-fold integer programming. \emph{Journal of Scheduling} 21, 493--503, 2018. \url{https://doi.org/10.1007/s10951-017-0550-0}.
\bibitem{kdi} A. Kramer, M. Dell'Amico and M. Iori.
Enhanced arc-flow formulations to minimize weighted completion time on identical parallel machines.
\emph{European Journal of Operational Research} 275 (2019), 67--79.
\url{https://doi.org/10.1016/j.ejor.2018.11.039}.
\bibitem{lm} E. L. Lawler and J. M. Moore. A functional equation and its application to resource allocation and sequencing problems.
\emph{Management Science} 16 (1969), 77--84. \url{https://doi.org/10.1287/mnsc.16.1.77}.
\bibitem{mit} MIT Hardness Group, J. Brunner, E. D. Demaine, F. Frei, T. Gomez, M. Hecher, J. Li and J. Lynch. ETH is Dead, Long Live SH. arXiv:2611.02650, 2026. \url{https://arxiv.org/abs/2611.02650}.
\bibitem{rote} G. Rote. The convergence rate of the Sandwich algorithm for approximating convex functions. \emph{Computing} 48 (1992), 337--361. \url{https://doi.org/10.1007/BF02238642}.
\bibitem{rothkopf} M. H. Rothkopf. Scheduling independent tasks on parallel processors.
\emph{Management Science} 12 (1966), 437--447. \url{https://doi.org/10.1287/mnsc.12.5.437}.
\bibitem{sahni} S. Sahni. Algorithms for scheduling independent tasks. \emph{Journal of the ACM} 23 (1976), 116--127. \url{https://doi.org/10.1145/321921.321934}.
\bibitem{lit-sw} M. Skutella and G. J. Woeginger. A PTAS for minimizing the total weighted completion time on identical parallel machines. \emph{Mathematics of Operations Research} 25, 63--75, 2000. \url{https://doi.org/10.1287/moor.25.1.63.15212}.
\bibitem{lit-smith} W. E. Smith. Various optimizers for single-stage production. \emph{Naval Research Logistics Quarterly} 3, 59--66, 1956. \url{https://doi.org/10.1002/nav.3800030106}.
\bibitem{tardos} \'{E}. Tardos. A strongly polynomial algorithm to solve combinatorial linear programs. \emph{Operations Research} 34 (1986), 250--256. \url{https://doi.org/10.1287/opre.34.2.250}.
\bibitem{woeg-dp} G. J. Woeginger. When does a dynamic programming formulation guarantee the existence of a fully polynomial time approximation scheme (FPTAS)?
\emph{INFORMS Journal on Computing} 12 (2000), 57--74. \url{https://doi.org/10.1287/ijoc.12.1.57.11901}.
\end{thebibliography}
\end{document}